\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm,headheight=14pt,headsep=12pt,footskip=23pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,46,64}
\definecolor{accent}{RGB}{12,90,100}
\usepackage{fancyhdr}
\usepackage[unicode,colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={A cascade for the singular generalized SQG equation on the torus},
 pdfauthor={Jianuo Xu},pdfsubject={Unforced active scalars with a positive-order velocity},
 pdfkeywords={gSQG, torus, finite time, active scalar, singular velocity}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\color{accent}ANALYSIS OF PDE \hfill PREPRINT \enspace / \enspace 26 DECEMBER 2026}
\par\vspace{1.6em}
{\raggedright\color{ink}\LARGE\bfseries
A cascade for the singular generalized SQG equation on the torus\par}
\vspace{.65em}
{\noindent\large Jianuo Xu\par}
\vspace{1.1em}
\hrule height .4pt
\vspace{1.1em}
\noindent\textbf{Abstract.}
We study the inviscid active scalar with velocity
$J\nabla\Lambda^{\alpha-2}\theta$ for $1<\alpha<2$.
For each exponent and each $S>0$ we construct a smooth mean-zero
datum on the two-dimensional torus with maximal smooth lifespan $S$.
The velocity stays bounded and has a continuous terminal trace.
Both fields have smooth spatial traces off a single point. There
the scalar has a flat maximum at each regular time, and minus the
curl of the velocity diverges with lower and upper logarithmic orders
$1$ and $25/16$. The main estimates concern the unstable band of
a shear layer, the selection of waves in a time-dependent shear, and
a global comparison profile adapted to a transported coordinate. A modified
clock in the finite truncation of the cascade permits a limit of
genuine solutions up to one common time. We also study the
loss of a logarithm in estimates uniform near the stationary endpoint
and the independence of kinetic energy from the conserved scalar
distribution and Hamiltonian.

\medskip
{\small\noindent\textbf{Formal proof.}
The accompanying Lean~4 development proves the finite-lifespan
theorem for the periodic equation and the pointwise growth laws.
Section~\ref{co:credit} describes the scope of the formal results,
authorship and AI assistance.\par}

\medskip
\noindent\textbf{Scope.}
With $\Lambda=(-\Delta)^{1/2}$, the equation on the angular torus is
\[
 \partial_t\theta+J\nabla\Lambda^{\alpha-2}\theta\cdot\nabla\theta=0,
 \qquad J(a,b)=(-b,a).
\]
The issue is the evolution of a single smooth finite-energy datum.
The Hamiltonian weights the square of the Fourier coefficient at $k$
by $|k|^{\alpha-2}$, and the kinetic energy uses
$|k|^{2(\alpha-1)}$. Even conservation of the complete distribution
of the scalar and of the Hamiltonian leaves the latter uncontrolled.
The velocity bound in the construction comes from the distribution
of the scales.

\medskip
\noindent\textbf{Structure of the argument.}
A thin strip generates a shear in its interior. A wave close to the
neutral frequency bends the strip so that a second, very weak
off-diagonal entry appears in the velocity gradient. Over a long
interval in the rescaled time this entry creates a large stretch.
The next strip is initially small in every fixed derivative norm,
yet its compression accelerates its own clock. The initial
amplitudes are chosen together with the velocity histories because
the total stretch of the preceding strip enters their definition.
The last part of the proof examines what survives the limit of
these finite choices, both at the origin and on the punctured torus.

\vfill
\noindent{\small\sffamily\color{accent}
MSC 2020 \enspace 35Q35 \enspace 76B03 \enspace 35B44
\hfill Original material under CC BY 4.0}
\clearpage
\tableofcontents
\clearpage
\section{Introduction}\label{in:sec}

Let $\mathbb T^2=(\mathbb R/2\pi\mathbb Z)^2$, $J(a,b)=(-b,a)$
and $\Lambda=(-\Delta)^{1/2}$. We consider
\begin{equation}\label{in:pde}
 \partial_t\theta+u\cdot\nabla\theta=0,\qquad
 u=\mathcal U\theta=J\nabla\Lambda^{\alpha-2}\theta,\qquad
 \theta(0)=f .
\end{equation}
We use real scalars. Our Fourier convention is
$\widehat f(k)=(2\pi)^{-2}\int_{\mathbb T^2}e^{-ik\cdot x}f(x)\,dx$.
The symbol of $\mathcal U$ is $iJk|k|^{\alpha-2}$ for $k\ne0$ and
zero at $k=0$. The input data in the main theorem have mean zero.
A constant may be added or subtracted in the construction.
A smooth solution on a closed interval has all joint derivatives
continuous up to the two faces, with one-sided time derivatives there.
We use the supremum of the lengths of such intervals starting at
zero as the smooth lifespan.

\subsection{The singular range}

For a transported scalar the vector $v=J\nabla\theta$ satisfies
\[
 (\partial_t+u\cdot\nabla)v=(v\cdot\nabla)u .
\]
Indeed, $-J(Du)^t=(Du)J$ by incompressibility. At $\alpha=1$,
$Du$ is obtained from $v$ by operators of order zero. This is the
analogy with vorticity stretching in three dimensions emphasized
by Constantin, Majda and Tabak \cite{CMT}. Their analysis of front
formation led to the question of finite-time breakdown for smooth SQG.
For $\alpha>1$, obtaining $Du$ from $v$ costs an additional
$q=\alpha-1$ derivatives. At the other endpoint, however,
$\alpha=2$ makes $u=J\nabla\theta$ tangent to every regular level
curve and the scalar is stationary. The order of the operator alone
therefore gives little information about the growth of a smooth
solution.

With our normalization the natural time of a strip of amplitude
$a$ and thickness $\delta$ is $\delta^\alpha/a$. This follows by
scaling both variables in the homogeneous multiplier. A single
isotropic rescaling of a smooth profile to a small length $\delta$
costs $\delta^{-m}$ in its derivatives of order $m$. If a sum of
initial profiles is made smooth by taking $a=o(\delta^m)$ for
every fixed $m$, its small strips have arbitrarily long initial
time scales. The construction makes their time scales short
\emph{during} the evolution. The shear from an earlier strip
compresses a younger one by a factor that enters its rate to
the power $\alpha$. We must obtain this compression with constants
valid at every step of an infinite sequence, for each fixed
$1<\alpha<2$.

\subsection{Main result and terminal behavior}

\begin{theorem}[Finite lifespan and the singular point]\label{in:main}
For every $1<\alpha<2$ and every $S>0$ there is an even,
mean-zero $f\in C^\infty(\mathbb T^2;\mathbb R)$ for which the
unique maximal smooth solution of \eqref{in:pde} has lifespan $S$.
It is smooth on every $[0,b]$ with $b<S$ and admits no smooth
extension through $S$. Both $\theta$ and $u$ have finite square
integrals uniformly up to $S$. The scalar distribution and the
Hamiltonian $\tfrac12\langle\theta\Lambda^{\alpha-2}\theta\rangle$
are conserved up to and including the terminal time, where
$\langle\cdot\rangle$ denotes spatial average.

The origin is the unique spatial maximum of $\theta(t)$ for $t<S$,
and all its spatial derivatives of positive order vanish there.
For $0<\varepsilon<\alpha-1$ and $1\le p<\infty$ the traces satisfy
\[
 \theta\in C([0,S];C^{1,\alpha-1-\varepsilon}),\qquad
 u\in C([0,S];C^{1-\varepsilon}\cap W^{1,p}).
\]
With these traces the scalar is jointly $C^1$ through the last
time face, with a one-sided time derivative there. On $[0,S]$ the
pair is unique even among solutions with a jointly $C^1$ scalar
and continuous velocity. Both traces are spatially smooth off the
origin. At the origin the terminal scalar fails to be
$C^{1,\alpha-1}$ and the terminal velocity is not differentiable. With $Z(t)=-\operatorname{curl}u(t,0)$
and $\tau=S-t$ one has
\begin{equation}\label{in:order}
 \tau Z(t)\longrightarrow\infty,\qquad
 \liminf_{t\uparrow S}\frac{\log Z(t)}{\log(1/\tau)}=1,\qquad
 \limsup_{t\uparrow S}\frac{\log Z(t)}{\log(1/\tau)}=\frac{25}{16}.
\end{equation}
In particular $\int_0^S\sum_{k\ne0}|k|^\alpha
|\widehat{\theta(t)}(k)|\,dt=\infty$.
\end{theorem}

Here and below evenness is central symmetry. Our assertion about the
singular set concerns spatial traces. We do not infer mixed derivative
estimates at $S$ away from the origin from spatial regularity alone.
The high logarithmic order in \eqref{in:order} comes from a particular
growth law for the sequence of scales. We make no universality claim.

The sign in the definition of $Z$ is fixed by
$-\operatorname{curl}u=\Lambda^\alpha\theta$. At a maximum the
kernel representation of this quantity has a nonnegative
integrand. Each thin strip supplies a deficit on a disk separated
from the centre by a distance comparable to its thickness.
The direct sum of these contributions yields the growth in
\eqref{in:order}. For this trajectory, Corollary~\ref{co:rates}
also identifies the exact time integrability threshold
\[
 \int_0^S Z(t)^p\,dt<\infty\quad\Longleftrightarrow\quad
 p<16/25\qquad (p>0).
\]
Corollary~\ref{co:envelopes} gives the upper and lower envelopes
of $Z$ and of its time distribution. In particular even the weak
$L^{16/25}$ bound fails.
The normalized gradient $Du(t,0)/Z(t)$ tends to a rank-one
shear $e(Je)^{\mathsf t}$ with a limiting unit direction $e$.
The flow has an area-preserving terminal homeomorphism whose
inverse fails to be H\"older of any positive order at zero.
We quantify the direction and the stretch in
Theorems~\ref{tf:map} and~\ref{tf:direction} and
Corollary~\ref{tf:stretch}.

\subsection{Smooth solutions and the role of the exponent}

The singular velocity in \eqref{in:pde} has a cancellation when
two differentiated scalar factors are paired. Chae, Constantin,
C\'ordoba, Gancedo and Wu \cite[Theorem~1.1]{CCCGW} used a
commutator to obtain local existence and uniqueness on $\mathbb R^2$
in integer spaces $H^m$, $m\ge4$, for the singular range.
Their periodic result \cite[Theorem~1.6]{CCCGW} concerns weak
solutions. Hu, Kukavica and Ziane \cite[Th\'eor\`eme~1]{HKZ}
obtained local existence for $s>1+\alpha$ on the plane.
A borderline result with an additional weight follows there from
Kumar and Martinez \cite[Theorem~3.1]{KM}. In their notation take
$\beta=\alpha$, $m=0$, $p_a=p_b=\omega_b=1$ and
$\omega_a(r)=(\log(e+r^2))^\rho$, $\rho>1/2$. The two quantities
in their (3.2) are bounded by
\[
 \left(2\int_0^\infty
 \frac{r\,dr}{(1+r^2)(\log(e+r^2))^{2\rho}}\right)^{1/2}
 \quad\text{and}\quad 1,
\]
respectively. Thus the theorem gives local well-posedness in
$H^{1+\alpha}$ with this extra Fourier weight. We make no claim
about local existence for arbitrary data in the unweighted endpoint space.
We give the periodic argument in Theorem~\ref{lt:local}, including
persistence, continuous dependence and a continuation criterion.
In particular the same $H^4$ bound that gives a common existence
interval controls the clock used in the finite construction.
For $1<\alpha<2$ even $H^3$ suffices. We use the Fourier quantity
$A_\alpha$ in \eqref{lt:div} to test for continuation. Retaining
the angle in the Fourier interaction gives the optimal coefficient
$s$ in $|E_s'|\le s A_\alpha E_s$ for $\alpha<s\le6$. As a
consequence, every finite loss of smoothness requires at least
logarithmic growth of the time integral of $A_\alpha$, with
leading coefficient at least $2/(1+\alpha)$
(Theorem~\ref{cu:rate} and Corollary~\ref{cu:cost}).
This remains true after removing the contribution of collinear
pairs from the control quantity. At the unweighted critical order
Theorem~\ref{cr:main} shows that, for $X=\log(1/(T_*-t))$,
\[
 \liminf_{t\uparrow T_*} X^{-1/2}\int_0^t\|\theta(r)\|_{H^{1+\alpha}}\,dr
 \ge \frac4{\sqrt{\pi\alpha}}.
\]
The corresponding upper limit is at least twice this constant.
Both limits are infinite under the H\"older bounds
in the main theorem. These estimates use the strain in the highest
derivative term and the angular average of its symbol.

There is a subtlety in trying to deduce singularity formation for
nearby powers from the SQG case. Kumar
\cite[Theorems~1.1--1.2]{Kumar} proves persistence on the plane
under perturbations of the exponent, on a fixed interval of
regularity for the reference solution. At the SQG endpoint the
theorem uses $H^{s+1}\cap L^1$ data with $s>3$. The admissible
perturbation depends on the reference bounds through that interval.
This supplies no upper bound for a neighbouring lifespan. Even in a
linearization, continuity of individual nonzero modes leaves open
what happens as the frequency approaches zero or the edge of the
unstable band.

Another issue is uniformity as $\alpha\uparrow2$. Chae, Jeong,
Na and Oh \cite[Theorem~B]{CJNO} studied long lifespans using
the regularized operator with factor $(10+\Lambda)^{-\eta}$.
For the homogeneous law in \eqref{in:pde}, Theorem~\ref{ls:sharp}
characterizes the price of extracting a factor $2-\alpha$
from the instantaneous Sobolev energy estimate. One logarithm
in the energy suffices, and no radial weight of smaller order
does, even for smooth solutions tested at a prescribed interior
time. This separate estimate does not use the cascade.

\subsection{Periodic strips and localization}

Held, Pierrehumbert, Garner and Swanson \cite[Sections~3--4]{HPGS}
analyzed the instability of a Gaussian SQG filament and suggested
that the successive time scales of filament instability might be
summable. Scott and Dritschel \cite{SD} observed a sequence of such
instabilities numerically in an SQG patch. For a strip with two
sharp edges, Harvey and Ambaum \cite{HA} studied the effects of
strain and shear at $\alpha=1$. Hunter, Shu and Zhang
\cite[Section~4]{HSZ} derived the dispersion relation for a pair
of flat fronts for a family of equations with parameter
$2-\alpha$ in our convention.

The construction communicated by Silvestre
\cite[Theorem~1.1]{Silvestre} gives a smooth periodic datum of
finite lifespan for SQG with a flat strict maximum at the centre
of symmetry. In that construction the thin strips are present
from the start. A wave on each strip stretches the next one.
The periodic construction of J.~Xu
\cite[Theorem~1.1 and Section~7]{Xu} uses a moving-frequency
selection to treat $0<\alpha<1$.
Both arguments use a contradiction to survival for an entire class
of candidates. This distinction matters when asking about the
singular trajectory. A fixed point obtained under the survival
assumption does not thereby specify the singular datum or the
position of a singularity.

The second version of J.~Xu's paper extends the results for
$0<\alpha<1$ to the plane and to local insertion in a background
flow \cite[Sections~8--15]{XuNew}. In particular,
\cite[Corollary~8.6]{XuNew} gives short-lifespan density on the
torus in $H^s$ for $s<1+\alpha$, with prescribed coefficients
on a finite set of modes. The insertion into a smooth background
can preserve coefficients on finitely many full frequency lines.
Corollary~15.3 there also prescribes the lifespan at zero
background. Our result addresses $1<\alpha<2$ on the torus
and identifies the singular point and quantitative terminal
behavior for a selected trajectory. We do not obtain insertion
or density in this range.

For $\alpha=1$ on the plane, X.~Xu \cite[Theorem~1]{XX}
and Wang \cite[Theorem~1.1]{Wang} give results for smooth
compactly supported initial scalars. Wang also treats insertion
near a prescribed even background \cite[Theorem~1.2]{Wang}.
An important precedent for allowing a trial to have short
lifespan is the reparametrized flow of X.~Xu
\cite[Section~3.4]{XX}. There one obtains data reaching increasing
Sobolev thresholds and uses compactness to select one datum.
Our finite truncations use the inverse of a strictly increasing
clock. We set its threshold above an a priori bound for that
particular truncation. At a fixed point we then prove that physical
time agrees with this clock through a common terminal time. This
lets us pass quantitative bounds on physical intervals to a limit
of actual solutions. The initial amplitudes and profiles can all
change between consecutive truncations.

\subsection{Which singularities are being distinguished}

There are several closely related results whose conclusions depend
on the class of data, the forcing and the geometry.

\paragraph{Derivative growth.}
In the notation of He and Kiselev \cite[Theorem~1.1]{HK}, the
power of $-\Delta$ in the vorticity form is $\alpha/2-1$ in
our parameters. Their periodic examples force at least exponential
growth of the running maximum of the Hessian if the solution stays
smooth. Growth on increasingly long intervals is compatible with
an infinite lifespan. At lower regularity, C\'ordoba, Lucas-Manch\'on
and Mart\'inez-Zoroa \cite[Theorems~1--2]{CLM} prove strong
ill-posedness and nonexistence in a range of supercritical Sobolev
spaces on the plane. For our parameters their range is
$\alpha+1/2<s<\alpha+1$. For the corresponding phenomena
in $C^{k,\sigma}$ on the plane see C\'ordoba and
Mart\'inez-Zoroa \cite[Theorems~1.1--1.2]{CM}, with $k\ge1$,
$0<\sigma\le1$ and $k+\sigma>\alpha$.
In the norm inflation result the datum can depend on the
desired amplification. Our question requires breakdown at a finite
time for one datum smooth to every order.

\paragraph{Forcing.}
C\'ordoba, Dom\'inguez, Lucas-Manch\'on and Mart\'inez-Zoroa
\cite[Theorem~1]{CDLM} give finite-time breakdown on $\mathbb R^2$
for $\gamma\in(0,1)$, corresponding to $\gamma=\alpha-1$ and the
opposite sign of the velocity. Negating both the scalar and the force
accounts for the sign convention. The force belongs to
$L^1_t H^\kappa_x$ for $2+\gamma\le\kappa\le\kappa_0$ with
$\kappa_0>2+\gamma$, while the time integral of the solution norm
in the same spaces diverges. In \eqref{in:pde} the force vanishes
identically. All errors in the wave approximations have to be
absorbed in the comparison with the unforced equation.

\paragraph{Energy and interfaces.}
Hou, Qin, Sire and Wu \cite[Theorem~1.1]{HQSW} construct
self-similar blow-up profiles using a one-dimensional reduction on
$\mathbb R^2$. Their exponent in $(0,1)$ equals $\alpha/2$ here.
The scalar is linear in the transverse variable. A nonzero profile
of this form has infinite square integral and is incompatible with
periodicity in that variable. For $7/4<\alpha<2$,
G\'omez-Serrano and Pasquariello \cite[Theorem~1.1]{GSP}
construct patch solutions in the plane whose unbounded graphical
front develops a corner. A patch has a jump in the scalar across
the front already at the initial time. Here all level sets come
from a smooth scalar and both square integrals stay bounded.

\paragraph{Hyperbolic geometry.}
C\'ordoba \cite{Cordoba} excluded a simple hyperbolic collapse for
SQG. In the more singular range, Ferreira and Guimar\~aes
\cite[Definition~2.1 and Theorem~3.1]{FG} impose quantitative
conditions on a family of coordinate maps describing the saddle
and derive an exponential lower bound for its opening. We refer
to version 3 of their preprint. In our construction the scalar at
the centre is a strict maximum. In particular its central level
cannot have the two intersecting branches in that definition.
The saddle-type stretching used here concerns a velocity inside
a plateau of an individual strip. The full scalar is a sum over
many nested plateaux.

\paragraph{Similarity.}
Bronzi, Guimar\~aes and Mondaini \cite[Theorem~2.1]{BGM}
give restrictions on exactly locally self-similar planar solutions
under growth assumptions on the profile and its gradient.
For the trajectory considered here, the scalar variation in the
corresponding similarity variables tends to zero on every fixed
ball. Corollary~\ref{co:zoom} identifies the much smaller radii
at which variation can survive the rescaling.
Theorem~\ref{zp:class} classifies all finite nonzero locally uniform
scalar limits for this trajectory. They are rescaled copies of
one stationary strip, attained at each of two distinct values of
$\log\log(1/r)/\sqrt{\log(1/(S-t))}$. The velocity distinguishes
the two limits. It converges locally uniformly at the smaller value.
At the larger value one must remove a diverging linear shear
to obtain a finite velocity limit.

\subsection{Changes required by the positive order of the velocity}

We describe three estimates that determine how the argument
differs from the one for $0<\alpha<1$ in \cite{Xu}.

\paragraph{Locating the wave.}
In the frozen strip problem, let $\kappa$ denote the horizontal
frequency and $B\ge0$ the imposed shear. As in
\cite[Section~7]{Silvestre}, the even and odd components
of the level displacement lead to two self-adjoint operators.
At most one direction of the combined form is negative.
For the profiles in \cite[Lemma~7.1]{Silvestre} and
\cite[Lemma~2.4(iv)]{Xu}, an interval of unstable long waves
remains for every finite $B$ in the continuous-frequency
problem. Here the potential kernel is integrable at horizontal
infinity even at $\kappa=0$ for nonzero vertical separation.
For the smooth profiles below the critical curve reaches zero
frequency at a \emph{finite} shear
$B_*$, and the vanishing there has the law
$\kappa_c(B)^q\asymp B_*-B$ at fixed strip thickness
(Theorem~\ref{fs:band}). Positivity at high frequencies and
the two small-growth branches in Corollary~\ref{fs:wave}
are needed together. Near zero and near the positive threshold
the derivatives of the squared normalized growth with respect to
shear have opposite signs. We use the branch near the positive
threshold.

\paragraph{Selecting the wave through a moving threshold.}
The prescription of a growing component at a final time already
appears in \cite[Section~9]{Silvestre}. We use the monotonicity
argument of \cite[Lemma~4.1]{Xu}. The time-dependent form
decreases in the rescaled time. A
terminal hyperplane on which it is nonnegative propagates
backward with this property, by \eqref{ev:mon}. In our application we use a
frequency partition fixed independently of the exterior field,
and compare on the last interval with the frozen problem at
zero shear. For a final window of length $2S$ with
$hS=c_0L$, the selected principal wave has a least logarithmic
gain of $2c_0L+o(L)$ over the allowed coefficient paths.
Corollary~\ref{ev:gain} also gives the prefactor for an affine
shear. We keep a common total order for derivatives of the graph. This lets us use the positive smoothing order
$2-\alpha$ of the potential even though differentiation of
the velocity itself would lose $q$ derivatives.

\paragraph{Comparing with physical transport.}
The most direct localization would insert a cutoff in the squared
error of transport. If $e$ is the error, the flux then contains
$\int e^2\,\mathcal Ue\cdot\nabla\chi$. Skew-adjointness controls the
term with a smooth background in place of one of the two factors
of $e$. It does not give the required quadratic bound on this flux.
We build a comparison on the entire torus before using stability
against the physical solution. Local comparison is used only between
profiles with available velocity bounds.

For the unmodulated part of a strip, the global comparison
uses a transverse coordinate transported by the older strips.
In the singular integral at a dimensionless distance $h\gg1$,
one can test the differentiated factors of a Poisson bracket
along a common tangent vector of length comparable to $h$.
The determinant costs the reciprocal of this length.
Together with the tail of the kernel this gives a factor
$h^{1-\alpha}$, small precisely in the range considered here.
Constants in all three steps may depend on $\alpha$.

\subsection{Guide to the proof}

Sections~\ref{fs:sec}--\ref{nl:construction} develop the mode
selection and the graph equation. Write $\nu=a\delta^{-\alpha}$ for the rate
of a strip. The growth of the weak unstable mode near
the neutral frequency allows a small wave to produce a long stretch
in units of $\nu^{-1}$. Sections~\ref{st:sec}--\ref{pk:sec} and the
following backward construction localize the wave in an exterior
field. For each moving strip we solve the selected linear equations
on finitely many horizontal frequencies. The graph products use
all frequencies, and we estimate the discarded part of the equation
in the physical residual. On the first strip we solve on the full
lattice. On a moving strip the backward construction preserves
compact support of the correction, so we can add it directly to
a global comparison profile. Section~\ref{os:sec} controls first variations of
the exterior flow. In Section~\ref{gb:sec} we transport a transverse
coordinate and use long tangent vectors to test each differentiated
Poisson bracket.

In Section~\ref{gc:sec} the strips are chosen by a single fixed point
for each finite number of levels. The estimates recover the prescribed
matrices exactly on every prefix on which the flow is physical.
Section~\ref{lm:sec} uses this last qualification twice. First we
obtain a physical solution through a fixed terminal time for each
finite truncation. We then take a limit on every shorter interval
and show that its curl at the origin diverges. This order of the
quantifiers is essential. The initial scalar in the theorem is one
smooth function. Section~\ref{oc:sec} treats the spatial traces.
Section~\ref{tf:sec} identifies the terminal flow and the limiting
direction of the shear. The appendices give independent results on endpoint estimates,
smooth steady strips and the scalar invariants.

\section{The periodic equation}\label{lt:sec}

We give the local argument in the geometry used here. The singular
velocity estimate of Chae, Constantin, C\'ordoba, Gancedo and Wu
\cite{CCCGW} motivates the use of skew-adjointness. Their
Theorem~1.1 is stated on the plane for integer $m\ge4$, while their
periodic Theorem~1.6 concerns weak solutions. The plane threshold
$s>1+\alpha$ also occurs in Hu, Kukavica and Ziane \cite{HKZ}.
We include the periodic dependence argument because we will take
limits in families of solutions, and because the velocity derivative
has order $\alpha$.

\subsection{Symbol, kernel and cancellation}

Fix $1<\alpha<2$ and write $s_0=2-\alpha$.
For a smooth periodic function lifted to the plane,
\begin{equation}\label{lt:pv}
 \mathcal U f(x)=
 \int_{\mathbb R^2}K(z)\big(f(x-z)-f(x)\big)\,dz,\quad
 K(z)=-\alpha g_\alpha\frac{Jz}{|z|^{2+\alpha}},\quad
 g_\alpha=\frac{2^{\alpha-2}\Gamma(\alpha/2)}
                  {\pi\Gamma(1-\alpha/2)} .
\end{equation}
This is integration with ordinary Lebesgue measure. The radial
integrals after subtraction are bounded by constants times
$\int_0^1 r^{1-\alpha}dr$ and $\int_1^\infty r^{-\alpha}dr$.
The same argument works for every derivative. In particular
annular truncations give the same limit by oddness.

For the normalization, integrate
$J\nabla [(4\pi t)^{-1}\exp(-|z|^2/(4t))]$ against
$t^{s_0/2-1}dt/\Gamma(s_0/2)$ on $(0,\infty)$.
At each $z\ne0$ the vector direction is fixed. The integral of
its magnitude therefore equals $|K(z)|$, by the change of variable
$|z|^2/(4t)$. After subtraction as in \eqref{lt:pv} this justifies
Fubini. Applying the Gaussian transform to each exponential gives
the symbol in Section~\ref{in:sec}, including the zero mode.
Equivalently $K=J\nabla(g_\alpha |z|^{-\alpha})$ off the diagonal.
The inner boundary term in integration by parts has zero constant
part and remaining size $O(r^{2-\alpha})$. The outer term for bounded
inputs is $O(r^{1-\alpha})$. The kernel coefficient tends to zero
linearly as $\alpha\uparrow2$. The near-field integral need not
tend to zero.

Write $D_i=(\mathcal U)_i$. Each component is skew-adjoint, by the
symbol or the odd annular kernel. For smooth real functions $a,e$
and normalized real inner product,
\begin{equation}\label{lt:comm}
 2\langle e,aD_i e\rangle
   =\langle e,[a,D_i]e\rangle,\qquad
 [a,D_i]e(x)=\int K_i(z)(a(x)-a(x-z))e(x-z)\,dz .
\end{equation}
This follows already at every finite annular truncation. Near zero
the absolute kernel is bounded by
$C_\alpha\|\nabla a\|_\infty |z|^{-\alpha}$.

Translations are isometries in $L^2$, so splitting at $r>0$ gives
\begin{equation}\label{lt:split}
 \|[a,D_i]e\|_2
 \le C_\alpha
  \big(r^{2-\alpha}\|\nabla a\|_\infty
       +r^{1-\alpha}\|a\|_\infty\big)\|e\|_2 .
\end{equation}
One may take $a=\chi\,\partial_i W$. In particular gradients of
the weight have a cost. In estimates involving two nested sets,
the integrand from $|z|\ge r$ can instead be controlled by a separate
tail bound. The near contribution only uses the $r$-neighbourhood
of the set on which the output is read.

\subsection{Lifespan and smooth dependence}

Put
\[
 E_s(f)=\sum_{k\in\mathbb Z^2}(1+|k|^2)^s|\widehat f(k)|^2,\qquad
 \|f\|_{H^s}=\sqrt{E_s(f)},\qquad
 A_\alpha(f)=\sum_{k\ne0}|k|^\alpha|\widehat f(k)|.
\]
\begin{theorem}\label{lt:local}
For $1<\alpha\le2$ and $s>1+\alpha$, real periodic $H^s$ data
have a unique maximal solution in
$C_tH^s\cap C_t^1H^{s-1}$ on compact subintervals of $[0,T_*)$.
Here $T_*>0$, and solutions depend continuously on the data in these
spaces through each shorter closed interval. If $T_*<\infty$ then
\begin{equation}\label{lt:div}
 \int_0^{T_*} A_\alpha(\theta(t))\,dt=\infty,\qquad
 \|\theta(t)\|_{H^s}\ge \frac{c_{s,\alpha}}{T_*-t}.
\end{equation}

For smooth data all these lifespans coincide with the smooth lifespan.
The solution and its velocity are jointly smooth on every shorter
closed interval, with continuous dependence in the smooth topology.
In particular $H^4$ controls a common positive smooth duration for
smooth data bounded in that norm. At $\alpha=2$ all solutions are
stationary.
\end{theorem}

\begin{proof}
For $\alpha=2$, $J\nabla\theta\cdot\nabla\theta=0$. We treat the
remaining range. Let $P_n$ project to $|k|_\infty\le n$ and solve
the real Fourier equations with initial datum $P_nf$ and $P_n$ on
the right hand side. The projection respects conjugation and the
spatial mean. The finite system is global since testing by the
unknown preserves its $L^2$ norm by incompressibility. Denote
the coefficients by $a_k$, extended by zero, set
$M_k=|k|^{\alpha-2}$ for $k\ne0$ and $M_0=0$.
Then $\dot a_k=\sum_{p+q=k}(p\wedge q)M_p a_p a_q$ in the box,
where $p\wedge q=p_1q_2-p_2q_1$.

Consider a weight $W_k=W(|k|)$ with
$W(x)=(1+x^2)^s b(x)$, where $b\ge1$ is smooth nondecreasing and
$x b'(x)\le C_b b(x)$. The derivative of
$\sum W_k|a_k|^2$ equals
\begin{equation}\label{lt:cyc}
 \frac13\sum_{p+q+r=0}(p\wedge q)
 \big[(W_r-W_q)(M_p-M_q)+(W_q-W_p)(M_r-M_q)\big]
 \operatorname{Re}(a_p a_q a_r).
\end{equation}

This is the average over all six permutations, using reality.
All three frequencies lie in the box, so no boundary error occurs.
The coefficient is symmetric and vanishes on a zero input.
Order the lengths as $1\le x=|p|\le y=|q|\le z=|r|\le2y$.
Then $z-y\le x$,
\[
 W_r-W_q\le C_{s,C_b}(x/y)W_q,\qquad
 M_p-M_q\le x^{\alpha-2},\qquad
 M_q-M_r\le (2-\alpha)x y^{\alpha-3}.
\]
The first inequality follows by integrating the logarithmic derivative
of $W$ between $y$ and $z$. Since $|p\wedge q|\le xy$, the absolute
coefficient is at most $C_{s,C_b}x^\alpha W_q$.
For $b=1$ and integer $s\ge1$ one may take $4^s$ by expanding the
geometric sum for $((1+z^2)/(1+y^2))^s-1$, as in
Appendix~\ref{ls:sec}. Apply
$2W_q|a_q a_r|\le W_q|a_q|^2+W_r|a_r|^2$,
allow each of the three modes to be the smallest, and sum. Thus
\begin{equation}\label{lt:energy}
 \left|\frac{d}{dt}\sum W_k|a_k|^2\right|
 \le C_{s,C_b} A_\alpha(\theta_n)\sum W_k|a_k|^2.
\end{equation}
By Cauchy--Schwarz $A_\alpha(f)\le C_{s,\alpha}\|f\|_{H^s}$,
since $2(s-\alpha)>2$. With $b=1$ the estimate gives a uniform
interval of length $c_{s,\alpha}/R$ with norms at most $2R$ if
$\|f\|_{H^s}\le R$, $R>0$.

For the difference $e=v-w$ of two smooth evolutions with forces
of difference $F$, incompressibility cancels transport by
$\mathcal Uv$. Symmetrizing the two $e$ factors in the other term
gives
\begin{equation}\label{lt:difference}
 \frac12\frac{d}{dt}\|e\|_2^2
 \le C A_\alpha(w)\|e\|_2^2+\|e\|_2\|F\|_2 .
\end{equation}
Indeed with $p$ the frequency of $w$, $k+h+p=0$, the absolute
symbol before the factor $1/2$ is
$|(k\wedge p)(M_k-M_h)|$. If
$\max(|k|,|h|)\le2|p|$, one can bound both terms by
$C|p|^\alpha$ using $k\wedge p=-h\wedge p$.
Otherwise the larger length $R'$ is comparable to both lengths and
the bound is $C |p|^2(R')^{\alpha-2}\le C |p|^\alpha$ by the mean
value theorem. Sum in $k$ by Cauchy--Schwarz.
Density gives this estimate for the asserted Sobolev class.

There is also uniqueness against a jointly $C^1$ scalar $v$ with
continuous velocity $\mathcal Uv$, compared with a smooth solution
$w$ for the same data. Indeed, for $e=v-w$, Parseval's identity
applied to $\mathcal Uv$ and $\nabla(e^2)$ gives zero pairing since
$k\cdot Jk=0$. For $V=\mathcal Uv-\mathcal Uw$ and $g=\partial_jw$
one has
\[
 \sum_{k,p}|\widehat e(k)\widehat V_j(p)\widehat g(-k-p)|
 \le\|\widehat e\|_{\ell^2}\|\widehat V_j\|_{\ell^2}
        \|\widehat g\|_{\ell^1}.
\]
This follows by Cauchy--Schwarz on the fibers of $k+p$.
Expanding the smooth $g$ and using Parseval identifies the sum
without absolute values with the mean of $eV_jg$. We can therefore
symmetrize as above. Estimate~\eqref{lt:difference} and Gronwall's
inequality give equality of the scalars, and the Fourier law gives
equality of the continuous velocities.
Since $s-1>1$, the algebra bound in $H^{s-1}$ gives
\[
 \|\mathcal Uv\cdot\nabla w\|_{H^{s-1}}
      \le C_s\|v\|_{H^s}\|w\|_{H^s}.
\]
Consequently each Galerkin solution solves the unprojected equation
with an $L^2$ residual bounded by $C_s n^{1-s}R^2$. By
\eqref{lt:difference} the approximants converge in $C_tL^2$, with
a limit depending Lipschitz continuously in this norm on the data
measured in $L^2$ on the indicated bounded set.

For top order convergence consider any convergent sequence of data
in $H^s$ with its limit, or a singleton. Choose radii $R_1\ge1$,
$R_{j+1}\ge4R_j$ so that the squared $H^s$ tails beyond $R_j$
are at most $2^{-j}$ for the entire compact set. With a smooth
nondecreasing cutoff $\chi$ equal to zero on $[0,1]$ and one on
$[2,\infty)$ put $b(x)=1+\sum_j\chi(x/R_j)$.
This is an admissible weight tending to infinity since only one
summand can have nonzero derivative at each $x$. The initial weighted
energies are bounded uniformly. Estimate \eqref{lt:energy} propagates
that bound, so the squared $H^s$ tails beyond $r$ are bounded by
$C/b(r)$. Together with convergence on finite sets of modes this
gives convergence and continuous dependence in $C_tH^s$.
The product estimate then passes the equation to the limit,
gives the time derivative in $C_tH^{s-1}$ and proves its continuity
in the data. Uniqueness follows by \eqref{lt:difference}.

Restarting on successive intervals gives continuous dependence
through each shorter regular time. For example, take a bound twice
the maximum norm on a reference compact interval, and subdivide
it into finitely many intervals shorter than the common duration.
Continuity at each subdivision point gives an open neighbourhood
of data for the next step. The lower rate in \eqref{lt:div} follows
by restarting at $t$. The integrated version of \eqref{lt:energy}
for $b=1$ passes to the limit since $A_\alpha$ is continuous in
$H^s$. Thus a finite integral in \eqref{lt:div} would contradict
the rate.

For smooth data a solution of higher order coincides with one of
lower order on their common interval, and cannot fail first by the
same integral criterion. Differentiating the equation inductively,
using that $\mathcal U$ maps $H^{m+1}$ continuously to $H^m$,
gives arbitrary time regularity with values in every $H^m$.
Sobolev embedding finishes the smooth assertions.
\end{proof}

\begin{proposition}\label{lt:conserve}
Throughout the smooth lifespan the solution has a smooth
area-preserving flow on every compact time interval. Its value
distribution, in particular its mean and every scalar $L^p$ norm,
is constant. The Hamiltonian is constant, and
$\|\mathcal U\theta\|_2^2=\sum_{k\ne0}|k|^{2(\alpha-1)}
|\widehat\theta(k)|^2$ is finite at each regular time.
\end{proposition}
\begin{proof}
The smooth periodic velocity integrates to a flow with determinant
one by $\operatorname{div}u=0$. Along it the scalar is constant.
For $\psi=\Lambda^{\alpha-2}\theta$ with zero constant mode, the
Hamiltonian derivative equals
$-\langle\psi\,u\cdot\nabla\theta\rangle
 =\langle\theta\,u\cdot\nabla\psi\rangle=0$ by self-adjointness
and $u=J\nabla\psi$. The velocity formula is Parseval's identity.
Appendix~\ref{ki:sec} gives an explicit failure of conservation for
this last norm.
\end{proof}

\begin{remark}\label{lt:casimir}
The scalar distribution in fact persists for a jointly $C^1$
periodic scalar with continuous periodic velocity satisfying the
equation and the Fourier law. For every periodic $C^1$ test $e$,
Parseval applied componentwise gives
\[
 (2\pi)^{-2}\int_{\mathbb T^2}\nabla e\cdot u
 =\sum_k i\widehat e(k)\, k\cdot\widehat u(-k)=0.
\]
The series is absolutely convergent by Cauchy--Schwarz. Taking
$e=\Phi(\theta(t))$ with $\Phi\in C^1(\mathbb R)$ gives
$\frac{d}{dt}\int\Phi(\theta)=0$ on the open interval by the
chain rule. The integral is continuous at both time faces.
Taking the sine and cosine at every real frequency identifies
the characteristic function and hence the distribution of the
scalar. All nonnegative real moments exist by compactness and
are conserved.

For a solution smooth before the last face the Hamiltonian also
persists there. Put $a_k(t)=|\widehat{\theta(t)}(k)|^2$ and
$w_k=\tfrac12|k|^{\alpha-2}$ for $k\ne0$, $w_0=0$.
Each coefficient is continuous in time, and
$\sum_k a_k(t)$ is constant on the closed interval by Parseval
and the square moment identity. Since $0\le w_k\le1$, Fatou's
lemma applied to $w_k a_k$ and to $(1-w_k)a_k$ bounds each
terminal sum by its conserved value before the endpoint.
The two bounds add to equality, so each is an equality.
\end{remark}

\subsection{A sharp differential inequality}\label{cu:sec}

There is a quantitative version of the continuation test which
uses both the angular factor and the ordering of the multiplier.
All results of this subsection are independent of the construction
of a singular solution.

\begin{theorem}\label{cu:rate}
Let $1<\alpha<2$. For every smooth solution and $1\le s\le 6$,
\begin{equation}\label{cu:tame}
 \left|\frac{d}{dt}E_s(\theta)\right|
       \le s A_\alpha(\theta) E_s(\theta).
\end{equation}
Write $a_k=\widehat\theta(k)$, $W_k=(1+|k|^2)^s$, and define
\[
 D_s=\sum_{p\wedge q=0}|p|^\alpha|a_p|W_q|a_q|^2,\qquad
 A_s^\perp=A_\alpha-D_s/E_s
\]
with $A_s^\perp=0$ for the zero field. In fact
\begin{equation}\label{cu:angular}
 |E_s'|\le s A_s^\perp E_s=s(A_\alpha E_s-D_s).
\end{equation}
The inequality in \eqref{cu:tame} is strict for nonconstant fields.
For $\alpha<s\le6$, the inequality $|E_s'|+B D_s\le C A_\alpha E_s$
holds at interior times for all smooth mean-zero solutions if and
only if $C\ge s$ and $B\le C$.
\end{theorem}

\begin{proof}
In \eqref{lt:cyc} take $W_k=(1+|k|^2)^s$. We use the notation
$x,y,z$ for the ordered lengths, excluding zero. Write $w=|p\wedge q|$ and let
\[
 t=x/y,\qquad c=\frac{p\cdot q}{xy},\qquad h=\frac{|p\wedge q|}{xy},
 \qquad U=z/y,\qquad v=U-1,\qquad d=U^2-1.
\]
Then $0<t\le1$, $0\le v\le t$, $h^2+c^2=1$, and $d=t(t+2c)$.
Since $U\ge u=((1+z^2)/(1+y^2))^{1/2}$ and
$M_p-M_q\le(1-t)x^{\alpha-2}$ by monotonicity of the positive power $\alpha-1$, we have for $s>0$
\[
 \frac{|p\wedge q|(M_p-M_q)(W_r-W_q)}
 {x^\alpha\sqrt{W_q W_r}}
 \le \frac{(1-t)h}{t}(U^s-U^{-s}).
\]
This vanishes at $d=0$. For $U>1$, convexity in $s\ge0$
reduces the desired upper bound $s$ for $0<s\le6$ to $s=6$.
By Cauchy--Schwarz, $h\le\sqrt2-c$. Complete a square to obtain
\[
\begin{aligned}
 \frac{(1-t)h d}{t}
 &\le\frac d2\left(\frac{2\sqrt2+d}{t}-\frac d{t^2}
                   -2\sqrt2+1-t\right)\\
 &=\frac{(2\sqrt2+d)^2}{8}-\frac{(2\sqrt2-1+t)d}{2}
       -\frac{(2d/t-2\sqrt2-d)^2}{8}\\
 &\le 1-\frac d5+\frac{d^2}{8}-\frac{vd}2
 = A(v),\qquad A(v)=1-\frac{2v}5-\frac{7v^2}{10}+\frac{v^4}8 .
\end{aligned}
\]
The last inequality uses $t\ge v,\sqrt2\ge7/5$ after expanding the
constant and linear terms in $d$. Hence it suffices to bound
$A(v)(U^{12}-1)\le6dU^6$. The following is an exact polynomial identity
obtained by expanding $U=1+v$ and $d=2v+v^2$ and inserting powers of $v+(1-v)=1$.
\[
 40(6dU^6-A(v)(U^{12}-1))
  =v^2\sum_{j=0}^{14} b_j v^j(1-v)^{14-j},
\]
where the coefficients in ascending order are
{\small\[
\begin{aligned}
(b_j)={}&(672,10640,75936,320260,877174,1607204,1938759,1432520,\\
  &586584,382864,873727,1149836,792198,283716,41985).
\end{aligned}
\]}
All terms in the sum are nonnegative. This proves the required bound.

The two products inside the brackets of \eqref{lt:cyc} have opposite
weak signs. The second has absolute value after multiplication
by $w$ at most $(2-\alpha)x^\alpha W_q$, by the bound on
$M_q-M_r$ in the proof of Theorem~\ref{lt:local}. Thus the maximum
of the two bounds suffices. Use
\[
 2\sqrt{W_qW_r}|a_qa_r|\le W_q|a_q|^2+W_r|a_r|^2.
\]
Summing over each of the three choices of lowest frequency cancels
the factor $1/3$ in \eqref{lt:cyc}. Smoothness justifies absolute
summation. For a resonant triple the determinants
$p\wedge q,q\wedge r,r\wedge p$ coincide. We may omit all collinear
triples before applying the estimate. Each of the six resulting
separated sums then equals $A_\alpha E_s-D_s$. This proves
\eqref{cu:angular} and the sufficiency of the conditions on $B,C$.
For any nonzero mode $p$ with $a_p\ne0$ the term $q=p$ contributes
strictly positively to $D_s$. A single cosine is stationary with
$D_s=A_\alpha E_s>0$, forcing $B\le C$.

For sharpness fix an integer $J\ge2$ and $s>\alpha$. Put
$p=(1,0)$ and $q_j=(N+j,N)$, $1\le j\le J$. Give the modes
$\pm p$ coefficient one and the modes $\pm q_j$ coefficient
$a=N^{-(\alpha+s)/2}$, setting all other coefficients to zero.
These data admit smooth solutions on a positive interval by
Theorem~\ref{lt:local}. In \eqref{lt:cyc}, the only nonzero
terms arise from $(p,q_j,-q_{j+1})$, $j<J$, their negatives and
permutations. Indeed the second coordinates force one low and
two opposite high rows unless all three modes are low, which
cannot occur. For each of these triples $w=N$ and
\[
 \frac{W_{q_{j+1}}}{W_{q_j}}=1+\frac{s}{N}+O_J(N^{-2}),
 \qquad M_p-M_{q_j}=1+o(1),\qquad
 N|M_{q_{j+1}}-M_{q_j}|=o(1).
\]
The signed coefficient including $p\wedge q_j$ but before
division by three is $(s+o(1))W_{q_1}$. All twelve orderings
including sign reversal contribute equally. Hence, for fixed $J$,
\[
 E_s'(0)\sim4s(J-1)a^2W_{q_1},\quad
 E_s(\theta(0))\sim2Ja^2W_{q_1},\quad A_\alpha(\theta(0))\to2 .
\]
For fixed $J$ the low modes contribute $O(1)$ to $D_s$, since
they are parallel only to each other among the supported modes.
The high modes contribute at most
$O_J(N^\alpha a) E_s=o(E_s)$. Thus $D_s/(A_\alpha E_s)\to0$.
A bound at interior times extends to zero by continuity, since all
series and the differentiated energy series converge uniformly
on compact intervals of smoothness. Letting $N$ and then $J$ tend
to infinity gives $C\ge s$.
\end{proof}

\begin{corollary}\label{cu:cost}
Suppose a smooth solution has finite lifespan $T_*$. Fix
$1+\alpha<s\le 6$ and set $Y_s(t)=\|\theta(t)\|_{H^s}$,
$B_{s,\alpha}=(\sum_k(1+|k|^2)^{\alpha-s})^{1/2}$.
For $0\le t<T_*$ one has
\begin{align}
 1&\le \tfrac s2 B_{s,\alpha}(T_*-t)Y_s(t),\label{cu:lower}\\
 \log\frac1{T_*-t}&\le
 \log\left(\tfrac s2 B_{s,\alpha}Y_s(0)\right)
 +\tfrac s2\int_0^t A_s^\perp(r)\,dr .\label{cu:work}
\end{align}
Suppose $0\le h<1+\alpha$ and $Y_h(t)\le M$ up to $T_*$.
Set $\sigma=(1+\alpha-h)/(s-h)$. Then
\begin{equation}\label{cu:interp}
 1\le C_{\alpha,s,h} M^{1-\sigma}(T_*-t)Y_s(t)^\sigma .
\end{equation}
Writing $X=\log(1/(T_*-t))$, we have
\begin{equation}\label{cu:end}
 \int_0^t A_s^\perp(r)\,dr\ge\frac{2X}{s\sigma}-C_{\alpha,s,h,M,f},
 \qquad
 \limsup_{t\uparrow T_*}(T_*-t)A_s^\perp(t)\ge\frac{2}{s\sigma}.
\end{equation}
In particular $h=0$ always gives the coefficient $2/(1+\alpha)$.
For $s=3$ and uniformly bounded kinetic energy one can take
$h=\alpha-1$, which gives $(4-\alpha)/3$.
\end{corollary}

\begin{proof}
The norm $Y_0$ is a positive constant since the zero solution is
global and the scalar square integral is conserved. All quantities
are continuous on each compact interval of smoothness. By
\eqref{cu:angular},
\[
 |(\log Y_s)'|\le\tfrac s2 A_s^\perp\le\tfrac s2 A_\alpha .
\]
Cauchy--Schwarz gives $A_\alpha\le B_{s,\alpha}Y_s$. The derivative
of $1/Y_s$ is thus at least $-sB_{s,\alpha}/2$. By \eqref{lt:div}
the reciprocal tends to zero, giving \eqref{cu:lower}.
Integration of the logarithmic inequality gives \eqref{cu:work}.

Split the sum for $A_\alpha$ at $R\ge1$. Cauchy--Schwarz on each
part and counting lattice points in dyadic annuli give
\[
 A_\alpha\le C_{\alpha,s,h}
 \big(R^{1+\alpha-h}Y_h+R^{1+\alpha-s}Y_s\big).
\]
With $R=(Y_s/Y_h)^{1/(s-h)}$ this becomes
$A_\alpha\le C_{\alpha,s,h}M^{1-\sigma}Y_s^\sigma$.
Integrate the lower bound for $(Y_s^{-\sigma})'$ to $T_*$
to obtain \eqref{cu:interp}.
Use the logarithmic inequality once more to get
\eqref{cu:end}, since a smaller upper bound for
$(T_*-t)A_s^\perp(t)$ throughout a terminal interval would
contradict the integral bound. The two stated choices of $h$ use
conservation of $Y_0$ and the velocity multiplier, respectively.
\end{proof}

\begin{corollary}[Critical norm on a smooth trajectory]\label{cu:critical}
With $X$ as in Corollary~\ref{cu:cost}, for all sufficiently large $X$,
\begin{equation}\label{cu:sqrt}
 \int_0^t\|\theta(r)\|_{H^{1+\alpha}}\,dr
 \ge \frac{4}{\sqrt{2\pi}}\sqrt{\frac{2-\alpha}{3(1+\alpha)}}\,
       \sqrt X - C_{\alpha,f}.
\end{equation}
\end{corollary}
\begin{proof}
Put $Y=Y_3$, $\delta=2-\alpha$ and $F=\log(e+Y)$. Split at
$R=(e+Y)^{1/\delta}$. On the high frequencies the contribution
to $A_\alpha$ is at most $C_\alpha R^{-\delta}Y\le C_\alpha$.
On the low frequencies use Cauchy--Schwarz with $Y_{1+\alpha}$,
and use
\[
 \sum_{0<|k|\le R}|k|^{2\alpha}(1+|k|^2)^{-1-\alpha}
 \le\sum_{0<|k|\le R}|k|^{-2}
 \le 2\pi\log R+C .
\]
Indeed, replacing $|k|^{-2}$ for $|k|\ge2$ by its integral on
the unit square about $k$ costs $O(|k|^{-3})$, a summable error.
Thus for some $C_0>0$,
\[
 \frac{d}{dt}\sqrt{F+C_0}
 \le \frac34\sqrt{2\pi/\delta}\,Y_{1+\alpha}+C_\alpha
\]
by Theorem~\ref{cu:rate}. Apply \eqref{cu:interp} with $h=0$ to
get $F\ge 3X/(1+\alpha)-C_{\alpha,f}$. Integration gives
\eqref{cu:sqrt}, absorbing the finite $C_\alpha T_*$ into the
additive constant.
\end{proof}

The optimal coefficient in Theorem~\ref{cu:rate} concerns
instantaneous derivatives. We do not know if the lower bounds
in \eqref{cu:end} or \eqref{cu:sqrt} are attained by singular solutions.

\subsection{Strain and the critical norm}\label{cr:sec}

We can strengthen Corollary~\ref{cu:critical} by using arbitrarily
high derivatives. Two facts matter here. Only the strain enters
the leading term, and the scalar is bounded in the supremum norm.
Use normalized area measure in spatial norms and put
\[
 a=1+\alpha,\quad V=Y_a,\quad
 S=\tfrac12(Du+Du^{\mathsf t}),\quad
 \Sigma=\sup_{x,\,|e|=1}|e^{\mathsf t}S(x)e|.
\]
Let $\theta_N$ denote a smooth dyadic projection at frequency $N$,
where $N=1,2,4,\ldots$. Use the nonnegative symbols
$\chi(k/N)-\chi(2k/N)$ for a smooth radial nonincreasing function
$\chi$ which is one on the unit ball and zero outside the ball of
radius two. Thus the sum of the symbols is one at each nonzero
lattice point. Write
\[
 B_q=\sup_N N^q\|\theta_N\|_\infty,\qquad
 U=\sum_N N^\alpha\|\theta_N\|_\infty.
\]

\begin{lemma}\label{cr:comm}
For each integer $s\ge4$ set
$N_s^2=\sum_k |k|^{2s}|\widehat\theta(k)|^2$. On a nonconstant
smooth trajectory,
\begin{equation}\label{cr:log}
 |(\log N_s)'|\le s\Sigma+C_{\alpha,s}V,\qquad
 |(\log N_s)'|\le C_{\alpha,s} U .
\end{equation}
\end{lemma}

\begin{proof}
For a smooth homogeneous multiplier $P$ of order $d$, restricted
by a smooth annular cutoff at $N$, the kernel has $L^1$ norm
$O(N^d)$ and first absolute moment $O(N^{d-1})$, with the
distance to zero taken on the torus. Indeed one can periodize
$N^{2+d}K(Nx)$ where $K$ is the inverse Fourier transform of the
unit-scale symbol in the Euclidean convention. Its Fourier
integrals on a cell give the prescribed symbol, and the moment
bounds follow by integration on the plane since $K$ is Schwartz.
An auxiliary cutoff equal to one on the support of the projection
can be used when acting on $\theta_N$. In particular
$\Sigma\le C U$. By counting modes and using finite overlap,
\begin{equation}\label{cr:bern}
 \sum_N (N^\alpha\|\theta_N\|_\infty)^2
 \le C\sum_N N^{2a}\|\theta_N\|_2^2\le C V^2 .
\end{equation}

Take all ordered derivatives of length $s$, summing their squared
norms to obtain $N_s^2$. Transport by $u$ contributes zero to the
energy identity. If exactly one derivative strikes the velocity,
summing over the index of that derivative gives
$\int (\nabla h)^{\mathsf t} S\nabla h$ for each ordered derivative
$h$ of length $s-1$, with a common sign. There are $s$ choices of
the distinguished slot. Thus the contribution to
$|\tfrac12(N_s^2)'|$ is at most $s\Sigma N_s^2$.

For $2\le j\le s-1$ derivatives on $u$, the orders of the two
factors as multipliers on the scalar are
$d_1=j+\alpha-1$ and $d_2=s-j+1$. Both lie in $(\alpha,s)$,
and their sum is $s+\alpha$. For either such multiplier put
\[
 G_d(x)^2=\sum_N N^{2(s-d)}|P\theta_N(x)|^2,\qquad
 \|G_d\|_2\le C_s N_s.
\]
At each point sum the smaller of the two bounds
$C N^{d-\alpha}B_\alpha$ and $N^{d-s}G_d(x)$ over $N$.
The two geometric sums, split at
$(G_d(x)/B_\alpha)^{1/(s-\alpha)}$, give
\[
 |P\theta(x)|\le C_{\alpha,s}
 B_\alpha^{1-\lambda}G_d(x)^\lambda,\qquad
 \lambda=(d-\alpha)/(s-\alpha).
\]
The zero cases follow directly. Since $\lambda_1+\lambda_2=1$,
H\"older bounds the product in $L^2$ by
$C_{\alpha,s} B_\alpha N_s$. We have $B_\alpha\le U$ and
$B_\alpha\le C V$ by \eqref{cr:bern}.

Finally, when all $s$ derivatives strike $u$, put $g=\partial^I\theta$
for the ordered derivative in question. By skew-adjointness the
contribution is a sum of pairings of $g$ with
$\tfrac12[\partial_i\theta,\mathcal U_i]g$, up to sign.
Localize $\mathcal U_i$ at frequency $L$ and $\partial_i\theta$
at frequency $N$. The operator commutator satisfies
\begin{align*}
 \|[\partial_i\theta_N,\mathcal U_{i,L}]\|_{2\to2}
 &\le C N\|\theta_N\|_\infty
       \min(L^{\alpha-1},N L^{\alpha-2}) \\
 &= C b_N\min((L/N)^{\alpha-1},(N/L)^{2-\alpha}),
 \qquad b_N=N^\alpha\|\theta_N\|_\infty .
\end{align*}
The first estimate uses the kernel norm, the second its first
moment and the difference of the two values of $\partial_i\theta_N$.
Summing over $L$ then $N$ gives $C_\alpha U$.

For the bound by $V$, let $g_{[R]}$ be the orthogonal projection
onto $R/8\le |k|\le 64R$. If $L\ge16N$, both copies of $g$ in
the pairing can be replaced by $g_{[L]}$. Indeed one frequency
has length in $[L/2,2L]$ and the two frequencies differ, up to
sign, by at most $2N$. Summing first over $N$ costs at most
$C_\alpha B_\alpha$ and $\sum_L\|g_{[L]}\|_2^2\le C\|g\|_2^2$.
For $L<16N$ both frequencies have length at most $34N$ and one
has length at least $N/4$, since the difference has length at
least $N/2$. The pairing of two copies of $g-g_{[N]}$ therefore
vanishes. After summing over $L<16N$, the remaining terms are
bounded by $C_\alpha b_N\|g_{[N]}\|_2\|g\|_2$. Cauchy--Schwarz
in $N$ and \eqref{cr:bern} complete the proof.
\end{proof}

\begin{theorem}[Critical growth with scalar control]\label{cr:main}
Suppose $T_*$ is finite. Write $X(t)=\log(1/(T_*-t))$ and let
$t_0<T_*$ be sufficiently close to $T_*$ that $X(t_0)>1$.
If $0\le q<\alpha$ and $B_q$ is bounded in time, put
$c_q=4/\sqrt{\pi(\alpha-q)}$. Then
\begin{align}
 \liminf_{t\uparrow T_*}
  \frac{\int_0^t V(u)\,du}{\sqrt{X(t)}}&\ge c_q,\qquad
 \limsup_{t\uparrow T_*}
  \frac{\int_0^t V(u)\,du}{\sqrt{X(t)}}\ge 2c_q,\label{cr:lower}\\
 \limsup_{t\uparrow T_*}(T_*-t)\sqrt{X(t)}\,V(t)&\ge c_q .\label{cr:peak}
\end{align}
For every real $p\ge1$,
\begin{equation}\label{cr:moment}
 \liminf_{t\uparrow T_*}\frac{1}{\log X(t)}
 \int_{t_0}^t (T_*-u)^{p-1}X(u)^{p/2-1} V(u)^p\,du
 \ge c_q^p .
\end{equation}
The case $q=0$ applies to every smooth trajectory. If the scalar
stays bounded in $C^{1,q-1}$ for every $1<q<\alpha$, all these
lower limits and upper limits are infinite.
\end{theorem}

\begin{proof}
The uniform bound for $B_0$ follows from the kernel bound for
the projections and conservation of $\|\theta\|_\infty$. For
$1<q<\alpha$, use the Euclidean kernel on the lift and subtract
the linear Taylor polynomial. The annular symbols vanish near
zero, so both its constant and its linear term integrate to zero.
The remainder is bounded by $C|z|^q$ under the stated hypothesis.

Fix an integer $s\ge4$. Set $F=\log N_s$, $d=s-a$ and
$r=(s-1-q)/(\alpha-q)$. The constants below may depend on this
fixed order and the bound for $B_q$. We have $F\to\infty$ by
\eqref{cu:lower} at order three and conservation of the mean.
Splitting $U$ at $R\ge1$ and using
$\|\theta_N\|_\infty\le C N^{1-s}N_s$ gives
\[
 U\le C(R^{\alpha-q}+R^{-d} N_s).
\]
Choose $R=N_s^{1/(s-1-q)}$ near $T_*$. The second estimate in
\eqref{cr:log} implies $|(N_s^{-1/r})'|\le C$, whence
$F\ge rX-C$.

For $1\le R\le L$ split the strain into $N\le R$, $R<N\le L$
and $N>L$. At every point, in the direction $e$, the symbol
of the quadratic form on the middle range has absolute value
bounded by $\tfrac12|k|^\alpha|\sin(2\angle(k,e))|$.
The weight from the combined projections lies in $[0,1]$.
By Cauchy--Schwarz, the middle contribution is bounded by
\[
 V\left(\frac{\pi}{4}\log\frac{L}{R}+C\right)^{1/2}.
\]
Indeed, for $R/2\le |k|\le 2L$, $k\ne0$, sum
$\tfrac14|k|^{-2}\sin^2(2\angle(k,e))$. The replacement by
the integral on the corresponding annulus costs $O(1)$ uniformly
in $e$. Away from the origin the gradient is $O(|k|^{-3})$
and the boundary squares contribute $O(1)$ at each circle.
The angular integral is $\pi/4$.
For the other two frequency ranges use the estimates for $U$.
Thus, with $k_s=(s/2)\sqrt{\pi/d}$, \eqref{cr:log} gives
\[
 \frac{dF}{dt}\le
 \left(k_s\sqrt{d\log(L/R)+C_0}+C_1\right)V
 +C\big(R^{\alpha-q}+L^{-d}N_s\big).
\]
Take $R=1$, $L=\exp(F/d)$. For any $\eta>0$ the coefficient
of $V$ is at most $(k_s+\eta)\sqrt{F+C_0}$ for all sufficiently
late times. Divide by $\sqrt{F+C_0}$ and integrate, using $F\ge rX-C$.
This proves the first bound of \eqref{cr:lower} with
$2\sqrt r/(k_s+\eta)$ in place of $c_q$.

For the other bounds regard $F$ as a function of $X$ and write
$Q(X)=\int_0^{T_*-e^{-X}}V(t)\,dt$. Set
\[
 Z=X-2\log X,\qquad R=\exp(Z/(\alpha-q)),\qquad
 L=\exp((F-Z)/d).
\]
We have $d\log(L/R)=F-rZ\ge 2r\log X-C$, so the split is
admissible for large $X$. Put $G=(F-rZ+C_0)^{1/2}$. With
primes now denoting $X$ derivatives, the estimate becomes
\[
 2G'+\frac rG
 \le (k_s+\eta)Q'+\frac{2r}{XG}+\frac C{X^2G}
\]
for sufficiently large $X$, since both end ranges cost $O(e^X/X^2)$
before the time change and $G\to\infty$. Divide by $\sqrt X$ and use
$G/X^{3/2}+r/(G\sqrt X)\ge 2\sqrt r/X$. Thus
\[
 2(G/\sqrt X)' +\frac{2\sqrt r}X
 \le (k_s+\eta)Q'/\sqrt X+O(X^{-3/2}).
\]
Integration, with $X_0=X(t_0)$, gives
\begin{equation}\label{cr:weight}
 \int_{X_0}^X\frac{Q'(x)}{\sqrt x}\,dx
 \ge c\log X-C,\qquad c=\frac{2\sqrt r}{k_s+\eta}.
\end{equation}
If $Q(X)\le b\sqrt X$ eventually, integration by parts bounds the
left side by $(b/2)\log X+O(1)$, forcing $b\ge2c$. If
$\sqrt X Q'(X)\le b$ eventually, direct integration gives $b\ge c$.
For the moment bound apply Jensen's inequality to
$\sqrt x Q'(x)$ with normalized measure $dx/x$ on $[X_0,X]$,
then change variables back to $t$. Finally let $\eta\downarrow0$
and then let the integer $s$ tend to infinity. Since
\[
 \frac{2\sqrt r}{k_s}
 =\frac4s\sqrt{\frac{(s-1-q)(s-1-\alpha)}{\pi(\alpha-q)}}\longrightarrow c_q ,
\]
this proves all three assertions. No uniformity of the error
constants in $s$ is required. Taking $q\uparrow\alpha$ proves
the last statement.
\end{proof}

\begin{corollary}\label{cr:lines}
If a finite-lifespan solution is bounded in $C^3$ outside each
neighbourhood of one point, then $A_3^\perp/A_\alpha\to1$ as
$t\uparrow T_*$. In particular the trajectory in
Theorem~\ref{oc:regularity} has $(T_*-t) A_3^\perp\to\infty$.
\end{corollary}
\begin{proof}
For any line $\ell$ through the origin containing a nonzero integer
point, the projection $P_\ell$ onto its Fourier modes averages
translations by $sv$, $0\le s\le2\pi$, with $v$ any nonzero
integer vector normal to $\ell$. This follows by integrating
characters and using density in $L^2$. For a function $f$ supported
in a ball of radius $\rho<\pi$, Cauchy--Schwarz gives
$\|P_\ell f\|_2^2\le(\rho/\pi)\|f\|_2^2$. Indeed, along each
orbit the fraction of time in the ball is at most $\rho/\pi$ by
considering a coordinate in which $v$ is nonzero. Apply this
estimate to the restriction to the ball of each derivative
through order three. The remaining parts have bounded $L^2$ norms
for fixed $\rho$, so expansion of $(1+|k|^2)^3$ gives
\[
 \sup_\ell E_3(P_\ell\theta)\le (2\rho/\pi)E_3(\theta)+C_\rho .
\]
Divide by $E_3$ and use \eqref{cu:lower}, then let $\rho$ tend to
zero. This proves the first assertion since $D_3$ is bounded by
$A_\alpha$ times the supremum on the left. The second follows
from $Z\le A_\alpha$ and \eqref{lm:order}.
\end{proof}

\section{The frozen strip in the singular range}\label{fs:sec}

We study the linearization on a straight strip. This is an auxiliary
problem on the line in the vertical variable. The construction of a
solution on the torus requires additional estimates. We use the strip
variables of Silvestre \cite{Silvestre} and the two parity components
of Xu \cite[Section~2]{Xu}, in a weighted space. For $1<\alpha<2$ the
kernel at horizontal frequency zero is positive and unbounded at the
diagonal. Its large values give a gap on the orthogonal complement of
the constants. A second change is that a \emph{finite} exterior shear
stabilizes every frequency.

\subsection{The profile and the quadratic forms}

Write $q=\alpha-1\in(0,1)$ and $s=2-\alpha=1-q$. With phase
$e^{-ix\kappa}$ for the Fourier transform, the kernel of
$(\kappa^2-\partial_y^2)^{-s/2}$ is, for $\kappa\ge0$ and $v\ne0$,
\begin{equation}\label{fs:kernels}
\begin{split}
G_\kappa(v)&=A_\alpha\int_0^\infty t^{-1-q/2}
                 e^{-\kappa^2t-v^2/(4t)}\,dt,\qquad
 A_\alpha=\frac{1}{2\sqrt{\pi}\,\Gamma(s/2)},\\
G_0(v)&=d|v|^{-q},\qquad d=d_\alpha=2^q A_\alpha\Gamma(q/2).
\end{split}
\end{equation}
The heat semigroup representation of the multiplier gives the first
formula. The second follows by the change of variable $v^2/(4t)$.
Equivalently $G_\kappa(v)$ is the horizontal transform of
\[
 G(x,v)=\frac{2^{\alpha-2}\Gamma(\alpha/2)}
                   {\pi\Gamma(1-\alpha/2)}(x^2+v^2)^{-\alpha/2}.
\]
For $v\ne0$ the horizontal integral is absolutely convergent even at
$\kappa=0$. The value on the diagonal plays no role in the integrals
below. We keep the factor $d$, which satisfies
$d\sim (2-\alpha)/2$ as $\alpha\uparrow2$.

Let $I=E_+=[1-\varepsilon,1+\varepsilon]$,
$E_-=-I$, $E=I\cup E_-$, $0<\varepsilon\le1/10$. Choose an even, nonnegative
$\varphi\in C^\infty_c(\mathbb R)$ supported in $E$ and positive on
its interior, with $\int_I\varphi^2=1$. Put
\[
 \phi=\varphi,\qquad\rho=\varphi^2,\qquad j(y)=\operatorname{sgn}(y),\qquad p=j\rho,
 \qquad b(y)=\int_y^\infty p(z)\,dz.
\]
The velocity of the steady scalar $b$ is $(U,0)$ with
$U=G_0*p$, an odd smooth function. Derivatives can be put on $p$.
In particular
\begin{equation}\label{fs:shear}
 \beta_0=U'(0)=2qd\int_I y^{-1-q}\rho(y)\,dy>0.
\end{equation}
Add a frozen shear $(By,0)$, $B\ge0$, and write $U_B=U+By$.
A graph displacement $f$ gives the first variation $pf$ of the
scalar. Its vertical velocity at frequency $\kappa>0$ is
$i\kappa G_\kappa*(pf)$. The transport equation linearized at $b$
therefore gives
\begin{equation}\label{fs:graph}
 f_t=i\kappa\bigl(-U_B f+G_\kappa*(pf)\bigr)\qquad\text{on } E .
\end{equation}
This identity follows first on the interior by $b'=-p$ and then
in the weighted space below. Negative frequencies are covered by
complex conjugation. The frequency zero generator is zero.

Use $d\nu=\rho\,dy$ on $I$, $\mathcal H=L^2(I,\nu;\mathbb C)$, with
inner product antilinear in its first entry. Write $\mathbf 1$ for the
unit constant, $\Pi$ for its orthogonal projection and
$\Pi^\perp=1-\Pi$. Write $f=jP+Q$ with $P,Q$ extended evenly from $I$.
Then $\|f\|_{L^2(E,\rho\,dy)}^2=2(\|P\|^2+\|Q\|^2)$. For
$y,z\in I$ put $a=|y-z|$, $r=y+z$, and let $T_\kappa^\pm$ and
$C_\kappa$ have kernels $G_\kappa^\pm(y,z)=G_\kappa(a)\pm G_\kappa(r)$
and $G_\kappa(r)$, respectively, relative to $\nu$. Taking odd and
even parts in \eqref{fs:graph} yields
\begin{equation}\label{fs:operators}
\begin{split}
 D=D_{\kappa,B}&=U_B-T_\kappa^+,\qquad
 K=K_{\kappa,B}=U_B-T_\kappa^-,\qquad D=K-2C_\kappa,\\
 \mathcal A=\mathcal A_{\kappa,B}&=-i\kappa
 \begin{pmatrix}0&K\\D&0\end{pmatrix},\qquad
 \partial_t\binom{P}{Q}=\mathcal A\binom{P}{Q}.
\end{split}
\end{equation}
Here $P,Q$ are graph components, with no division by $\varphi$ at
the endpoints.

We first choose a fixed $R>1$, then take a sufficiently large constant
$N$ and finally a sufficiently small $\varepsilon$, in this order.
The choices may depend on $\alpha$. In the form, threshold and rate
estimates that explicitly retain $d$, the comparison constants and
these choices can be taken uniformly for $q_0\le q<1$ with any fixed
$q_0>0$. A subscript $\alpha,\rho$ allows dependence on the exponent
and profile. The symbol $\asymp$ denotes two inequalities with positive
multiplicative constants. Put
\[
 \omega=B+d\min\{\kappa^2,1\},\qquad
 \Gamma_{\kappa,B}(y)=By+\int_I (G_0^--G_\kappa^-)(y,z)\,d\nu(z).
\]

\begin{lemma}[Coercivity and monotonicity]\label{fs:forms}
The operators $D,K$ are bounded and self-adjoint, continuous in
$(\kappa,B)$ up to $\kappa=0$ and real analytic for $\kappa>0$.
Each increases strictly in quadratic forms in either parameter.
For all $\kappa,B\ge0$,
\begin{align}
 &\|D\|+\|K\|+\|U_B\|_{L^\infty(I)}
       \le C_{\alpha,\rho}(1+B),\qquad
   \|C_\kappa\|\le d,\qquad U_B\ge Nd+\tfrac34 B\quad\text{on } I,
       \label{fs:bounds}\\
 &K\ge Nd\Pi^\perp+\tfrac34 B,\quad K\ge c\omega,\qquad
   D\ge Nd\Pi^\perp+\tfrac34B-2d .
       \label{fs:gap}
\end{align}
For $\kappa\ge R$, $D,K\ge 2d+\tfrac34 B$. For $0\le\kappa\le R$,
$G_\kappa^-\ge Nd$ off the diagonal and
$\Gamma_{\kappa,B}\asymp\omega$ pointwise. For $0<\kappa\le R$ the
kernels, relative to $\nu$, of the operator derivatives satisfy
\begin{equation}\label{fs:derivatives}
  (\partial_\kappa D)(y,z)\asymp d\kappa^{q-1},
  \qquad (\partial_\kappa K)(y,z)\asymp d\kappa .
\end{equation}
For all $\kappa>0$ both derivative norms are at most
$C d\kappa^{q-1}$ and $\partial_\kappa D,\partial_\kappa K\ge0$
in quadratic forms. Moreover
\begin{equation}\label{fs:Alip}
 \|\partial_\kappa\mathcal A\|\le C_{\alpha,\rho}(1+B),
 \qquad \|\partial_B\mathcal A\|\le5\kappa/4 .
\end{equation}
\end{lemma}

\begin{proof}
Schur's test applies by $G_\kappa\le G_0$ and $q<1$.
Since $r\ge3/2$, $C_\kappa$ has kernel bounded by $d$.
If $F$ is the even or odd extension of $\rho g$ from $I$ by reflection
and then zero, it belongs to $L^1\cap L^2$ for $g\in\mathcal H$.
Plancherel and the heat representation give
\[
 \langle g,T_\kappa^\pm g\rangle
 =\frac{1}{4\pi}\int_{\mathbb R}
          (\kappa^2+\zeta^2)^{-s/2}|\widehat F(\zeta)|^2\,d\zeta .
\]
At $\kappa=0$ the integrand is locally integrable since $s<1$.
This proves strict form monotonicity and the derivative signs.
For $\kappa\ge1$ the multiplier and its logarithmic derivative
$\kappa\partial_\kappa$ applied to it are bounded in magnitude by
$\kappa^{-s}$. Since $\|F\|_2^2\le2\|\rho\|_\infty\|g\|^2$,
\begin{equation}\label{fs:highkernel}
 \|T_\kappa^\pm\|+\kappa\|\partial_\kappa T_\kappa^\pm\|
 \le C_\rho\kappa^{-s}.
\end{equation}
This proves \eqref{fs:Alip} at high frequencies. For $\kappa\le1$
it follows from the global derivative bound below.
For analyticity around $\kappa>0$, take a complex disc on which
$\operatorname{Re}(\kappa^2)>0$. Schur's test with the same majorant
and differentiation of the heat integral on a smaller disc give
operator analyticity. Moreover
\[
 -\partial_\kappa G_\kappa(v)=
 2A_\alpha\kappa^{q-1}\int_0^\infty
         t^{-q/2}e^{-t-\kappa^2v^2/(4t)}\,dt .
\]
This gives the global derivative norm bounds, continuity at zero by
integration, and both bounds on $\partial_\kappa D$ for $\kappa\le R$.
The derivative of $K$ has kernel
\[
 2\kappa A_\alpha\int_0^\infty t^{-q/2}e^{-\kappa^2t}
                 (e^{-a^2/(4t)}-e^{-r^2/(4t)})\,dt.
\]
The difference in parentheses is bounded by $C\min(1,t^{-1})$,
and is bounded below by a positive constant on $[1,2]$.
This proves \eqref{fs:derivatives} and gives
$\Gamma_{\kappa,B}\asymp\omega$ by integration for $\kappa\le R$.
The constants here are uniform for $q_0\le q<1$ since
$A_\alpha/d=2^{-q}/\Gamma(q/2)$.

We specify the choices of $R,N,\varepsilon$. The difference
$G_0^--G_R^-$ is given by
\[
 A_\alpha\int_0^\infty t^{-1-q/2}(1-e^{-R^2t})
                   (e^{-a^2/(4t)}-e^{-r^2/(4t)})\,dt .
\]
On $[R^{-2},2R^{-2}]$, if $2\varepsilon\le 1/R$ and $R$ is large,
this contributes at least $c dR^q$. Fix $R$ so this exceeds $4d$.
For any prescribed large $N$, further reduce $\varepsilon$ so that
$G_R(a)-G_R(r)\ge Nd$. Indeed
$G_0(a)-G_R(a)\le C dR^q$ by the derivative bound, whereas
$G_0(a)\ge d(2\varepsilon)^{-q}$. This also gives $G_\kappa^-\ge Nd$
for $\kappa\le R$, and $U=T_0^-\mathbf 1\ge Nd$ on $I$.

Finally $K\mathbf 1=\Gamma_{\kappa,B}$ and
\begin{equation}\label{fs:graph-form}
 \langle g,Kg\rangle=
 \frac12\int_{I^2}G_\kappa^-(y,z)|g(y)-g(z)|^2\,d\nu(y)d\nu(z)
 +\int_I\Gamma_{\kappa,B}|g|^2\,d\nu .
\end{equation}
Expansion is justified by Schur's test. The first term at $\kappa=0$
dominates $Nd\|\Pi^\perp g\|^2$, and $G_\kappa^-\ge0$ always.
Monotonicity, the lower bounds for $\Gamma_{\kappa,B}$ up to $R$,
and $\Gamma_{R,B}\ge4d+3B/4$ prove all the assertions.
\end{proof}

\subsection{The band and its cutoff by shear}

\begin{theorem}[One possible negative direction]\label{fs:band}
Let $m(\kappa,B)=\inf\operatorname{spec}D_{\kappa,B}$.
There is a $B_*\asymp d$ with $m(0,B_*)=0$. For $0\le B<B_*$
there is a unique $\kappa_c(B)\in(0,R)$ with $m(\kappa_c(B),B)=0$.
Put $\kappa_c(B)=0$ for $B\ge B_*$, and $\kappa_0=\kappa_c(0)$.
For $\kappa>0$ the form $\operatorname{diag}(D,K)$ has exactly one
negative direction if $\kappa<\kappa_c(B)$ and is positive definite
if $\kappa>\kappa_c(B)$. At a positive threshold its kernel has
dimension one and its negative index is zero. On $[0,B_*)$ the
threshold is real analytic and strictly decreasing. In this range
\begin{align}
 \kappa_c(B)^q&\asymp (B_*-B)/d,\qquad
  -\kappa_c'(B)\asymp \kappa_c(B)^{1-q}/d,
                  \label{fs:curve}\\
 |m(\kappa,B)|&\asymp d\,|\kappa^q-\kappa_c(B)^q|
                    \qquad(0\le\kappa\le R).
                   \label{fs:m}
\end{align}
In particular $\kappa_0\asymp1$. For all $B\ge0$ and $0<\delta\le1$,
\begin{equation}\label{fs:high}
 \kappa\ge\kappa_0+\delta
 \quad\Longrightarrow\quad D,K\ge c(d\delta+B).
\end{equation}
\end{theorem}

\begin{proof}
On $\mathbf 1^\perp$ the form of $D$ is bounded below by
$(N-2)d+3B/4$. Its spectral projection strictly below this bound
has rank at most one, since a two-dimensional subspace contains a
nonzero vector orthogonal to $\mathbf 1$. On
$[0,R]\times[0,4d]$ the trial function $\mathbf 1$ gives
$m\le\int_I\Gamma_{\kappa,B}\,d\nu\le C_R d$,
with $C_R$ independent of $N$. Taking $N$ large fixes an isolated
simple lowest eigenvalue on this rectangle. Its unit eigenfunction
$v$ can be taken nonnegative, since replacing a real minimizer by
its absolute value cannot increase the form of $D$.
By \eqref{fs:gap}, $\|\Pi^\perp v\|^2\le(C_R+2)/N$, hence
$\langle\mathbf 1,v\rangle\ge1/2$.

For $\kappa>0$ the eigenvalue and this normalized eigenvector are
real analytic locally. Indeed the resolvent on a small surrounding
circle has a norm convergent Neumann expansion in the change of
operator. Integrating the resolvent around the circle gives a
rank-one projection, and normalizing the projection of the original
eigenvector fixes the sign. Differentiating the Rayleigh quotient
and using \eqref{fs:derivatives} gives
\[
 \tfrac34\le \partial_B m=\int_I yv^2\,d\nu\le\tfrac54,
 \qquad
 \partial_\kappa m=\langle v,(\partial_\kappa D)v\rangle
                     \asymp d\kappa^{q-1}.
\]
The $B$ bounds also hold at $\kappa=0$. We have
$-2d\le m(0,0)\le-2\langle\mathbf 1,C_0\mathbf 1\rangle\le-cd$,
$m(0,4d)\ge d$ and $m(R,B)\ge 2d$. Monotonicity, continuity and
the implicit function theorem prove the existence and simplicity
assertions, including strict positivity beyond the rectangle.
Integration of the derivative bounds proves \eqref{fs:curve} and
\eqref{fs:m}. For \eqref{fs:high} use \eqref{fs:m} at $B=0$ up to
$R$, the bound for $\kappa\ge R$ thereafter, and add $By$.
\end{proof}

\subsection{A regularity observation}

For later use we record how to work with the singular diagonal
without taking a whole derivative of the kernel.
\begin{lemma}\label{fs:gain}
Fix the exponent and profile. The maps $T_\kappa^\pm$ are uniformly
bounded on $C^l(I)$ for every integer $l\ge0$. After inserting
smooth multipliers bounded in every $C^l$, a product of $n$ such
maps sends $\mathcal H$ boundedly into $C^l(I)$, uniformly in
the nonnegative frequencies, whenever $ns>l+1/2$.
The same holds for matrices of these maps and for $f\mapsto
G_\kappa*(pf)$ on $E$ with its weighted space.
\end{lemma}
\begin{proof}
One may transfer every derivative to the even or odd extension of
$\rho g$, which is $C^l$ and compactly supported for $g\in C^l(I)$
by flatness at the endpoints. Local integrability of $G_0$ proves
the first assertion. For the second, the initial extension has
$L^2$ norm at most $(2\|\rho\|_\infty)^{1/2}\|g\|_{\mathcal H}$.
For compactly supported input $F\in H^u(\mathbb R)$ with support
in a fixed compact interval, $u\ge0$, convolution by $G_\kappa$
gains $s$ derivatives locally in $L^2$. Indeed for $|\zeta|\ge1$
the multiplier is at most $|\zeta|^{-s}$. For $|\zeta|<1$ the
inverse transform and all its derivatives are bounded by
$C_s\|F\|_{L^1}$, since $|\zeta|^{-s}$ is integrable there.
Multiply by a smooth cutoff before taking the local Sobolev norm.
For the next step, the reflected zero extension of $\rho$ times the
output is obtained by smooth multiplication and reflection, which
preserve $H^{u+s}$. Multipliers on $I$ need only a bounded smooth
extension up to the finite orders in use, obtainable by a finite
Taylor extension at each endpoint. Iteration and one-dimensional
Sobolev embedding give the result.
\end{proof}

\subsection{The growing mode and its size}

\begin{theorem}[The real pair]\label{fs:mode}
For $B\ge0$ and $0<\kappa<\kappa_c(B)$ put $M=-m(\kappa,B)$.
The only spectrum of $\mathcal A$ off the imaginary axis consists
of two algebraically simple eigenvalues $\pm\sigma=\pm\kappa\tau$
with $\tau>0$. Their eigenvectors can be chosen as
$n_\pm=(\xi,\pm i\tau\eta)$ with real functions satisfying
\begin{equation}\label{fs:normalization}
 K\eta=\xi,\qquad D\xi=-\tau^2\eta,\qquad
 \langle\xi,\eta\rangle=1,\qquad
 \langle\mathbf 1,\xi\rangle>0 .
\end{equation}
With this normalization the pair is unique,
$\xi\asymp\sqrt\omega$ and $\eta\asymp1/\sqrt\omega$ pointwise.
For a fixed exponent and profile,
$\|\xi\|_{C^l}\le C_{l,\alpha,\rho}\sqrt\omega$ and
$\|\eta\|_{C^l}\le C_{l,\alpha,\rho}/\sqrt\omega$ for all $l$.
The rates satisfy
\begin{equation}\label{fs:rate}
 \tau^2\asymp \omega M,\qquad
 \sigma^2\asymp\kappa^2(B+d\kappa^2)d(\kappa_c(B)^q-\kappa^q).
\end{equation}
The functions $\tau^2,\xi,\eta$ are real analytic in the open
unstable region, with vector values in $\mathcal H$. For
$\partial=\partial_B,\partial_\kappa$ one has
\begin{equation}\label{fs:Hellmann}
 \partial(\tau^2)=\tau^2\langle\eta,(\partial K)\eta\rangle
                       -\langle\xi,(\partial D)\xi\rangle .
\end{equation}
Consequently
\begin{align}
 cM-C\omega&\le \partial_B(\tau^2)\le CM-c\omega,\label{fs:B}\\
 c d\kappa M-Cd\kappa^{q-1}\omega
      &\le\partial_\kappa(\tau^2)
                 \le C d\kappa M-cd\kappa^{q-1}\omega .
                      \label{fs:k}
\end{align}
In particular, at $B=0$ the maximal growth rate over all frequencies
is comparable to $d$, hence vanishes linearly as $\alpha\uparrow2$
for the uniformly thin profiles above.
\end{theorem}

\begin{proof}
Set $H=K^{1/2}DK^{1/2}$. Since $K\ge c\omega>0$,
$H$ has a negative direction, and on the codimension-one space
$K^{1/2}g\perp\mathbf 1$ it is bounded below in forms by
$c(N-2)d\omega$. Thus it has exactly one simple negative eigenvalue
$-\tau^2$ and its remaining spectrum is positive. In the variables
$(K^{-1/2}P,K^{1/2}Q)$ the generator is
$-i\kappa\left(\begin{smallmatrix}0&1\\H&0\end{smallmatrix}\right)$.
Squaring or applying the spectral theorem shows that the spectrum
is given by $-\zeta^2/\kappa^2\in\operatorname{spec}H$. On the
negative eigenspace the resulting two by two matrix has two distinct
real eigenvalues. For a real unit negative eigenvector $w$ take
$\xi=K^{1/2}w$ and $\eta=K^{-1/2}w$. The sign in
\eqref{fs:normalization} is available by positivity of $D$ on
$\mathbf 1^\perp$. This also proves uniqueness. If $D\ge0$ the
same transformation gives purely imaginary spectrum, including
zero at threshold.

To estimate $\tau$ use
\[
 -\tau^2=\inf_{g\ne0}
       \frac{\langle g,Dg\rangle}{\langle g,K^{-1}g\rangle}.
\]
Testing with the lowest eigenfunction of $D$ gives
$\tau^2\ge c\omega M$. For the reverse inequality put
$D_1=\Pi^\perp D|_{\mathbf 1^\perp}$ and
$u=\Pi^\perp D\mathbf 1$. Here $\|u\|\le C_Rd$ by
$D\mathbf 1=\Gamma_{\kappa,B}-2C_\kappa\mathbf 1$ and $B\le4d$.
The vector $e=\mathbf 1-D_1^{-1}u$ has norm at most $2$ and
$De$ is constant. Writing $g=\langle\mathbf 1,g\rangle e+g_1$
with $g_1\perp\mathbf 1$ gives
\[
 \langle g,Dg\rangle\ge -4M|\langle\mathbf 1,g\rangle|^2,\qquad
 |\langle\mathbf 1,g\rangle|^2\le
 \langle\mathbf 1,K\mathbf 1\rangle\,\langle g,K^{-1}g\rangle
 \le C_R\omega\,\langle g,K^{-1}g\rangle .
\]
This proves \eqref{fs:rate} by \eqref{fs:m}.

For pointwise estimates first observe that the functions are smooth.
In the equations
\[
 \begin{pmatrix}U_B&\tau^2\\-1&U_B\end{pmatrix}
 \binom{\xi}{\eta}=\binom{T_\kappa^+\xi}{T_\kappa^-\eta}
\]
the determinant $U_B^2+\tau^2$ is strictly positive. Lemma
\ref{fs:gain} applies by iteration for each fixed $(\kappa,B)$.
For uniform estimates use the pointwise identity
\[
 (Kg)(y)=\Gamma_{\kappa,B}(y)g(y)+
       \int_I G_\kappa^-(y,z)\bigl(g(y)-g(z)\bigr)\,d\nu(z).
\]
At a positive maximum of a real $g$ the integral is at least
$Nd(g(y)-\int_I g\,d\nu)$, and at a negative minimum the reverse
inequality holds. At an extremum of largest absolute value in
$K\eta=\xi$ this gives
$\|\eta\|_\infty\le C\|\xi\|_\infty/\omega$.
Thus $\|K\xi\|_\infty=\|2C_\kappa\xi-\tau^2\eta\|_\infty
\le C_R d\|\xi\|_\infty$ by \eqref{fs:rate} and $M\le2d$.
At the maximum and minimum of $\xi$, using the bound on
$\Gamma_{\kappa,B}$ regardless of the sign of the extremum, we get
\begin{equation}\label{fs:osc}
 \|\xi-\langle\mathbf 1,\xi\rangle\|_\infty
             \le (C_R/N)\|\xi\|_\infty,\qquad
 \|\eta-\langle\mathbf 1,\eta\rangle\|_\infty
             \le (C_R/(Nd))\|\xi\|_\infty .
\end{equation}
Choose $N$ large. Then $\xi\ge\frac12\|\xi\|_\infty$.
At the minimum of $\eta$ the integral in $K\eta$ is nonpositive,
so $\eta\ge c\|\xi\|_\infty/\omega$. The claimed sizes follow from
$\langle\xi,\eta\rangle=1$. In the smoothness argument, rescaling
the unknowns to $\xi/\sqrt\omega$ and $\sqrt\omega\,\eta$ replaces
the off-diagonal entries by $\tau^2/\omega$ and $-\omega$. These
are uniformly bounded, and the determinant remains the same.
Lemma \ref{fs:gain} now gives the uniform derivative bounds.

The local square root and its inverse are analytic by binomial
series about a scalar multiple of the identity, using
$0<c\omega\le K\le C_{\alpha,\rho}(1+B)$. The spectral projection
argument from Theorem~\ref{fs:band} thus applies to $H$.
Differentiating $\langle\xi,(D+\tau^2 K^{-1})\xi\rangle=0$
gives \eqref{fs:Hellmann}, since $(D+\tau^2 K^{-1})\xi=0$.
Use the pointwise bounds, $\partial_BD=\partial_BK=y$ and
\eqref{fs:derivatives} to obtain \eqref{fs:B} and \eqref{fs:k}.
At $B=0$, \eqref{fs:rate} gives an upper bound $Cd$ on $\sigma$
and a lower bound $cd$ at $\kappa=\kappa_0/2$.
\end{proof}

\subsection{Projections, long waves and the threshold}

In the remainder of this section the constants may depend on the
fixed exponent and profile. For $X=(P,Q)$, $Y=(P',Q')$ let
\[
 \mathcal E(X)=\langle P,DP\rangle+\langle Q,KQ\rangle,\qquad
 [X,Y]=\langle P,Q'\rangle+\langle Q,P'\rangle,\qquad
 S(t)=\exp(t\mathcal A).
\]
\begin{proposition}[Frozen evolution]\label{fs:group}
The group $S$ preserves both forms. In the unstable band put
\begin{equation}\label{fs:projection}
 c_\pm(X)=\tfrac12\bigl(\langle\eta,P\rangle
                 \mp i\tau^{-1}\langle\xi,Q\rangle\bigr),
 \qquad P_\pm X=c_\pm(X)n_\pm,\qquad P_0=1-P_+-P_-.
\end{equation}
These are complementary spectral projections. The energy satisfies
\begin{equation}\label{fs:energy}
 \mathcal E(X)=\mathcal E(P_0X)
       -4\tau^2\operatorname{Re}(\overline{c_+(X)}c_-(X)),
 \qquad
 \mathcal E(P_0X)\asymp (1+B)\|P_0X\|^2 .
\end{equation}
In particular $\mathcal E\ge0$ on $[n_-,X]=0$ and on $[n_+,X]=0$.
Uniformly throughout that band,
\begin{align}
 &\|P_0\|+\|P_++P_-\|+\|S(t)P_0\|\le C,\qquad
 \|P_\pm\|\asymp\sqrt{M/\omega}+\sqrt{\omega/M}, \label{fs:projection-size}\\
 &\|S(t)\|\le C e^{\sigma|t|}
       \left(1+\min\{\kappa(M+\omega)|t|,
                     \sqrt{M/\omega}+\sqrt{\omega/M}\}\right).
                 \label{fs:growing}
\end{align}
For $0\le B\le B_1$ with $B_1>0$ sufficiently small,
$0<\kappa\le\kappa_0/2$, and $F=(F^1,F^2)$, one has
\begin{align}
 \sigma&\asymp\kappa\sqrt{B+\kappa^2},\qquad
 \|P_\pm F\|\le C\bigl((B+\kappa^2)^{-1/2}\|F^1\|+\|F^2\|\bigr),
                    \label{fs:long}\\
 \kappa\|S(t)\|&\le C e^{\sigma|t|}
                    (\kappa+\min\{1,\kappa^2|t|\}). \label{fs:long-group}
\end{align}
In the stable region $\kappa>0$, $m\ge0$, for all $B\ge0$,
\begin{equation}\label{fs:stable}
 \|S(t)\|\le C\left(1+\min\{\kappa(1+B)|t|,\sqrt{(1+B)/m}\}\right),
\end{equation}
where the second entry is $+\infty$ at $m=0$.
\end{proposition}

\begin{proof}
Differentiating the two forms and using self-adjointness gives
conservation. In the unstable case $c_\pm=\pm[n_\mp,X]/(2i\tau)$.
The two by two system in the proof of Theorem~\ref{fs:mode}
shows that the sum projection is
\[
 (P_++P_-)X=(\langle\eta,P\rangle\xi,\langle\xi,Q\rangle\eta),
\]
with the remaining spectral subspace given by
$\langle\eta,P\rangle=\langle\xi,Q\rangle=0$.
For $P$ satisfying this orthogonality, \eqref{fs:osc} gives
$|\langle\mathbf 1,P\rangle|\le C_R\omega\|\Pi^\perp P\|/(Nd)$.
Likewise $|\langle\mathbf 1,Q\rangle|\le C_R\|\Pi^\perp Q\|/N$.
As $\omega\le5d$, \eqref{fs:gap} gives coercivity on this
subspace. The two eigenvectors are null for the energy, orthogonal
in its sesquilinear form to that subspace, and have mutual pairing
$-2\tau^2$. This proves \eqref{fs:energy}. Boundedness of the
sum projection follows from $\|\xi\|\|\eta\|\le C$.
Conservation gives the bound for $S(t)P_0$. The rank-one norm is
\[
 \|P_\pm\|=\frac{\|\xi\|^2+\tau^2\|\eta\|^2}{2\tau},
\]
and the two real branches evolve by
$\cosh(\sigma t)(P_++P_-)+\sinh(\sigma t)(P_+-P_-)$.
Use $|\sinh z|\le \min(1,|z|)e^{|z|}$ for real $z$ to obtain
\eqref{fs:growing}. Take $B_1$ so $\kappa_c(B_1)>3\kappa_0/4$.
In \eqref{fs:long} one has $M\asymp1$, $\omega\asymp B+\kappa^2$
and $\tau^2\asymp\omega$. Substitution into
\eqref{fs:projection} and \eqref{fs:growing} gives the long-wave
estimates.

In the stable region $K\asymp1+B$ in forms. For $B\le B_1$ this
uses $\kappa\ge\kappa_c(B_1)$, and for $B>B_1$ it uses $K\ge3B/4$.
Hence $H\ge c m(1+B)$ and $\|H\|\le C(1+B)^2$.
In the variables of Theorem~\ref{fs:mode}, the evolution has
diagonal entries $\cos(\kappa t\sqrt H)$ and off-diagonal entries
$-i\sin(\kappa t\sqrt H)/\sqrt H$ and $-i\sqrt H\sin(\kappa t\sqrt H)$,
with the continuous value at zero. Conjugating back, the diagonal
and lower-left blocks are bounded by $C$ and the upper-right block
by $C(1+B)\min(\kappa |t|,1/\sqrt{m(1+B)})$. This proves
\eqref{fs:stable}.
\end{proof}

\begin{corollary}[Two slow frequencies and the selected wave]\label{fs:wave}
There exist $\kappa_1>0$, $\kappa_2\in[3\kappa_0/4,\kappa_0)$
and $B_1>0$, reducing $B_1$ from Proposition~\ref{fs:group}
if necessary, with $\kappa_1<\kappa_2<\kappa_c(B_1)$.
For $0\le B\le B_1$,
\[
 \partial_B(\tau^2)\ge c\quad(0<\kappa\le\kappa_1),\qquad
 -\partial_B(\tau^2),\ -\partial_\kappa(\tau^2)\asymp1
      \quad(\kappa_2\le\kappa<\kappa_c(B)).
\]
On the latter interval $\tau^2\asymp\kappa_c(B)-\kappa$.
Extend $\sigma$ by zero to the stable region. For all $\kappa>0$
and $B\ge0$,
\begin{equation}\label{fs:variation}
 \begin{split}
 |\sigma(\kappa,B)^2-\sigma(\kappa,0)^2|&\le C B\kappa^2,\\
 \sigma(\kappa,B)&\le \sigma(\kappa,0)+C\min\{B,\kappa\sqrt B\}.
 \end{split}
\end{equation}
For all sufficiently small $\mu>0$ there are exactly two solutions
of $\tau(\kappa,0)=\mu$. The smaller is comparable to $\mu$.
The larger is the unique solution $\lambda_f$ in
$[\kappa_2,\kappa_0)$ and satisfies
\begin{equation}\label{fs:lambda}
 \lambda_f=\kappa_0-c_\sharp^{-1}\mu^2+O(\mu^4),\qquad
 c_\sharp=-\partial_\kappa(\tau^2)(\kappa_0-,0)>0,\qquad
 h=\sigma(\lambda_f,0)=\lambda_f\mu .
\end{equation}
The two-dimensional spectral subspace for the real pair extends
real analytically across $(\kappa_0,0)$ as a single projection.
At each positive threshold close to this point the restriction of
$\mathcal A$ is a single Jordan block of size two at zero.
\end{corollary}

\begin{proof}
For small $\kappa,B$, $M\asymp1$ while $\omega$ is small.
For $\kappa$ close to $\kappa_0$ and $B$ small in the band these
roles are reversed. Thus \eqref{fs:B} and \eqref{fs:k} give the
derivative bounds. Moreover for $B=0$ and small $\kappa$,
$\partial_\kappa(\tau^2)\ge c\kappa-C\kappa^{1+q}\ge c'\kappa$.
This proves strict increase at the low end. The positive minimum
on the intervening compact subinterval and \eqref{fs:rate} show
that exactly two roots exist for small $\mu$. To see
\eqref{fs:variation}, integrate \eqref{fs:B} up to the first
stabilizing shear. Continuity of the extended rate follows from
\eqref{fs:rate}. Taking square roots gives one of the two upper
bounds. For $\kappa\le\kappa_2$ divide the first bound by
$\sigma(\kappa,0)\ge c\kappa^2$. For $\kappa\ge\kappa_2$ there is
no increase at $B\le B_1$, and larger $B$ is handled by boundedness
of $\sigma$.

At $(\kappa_0,0)$ the lowest eigenvalue of $H$ is zero and simple,
with the rest separated from zero by the argument of
Theorem~\ref{fs:mode}. Its negative gives a real analytic signed
continuation of $\tau^2$. Taylor expansion gives \eqref{fs:lambda}.
The rank-one spectral projection of $H$ acting on both transformed
coordinates, conjugated back by the change of variables in that
theorem, gives the desired projection. In these coordinates the
matrix on its range is
$-i\kappa\left(\begin{smallmatrix}0&1\\-\tau^2&0\end{smallmatrix}\right)$,
including at threshold, proving the last assertion.
\end{proof}

For $\kappa=\lambda_f$, $B=0$, let
\begin{equation}\label{fs:graph-mode}
 f_+=j\xi+i\mu\eta,\qquad e_+=f_+/\|f_+\|_{C^0(E)} .
\end{equation}
This eigenfunction is uniformly bounded in every $C^l(E)$, satisfies
$e_+(-y)=-\overline{e_+(y)}$ and has real part bounded below by a
positive constant on $I$. Its potential at the origin satisfies
\begin{equation}\label{fs:sign}
 (G_{\lambda_f}*(p e_+))(0)
 =\frac{2}{\|f_+\|_{C^0(E)}}\int_I G_{\lambda_f}(y)\xi(y)\,d\nu(y)
 \asymp1 .
\end{equation}
Indeed $\omega\asymp1$ here, and the kernel is positive and
bounded above and below on this compact frequency and distance range.

\begin{proposition}[Real resolvents]\label{fs:res}
Let $\zeta\in\mathbb R$. In the unstable band,
$\zeta\ne\pm\sigma$,
\[
 \|(\zeta-\mathcal A)^{-1}P_0\|
             \le C(\zeta^2+\kappa^2)^{-1/2}.
\]
For all $B\ge0$, $0<\delta\le1$ and $\kappa\ge\kappa_0+\delta$,
\begin{equation}\label{fs:res-high}
 \|(\zeta-\mathcal A)^{-1}\|\le
 C\delta^{-1/2}\bigl(\zeta^2+\delta\kappa^2(1+B)^2\bigr)^{-1/2}.
\end{equation}
With $B=0$, $h$ and $\lambda_f$ from \eqref{fs:lambda} and
$\kappa=|k|\lambda_f$, the following estimates hold both in the
energy space and for the graph operator on $C^l(E)$,
for every integer $l\ge0$:
\begin{equation}\label{fs:res-wave}
 \|(nh-\mathcal A)^{-1}\|
 \le
 \begin{cases}
 C_l/(nh+|k|), & |k|\ge2,\ n\ge1,\\
 C_l(1+nh)/(nh)^2\le C'_l/(n\mu^2),& |k|=1,\ n\ge2.
 \end{cases}
\end{equation}
The graph norm estimates apply separately to either sign of $k$.
\end{proposition}

\begin{proof}
On the range of $P_0$ conservation and \eqref{fs:energy} make the
generator skew-adjoint for an equivalent norm. There
$\|\mathcal A X\|=\kappa\|(DP,KQ)\|\ge c\kappa\|X\|$ by
Cauchy--Schwarz and \eqref{fs:energy}. The spectral theorem gives
the first claim, using boundedness of $P_0$. In the high-frequency
case the energy is between $c\delta(1+B)\|X\|^2$ and
$C(1+B)\|X\|^2$, while $H\ge c\delta(1+B)^2$.
This proves \eqref{fs:res-high} in the same way.
For $|k|\ge2$ we have $\kappa\ge3\kappa_0/2$. For $|k|=1$ the
sum projection is bounded and $\mathcal A^2=h^2$ on its range.
There the inverse is $(nh+\mathcal A)/((nh)^2-h^2)$.
These facts prove \eqref{fs:res-wave} in the energy space.

On graph functions write $(\zeta-\mathcal A)f=F$ as
\[
 f=\mathcal M f+g,\qquad
 \mathcal M f=\frac{i\kappa}{\zeta+i\kappa U_B}\,G_\kappa*(pf),
 \qquad g=\frac{F}{\zeta+i\kappa U_B}.
\]
For $\zeta$ real, the reciprocal multiplier and its derivatives
through order $l$ are bounded by $C_l/(|\zeta|+\kappa(1+B))$,
since $|U_B|\ge c(1+B)$ on $E$ and its derivatives are
$O_l(1+B)$. Hence $\mathcal M$ is uniformly bounded in $C^l$ and
$\mathcal M^a$ maps the weighted space to $C^l$ for $as>l+1/2$
by Lemma~\ref{fs:gain}. The identity
$f=\sum_{j=0}^{a-1}\mathcal M^j g+\mathcal M^a f$ yields the
claimed bounds, existence and uniqueness in $C^l$.
\end{proof}

\subsection{Exact linear growth on the square torus}

For a vertical period $\mathsf L>10$, define
\begin{equation}\label{fs:periodic}
 U^{\mathsf L}(Y)=\sum_{a\in\mathbb Z} U(Y+a\mathsf L),\qquad
 G_\kappa^{\mathsf L}(v)=\sum_{a\in\mathbb Z}
 G_\kappa(v+a\mathsf L)\quad(\kappa>0).
\end{equation}
The zero-frequency formula periodizes the \emph{velocity} $U$.
The series of the unsubtracted kernels $G_0$ would diverge.
Use these two functions in \eqref{fs:operators} at $B=0$ to define
$D^{\mathsf L},K^{\mathsf L},\mathcal A^{\mathsf L}$.
We use periodic extension across the seam.
Write $b^{\mathsf L}$ for $b$ repeated with period $\mathsf L$,
and likewise for functions supported on $E$.

\begin{theorem}[A periodic shear with a prescribed slow mode]\label{fs:torus}
Fix the exponent and profile. For every sufficiently large integer
$n$ and every sufficiently small $\mu>0$, independently of $n$,
there is a frequency $\lambda=\lambda_f(n,\mu)$ such that
\begin{equation}\label{fs:period-choice}
 \lambda=\kappa_0-c_\sharp^{-1}\mu^2+
          O(\mu^4+n^{-1-\alpha}),\qquad
 \delta=\lambda/n,\qquad \mathsf L=2\pi/\delta,\qquad h=\mu\lambda.
\end{equation}
At $\kappa=\lambda$, $\mathcal A^{\mathsf L}$ has a simple growing
eigenvalue $h$ with a graph $e_+^{\mathsf L}$ of supremum norm one.
It satisfies
\begin{equation}\label{fs:period-graph}
 \begin{gathered}
 e_+^{\mathsf L}(-y)=-\overline{e_+^{\mathsf L}(y)},\qquad
 \operatorname{Re}e_+^{\mathsf L}\ge c\quad\text{on } I,\qquad
 \|\operatorname{Re}e_+^{\mathsf L}\|_{C^l(E)}
 +\mu^{-1}\|\operatorname{Im}e_+^{\mathsf L}\|_{C^l(E)}\le C_l,\\
 \Psi(0)\asymp1,\qquad
 \Psi(Y)=\int_E G_\lambda^{\mathsf L}(Y-z)p(z)e_+^{\mathsf L}(z)\,dz .
 \end{gathered}
\end{equation}
At the harmonics $\kappa=|k|\lambda$ the bounds
\eqref{fs:res-wave} hold for $\mathcal A^{\mathsf L}$ uniformly
in the period and $\mu$, with the series index in
\eqref{fs:res-wave} independent of the integer $n$ in
\eqref{fs:period-choice}.

On $(\mathbb R/2\pi\mathbb Z)^2$, set $Y=x_2/\delta$ and
$\bar b=\mathsf L^{-1}\int_{\mathbb R} b$. Then
\begin{equation}\label{fs:period-scalar}
 \begin{split}
 \theta_b(x)&=\delta^\alpha (b^{\mathsf L}(Y)-\bar b),\\
 \theta_1(t,x)&=-2\delta^\alpha e^{ht}
       \operatorname{Re}\bigl(e^{inx_1}(p e_+^{\mathsf L})^{\mathsf L}(Y)\bigr)
 \end{split}
\end{equation}
are a steady solution and an exact growing solution of the
linearized scalar equation at this steady state, respectively.
Both are smooth, real, even under $x\mapsto-x$ and of zero mean.
Write $u_b,u_1$ for their velocities. At the origin, for real $r$,
\begin{equation}\label{fs:period-matrix}
 \nabla(u_b+r u_1(0,\cdot))(0)
 =\begin{pmatrix}
 O(\mu|r|)&\beta_0+O(n^{-1-\alpha}+|r|)\\
 2r\lambda^2\Psi(0)&O(\mu|r|)
 \end{pmatrix}.
\end{equation}
Thus the sign of the off-diagonal perturbation for $r>0$ agrees
with the sign of the shear. The sum in \eqref{fs:period-matrix}
describes a linear perturbation, with no assertion here that
$\theta_b+r\theta_1$ solves the nonlinear equation.
\end{theorem}

\begin{proof}
First we justify \eqref{fs:periodic} and its approximation properties.
For $|Y|\ge3$, $\int p=0$ and the mean value theorem give
$|\partial_Y^l U(Y)|\le C_l |Y|^{-q-1-l}$. Thus $U\in L^1$ and its
transform is $|\zeta|^{-s}\widehat p(\zeta)$, with continuous value
zero at $\zeta=0$. Integrating the periodization against each
Fourier character gives exactly the periodic multiplier applied to
the periodic $p$. For $\kappa>0$, $G_\kappa$ is integrable and
the same argument gives the periodic multiplier
$(\kappa^2+\zeta^2)^{-s/2}$ at $\zeta\in(2\pi/\mathsf L)\mathbb Z$.
In both computations the kernel convolution uses ordinary Lebesgue
measure on one period. In particular $U^{\mathsf L}$ has mean zero.

For $|Y|\le 3$ the terms in $U^{\mathsf L}-U$ with indices
$a,-a$ sum to $U(a\mathsf L+Y)-U(a\mathsf L-Y)$ by oddness.
The derivative bound above yields
\begin{equation}\label{fs:Uerror}
 \|U^{\mathsf L}-U\|_{C^l([-3,3])}
      +\|\mathsf L\partial_{\mathsf L} U^{\mathsf L}\|_{C^l([-3,3])}
       \le C_l\mathsf L^{-q-2}.
\end{equation}
Indeed the zeroth derivative needs the difference in the paired
terms, and for each positive derivative absolute summation suffices.
The same argument with $a\mathsf L\,U'$ gives the estimate of the
period derivative.

Take $\lambda$ in a small closed neighborhood of $\kappa_0$,
$\mathsf L=2\pi n/\lambda$, $k\ne0$ integral and $\kappa=|k|\lambda$.
Then
\begin{equation}\label{fs:period-Gerror}
 \sum_{j=0}^1\big\|\partial_\lambda^j
      (G_\kappa^{\mathsf L}-G_\kappa)\big\|_{C^l([-4,4])}
          \le C_l e^{-c |k|n}.
\end{equation}
Only nonzero translates occur in the difference. To see the
bound, differentiate \eqref{fs:kernels} away from zero. Powers of
$v/\sqrt t$ and $\kappa\sqrt t$ can be absorbed into a portion of
the Gaussians, leaving $t^{-l/2}$ for $l$ vertical derivatives
and a bounded factor for a logarithmic frequency derivative.
A further portion gives $e^{-c\kappa |v|}$ by the arithmetic-geometric
mean inequality. Integrating the remaining vertical Gaussian with
$t^{-1-q/2-l/2}$ costs at most $C_l|v|^{-q-l}$. At
$v=Y+a\mathsf L$ the differentiated translate also introduces
$|a|\mathsf L/\lambda$ times one more vertical derivative, covered
by this bound. Summation gives \eqref{fs:period-Gerror}.

For $|k|=1$, \eqref{fs:Uerror} and \eqref{fs:period-Gerror} give a
$C^1$ error in $\lambda$ of $O(n^{-q-2})$ in operator norm for
$D,K$ and therefore for $H$ by uniform positivity of $K$.
Shrink the neighborhood to $[\kappa_0-r_*,\kappa_0+r_*]$,
$0<r_*<\kappa_0/4$, so that the signed continuation of $\tau^2$
from Corollary~\ref{fs:wave} has derivative at most $-c<0$.
On this neighborhood the lowest eigenvalue remains simple and
isolated under the perturbation for large $n$. In detail, one
circle about zero separates this eigenvalue from the rest of
the spectrum throughout a small enough neighborhood. The resolvent
identity, its differentiated version and integration around the
circle give an $O(n^{-q-2})$ error for the rank-one projection in
$C^1$. The same bound follows for the eigenvalue by normalizing
the projection of the eigenvector at the central point.
The negative of this perturbed eigenvalue consequently equals
$\mu^2$ at exactly one point of the chosen neighborhood, for
all small enough $\mu$. The mean value theorem and
\eqref{fs:lambda} give \eqref{fs:period-choice} since $q+2=1+\alpha$.

Use the normalization \eqref{fs:normalization} with the perturbed
operators and write $\xi^{\mathsf L},\eta^{\mathsf L}$ for the
result. These vectors converge to the limiting pair of the line
problem at $(\kappa_0,0)$, with error $O(\mu^2+n^{-q-2})$ in
$\mathcal H$ by the projection argument. The same estimate holds
in every fixed $C^l(I)$ with a constant depending on $l$.
To justify this upgrade, write each pair as $v=\mathcal M v$
by inverting the pointwise two by two matrix in the proof of
Theorem~\ref{fs:mode}. Uniform bounds from Lemma~\ref{fs:gain}
persist under addition of the smooth kernels in
\eqref{fs:period-Gerror}. On $C^l$, the change of $\mathcal M$
has norm $O_l(\mu^2+n^{-q-2})$ by \eqref{fs:Uerror},
\eqref{fs:period-Gerror}, and differentiation in $\kappa$ of the
line convolution with vertical derivatives put on the source.
Apply a fixed power $\mathcal M^a$ with $as>l+1/2$ to the
difference of the pairs, and estimate the difference of the two
powers on the limiting pair by a telescoping sum. This argument
also proves $C^l$ convergence of the line pair at threshold.
Its first component is bounded below by Theorem~\ref{fs:mode}.
Taking $e_+^{\mathsf L}$ to be the normalized
$j\xi^{\mathsf L}+i\mu\eta^{\mathsf L}$ now gives
\eqref{fs:period-graph} as in \eqref{fs:sign}.

The sum projection at the selected frequency stays bounded, and
the complementary space still has a coercive energy with a
uniform constant. Indeed both the projection and the energy
operator converge in norm to their values at the threshold, where
coercivity on the complementary space follows by continuity from
\eqref{fs:energy}. A vector in the perturbed complementary space
differs from its projection on the limiting space by $o(1)$ times
its norm. For $|k|\ge2$, $\kappa\ge3\kappa_0/2$, so the uniform
coercivity from \eqref{fs:high} persists by the same kernel bounds.
The proof of Proposition~\ref{fs:res} applies with these
estimates and the uniform smoothing bounds just established.

Finally, rescaling $(x_1,x_2)=\delta(X,Y)$ sends a scalar
$\delta^\alpha W(X,Y)$ on the torus of period $2\pi$
to $W$ on the torus of period $\mathsf L$. Each nonzero frequency
is rescaled by $\delta^{-1}$ from the latter to the former. The
potential and velocity of the original scalar thus acquire factors
$\delta^2$ and $\delta$, respectively, with no time rescaling.
The constant mode has velocity zero. In the large coordinates the
linearized equation is
\[
 \partial_t V+U^{\mathsf L}(Y)\partial_X V
       -p^{\mathsf L}(Y)\partial_X\Lambda^{-s}V=0 .
\]
At frequency $\lambda$ the substitution
$V=e^{ht+i\lambda X}(p e_+^{\mathsf L})^{\mathsf L}(Y)$
solves it by \eqref{fs:graph} with the periodic kernels.
The identity also holds off the bands because $p^{\mathsf L}=0$
there. Flatness of $p$ gives global smoothness.
Since $\lambda X=nx_1$, taking $-2$ times the real part gives
\eqref{fs:period-scalar}. The potential of $\theta_1(0,\cdot)$ is
$-2\delta^2\operatorname{Re}(e^{inx_1}\Psi(Y))$.
On $|Y|\le1/2$, the kernel stays away from its singularity,
so $\|\Psi\|_{C^2}\le C$ and $\|\operatorname{Im}\Psi\|_{C^2}
\le C\mu$. Differentiation twice and \eqref{fs:Uerror} prove
\eqref{fs:period-matrix}.
\end{proof}

\begin{corollary}[Counting the unstable scalar modes]\label{fs:count}
Fix a large $\mathsf L$ and put $\delta=2\pi/\mathsf L$.
Consider the steady state $\theta_b$ of \eqref{fs:period-scalar}
at this width, with no frequency tuning. There exists
$\kappa_{0,\mathsf L}$ such that the linearized \emph{scalar}
operator on the horizontal Fourier block $m\in\mathbb Z\setminus\{0\}$
in complex $L^2$ has spectrum off the imaginary axis precisely when
\[
                   0<\delta|m|<\kappa_{0,\mathsf L}.
\]
In that case the off-axis spectrum consists of one simple real pair.
The positive eigenvalue is comparable to $(\delta|m|)^2$ for
$\delta|m|\le\kappa_0/2$, uniformly for large $\mathsf L$.
The real span of all exponentially growing eigenmodes on the torus
therefore has dimension $2(\lceil\kappa_{0,\mathsf L}/\delta\rceil-1)$.
In fact, with $v_0$ the positive unit null vector of $D_{\kappa_0,0}$,
$M_1=\int_{\mathbb R}zp(z)\,dz$ and $\zeta_{\rm R}$ the Riemann zeta
function, one has
\begin{equation}\label{fs:period-shift}
 \begin{split}
 \kappa_{0,\mathsf L}
 &=\kappa_0+c_{\rm per}\mathsf L^{-q-2}+O(\mathsf L^{-q-4}),\\
 c_{\rm per}
 &=\frac{2dq(q+1)M_1\zeta_{\rm R}(q+2)
               \langle v_0,yv_0\rangle}
              {\partial_\kappa m(\kappa_0,0)}>0 .
 \end{split}
\end{equation}
In the last denominator $m(\cdot,\cdot)$ denotes the spectral
infimum in Theorem~\ref{fs:band}.
\end{corollary}

\begin{proof}
Let $\kappa\ge\delta$ initially be continuous. For $|v|\le3$ the
noncentral translates of $G_\kappa$ have sum $O(\mathsf L^{-q})$,
since the bound from the heat integral for each translate is
$C(|a|\mathsf L)^{-q}e^{-c\kappa|a|\mathsf L}$ and
$\kappa\mathsf L\ge2\pi$. The sum is even and its second derivative
is $O(\mathsf L^{-q-2})$ by the same calculation. Its difference
at $y-z$ and $y+z$ is therefore $O(\mathsf L^{-q-2})$.
Together with \eqref{fs:Uerror} this yields
\[
 \|D^{\mathsf L}-D\|\le C\mathsf L^{-q},\qquad
 \|K^{\mathsf L}-K\|\le C\mathsf L^{-q-2}.
\]
In particular $K^{\mathsf L}\ge c\min(1,\kappa^2)$,
$\langle\mathbf 1,K^{\mathsf L}\mathbf 1\rangle\le C\kappa^2$
for $\kappa\le\kappa_0/2$, and the restriction in forms of
$D^{\mathsf L}$ to $\mathbf 1^\perp$ remains strictly positive.
The lowest spectral point of $D^{\mathsf L}$ is strictly negative
below a fixed neighborhood of $\kappa_0$, and strictly positive above
it, by Theorem~\ref{fs:band}. In that neighborhood it has a unique
simple zero, since the perturbation is $C^1$ small in $\kappa$ by
\eqref{fs:Uerror} and exponential decay of the noncentral translates
at fixed $\mathsf L$. The spectral and quotient arguments of
Theorem~\ref{fs:mode} now apply. In the indicated low range the
negative spectral point stays bounded away from zero, giving the
claimed size of the positive eigenvalue.

To locate the zero, for $x>6$ Taylor expansion and oddness of $p$
give
\[
 U'(x)=-d q(q+1)M_1 x^{-q-2}+O(x^{-q-4}).
\]
Since $U'''(x)=O(x^{-q-4})$, pairing the translates in
\eqref{fs:periodic} gives, on $I$,
\[
 U^{\mathsf L}(y)-U(y)
   =-2dq(q+1)M_1\zeta_{\rm R}(q+2)y\,\mathsf L^{-q-2}
     +O(\mathsf L^{-q-4}).
\]
At the cutoff the other kernel perturbations are exponentially small.
The perturbed zero differs from $\kappa_0$ by $O(\mathsf L^{-q-2})$
by the derivative lower bound. Expand the isolated simple eigenvalue
to first order in the change of the operator. Its linear part is the
expectation in $v_0$, and the remainder is quadratic by the resolvent
expansion. This proves \eqref{fs:period-shift}.

Finally take $m>0$, $\kappa=\delta m$. Write $\mathcal G$ for
convolution by $G_\kappa^{\mathsf L}$ on the vertical circle and
$\mathcal J f=p^{\mathsf L} f$ for the map extending graph components
on $E$ by multiplication and then zero. For
$\operatorname{Re}z\ne0$ set
\[
 \mathcal R_z V=
  \left.\frac{i\kappa\,\mathcal G V}{z+i\kappa U^{\mathsf L}}\right|_E .
\]
These maps are bounded between the weighted graph space and ordinary
$L^2$ in the indicated directions. Factoring out the invertible
multiplication by $z+i\kappa U^{\mathsf L}$, the resolvent equations
for the scalar and graph operators involve $1-\mathcal J\mathcal R_z$
and $1-\mathcal R_z\mathcal J$, respectively. Their invertibility
is equivalent by
\[
 (1-\mathcal J\mathcal R_z)^{-1}
  =1+\mathcal J(1-\mathcal R_z\mathcal J)^{-1}\mathcal R_z
\]
and its converse. The identity carries the simple graph resolvent
pole to a pole of order at most one with residue of rank at most one,
since $\mathcal R_z$ and both multiplication factors are holomorphic
there. The map $\mathcal J$ is injective and intertwines the two
generators. Thus the scalar eigenvalue is present and its residue
has rank one. The eigenvectors are smooth by the smoothing argument at
fixed positive $\kappa$.
The negative blocks are the complex conjugates and the zero block
has vanishing generator. Counting the positive integers strictly
below the cutoff gives the stated dimension.
\end{proof}

\section{The graph potential and a finite wave expansion}\label{nl:sec}

We use the level sets of a smooth strip, following Silvestre \cite{Silvestre}
and Xu \cite[Sections 3 and 5]{Xu}. Here $1<\alpha<2$ and $q=\alpha-1$.
In this range a term of degree $n$ admits one undifferentiated input
in a kernel bound. The distinction matters even for $n=2$. The
derivative at the output will be estimated in a norm of total spatial
order. Throughout this section constants can depend on $\alpha$, on
the fixed profile in Section~\ref{fs:sec}, and on the cutoff. In
particular we use no uniform bound as $\alpha$ tends to an endpoint.
We first prove estimates on arbitrary horizontal lattices. The
integer harmonics of the growing mode will then give a finite
polynomial with an explicitly controlled error. In the first strip
we correct this error on the whole periodic lattice. In the moving
strips we use a finite set of frequencies for each linear correction.

\subsection{The potential on the level sets}
Use $p=-b'$, $E=E_+\cup E_-$ and $\phi=\sqrt{|p|}$ as in
Section~\ref{fs:sec}. All endpoint derivatives of $p$ vanish. Let
$G(r,v)=c_\alpha(r^2+v^2)^{-\alpha/2}$ with the normalization of
\eqref{fs:kernels}. For $8\le d<\infty$ set
\[
 G_d(r,v)=\varrho(r/d)\varrho(v/d)G(r,v),\qquad
 \Gamma_d(r,v)=\int_0^v G_d(r,u)\,du ,
\]
where $0\le\varrho\le1$ is smooth and even, equal to one on
$[-1/2,1/2]$ and zero outside $(-1,1)$. Set $G_\infty=G$, with
the same convention for the primitive. Values on $r=0$ in the
primitive can be assigned arbitrarily in integrations in $r$.
For $\lambda>0$ and a real graph $Z$ write
\begin{align}
 V&=y-y'+Z(x,y)-Z(x-\lambda r,y'),\nonumber\\
 \mathcal D_{\lambda,d}(Z)(x,y)
   &=-\int_{\mathbb R}\int_E p(y')\Gamma_d(r,V)\,dy'\,dr .
 \label{nl:D}
\end{align}
We suppress $\lambda,d$ when fixed. For $|V|\le 4$ the primitive
is bounded by $C\min(|r|^{1-\alpha},|r|^{-\alpha})$,
by scaling near zero and the length of the integral at infinity.
Thus \eqref{nl:D} converges absolutely even for $d=\infty$.
All horizontal frequencies including zero are allowed.

\begin{lemma}[Graph identity]\label{nl:level}
Let $\lambda'=-2\chi\lambda$, $x=\lambda X$ and suppose $Z=Z(t,x,y)$
is $C^1$ with $|Z|+|Z_y|\le 1/16$ and bounded $Z_x$. Set
\begin{equation}\label{nl:profile}
 W(t,X,Y)=\int_E p(y')\,{\bf1}_{\{Y<y'+Z(t,\lambda X,y')\}}\,dy'.
\end{equation}
Then $0\le W\le1$, $W=1$ for $|Y|\le 3/4$, $W=0$ for
$|Y|\ge 5/4$, and $W$ is $C^1$. If $Z$ is odd under
$(x,y)\mapsto(-x,-y)$, $W$ is even. On $Y=y+Z(t,x,y)$,
\[
 W(t,X,Y)=b(y),\qquad (G_d*W)(t,X,Y)=\mathcal D_{\lambda,d}(Z)(t,x,y).
\]
In particular, with $K_dW=J\nabla(G_d*W)$, the equation
\begin{equation}\label{nl:graph}
 \partial_t Z=\lambda\partial_x\left[
 \nu\mathcal D_{\lambda,d}(Z)-\tfrac12 b_*(y+Z)^2+
 \Psi(t,x/\lambda,y+Z)\right]
\end{equation}
implies, for spatially $C^1$ exterior potentials on the transition bands,
\[
 \partial_t W+(2\chi X+b_*Y)\partial_X W+
 (\nu K_d W+J\nabla\Psi)\cdot\nabla W=0 .
\]
The product involving the exterior potential is extended by zero off the
bands. A spatial $C^m$ graph with bounded derivatives gives a spatial
$C^m$ profile, with bounds depending only on the graph bounds in
$(X,y)$ coordinates, $m$, and $b$.

If the right side of \eqref{nl:graph} contains an additional
term $R(t,x,y)$, the scalar equation has right side $-R W_Y$
on the graphs and zero elsewhere. Also, for displacements $Z,Z'$
satisfying these smallness conditions and bounded in $C^{m+1}$
in $(X,y)$, the corresponding profiles obey
\begin{equation}\label{nl:profilediff}
 \|W-W'\|_{C^m_b(X,Y)}
 \le C_m\|Z(t,\lambda X,y)-Z'(t,\lambda X,y)\|_{C^m_b(X,y)}
 \qquad (m\ge0)
\end{equation}
with $C_m$ depending on the indicated bounds and the profile.
\end{lemma}
\begin{proof}
The inverse of $y\mapsto y+Z(t,\lambda X,y)$ exists on each
component and preserves the order of the two components.
On their images $W$ is $b$ of the inverse. Outside the images it
is constant on each gap. Flatness of $b'$ proves the asserted matching
and the derivative bounds follow by differentiating the inverse.
Reflection in \eqref{nl:profile} uses $\int_Ep=0$.

For the convolution first keep the vertical source variable in a
fixed bounded interval containing the support, with lower endpoint
below both images. Exchange the integrals by local integrability of $G$
and its integrability along horizontal tails of bounded height.
The contribution from the common lower endpoint of the integral
against each indicator vanishes by $\int p=0$, giving \eqref{nl:D}.
The velocity is given by $G_d*(J\nabla W)$, using differentiation on
$W$. Equivalently one can integrate $J\nabla G_d$ in principal value.
On the circle of radius $\varepsilon$ the constant part of the boundary
term vanishes by symmetry and the remainder is
$O(\varepsilon^{2-\alpha}\|\nabla W\|_\infty)$. A large horizontal
boundary contributes $O(R^{-\alpha})$ for $d=\infty$.
No absolute integral of $|\nabla G|$ near zero is needed.
On a graph the differentiated identity for $W$ gives
$W_X=-\lambda Z_x W_Y$ and $W_t=-(Z_t-2\chi x Z_x)W_Y$.
Using the ordinary chain rule for the restricted potential now proves
the equation, including the asserted sign of the residual. The
same argument on a vertical period cell applies when $W$ vanishes
near its seam and the stream potential is periodic.

For \eqref{nl:profilediff} interpolate by $Z_\theta=Z'+\theta(Z-Z')$
with $0\le\theta\le1$. At the inverse label the corresponding
profile has $\partial_\theta W_\theta=-(Z-Z')\partial_Y W_\theta$.
Off the images of the two components this derivative is zero.
The formula and its spatial derivatives through order $m$ match
across the endpoints by flatness of $b'$. Indeed the inverse label
and its derivatives up to order $m+1$ are uniformly bounded on
each image by implicit differentiation, using
$1+\partial_y Z_\theta\ge15/16$. The product rule and integration
in $\theta$ give the estimate.
\end{proof}

\subsection{Fourier norms of total order}

Fix a positive integer $N$. On $\mathcal L=N^{-1}\mathbb Z$ use
counting measure $\mathfrak m$ and write
\[
 f(x,y)=\sum_{k\in\mathcal L}e^{ikx}\widehat f(k,y),\qquad
 \widehat f(k,y)=\frac1{2\pi N}\int_{-\pi N}^{\pi N}
                       e^{-ikx} f(x,y)\,dx .
\]
Ordinary multiplication corresponds to convolution $\star$ with
counting measure. In a product of $n$ factors the output at $k$ is
a sum over $k_1+\cdots+k_n=k$. Absolute summation bounds its
coefficient norm by the convolution of the input majorants,
without a factor depending on $N$. All lattice products below use
this full sum, even when just a finite set of output coefficients
is needed. In particular zero is included unless a projection is
specified. The integer harmonics belong to every such lattice.

For a horizontal scale $\omega>0$, an integer $m\ge1$ and a
coefficient $a$ on $E$, put
\begin{align*}
 P_\omega(k)&=1+\omega|k|,\qquad P(k)=P_1(k),\\
 A_{m,\omega}(k,a)&=\sum_{j=0}^m P_\omega(k)^{m-j}
                         \|\partial_y^j a\|_\infty,\qquad
 \tau(a)=\|\phi a\|_{L^2(E)}.
\end{align*}
All derivatives on $E$ are taken separately on its two closed
components. We usually use $\omega=\lambda$ or $\omega=1$.
For $0<K\le\infty$ define
\[
 m_K(k)=\min(|k|,K),\qquad
 \|f\|_{m,\omega,\rho}=
    \sum_{k\in\mathcal L} e^{\rho m_K(k)}
          A_{m,\omega}(k,\widehat f(k)).
\]
The default is $K=\infty$. A finite $K$ caps the exponential
weight and leaves all polynomial weights unchanged. Let $s$ vary
on a compact interval $I'$ and let $\omega,w$ be positive
continuous functions and $\rho\ge0$ continuous there. We write
\begin{equation}\label{nl:mass}
 [f]_{m,\omega,I'}(w)=
 \sum_{k\in\mathcal L}\sup_{s\in I'}
 \frac{e^{\rho(s)m_K(k)}}{w(s)}
 A_{m,\omega(s)}(k,\widehat f(s,k)).
\end{equation}
We use paths continuous into $C^m(E)$ at every frequency.
The space with finite norm \eqref{nl:mass} is complete. Indeed
for each $k$ the weighted path norm is equivalent to the uniform
$C^m$ path norm. The sum of these Banach spaces with the $\ell^1$
norm is complete. Piecewise continuous weights bounded above and
away from zero can be treated on each closed piece.

The convolution estimates apply with the time supremum inside
the sum, since $m_K$ is subadditive and any time weights on the
factors can be multiplied at the same time before taking suprema.
The same majorants give absolute convergence in the coefficient
path norms. This also proves continuity of the sums whenever the
summands are continuous and the indicated majorants are summable.

\subsection{One free factor}
Write $z=(r,y-y')$, $v=y-y'$. For $n\ge 1$ and coefficients
$a_i$ at $k_i$ define
\begin{align}
 \Delta_i&=a_i(y)-e^{-i\lambda k_i r}a_i(y'),\nonumber\\
 M_n[p;a_1,\ldots,a_n](y)
 &=-\frac{1}{n!}\int_{\mathbb R}\int_E
 p(y')\partial_v^{n-1}G_d(r,y-y')\prod_{i=1}^n\Delta_i\,dy'\,dr .
 \label{nl:multi}
\end{align}
Denote the forms obtained by summing at fixed output frequency by
$D_n$. Thus $D_1$ is diagonal in $k$. Define
$\mathcal Q_{\lambda,d}=\sum_{n\ge2}D_n$ on the diagonal in its inputs.

\begin{lemma}\label{nl:one}
Let $i_*$ be any one of the indices. With $A_i=A_{1,\lambda}(k_i,a_i)$
there is a $C_0\ge 1$ independent of $n,\lambda,d$ such that
\begin{align}
 \|M_n\|_\infty &\le C_0^n\|a_{i_*}\|_\infty
                  \prod_{i\ne i_*}A_i,\nonumber\\
 \tau(M_n)&\le C_0^n\tau(a_{i_*})\prod_{i\ne i_*}A_i .
 \label{nl:free}
\end{align}
The first bound holds with $p$ replaced by $p^{(j)}$ and an
additional factor $C_j$. For $k=\sum_i k_i$ and $m\ge1$,
\begin{equation}\label{nl:total}
 A_{m,\lambda}(k,M_n)\le C_m (n+1)^{2m}C_0^n
             \prod_i A_{m,\lambda}(k_i,a_i).
\end{equation}
Here and below $C_0$ may be enlarged by a fixed factor independent of $m$.
Each bound for the difference of the forms at $d$ and $\infty$
gains $d^{-q}$. For the difference at $\lambda,\lambda'$ with
$1/2\le\lambda'/\lambda\le2$ and the same $d$, each bound gains
$|\lambda'-\lambda|/\lambda$ with a possible further enlargement of $C_0$.
\end{lemma}
\begin{proof}
On the real interval $|v|\le 4$ the vertical cutoff is one.
Take its continuation to be identically one on the complex disc.
Thus for $|v|\le3$ we apply Cauchy's inequality on the circle of
radius $|z|/4$ to $\varrho(r/d)G(r,\cdot)$, obtaining
\[
 \frac{1}{n!}|\partial_v^{n-1}G_d(r,v)|
       \le C 4^n|z|^{-\alpha-n+1}.
\]
In fact the real part of $r^2+(v+h)^2$ is at least
$7|z|^2/16$ there. We have
\[
 |\Delta_i|\le |a_i(y)|+|a_i(y')|,\qquad
 |\Delta_i|\le C|z| A_i ,
\]
where the second bound across the two components uses their separation.
Use the first bound at $i_*$ and the second one at every other
index. The resulting kernel is bounded by a constant times
\[
 |z|^{-\alpha}{\bf1}_{|v|\le 3},\qquad
 \int_{\mathbb R}(r^2+v^2)^{-\alpha/2}\,dr=C_\alpha |v|^{-q}
       \quad (v\ne0).
\]
The latter kernel is integrable on $[-3,3]$. Its contribution
from $|r|\ge d/2$ has $L^1([-3,3])$ norm at most $Cd^{-q}$.
This proves the first bound and the cutoff comparison.
For the second bound the local term contains $\phi(y)a_{i_*}(y)$.
For the other term use $|p(y')|=\phi(y')^2$, boundedness of
$\phi$, and Young's inequality with the same $L^1$ kernel on
the line after extending by zero.

In \eqref{nl:multi} set $y'=y-v$. Vertical derivatives now fall
on $p$ and the two arguments of each difference simultaneously.
Thus for each $j$ the derivative is the sum over
$j_0+\cdots+j_n=j$ of the same expressions with $p^{(j_0)}$
and inputs $a_i^{(j_i)}$, with the multinomial coefficients.
To justify this formula one may first remove a fixed ball in
$(r,v)$, differentiate there, and pass to the limit. The product with
$p$ matches all the necessary jets by zero at moving endpoints.
The estimates just given bound the removed parts of all derivatives
uniformly by $O(\varepsilon^{2-\alpha})$ times the corresponding
jet bounds, which justifies differentiation on each closed interval.

A horizontal derivative charges a factor $\lambda |k_i|$ to one input.
Equivalently, expand $P_\lambda(k)^{m-j}$ using
$P_\lambda(k)\le 1+\sum_i \lambda|k_i|$.
Each resulting term assigns total orders $j_i+h_i$ to the inputs,
with $\sum_i(j_i+h_i)\le m$. At most one of them can equal $m$.
Use this index as $i_*$ if present. Every other index can pay the
extra first derivative of its difference within $A_{m,\lambda}$.
The sum of the coefficients is bounded by $C_m(n+1)^{2m}$.
These bounds also give continuity of the multilinear maps on
the stated jets, by the truncation argument.

For variation of $\lambda$ first change variables $u=\lambda r$.
The phases are now independent of $\lambda$. Logarithmic
differentiation of the remaining kernel gives
$-\lambda^{-1}(1+r\partial_r)\partial_v^{n-1}G_d(r,v)$.
The extra derivative $r\partial_r$ gives the same Cauchy
bound with a fixed constant, including the term
$(r/d)\varrho'(r/d)$. At intermediate scales between $\lambda$
and $\lambda'$ the input weights are comparable, with at most
$2^{\sum_i h_i}$ for the assigned horizontal derivatives and
$2^n$ for the extra first differences. Integration in the scale
proves the last assertion.
\end{proof}

It follows that, for sufficiently small $\|Z\|_{m,\lambda,\rho}$,
\begin{equation}\label{nl:exp}
 \mathcal D_{\lambda,d}(Z)=\mathcal D_{\lambda,d}(0)
                 +D_{1,\lambda,d}Z+\mathcal Q_{\lambda,d}(Z).
\end{equation}
Indeed the displacement in $V$ is at most
$C|z|\|Z\|_{1,\lambda,0}$, so that the primitive can be
expanded on the same complex disc. The integrated series converges
absolutely by \eqref{nl:free} and Fubini. By \eqref{nl:total} it
also converges in the stated norm. For $d=\infty$ the linear multiplier is
\begin{equation}\label{nl:linear}
 (D_{1,\lambda,\infty} f)^\wedge(k)
       =-U\widehat f(k)+G_{\lambda k}*(p\widehat f(k)),
 \qquad U=G_0*p ,
\end{equation}
where $G_{\lambda k}=G_{|\lambda k|}$ denotes the horizontal transform of the
\emph{full} kernel. Its value on the vertical diagonal is immaterial.
The constant term $\mathcal D_{\lambda,d}(0)$ has only the
horizontal frequency zero. The operator
$\lambda\partial_x\mathcal D_{\lambda,d}$ costs one horizontal
derivative. The estimates for its potential cost none.

For later use, write $\mathcal T(F)z=\mathcal Q'(F)z$.
If $F,z_1,z_2$ are small in $\|\cdot\|_{m,\lambda,\rho}$,
$\zeta=z_1-z_2$, and
$R=\mathcal Q(F+z_1)-\mathcal Q(F+z_2)-\mathcal T(F)\zeta$, then
in the single norm $\|\cdot\|=\|\cdot\|_{m,\lambda,\rho}$,
\begin{equation}\label{nl:quad}
 \|\mathcal Q(F)\|\le C_m\|F\|^2,\quad
 \|\mathcal T(F)\zeta\|\le C_m\|F\|\|\zeta\|,\quad
 \|R\|\le C_m(\|z_1\|+\|z_2\|)\|\zeta\|.
\end{equation}
For the last estimate telescope twice, retaining $\zeta$ and one of
$z_1,z_2$ in distinguished positions. There are at most $n(n-1)$ choices.
In \eqref{nl:mass} a separate time weight can be assigned to each
distinguished input, with the product used at the output. The
remaining factors must be small with weight one. This follows by
the same telescoping, using the bounds before summation
at the output frequency. Products of functions have the same estimates of
total order, by Leibniz' formula without the extra difference.
If $F$ has extra derivatives, we can keep $\zeta$ as the free input
in every term of $\partial_y^j\mathcal T(F)\zeta$.
For $j\le M$ all other inputs can be bounded by
\begin{equation}\label{nl:strong}
 H_M(F;k)=P(k)^M\sum_{a=0}^M
           A_{1,\lambda}(k,\partial_y^a\widehat F(k)).
\end{equation}
In particular a differentiated term after the output weight
$P(k)^{M-j}$ is bounded by convolutions of $n-1$ such majorants
and $\sum_{a\le j}P^{M-a}\|\partial_y^a\widehat\zeta\|_\infty$,
times $C_M(n+1)^{2M+1} C_0^n$. With no vertical derivatives
the same conclusion holds for $P^M\tau$ of the output with the
last input measured in $P^M\tau$. This is \eqref{nl:free} and
$P(\sum k_i)\le\prod P(k_i)$. These statements use only $n\ge 2$.

\begin{proposition}[Failure of the rectangular first-order bound]\label{nl:failure}
On integer frequencies, with $\lambda=1$, $d=\infty$, fix $\rho\ge0$
and let
\[
 \|f\|_{\rm mix}=\sum_{k\in\mathbb Z}
     e^{\rho|k|}(1+|k|)\|\widehat f(k)\|_{C^1(E)} .
\]
The quadratic map $D_2$ has no bounded bilinear estimate from two
copies of this space into the same space. This holds even for real
odd graphs of zero horizontal average.
\end{proposition}
\begin{proof}
In this example $K$ denotes an integer frequency, $K\ge3$. Take
\[
 f_K=K^{-1}e^{-\rho K}\sin(Kx),\qquad
 g_K=K^{-1}e^{-\rho}\sin(x+Ky).
\]
Their mixed norms are bounded. The coefficient of $D_2(f_K,g_K)$
at $K+1$ comes only from the two positive frequencies. Substitution
of $(u,w)=K(r,y-y')$ in \eqref{nl:multi} gives
\[
 \frac{e^{-\rho(K+1)}K^{\alpha-3}}8 e^{iKy} I_K(y),\qquad
 I_K(y)=\int_{\mathbb R^2} p(y-w/K)\partial_wG(u,w)
        (1-e^{-iu})(1-e^{-i(w+u/K)})\,du\,dw .
\]
Both $I_K$ and its $y$ derivative are uniformly bounded, since
$C |(u,w)|^{-1-\alpha}\min(1,|(u,w)|^2)$ is integrable.
At an interior point $y$ with $p(y)>0$, dominated convergence gives
\[
 I_K(y)\longrightarrow
 i p(y)\big(2^{(\alpha-2)/2}-1\big)\ne0 .
\]
Indeed the principal value Fourier transform of $\partial_wG$
is $i\xi_2|\xi|^{\alpha-2}$, with continuous value zero at
the origin. To evaluate it on the four exponentials one can truncate
at infinity by absolute integrability, and at zero subtract each
constant by oddness. This gives a continuous function of frequency
locally uniformly, representing the distributional Fourier transform
by testing on compact frequency sets. Expanding the differences
therefore gives exactly the displayed limit. The derivative of
$e^{iKy}I_K(y)$ has modulus at least $cK$ for large $K$, proving
$\|D_2(f_K,g_K)\|_{\rm mix}\ge c K^{\alpha-1}$.
\end{proof}

\subsection{A polynomial in the amplitude of the growing mode}

Use the larger root $\lambda_f$ of \eqref{fs:lambda}, the rate
$h=\lambda_f\mu$ and the normalized graph $e_+$ of
\eqref{fs:graph-mode}. Write $D_1^f=D_{1,\lambda_f,\infty}$ and
$\mathcal Q^f=\mathcal Q_{\lambda_f,\infty}$. In this subsection
the harmonics are integers. Subscripts on $Z_j,Q_j,B_j,P_j$
will indicate the power of the amplitude. On the $k$-th harmonic put
\[
 \kappa=\lambda_f k,\qquad
 \mathcal L_k g=i\kappa\big(-Ug+G_{|\kappa|}*(pg)\big),\qquad
 Z_1(x,y)=-\big(e_+(y)e^{ix}+\overline{e_+(y)}e^{-ix}\big).
\]
Thus $\lambda_f\partial_x D_1^f Z_1=h Z_1$. By \eqref{fs:sign}
the first variation of the $(2,1)$ entry of the velocity gradient
at the origin is positive with this sign of $Z_1$.
Fix an integer $M\ge2$ and set
\begin{equation}\label{nl:degree}
 \begin{gathered}
 d_0=\left\lceil4+\frac{2}{2-\alpha}\right\rceil,\qquad
 A_*=40d_0(M+1),\qquad B_*=10(A_*+100),\\
 p_*=2+\left\lceil(3B_*+100)/38\right\rceil,\qquad
 \mu=L^{-40},\quad r_0=L^{-78},\quad r(s)=r_0e^{hs}\quad(s\le0).
 \end{gathered}
\end{equation}
We will use $M=5$ for the first strip and $M=14$ for the moving
strips. The polynomial degree is independent of $L$, of the
lattice used later and of the number of strips. For integers
$a,m\ge0$ and a fixed radius $\rho_0\ge0$ write
\[
 |f|_{a,m}=\sum_{k\in\mathbb Z}
          e^{\rho_0|k|}P(k)^a\|\widehat f(k)\|_{C^m(E)} .
\]
Bounds at a fixed upper radius include the choice $\rho_0=\lambda_f/16$
since $\lambda_f$ stays in a fixed compact subinterval of $(0,\infty)$.
Use $P_{=1}$ and $P_{\ge2}$ for the projections on $|k|=1$ and
$|k|\ge2$.

\begin{theorem}[Finite approximation and potential error]\label{nl:wave}
For large $L$ there is a real polynomial
$Z^\circ(r)=\sum_{j=1}^{p_*}r^j Z_j$
with the prescribed linear coefficient $Z_1$. Its coefficients are
smooth, odd under simultaneous reflection and supported on
$1\le |k|\le j$, $k\equiv j\pmod 2$. Let
$Q_j=[r^j]\mathcal Q^f(Z^\circ)$ denote a coefficient in the
amplitude expansion, and put $E^\circ(r)=\sum_{j>p_*}r^jQ_j$.
For $0\le r\le r_0$ one has
\begin{equation}\label{nl:truncated}
 hr\partial_r Z^\circ
    =\lambda_f\partial_x\big(
       D_1^f Z^\circ+\mathcal Q^f(Z^\circ)-E^\circ\big).
\end{equation}
This identity uniquely determines all coefficients through degree
$p_*$ once $Z_1$ is fixed.

For every fixed $C_\circ\ge1$ and all sufficiently large $L$,
we have, for every pair of integers $a,m\ge0$,
\begin{align}
 \sum_{j=2}^{p_*}(C_\circ r)^j |P_{\ge2}Z_j|_{a,m}
      &\le C r^2,\qquad
 \sum_{j=2}^{p_*}(C_\circ r)^j |P_{=1}Z_j|_{a,m}
      \le C\mu^{-2}r^3,\label{nl:tail}\\
 \sum_{j>p_*}(C_\circ r)^j |Q_j|_{a,m}
      &\le C r^2 (r/\mu)^{p_*-1}
       \le C r^2 L^{-38(p_*-1)} .\label{nl:defect}
\end{align}
The constants may depend on $a,m,\rho_0,C_\circ$ and $p_*$.
For fixed $C_\circ$, $\rho_0$, $\alpha$ and $M$, the lower threshold
for $L$ can be chosen independently of $a,m$. The same bounds
hold with an extra factor $j$ in the sums.
\end{theorem}

\begin{proof}
Compute the coefficients successively for $2\le j\le p_*$ by
\begin{equation}\label{nl:rec}
 \begin{aligned}
 Q_j&=[r^j]\mathcal Q^f\left(\sum_{i=1}^{j-1}r^i Z_i\right),\\
 \widehat Z_j(k)&=\mathcal R_{j,k}\widehat Q_j(k),\qquad
 \mathcal R_{j,k}=i\kappa(jh-\mathcal L_k)^{-1}
                       \quad (k\ne0),\qquad \widehat Z_j(0)=0 .
 \end{aligned}
\end{equation}
Only the lower degrees enter because $\mathcal Q^f$ begins at
degree two. Proposition~\ref{fs:res} gives, for every $m\ge0$,
\begin{equation}\label{nl:res}
 \|\mathcal R_{j,k}F\|_{C^m(E)}
   \le C_m\Theta_k\|F\|_{C^m(E)},\qquad
 \Theta_k=
 \begin{cases}
 \mu^{-2},& |k|=1,\\
 1,& |k|\ge2 .
 \end{cases}
\end{equation}
These inverse operators on different graph spaces agree on
their common domain by uniqueness. Substitution in each order
of \eqref{nl:truncated} gives exactly \eqref{nl:rec}, including
the zero output at which $jh\widehat Z_j(0)=0$. Addition of
frequencies gives the support and parity of the indices. By
\eqref{nl:D}, the potential of $-Z(-x,-y)$ at $(x,y)$ equals
that of $Z$ at $(-x,-y)$. This follows by changing $(r,y')$
to $(-r,-y')$ in that integral and using oddness of $p$ and
of $\Gamma_d$ in its second argument. Hence the recursion is
invariant under $Z(x,y)\mapsto-Z(-x,-y)$ and under complex
conjugation. The symmetries hold for $Z_1$ by
\eqref{fs:graph-mode}, and uniqueness gives them at each degree.

We claim
\begin{equation}\label{nl:coefficient}
 |Z_j|_{a,m}\le C_{a,m,j}\mu^{-(j-1)},\qquad
 |P_{\ge2}Z_j|_{a,m}+|Q_j|_{a,m}
       \le C_{a,m,j}\mu^{-(j-2)}\quad(2\le j\le p_*).
\end{equation}
The initial $Z_1$ is uniformly bounded in every such norm.
Induct on $j$, using the claim for all fixed orders at lower
degrees. A term in $Q_j$ with $n\ge2$ factors of degrees $j_i$
has bound $C_{a,m,j}\mu^{-\sum_i(j_i-1)}=C_{a,m,j}\mu^{-(j-n)}$.
Indeed use \eqref{nl:total} at total order $a+m+1$ and the
equivalence of $P_{\lambda_f}$ and $P$. Each term is a finite
sum on these harmonics. This proves the second bound by
\eqref{nl:res} on $|k|\ge2$. On $|k|=1$, for $n\ge3$
the loss $\mu^{-2}$ still yields the first bound. For $n=2$
at least one of the input frequencies has modulus at least two,
since both frequencies are nonzero integers and two fundamental
frequencies cannot sum to $1$ or $-1$. The improved bound on
that input saves one power of $\mu$. This proves
\eqref{nl:coefficient} and smoothness of the finite polynomial.
The fundamental harmonic has no quadratic correction.
Consequently \eqref{nl:tail} follows by factoring out $r^2$
and $\mu^{-2}r^3$, respectively, since $r/\mu\le L^{-38}$.

We justify the infinite sum for the potential error at a common
lower threshold. To majorize a power series at $t>0$, sum the
norms of its coefficients multiplied by $t^j$. Take
$t=C_\circ\mu$. By \eqref{nl:coefficient} the majorant of
$Z^\circ$ in $\|\cdot\|_{1,\lambda_f,\rho_0}$ is bounded by
$C_1\mu$, and in each fixed higher total order $b$ by $C_b\mu$.
For a term of multilinear degree $n$, apply the proof of
\eqref{nl:total} before replacing first derivatives by derivatives
of order $b$. A distribution of at most $b$ derivatives puts
positive orders on at most $b$ inputs. Select an input of maximal
assigned order as the free one, so every other differentiated
input can also pay for its first difference within order $b$.
All undifferentiated inputs use just the first-order bound.
Derivatives on $p$ cost a fixed constant at order $b$. With
$b=a+m+1$, the majorant of this term in $|\cdot|_{a,m}$ is
therefore bounded by
\[
 C'_b(n+1)^{2b}(C_0C_1\mu)^n .
\]
The factor from the at most $b$ higher-order inputs is included
in $C'_b$, independent of $n,L$. A factor $j$ in the amplitude
series costs at most $np_*$. Choose $L$ so that $C_0C_1\mu\le1/2$
and the first-order expansion \eqref{nl:exp} is valid. Summing
from $n=2$ yields
\[
 \sum_{j\ge2}(1+j)(C_\circ\mu)^j |Q_j|_{a,m}\le C_{a,m}\mu^2 .
\]
This proves absolute convergence, identifies the formal expansion
with the potential, and gives \eqref{nl:defect} by extracting
$(r/\mu)^{p_*+1}$ on $j>p_*$. The coefficient identities now
give \eqref{nl:truncated} as an equality of smooth functions.
\end{proof}

The bounds also hold for the sums of coefficient suprema with the
indicated amplitude weights. For instance with
$\zeta_2=Z^\circ-rZ_1$ we have
\begin{equation}\label{nl:wavebound}
 \sum_{k\in\mathbb Z}P(k)^a e^{\rho_0|k|}
   \sup_{s\le0}\frac{\|\widehat{\zeta_2}(s,k)\|_{C^m(E)}}{r(s)^2}
 \le C_{a,m}(1+\mu^{-2}r_0)\le C'_{a,m}L^2 .
\end{equation}
Indeed use $r(s)^{j-2}\le r_0^{j-2}$ before summation.
For the defect use the same argument with $j-p_*-1$
as the remaining exponent.

For localization it is convenient to introduce, for $2\le j\le p_*$,
\begin{equation}\label{nl:primitive}
 B_j=D_1^f Z_j+Q_j,\qquad P_j=\frac{\lambda_f}{jh}B_j,\qquad
 \partial_x P_j=Z_j .
\end{equation}
The last identity is \eqref{nl:rec}. We retain the mean of
$B_j$ in $P_j$, since $\partial_s(r^jP_j)=\lambda_f r^j B_j$
is needed at all frequencies. In fact the potential gains a power
of $\mu$ on the fundamental. At every nonzero integer $k$ the
recursion gives
\[
 ik\widehat B_j(k)=j\mu\,\widehat Z_j(k).
\]
At zero, $\widehat B_j(0)=\widehat Q_j(0)$ since $D_1^f$
preserves frequencies and $\widehat Z_j(0)=0$. Thus
\eqref{nl:coefficient} and $|k|\ge1$ off zero give
$|B_j|_{a,m}+\mu|P_j|_{a,m}\le C_{a,m,j}\mu^{2-j}$
for the full range $2\le j\le p_*$. Summing at $0\le r\le\mu$
gives
\[
 \sum_{j=2}^{p_*}(C_\circ r)^j
    \big(|B_j|_{a,m}+\mu |P_j|_{a,m}\big)
 \le C_{a,m,C_\circ}r^2 .
\]
This estimate also allows an extra factor $j$ and time suprema
as in \eqref{nl:wavebound}.

We record the effect on initial data. Suppose $0\le\eta(x)\le1$
is a smooth cutoff whose derivatives of every fixed order are
bounded independently of $L$. The case $\eta=1$ is allowed. For
each integer $m\ge0$ we have, at all $0\le r\le r_0$,
\begin{equation}\label{nl:carriertrace}
 \|Z^\circ(r)\|_{C^m_b(x,y)}
  +\left\|\partial_x\sum_{j=2}^{p_*}r^j\eta(x)^j P_j
    \right\|_{C^m_b(x,y)}\le C_m r .
\end{equation}
Indeed $\|\eta^j\|_{C^{m+1}_b}\le C_m(1+j)^{m+1}$ by the product
rule, and $j\le p_*$. Use the preceding bounds with one extra
horizontal derivative, and
$\mu^{-1}r^2\le r L^{-38}$.
Thus the same polynomial controls every fixed spatial order at
the first initial time and at the start of the moving clock.
In physical horizontal coordinates each further derivative costs
a factor $\lambda$ at the time under consideration.

\subsection{The periodic correction on the first strip}\label{nl:torus}

The first strip uses a square torus and the full-line root
$\lambda_f$ of \eqref{fs:lambda}. To use the same linear estimates
at all the lattice frequencies we include the change in kernel in
the forcing potential. In scaled coordinates the vertical period is
$\mathsf L=2\pi/\delta$. Let $G^{\rm per}(z)=
 \delta^\alpha G_{\mathbb T^2}(\delta z)$, using the kernel for
convolution against area measure. On $|r|\le\mathsf L/2$, $|v|\le4$,
set $d=\mathsf L/8$ and $\mathsf E=G^{\rm per}-G_d$.
We use the local Green function estimate
\begin{equation}\label{nl:E}
 |\partial_v^a\mathsf E(r,v)|\le C C_0^a a!\mathsf L^{-\alpha-a}.
\end{equation}
This is the kernel estimate of Lemma~\ref{st:periodic} with no
horizontal derivatives. Its proof uses only the periodic heat
kernel. The rescaled difference from the full kernel at unit
period has a common complex neighborhood in the vertical variable
because the singular parts cancel at the origin. The additional
horizontal cutoff changes the kernel only away from the singularity,
and the vertical cutoff is identically one on this slab. Scaling
and Cauchy's formula give \eqref{nl:E}.

Suppose $\lambda\mathsf L=2\pi N$, $N$ a positive integer, and use
counting measure on $N^{-1}\mathbb Z$. Extend \eqref{nl:profile}
periodically from the central vertical cell. The graph potential
$\mathcal D^{\rm per}$ equals $\mathcal D_{\lambda,d}$ plus the
expression in \eqref{nl:D} with $\mathsf E$ in place of $G_d$ over
one horizontal period. This follows from the common lower endpoint
cancellation in Lemma~\ref{nl:level}. Consequently the estimates
\eqref{nl:free} and \eqref{nl:total} hold also for its Taylor forms,
uniformly in $N$ and sufficiently large $\mathsf L$. The difference
of these forms from the full line forms gains the factor
\begin{equation}\label{nl:perloss}
 C\mathsf L^{-q}.
\end{equation}
For the contribution of $\mathsf E$, expand at $v=y-y'$. In
order $n$ use \eqref{nl:E} with $a=n-1$, bound all differences
by sums of absolute values, and use the horizontal length $\mathsf L$.
This gives $C_0^n\mathsf L^{-q-(n-1)}$. The weighted estimate uses
$\int_E |pa|\le\sqrt{2}\,\tau(a)$. The vertical derivative identity
continues to hold by common translation, with $p$ extended by zero.
The remaining cutoff difference is covered by Lemma~\ref{nl:one}.
The same proof as for \eqref{nl:quad} therefore gives, in any fixed
total-order norm on its small ball, with $P_{\ne0}$ denoting deletion
of the output frequency zero,
\begin{equation}\label{nl:perdiff}
 \left\|P_{\ne0}\left[(\mathcal D^{\rm per}-\mathcal D_{\lambda,\infty})(F)
        -(\mathcal D^{\rm per}-\mathcal D_{\lambda,\infty})(F')\right]\right\|
 \le C_m\mathsf L^{-q}\|F-F'\|.
\end{equation}
In particular the estimate applies before any time integration,
with the supremum in \eqref{nl:mass} inside the coefficient sum.
The constant output of the difference need only be removed after
evaluation on the complete graphs.

\section{A choice of solutions for moving horizontal frequencies}\label{ev:sec}

We use the decreasing quadratic form from Xu's work on
$0<\alpha<1$ \cite[Section~4]{Xu}. Three changes are useful here. The last interval is
compared with the equation at zero imposed shear, even when the actual
shear stays positive. Thus the frequency partition is independent of the
exterior flow. Prescribing one scalar at the final time constructs the
principal wave as well as the forced corrections. Finally the vertical
estimates use the positive smoothing order $2-\alpha$ of the potential.
They allow one difference to be estimated without a derivative in the nonlinear
estimates by assigning a fixed \emph{total} order to the two space
variables.

We first work at a single nonzero frequency. For the moving strip
the resulting equations will only be solved at a finite set of
horizontal frequencies, with no truncation in the vertical variable.
The first strip uses all frequencies of its horizontal lattice.
In both constructions the operator at a fixed frequency is the
one with the full vertical line kernel.

\subsection{Time scales and change of variables}

Fix $1<\alpha<2$ and the profile of Section~\ref{fs:sec},
writing $\phi=\varphi$. For $L$ large
and $0<c_0\le 1$ put
\begin{equation}\label{ev:scales}
\begin{gathered}
 Q=\exp((\log L)^2),\qquad \mu=L^{-40},\qquad
 \lambda_f=\lambda_f(\mu),\qquad h=\lambda_f\mu,\qquad
 S=c_0 L/h,\qquad s_e=-S,\\
 r_0=L^{-78},\qquad r(s)=r_0e^{hs},\qquad r_e=r(s_e),\qquad
 I=[s_0,s_e],\qquad J=[s_e,0].
\end{gathered}
\end{equation}
We take the root from Corollary~\ref{fs:wave}, so
$\sigma(\lambda_f,0)=h$, $\kappa_0-\lambda_f\asymp\mu^2$,
$\lambda_f\ge 3\kappa_0/4$. All large-scale statements below hold for
fixed $c_0$. The constants may depend on the profile and $\alpha$,
and those in powers of $Q$ may also depend on $C_\Lambda$ below.
Constants for derivative estimates may depend on the derivative order.
We assume that $\lambda,B$ are real Lipschitz functions satisfying
\begin{equation}\label{ev:lambda}
\begin{gathered}
 -Q^2\le s_0<-2S,\qquad \lambda(0)=\lambda_f,\quad B\ge0,\quad
 \lambda_s\le0,\quad B_s\le-Q^{-3},\\
 \lambda+B+|\lambda_s|+|B_s|\le Q^{C_\Lambda}
       \quad\text{on }[s_0,0],\qquad
 |\lambda-\lambda_f|+B\le Q^{-1/2}\quad\text{on }[-2S,0].
\end{gathered}
\end{equation}
Conditions on derivatives are almost everywhere. In particular
$\lambda\ge\lambda_f$. The first, periodic strip uses a separate
constant-coefficient version.

\begin{lemma}[Clock in a stretching frame]\label{ev:clock}
Suppose $L=l^{5/4}$, $H=QH_p$, $1\le H_p\le H\le Q^3$,
$0<T\le L^{40}$, $g(0)=1$, $g'=\chi g$, $g(T)=R$ and $g>0$.
Assume that $g(u)\le l g(t)$ for $0\le u\le t\le T$,
$|\log g|\le C l$ and that, on $[T-\tau l^{40}/H_p,T]\subset[0,T]$,
\[
 c H_p l^{-39}\le\chi\le C H_p l^{-39},\qquad
 c H_p\le b_*\le C H_p,\qquad
 |b_0-b_*|\le 2e^{-l^{1/10}},\qquad |b'_0|\le C H_p^2 l^{-78}.
\]
Here $c,C,\tau>0$ are fixed, $\chi,b_*$ are continuous and $b_0$ is
Lipschitz on the last interval. Define
\[
 \lambda=\lambda_f R^2/g^2,\qquad \nu=H(g/R)^\alpha,\qquad
 s(t)=-\int_t^T\nu(u)\,du,\qquad A_1\ge 2010/\alpha
\]
with $A_1$ fixed. There is a unique $t_0$ in the last interval at
which $\lambda=Q^{A_1}$. Then
\[
 \int_0^{t_0}\nu\,dt\le Q^{-1000},\qquad
 s_0=s(t_0),\qquad B=b_0/\nu,\qquad C_\Lambda=2A_1+3
\]
give \eqref{ev:lambda} on $[s_0,0]$. Also $\nu^{-1}\le Q^{A_1}$ there,
$|b_*/\nu-B|\le 2Q^{A_1}e^{-l^{1/10}}$ and $b_*/\nu\le C'Q^{-1}$
on $[-2S,0]$.
\end{lemma}

\begin{proof}
We have $\lambda_t=-2\chi\lambda$, $\nu=H(\lambda_f/\lambda)^{\alpha/2}$
and $\lambda(t)\le l^2\lambda(u)$ for $u\le t$.
On the last interval $\lambda$ decreases strictly from at least
$\lambda_f e^{2c\tau l}$ to $\lambda_f$. Thus $t_0$ exists and
$T-t_0\le (2cH_p)^{-1} l^{39}\log(Q^{A_1}/\lambda_f)\le Q^{1/2}/H_p$.
For $t\le t_0$, $\lambda(t)\ge l^{-2}Q^{A_1}$, so
$\nu(t)\le C'Hl^\alpha Q^{-\alpha A_1/2}\le Q^{-1001}$. Since
$T\le Q$, this proves the early integral bound.
On $[t_0,T]$ we have $\nu\le H$ and
$\nu^{-1}\le H^{-1}\lambda_f^{-\alpha/2}Q^{\alpha A_1/2}\le Q^{A_1}$
for large $L$, using $\alpha<2$. In particular the clock has a
Lipschitz inverse there, and $|s_0|\le H(T-t_0)\le Q^2$.

In this clock $\eta=-\lambda_s/\lambda=2\chi/\nu$ and
$B_s=B(b'_0/(b_0\nu)-\alpha\eta/2)$. Since $b_0\ge cH_p/2$,
$|b'_0/(b_0\nu)|\le C'l^{-39}\eta$. Thus
$-B_s\ge\alpha\eta B/4\ge c' Q^{-2}l^{-39}\ge Q^{-3}$.
Also $B+\eta\le C'Q^{-1+\alpha A_1/2}\le Q^{A_1}$, giving the
stated power bounds. Until $\lambda$ first doubles going backwards
from $s=0$, both $\eta$ and $b_*/\nu$ are at most $C'/Q$. Hence the
doubling takes more than $2S$ units of $s$-time, and
$|\lambda-\lambda_f|+B\le C'(1+S)/Q\le Q^{-1/2}$ on $[-2S,0]$.
The shear comparison follows from the bound for $\nu^{-1}$.
\end{proof}

\subsection{One terminal constraint}

Let $\mathsf H=\mathcal H\oplus\mathcal H$ with
$\mathcal H=L^2(E_+,\phi^2dy)$. Write $X=(P,\mathsf Q)$ and
extend both components evenly to $E$. Its graph is
$f=(\operatorname{sgn}y)P+\mathsf Q$. The map $\iota$ taking $f$
to $X$ restricts its odd and even parts to $E_+$ in this order. Thus
$\tau(f):=\|\phi f\|_{L^2(E)}=\sqrt2\,\|X\|$. At $k>0$ set
$\kappa=\lambda(s)k$. The graph equation and the energy-space equation
are
\begin{equation}\label{ev:equation}
 f_s=i\kappa(-U_B f+G_\kappa*(pf)+N),\qquad
 X_s=A(s)X+F,\qquad F=i\kappa\iota N .
\end{equation}
Here $U_B=U+By$, $A(s)=\mathcal A_{\kappa,B}$ from
\eqref{fs:operators}. Equivalently, with $X^\flat=(\mathsf Q,P)=\mathcal J X$
and $H_s=\operatorname{diag}(D_{\kappa,B},K_{\kappa,B})$,
\[
 A(s)=-i\kappa\mathcal JH_s,\qquad E_s(X)=\langle X,H_s X\rangle,\qquad
 [Y,X]=\langle\mathcal JY,X\rangle .
\]
The first slot is antilinear. For each fixed $k>0$ these operators are
bounded and Lipschitz in time. In particular the propagator
$\Phi(s,u)$ exists in both directions, and $L^1$ sources give unique
absolutely continuous solutions with prescribed value at one time.
Indeed the generator is norm continuous, so successive integration
converges by the exponential series.

For homogeneous $Y$ and arbitrary $X$ in \eqref{ev:equation},
\begin{equation}\label{ev:mon}
 \frac{d}{ds}[Y,X]=[Y,F],\qquad
 \frac{d}{ds}E_s(X)\le -b\|X\|^2+
                   2\operatorname{Re}\langle H_sX,F\rangle ,
 \qquad b=Q^{-3}/2 .
\end{equation}
In fact $\mathcal JA$ and $H_sA$ are skew-adjoint. By
Lemma~\ref{fs:forms} each block of $\partial_s H_s$ is the sum
of $B_s y$ and a nonpositive operator, since $\kappa_s\le0$.
Use $y\ge 3/4$ on $E_+$. This is where monotonicity is needed.

\begin{lemma}[Bound on the selected solution]\label{ev:hyper}
Let $s_0\le a<t\le0$ and choose a nonzero terminal vector $Y_t$ with
$[Y_t,Y_t]=0$ and $E_t\ge0$ on $\{[Y_t,X]=0\}$. Set
$Y(s)=\Phi(s,t)Y_t$, choose $N_*\ge1$ bounding $\|A(s)\|,\|H_s\|$
on $[a,t]$ and put $R_*=1+2N_*^2/b$. Then
\[
 E_s\big|_{\{[Y(s),X]=0\}}\ge0,\qquad
 \|\Phi(u,s)X\|\le\sqrt{R_*}\|X\|\quad
 (a\le s\le u\le t,\ [Y(s),X]=0).
\]
In particular $\|Y(u)\|\le\sqrt{R_*}\|Y(s)\|$.
For $F\in L^1([a,t],\mathsf H)$ prescribe $[Y_t,X(t)]=y_t$ and choose
\begin{equation}\label{ev:init}
 y(s)=y_t-\int_s^t[Y(u),F(u)]\,du,\qquad
 X(a)=\frac{y(a)}{\|Y(a)\|^2}Y(a)^\flat .
\end{equation}
This is the initial value of smallest norm satisfying the constraint.
The resulting solution satisfies
\begin{equation}\label{ev:bound}
 \sup_{[a,t]}\|X\|
 \le 6R_*^{3/2}\left(\frac{|y_t|}{\|Y_t\|}
                       +\int_a^t\|F(u)\|\,du\right).
\end{equation}
The estimate has no additional factor depending on the interval length.
\end{lemma}

\begin{proof}
By \eqref{ev:mon} the hyperplanes are transported into each other.
Nonnegativity at $t$ therefore implies nonnegativity earlier.
Define $Z=\|X\|^2+2N_*E_s(X)/b$. Then
\[
 Z\le R_*\|X\|^2,\qquad Z'\le2R_*\|X\|\|F\|.
\]
For a homogeneous orbit in the hyperplanes $Z\ge\|X\|^2$ throughout,
which proves the forward estimate, including that for $Y$.
The latter never vanishes by uniqueness. The bracket identity gives
$[Y,X]=y$, and orthogonal projection gives the minimum in
\eqref{ev:init}. Denote the parenthesis in \eqref{ev:bound} by
$\beta_*$. Put $a_s=|y(s)|/\|Y(s)\|$. Cauchy--Schwarz and the forward
estimate for $Y$ give $a_s\le\min(\|X(s)\|,\sqrt{R_*}\beta_*)$.
Subtracting the orthogonal component of length $a_s$ normal to the
hyperplane and expanding the form gives
$E_s(X)\ge-3N_*a_s\|X\|$.
With $U_*=\sup_{[a,t]}\|X\|$ we have
$Z(a)\le R_*^2\beta_*^2$ and
\[
 U_*^2\le R_*^2\beta_*^2+
           (3R_*^{3/2}+2R_*)\beta_*U_* .
\]
Since $R_*\ge1$, the positive quadratic root is bounded by
$6R_*^{3/2}\beta_*$. This also gives $U_*=0$ for zero data.
\end{proof}

\subsection{Freezing the late interval at zero shear}

For $0<k\le7/2$ write
\[
 \kappa_f=\lambda_f k,\quad A_f=\mathcal A_{\kappa_f,0},\quad
 S_f(t)=e^{tA_f},\qquad \sigma_*=\sigma(\kappa_f,0),
 \qquad \mathfrak U=\{0<k\le7/2:\ \sigma_*\ge h\}.
\]
As usual the growth rate is zero on the stable side. Denote by $\mathcal P$
the growing projection $P_+$ at $(\kappa_f,0)$ on $\mathfrak U$,
and set $\mathcal P=0$ outside $\mathfrak U$. For
$G=(G^1,G^2)\in\mathsf H$ put
\[
 \|G\|_*=(1+\kappa_f^{-1})\|G^1\|+\|G^2\|,\quad
 \mathfrak T=\{k:\ ||k|-1|\le\mu\},\quad
 \mathfrak c(k)=
 \begin{cases}
 L^2\mu^{-2}& k\in\mathfrak T,\\
 L\mu^{-3/2}& k\notin\mathfrak T,\quad |k|\le7/2,\\
 L\mu^{-1}& |k|>7/2.
 \end{cases}
\]
On $J_a=[a,0]\subset[-2S,0]$ consider the right inverse
\begin{equation}\label{ev:frozen}
 (\mathcal T_a G)(s)=
   \int_a^s S_f(s-u)(1-\mathcal P)G(u)\,du
     -\int_s^0 S_f(s-u)\mathcal P G(u)\,du .
\end{equation}
On the same interval let $\|G\|_{*,r}=\operatorname*{ess\,sup}\|G(s)\|_*/r(s)$
and use $\|\cdot\|_r$ for the corresponding unstarred norm.

\begin{lemma}\label{ev:short}
Uniformly for $0<k\le7/2$ and $-2S\le a<0$,
\[
 \|\mathcal T_a G\|_r\le C\mathfrak c(k)\|G\|_{*,r},\qquad
 \|(A(s)-A_f)X\|_*\le C Q^{-1/2}\|X\| \quad (s\in J_a).
\]
For $k\notin\mathfrak U$ in this range,
$\|S_f(t)\|\le C(1+t)e^{ht}$ for $0\le t\le2S$.
\end{lemma}

\begin{proof}
In the long-wave range $\kappa_f\le\kappa_0/2$, Proposition~\ref{fs:group}
bounds $P_\pm G$ by $C\|G\|_*$ and the centre evolution by $C\|G\|$.
For $k\in\mathfrak U$ the backward exponential divided by the weight
is $e^{-(\sigma_*-h)(u-s)}\le1$. For $k\notin\mathfrak U$ the forward
one gives $e^{-(h-\sigma_*)(s-u)}\le1$. In either case the cost is at
most $C S$. For an unweighted input in the latter case use
$\|P_\pm\|\le C/\kappa_f$ and
\[
 S_f(t)(P_++P_-)
 =\cosh(\sigma_*t)(P_++P_-)+\sinh(\sigma_*t)(P_+-P_-).
\]
Here $P_++P_-$ is bounded and $\sigma_*\le C\kappa_f$, so the
unstarred growth estimate follows.

For $\kappa_0/2<\kappa_f<\kappa_0$ put $\delta=\kappa_0-\kappa_f$.
We have $\sigma_*^2\asymp\delta$ and $\|P_\pm\|\le C\delta^{-1/2}$.
When $k\in\mathfrak U$, $\delta\ge c\mu^2$ and hence the cost is at
most $CS\mu^{-1}$. Off $\mathfrak T$ one has $k<1-\mu$ and
$\delta\ge c\mu$, reducing the cost to $CS\mu^{-1/2}$. In the other
case $\sigma_*<h$ implies $\delta\le C\mu^2$, so
$|k-1|\le C\mu^2\le\mu$. The combined projection formula above and
the bounded centre give $C(1+t)e^{ht}$ forward, with integral cost
$C(1+S)^2$ after weighting.

On the stable side near $\kappa_0$, the group bound is
$C(1+\min(t,(\kappa_f-\kappa_0)^{-1/2}))$ for $t\ge0$, with the
minimum equal to $t$ at equality, by Proposition~\ref{fs:group}
and Corollary~\ref{fs:wave}. Integrating against $e^{-ht}$ costs
$C h^{-2}$, or $C\mu^{-1/2}h^{-1}$ off $\mathfrak T$ since
$k>1+\mu$ there and $\kappa_f-\kappa_0\ge c\mu$. Away from the
threshold on the stable side the uniform group bound costs $C/h$.

For the perturbation estimate, \eqref{fs:kernels} gives
\[
 |G_\kappa(v)|+|\kappa\partial_\kappa G_\kappa(v)|
       \le C |v|^{1-\alpha}\qquad (v\ne0,\ \kappa>0).
\]
Indeed differentiating the heat exponential introduces a polynomial
in its argument which is absorbed by halving the exponential rate.
The majorant is locally integrable and the profile is bounded.
Schur's estimate gives bounded operators for
$\partial_\kappa(\kappa D_{\kappa,B})$ and
$\partial_\kappa(\kappa K_{\kappa,B})$ when $0\le B\le1$.
The two components of the difference are therefore at most
$C\kappa_f(|\lambda-\lambda_f|+B)\|X\|$. This proves the starred
estimate including arbitrarily small $k$.
\end{proof}

For $0<k\le 7/2$ use \eqref{ev:init} with $a=s_0$, $y_t=0$ and
\begin{equation}\label{ev:terminal}
 \begin{cases}
 t=0,\quad Y_t=n_-(\kappa_f,0) & (k\in\mathfrak U),\\
 t=s_e,\quad Y_t=(0,i\mathbf1) & (k\notin\mathfrak U).
 \end{cases}
\end{equation}
In the second case continue the solution forward from $s_e$.
Both vectors are isotropic for $[\cdot,\cdot]$. In the second case
the hyperplane is $\int_{E_+}P\phi^2\,dy=0$ in graph components, so
Lemma~\ref{fs:forms} applies. In the first case the hyperplane is
$\ker P_+$ and the frozen energy at $(\kappa_f,0)$ is nonnegative
there by Proposition~\ref{fs:group}. The terminal energy adds
$B(0)y\ge0$ to each diagonal block. Thus Lemma~\ref{ev:hyper} applies
to the \emph{actual} equation in both cases. The partition in
\eqref{ev:terminal} does not depend on $\lambda(\cdot),B(\cdot)$
or $s_0$.

For $k>7/2$ prescribe $X(s_0)=0$. Denote the solution by $\mathcal V_k F$.
Use the conjugate choice at negative frequencies and put zero output
at $k=0$ for horizontal derivative sources. On $\mathsf H$ the real
subspace on which $P$ and $i\mathsf Q$ are real
is invariant. Its bracket is purely imaginary and $iX^\flat$
again belongs to it. Since the vectors in \eqref{ev:terminal}
belong to this subspace, the selection preserves the symmetry
$f(-y)=-\overline{f(y)}$ of a positive-frequency graph.

\begin{proposition}[Two-interval bounds]\label{ev:select}
For $0<k\le7/2$ put $n_I=\operatorname*{ess\,sup}_I\|F\|$,
$n_J=\operatorname*{ess\,sup}_J r^{-1}\|F\|_*$. With some fixed $C_*$,
$X=\mathcal V_kF$ satisfies
\begin{align}
 \|X(s)\|&\le Q^{C_*}(n_I+n_J r_e) &&(s\in I),\label{ev:I}\\
 \|X(s)\|&\le C\mathfrak c(k)n_Jr(s)
       +Q^{C_*}\big(n_Jr_e+n_I r(s)/r_e\big) &&(s\in J).\label{ev:J}
\end{align}
For $k>7/2$ the forward propagator has norm at most $Q^{C_*}$
on the whole interval and at most $C$ on $J$.
\end{proposition}

\begin{proof}
For $0<k\le7/2$ the bound $|G_\kappa(v)|\le C|v|^{1-\alpha}$ gives
$\|A(s)\|+\|H_s\|\le C(1+\kappa)(1+B)\le Q^C$ even at arbitrarily
small $k$. All losses in Lemma~\ref{ev:hyper} are powers of $Q$.
On $J$ solve
\[
 X_J=\mathcal T_{s_e}(F+(A-A_f)X_J)
\]
in the norm $\|\cdot\|_r$. By Lemma~\ref{ev:short} the contraction
constant is at most $C\mathfrak c(k) Q^{-1/2}\le1/2$, and
$\|X_J(s)\|\le C\mathfrak c(k)n_Jr(s)$.

If $k\notin\mathfrak U$, Lemma~\ref{ev:hyper} gives the bound
$Q^C n_I$ on $I$ because $|I|\le Q^2$. Since $X_J(s_e)=0$,
$X-X_J$ solves the homogeneous problem on $J$ with initial value
$X(s_e)$. Duhamel's formula with $S_f$ and the same contraction bound
give $\|X-X_J\|_r\le C(1+S)\|X(s_e)\|/r_e$.

If $k\in\mathfrak U$, then $P_+X_J(0)=0$ and
$[Y,X-X_J]$ vanishes on $J$. In particular,
\[
 |[Y(s_e),X(s_e)]|/\|Y(s_e)\|\le\|X_J(s_e)\|.
\]
On $I$ the
initial condition \eqref{ev:init} is unchanged when the end time
is replaced by $s_e$ with this prescribed bracket. The transported
hyperplane and Lemma~\ref{ev:hyper} give \eqref{ev:I}. On $J$,
$X-X_J$ grows by at most $Q^C$ by the homogeneous estimate in that
lemma, giving \eqref{ev:J}.

Finally if $k>7/2$ then $\kappa\ge2\kappa_0$ and
$c(1+B)\|X\|^2\le E_s(X)\le C(1+B)\|X\|^2$ by the frozen
coercivity bounds. Equation~\eqref{ev:mon} gives
$\|\Phi(s,u)\|^2\le C(1+B(u))/(1+B(s))$ for $u\le s$.
\end{proof}

\subsection{Recovery of vertical derivatives and the principal wave}

Put $\beta=2-\alpha\in(0,1)$ and, at one frequency, define
\[
 L_0(f)=\tau(f),\qquad L_j(f)=\sum_{i=0}^{j-1}
                      \|\partial_y^if\|_\infty\quad(j\ge1).
\]
For every integer $j\ge0$ and $0<\delta\le1$, the following estimate
is uniform in $\kappa>0$.
\begin{equation}\label{ev:cut}
 \|\partial_y^j(G_\kappa*(pf))\|_\infty
 \le C_j\left(\delta^\beta\|\partial_y^jf\|_\infty+
                \delta^{\beta-1}L_j(f)\right).
\end{equation}
To see this, use a smooth cutoff equal to one on $|v|\le\delta$
and zero on $|v|\ge2\delta$. The near kernel has $L^1$ norm at most
$C\delta^\beta$ and all derivatives can be put on $pf$, extended by
zero since $p$ is flat. For $j=0$ the remaining kernel is bounded by
$C\delta^{\beta-1}$, and $\|pf\|_1\le\sqrt2\,\tau(f)$. For $j\ge1$
put one derivative on the remaining kernel. Its $L^1$ norm after
differentiation is at most $C\delta^{\beta-1}$, including the cutoff
term, by $|G_\kappa'(v)|\le C|v|^{\beta-2}$ from the heat formula.
Put the other $j-1$ derivatives on $pf$. This avoids integrating
$G_\kappa'$ across zero.

The graph generator on $C^m(E)$ is bounded and norm continuous in
$(\kappa,B)$ for $\kappa>0$, by moving derivatives to the $C^m$
zero extension of $pf$ and using dominated convergence.
For data and integrable sources in this Banach space its solution
represents the energy solution by uniqueness. Differentiating the
graph equation $j$ times and removing the phase from the real
multiplication operator $-\kappa U_B$ gives, for $s\ge u$,
\begin{equation}\label{ev:jets}
\begin{split}
 \|\partial_y^j f(s)\|_\infty
 &\le \|\partial_y^j f(u)\|_\infty+
 \int_u^s \kappa(v)\left[\|\partial_y^jN(v)\|_\infty
                 + C_j\delta^\beta\|\partial_y^jf(v)\|_\infty\right.\\
 &\hspace{42mm}\left.{}+
          C_j(1+B(v)+\delta^{\beta-1})L_j(f(v))\right]\,dv .
\end{split}
\end{equation}
The same bound holds backwards with the two integration limits
exchanged. Whenever $\kappa+B$ and the interval length are bounded
by a power of a parameter $P_*\ge2$, this inequality controls
$\sup\|f\|_{C^m}$ by a power of $P_*$ times the sum of the initial
$C^m$ norm, $\sup\tau(f)$ and $\int\kappa\|N\|_{C^m}$. Indeed take
$\delta$ a sufficiently small reciprocal power of $P_*$ so that
$C_j\delta^\beta\int\kappa\le1/2$ for all $j\le m$, absorb the same
derivative and induct on $j$. A nondecreasing positive time weight
can divide the norms in this forward estimate, by bounding the
earlier weight by the later one.

\begin{lemma}[Initial graphs]\label{ev:trace}
At $0<k\le7/2$, every initial value in the line spanned by
$Y(s_0)^\flat$ in \eqref{ev:terminal} has a smooth graph satisfying
$\|f(s_0)\|_{C^m}\le Q^{C_m}\|X(s_0)\|$. The constant in the
exponent may depend on $m$ but is independent of $k$.
At zero frozen shear the graph of any element of the growing
or decaying line satisfies $\|f\|_{C^m}\le C_m\|X\|$.
\end{lemma}

\begin{proof}
The latter graphs are smooth by the frozen mode construction.
For uniformity, their equations at zero imposed shear read
$(U\mp i\sigma_*/\kappa_f)f=G_{\kappa_f}*(pf)$.
Since $|U|\ge c>0$ on $E$, apply \eqref{ev:cut} to the equation
and then to each differentiated equation. Use $\delta$ sufficiently
small at the fixed order to absorb the top derivative. This gives
the uniform bound for the frozen lines used here. The other
terminal vector $(0,i\mathbf1)$ has constant graph. Apply
\eqref{ev:jets} backwards with $P_*=Q$ using
$\|Y(u)\|\le Q^C\|Y(s_0)\|$ for $u\ge s_0$ up to the terminal time,
by Lemma~\ref{ev:hyper}. Taking the flat operation multiplies the
graph by $\operatorname{sgn} y$ and preserves its norm on the
two components.
\end{proof}

\begin{proposition}[Principal wave]\label{ev:wave}
At $k=1$ let $e_+$ be the growing graph at $(\lambda_f,0)$,
normalized in $C^0(E)$ with the sign from the frozen construction,
and let $X_1=\iota(-e_+)$. There is a homogeneous solution
$\ell$ with initial value in the line of Lemma~\ref{ev:trace}
and $P_+\ell(0)=r_0X_1$. It is unique under these constraints.
Its graph $\widehat\ell$ obeys the reflection symmetry, and for
each fixed $m$, for sufficiently large $L$,
\begin{equation}\label{ev:wavebounds}
 \|\widehat\ell(s)\|_{C^m}
       \le Q^{C_m}r_e\quad(s\in I),\qquad
 \|\widehat\ell(s)+r(s)e_+\|_{C^m}
       \le Q^{-1/4}r(s)\quad(s\in J).
\end{equation}
\end{proposition}

\begin{proof}
The equality $\sigma_*=h$ puts $k=1$ in the first branch of
\eqref{ev:terminal}. Apply \eqref{ev:init} with $F=0$ and
$y_t=[n_-,r_0X_1]$. Since $\ker P_+$ is precisely the kernel of
this bracket functional, this gives the specified solution and
uniqueness. The bracket is purely imaginary on the invariant real
space, so $\ell$ has the stated symmetry.

Set $a=-2S$. On $J_a$ solve
\[
 Z=rX_1+\mathcal T_a\big((A-A_f)Z\big).
\]
As before the map is a contraction and
$\|Z(s)-r(s)X_1\|\le C\mathfrak c(1)Q^{-1/2}r(s)\le Q^{-1/3}r(s)$.
The solution is homogeneous for the moving operator with the same
terminal bracket as $\ell$. Hence $[Y,\ell-Z]=0$ on $J_a$.
On $[s_0,a]$ the bracket prescribed for $\ell$ at $a$ divided by
$\|Y(a)\|$ has modulus at most $\|Z(a)\|\le C r(a)$. From
Lemma~\ref{ev:hyper} on the two intervals,
\[
 \|\ell\|\le Q^C r(a)\quad(s_0\le s\le a),\qquad
 \|\ell-Z\|\le Q^C r(a)\quad(a\le s\le0).
\]
In particular $\sup_I\|\ell\|\le Q^C r_e$.
Lemma~\ref{ev:trace} and \eqref{ev:jets} with parameter $Q$ give
the early graph bound, including the stronger $Q^{C_m}r(a)$ bound
at $a$ by restriction to the first interval.

On $J_a$, the difference $\ell-rX_1$ satisfies the moving equation
with source $(A-A_f)rX_1$. Its graph norm in $C^m$ is at most
$C_m Q^{-1/2}r(s)$, by the kernel derivative estimate in the proof
of Lemma~\ref{ev:short} with derivatives transferred to $pe_+$,
and the uniform bounds for $e_+$. Here $\kappa$ is bounded above
and away from zero. Apply \eqref{ev:jets} with parameter $L$ on
$[a,s]$ for each $s\in J$. The difference graph is bounded by
\[
 C_m L^{C_m}\big(Q^{-1/3}r(s)+Q^{C_m}r(a)\big)
       \le Q^{-1/4}r(s),
\]
since $r(a)/r(s)\le e^{-c_0 L}$. This proves \eqref{ev:wavebounds}.
\end{proof}

\begin{corollary}[Minimum logarithmic gain]\label{ev:gain}
Fix $c_0\in(0,1]$ and $C_\Lambda\ge3$. Let $\mathfrak A_L$ be the
class of triples $(s_0,\lambda,B)$ satisfying \eqref{ev:lambda}.
For the principal wave selected in Proposition~\ref{ev:wave},
\[
 \lim_{L\to\infty}\inf_{\mathfrak A_L}
  \frac1L\log\frac{\|\ell(0)\|}{\|\ell(s_0)\|}=2c_0 .
\]
More precisely, for any fixed $\gamma\ge2$, the choices
\[
 s_0=-\gamma S-1,\qquad \lambda(s)=\lambda_f,\qquad
 B(s)=Q^{-3}(1-s)
\]
belong to $\mathfrak A_L$ for all large $L$ and give
\begin{equation}\label{ev:affine}
 \frac{\|\ell(0)\|}{\|\ell(s_0)\|}
   =(1+O(Q^{-1/4}))\,\|P_+\|e^{h|s_0|}.
\end{equation}
The infimum here is over the coefficient class. No assertion of
realizability by a periodic exterior flow is needed. The limit is
unchanged if $B>0$ is required on the entire closed interval, since
the affine examples satisfy this condition.
\end{corollary}
\begin{proof}
The normalization in \eqref{fs:graph-mode} gives
$\|X_1\|\asymp1$. Thus \eqref{ev:wavebounds} at zero gives
$\|\ell(0)\|=r_0\|X_1\|(1+O(Q^{-1/4}))$, and uniqueness for the
initial value problem gives $\ell(s_0)\ne0$. The stronger bound
at the start of the preceding proof gives
$\|\ell(s_0)\|\le Q^C r_0 e^{-2c_0L}$. This proves the uniform
lower estimate since $\log Q=o(L)$.

For the displayed choices, $|s_0|=O_\gamma(L^{41})$, so all the
inequalities in \eqref{ev:lambda} follow for large $L$. Take
$Y(0)=n_-$ as in \eqref{ev:terminal}. Write
$V(t)=e^{-ht}Y(-t)$ for $0\le t\le |s_0|$.
Since $A_f n_-=-h n_-$, the frozen solution for $V$ is constant.
By \eqref{fs:growing} we have
$\|e^{-ht}S_f(-t)\|\le C\mu^{-1}$ for $t\ge0$. The generator
perturbation has norm at most $C Q^{-3}(1+t)$. Duhamel's formula gives
\[
 \|V-Y(0)\|_\infty
 \le C\mu^{-1} Q^{-3}(1+|s_0|)^2\,\|V\|_\infty
 \le Q^{-2}\|V\|_\infty .
\]
Consequently $\|Y(s_0)\|=(1+O(Q^{-2}))e^{h|s_0|}\|Y(0)\|$.
The minimum norm identity \eqref{ev:init} and the rank-one formula
for the projection give
\[
 \|\ell(s_0)\|=r_0\,\frac{|[Y(0),X_1]|}{\|Y(s_0)\|},\qquad
 \|P_+\|=\frac{\|X_1\|\,\|Y(0)\|}{|[Y(0),X_1]|}.
\]
This proves \eqref{ev:affine}. Taking $\gamma=2$ and using
$1\le\|P_+\|\le C\mu^{-1}$ yields the matching upper estimate.
\end{proof}

\subsection{Weighted estimates of fixed total order}

Use counting measure $\mathfrak m$ on $\mathcal L=B_x^{-1}\mathbb Z$
with $B_x$ a positive integer. The Fourier coefficient of a function
of period $2\pi B_x$ uses the normalized integral over one period.
Write
\begin{equation}\label{ev:cutoff}
 m_K(k)=\min(|k|,K),\qquad
 \widehat{\mathcal P_{\le K}N}(k)=\mathbf1_{\{|k|\le K\}}\widehat N(k).
\end{equation}
Here $K\ge4$ is finite for a moving strip and $K=\infty$ for
the first strip, in which case $B_x=N_1$. In particular the first
strip uses $m_\infty(k)=|k|$. We will take $K=M_a^2$ in the
moving construction. The norm estimates for the linear choice are
independent of both the mesh and the finite cap. Products and sources
are measured on the whole lattice. Only the input to the linear
choice is projected.

Fix an integer $M\ge1$. Let $\rho_0=\lambda_f/16$. The radius
$\rho(s)$ on $[-Q^2,0]$ starts at $\rho_0$ and is continuous
piecewise affine, with slopes $-\rho_0/(4Q^2)$ before $s_e$ and
$-\rho_0/(4S)$ on $J$. Thus $\rho_0/2\le\rho\le\rho_0$.
Let $r_J=0$ before $s_e$ and $r_J=r$ on $J$. For
$0\le j\le M$ use
\begin{equation}\label{ev:weights}
\begin{gathered}
 d_0=\lceil 4+2/(2-\alpha)\rceil,\qquad \omega_e=Q^{C_6}r_e,\qquad
 w_v=r_J+\omega_e,\qquad
 w_j=\mu^{-d_0(1+j)}r_J+Q^{(1+j)C_7}r_e,\\
 \varpi(k)=L^{-5}\quad(k\in\mathfrak T),\qquad
 \varpi(k)=1\quad(k\notin\mathfrak T).
\end{gathered}
\end{equation}
Choose $C_6>C_*+1$ and then $C_7$ sufficiently large depending on
$C_6,M,C_\Lambda,\alpha$ and the profile. Both can be enlarged before
fixing $L$. The weights are nondecreasing. On $J$ we have
\begin{equation}\label{ev:wratio}
 w_v^2\le4r_0r,\qquad w_M^2\le4\mu^{-2d_0(1+M)}r_0r,\qquad
 \frac{w_v}{w_0}\le\mu^{d_0},\qquad
 \frac{w_i}{w_j}\le\mu^{d_0}\quad(i<j).
\end{equation}
Indeed $Q^C r_e/r_0\to0$ for any fixed $C$, and $Q^{C_6-C_7}\le
\mu^{d_0}$ for $C_7>C_6$. The estimates with $w_j$ on the left
half include $s_e$ up to a factor two.

Write $\langle k\rangle=1+|k|$ and $f(s,k)$ for a graph coefficient.
Take the suprema on the actual clock interval. We specify below
when constant extensions to $s<s_0$ are useful.
\begin{equation}\label{ev:norm}
\begin{aligned}
 f^v(k)&=\sup_s\frac{e^{\rho(s)m_K(k)}\langle k\rangle^M\tau(f(s,k))}
                                   {w_v(s)},\\
 f^j(k)&=\sup_s\frac{e^{\rho(s)m_K(k)}\langle k\rangle^{M-j}
                              \|\partial_y^j f(s,k)\|_\infty}{w_j(s)},\\
 \|f\|_{\mathcal Z}&=
 \sum_{k\in\mathcal L}\left(\varpi(k) f^v(k)+\sum_{j=0}^M f^j(k)\right).
\end{aligned}
\end{equation}
Losing one horizontal power for each vertical derivative in
\eqref{ev:norm} keeps the total derivative order fixed.
At fixed scales the norm is equivalent to the sum over the lattice
of the time suprema of the vertical derivatives with factors
$\langle k\rangle^{M-j}e^{\rho(s)m_K(k)}$. It gives a Banach space
of continuous $C^M(E)$ coefficient paths. Indeed at each frequency
the path norm is equivalent to the uniform $C^M$ norm, and the
complete space is their $\ell^1$ sum. At a fixed finite cap,
constant extension to the left defines a bounded map into the
corresponding space on $[-Q^2,0]$, possibly with a scale-dependent
norm. The estimates below use the actual intervals. For the
\emph{selected output}, the extension has only bounded frequencies
and costs a uniform constant.

For a graph source $N$ in \eqref{ev:equation} let the nonnegative
numbers $a,a^j,a_I$ at every $k\in\mathcal L$ satisfy the bounds
\begin{equation}\label{ev:source}
\begin{aligned}
 e^{\rho m_K(k)}\langle k\rangle^M\tau(N)
       &\le r_0 r\, a &&(s\in J),\\
 e^{\rho m_K(k)}\langle k\rangle^{M-j}\|\partial_y^j N\|_\infty
       &\le r_0 w_j\,a^j &&(s\in J,\ 0\le j\le M),\\
 e^{\rho m_K(k)}\sum_{j=0}^M\langle k\rangle^{M-j}
                 \|\partial_y^j N\|_\infty
       &\le \omega_e a_I &&(s\in I).
\end{aligned}
\end{equation}
For measurable sources essential suprema in time suffice.
The bounds include the potential at $k=0$, needed when solving
for a horizontal primitive. The horizontal derivative has zero
output there. The tails of $G$ are integrable along horizontal lines
for $\alpha>1$, so no singular scalar arises from this frequency.

For the \emph{first strip}, replace $[s_0,0]$ by $[-T,0]$,
$T=L^{40}$, use $\lambda=\lambda_f$, $B=0$, and only the late
bounds in \eqref{ev:source}. Set
\[
 J=[-T,0],\qquad \rho(s)=\rho_0(1-(s+T)/(2T)),\qquad
 w_v=r_0,\qquad w_j=\mu^{-d_0(1+j)}r_0 .
\]
In the first source bound use $r_0^2$ in place of $r_0r$.
Here $r\asymp r_0$, and we use \eqref{ev:frozen} with $a=-T$
for $0<k\le7/2$ and the forward integral for $k>7/2$.
The number $a_I$ is zero. These definitions work on every
lattice $N_1^{-1}\mathbb Z$, with constants independent of $N_1$.

\begin{theorem}[Weighted linear step]\label{ev:linear}
For $0<|k|\le K$ take $f$ to be the selected solution of
\eqref{ev:equation} with $F=i\lambda k\,\iota N$ and the conjugate
generator for $k<0$. Set $f=0$ at $k=0$ and $|k|>K$.
Thus the differentiated source is $\lambda\partial_x\mathcal P_{\le K}N$.
For both strips, with $S'=S$ in the moving case and $S'=T$
in the first case, there exists a fixed $C_8$ such that
\begin{align}
 f^v&\le C\mathfrak c(k)r_0 a+Q^{C_8}a_I,\label{ev:lv}\\
 f^j&\le\mu\Big(f^v+\sum_{i<j}f^i\Big)
                   +C S' r_0 a^j+Q^{C_8}a_I\quad(0\le j\le M).
                   \label{ev:lj}
\end{align}
Consequently
\begin{equation}\label{ev:linn}
 \|f\|_{\mathcal Z}
 \le C\sum_{k\in\mathcal L}\left[
 \big(L^{-1}\mathbf1_{\mathfrak T}(k)
       +L^{-17}\mathbf1_{\mathcal L\setminus\mathfrak T}(k)\big)a
       + L^{-37}\sum_{j=0}^M a^j+Q^{C_8}a_I\right].
\end{equation}
The initial graphs vanish for $|k|>7/2$. For each integer $m\ge0$
their $C^m$ norms are bounded by $Q^{C_m}\omega_e f^v(k)$ in
the moving case and $C_m r_0 f^v(k)$ in the first case.
For $0<|k|\le Q^{-1}$ on a moving strip one also has
\begin{equation}\label{ev:tiny}
 \|f(s_0,k)\|_{C^m(E)}
     \le Q^{C_m}|k|\omega_e a_I(k).
\end{equation}
The constants in the initial estimates for order $m$ require
no source derivatives beyond the fixed total order $M$.
\end{theorem}

\begin{proof}
Only $0<|k|\le K$ needs to be considered. Take $k>0$ there,
so $m_K(k)=k$. For $s\in J$ we have
\begin{equation}\label{ev:absorb}
 \int_{\inf J}^s \lambda(u)k\,
       e^{-(\rho(u)-\rho(s))k}\,du\le C S'.
\end{equation}
Indeed $\lambda\le 2\lambda_f$ on the late interval and the
negative slope of $\rho$ has magnitude at least $\rho_0/(4S')$.
The corresponding integral on $I$ is at most $Q^C$, also when
the final weight is evaluated later. All these estimates are
independent of the selected frequency. The estimate for
$\lambda k$ would not be uniform for $k>K$ with the capped
exponential. We never apply it in that range.

For $0<k\le7/2$ the exponential and polynomial frequency weights
are bounded. On $J$, $\|F\|_*\le C\tau(N)$ and hence
$n_J\le C r_0 a$. On $I$, $n_I\le Q^C\omega_e a_I$.
Apply Proposition~\ref{ev:select} and divide by $w_v$.
The term $Q^{C_*}n_J r_e$ is covered by $\omega_e n_J$,
and $Q^{C_*}n_Ir(s)/r_e$ divided by $w_v$ costs a fixed
power of $Q$ times $a_I$. In the first case use
Lemma~\ref{ev:short} on $[-T,0]$ and $r\asymp r_0$
(the interval lies in $[-2S,0]$ for large $L$).
For $k>7/2$, the forward propagator bounds and
\eqref{ev:absorb} directly give \eqref{ev:lv}. On $J$ the
late source at $u\le s$ has weight at most $r_0w_v(s)$, and
the early source costs at most $Q^C\omega_e a_I$ with the
frequency weights. The frozen high-frequency propagator is
uniformly bounded by coercivity. The constant extension does
not change the high frequencies, which vanish at the left end.
At bounded frequencies its weight changes by at most a constant.

For the initial graphs in the moving case use
Lemma~\ref{ev:trace} and $w_v(s_0)=\omega_e$. In the first case
the only possible nonzero initial value belongs to the growing
eigenspace by \eqref{ev:frozen}, giving the stated bound.
For \eqref{ev:tiny}, the bound $\|A_f\|\le Ck<h$ at
$0<k\le Q^{-1}$ follows from the integrable kernel majorant in
Lemma~\ref{ev:short}. The constraint of \eqref{ev:terminal} is then
at $s_e$. On $I$ the source has energy norm at most
$Q^C k\omega_e a_I(k)$. Apply Lemma~\ref{ev:hyper} on $I$, whose
length is bounded by $Q^2$, and then Lemma~\ref{ev:trace} to get
\eqref{ev:tiny}. This factor of $k$ avoids a loss of $B_x$ when
dividing the selected initial value by $ik$.

Set
\[
 H_j(s)=e^{\rho(s)k}\langle k\rangle^{M-j}
                 \|\partial_y^j f(s,k)\|_\infty .
\]
In the moving case we claim
\begin{equation}\label{ev:earlyjet}
 \sup_{s\le s_e} H_j(s)\le Q^{C'}\omega_e(f^v+a_I)
 \qquad(0\le j\le M).
\end{equation}
Here $C'$ depends on $M,C_\Lambda,\alpha$ and the profile,
independently of $C_6,C_7$. Apply \eqref{ev:jets} from $s_0$
on $I$, multiplying by the frequency weights. In every integral
a factor $e^{-(\rho(u)-\rho(s))k}$ remains. The lower order terms
use $\langle k\rangle^{M-j}\le\langle k\rangle^{M-i}$ for
$i<j$, or the energy bound for $j=0$. The integral factor is
$Q^C$ by the early analogue of \eqref{ev:absorb}. Choose
$\delta=Q^{-C''}$ so that the coefficient of $\sup_I H_j$ from
$\delta^\beta$ is at most $1/2$ for all $j\le M$.
Induction from $j=0$ proves \eqref{ev:earlyjet}, including the
constant extensions as before.

On $J$, apply \eqref{ev:jets} from its left endpoint, multiply
by the frequency weights and divide by $w_j(s)$. The term from
that endpoint in the moving case is at most
$Q^{C'+C_6-C_7}(f^v+a_I)$ by \eqref{ev:earlyjet}.
In the first case it is at most $C(M)\mu^{d_0}f^v$ since only
bounded frequencies have nonzero initial values.
With $D_j=\sup_J H_j/w_j$, the integral terms are bounded by
\[
 C(M) S'\left(r_0 a^j+\delta^\beta D_j+
     \delta^{\beta-1}\mu^{d_0}
                   \big(f^v+\sum_{i<j} f^i\big)\right).
\]
This uses \eqref{ev:wratio} at the earlier time, the monotonicity
of $w_j$, \eqref{ev:absorb}, and the boundedness of $B$ there.
Choose $\delta=(4C(M) S')^{-1/\beta}$, increasing $C(M)$ if
necessary. Then
\[
 C(M) S'\delta^{\beta-1}\mu^{d_0}
 \le C'(M) (S')^{1/\beta}\mu^{d_0}=o(\mu),
\]
since $S'\le CL^{41}$ and $40d_0>40+41/\beta$.
First take $C_7>C'+C_6+1$, then $L$ large. Absorbing $D_j/4$
and using the early estimate divided by $w_j$ proves
\eqref{ev:lj}. All bounds also hold at negative frequencies
by conjugation.

Finally $\mu=o(\varpi)$ uniformly. Sum \eqref{ev:lj} and use
\eqref{ev:lv}. On $\mathfrak T$ the factor
$\varpi\mathfrak c r_0=L^{-5}L^2L^{80}L^{-78}=L^{-1}$,
off $\mathfrak T$ it is at most $L^{-17}$, and
$S'r_0\le C L^{-37}$. This proves \eqref{ev:linn}.
\end{proof}

\begin{lemma}[Dependence on the exterior data]\label{ev:cont}
Fix the scales, lattice and truncation. Suppose that $s_0$
converges, the constantly extended coefficients $\lambda,B$ converge
uniformly and at each $0<|k|\le K$ the sources extended by zero
to the left converge in $L^1_s C^M(E)$. The moving outputs
converge with constant left extensions in
$C([-Q^2,0],C^M(E))$ at each frequency and in the norm
\eqref{ev:norm} on this common interval. Their initial values
converge in every $C^m(E)$ coefficient norm, with the sum over
the whole initial support. The statements hold also for the
principal wave at $k=1$.

For the first strip, convergence of the source differences to zero
in the sum on the right of \eqref{ev:linn} implies convergence in
$\mathcal Z$ and the corresponding all-order initial convergence.
\end{lemma}

\begin{proof}
The frequency sets and terminal data of \eqref{ev:terminal} are
fixed as the exterior data vary. On $[-Q^2,0]$ multiply the
generator by the indicator of $[s_0,0]$. At a fixed positive
frequency these generators converge in $L^1$ in operator norm on
$C^m(E)$ for every $m$. Indeed the generator is continuous on
the compact parameter range by the argument before \eqref{ev:jets},
and the indicators converge in $L^1$. The homogeneous backward
paths $Y$ in the terminal choice therefore converge uniformly
in every $C^m(E)$ by the integral equation and Gronwall's
inequality. Their values at the moving initial times converge
to the nonzero value of the limiting path. The scalar in
\eqref{ev:init} converges already by the source convergence at
order zero. Multiplication by $Y(s_0)^\flat$ gives all-order
initial convergence. The initial values at $k>7/2$ are identically
zero. The forward integral equation now gives convergence in
$C^M(E)$ uniformly in time, including the constant extensions.
The principal wave uses a fixed nonzero terminal scalar and zero
source. For negative frequencies use conjugation. Only finitely
many equations occur and the weights are bounded at fixed scales,
so summation preserves convergence.

On the first strip the operator is fixed, hence \eqref{ev:linn}
applies directly to differences. For every fixed $a,m$ the initial
sum with factors $\langle k\rangle^a$ is at most
$C_{a,m}r_0 L^5$ times the $\mathcal Z$ norm of the output
difference, by Theorem~\ref{ev:linear}. This gives the assertion
without any dependence on the number of lattice points in a
bounded frequency band.
\end{proof}

For later use, let $\|N\|_{\mathcal Y}$ denote the sum on the
right of \eqref{ev:linn}, without the leading constant, using the
least controls in \eqref{ev:source}. For continuous coefficient
paths on the moving strip, writing
$A_{M,1}$ as in \eqref{nl:mass}, we have
\begin{equation}\label{ev:discard}
 \sum_{|k|>K}\sup_{s_0\le s\le0}
              A_{M,1}(k,\widehat N(s,k))
       \le Q^C e^{-\rho_0 K/2}\|N\|_{\mathcal Y}.
\end{equation}
Indeed $\rho\ge\rho_0/2$. On $J$ sum the bounds with $a^j$
and use $\sup_J r_0w_M\le Q^C$, paying $L^{37}$ for their source
weight. On $I$ use the bound with $a_I$ instead. The estimate
concerns the ordinary total-order norm. It gives no small factor
on the projected tail in the capped norm itself.

\begin{corollary}[Smaller analytic radius]\label{ev:thin}
Both versions of Theorem~\ref{ev:linear} allow
$\rho_0=\lambda_f/(16P_*)$ with $1\le P_*\le L^{20}$.
Use $P_* L\mu^{-1}$ as the value of $\mathfrak c(k)$ for
$|k|>7/2$, replace $S'$ by $P_*S'$ in \eqref{ev:lj} and
$L^{-37}$ by $P_*L^{-37}$ in \eqref{ev:linn}. In particular
$P_*=L$ costs one power in the derivative estimate and leaves
the two displayed energy coefficients in \eqref{ev:linn}
unchanged.
\end{corollary}

\begin{proof}
The bound in \eqref{ev:absorb} becomes $CP_*S'$ and its early
counterpart still costs at most $Q^C$. Use
$\delta=(4C(M)P_*S')^{-1/\beta}$ in the late derivative estimate.
The absorption works since $P_*S'\le C L^{61}$ and
$40d_0>40+61/\beta$. On bounded frequencies the exponentials
remain bounded above and below by fixed constants. At high
frequencies $P_* L\mu^{-1}r_0\le L^{-17}$, as claimed.
\end{proof}

\section{Solving the graph equation on horizontal lattices}\label{nl:construction}

We combine the graph estimates of Section~\ref{nl:sec} with
Section~\ref{ev:sec}. The slowly varying graph has positive
analytic radius throughout the physical interval. In the moving
correction we cap the exponential weight and solve the
selected linear equation on finitely many horizontal frequencies.
On the first strip the exponential is uncapped and every lattice
frequency enters the selected linear equation.

Use the clock and scales in \eqref{ev:scales}, Lemma~\ref{ev:clock}
and Section~\ref{st:data}, with
\[
 q=\alpha-1,\quad d=D^{1-q/20},\quad M_a=Q^{C_M},\quad
 K=M_a^2,\qquad
 B_x=\left\lceil e^{(4C_H+20)l}\right\rceil,\qquad
 \mathcal L=B_x^{-1}\mathbb Z .
\]
Here $C_H$ is the fixed constant of (H1), $C_M\ge1$ is fixed,
$\epsilon=\varepsilon_*=e^{-L^{1/15}}$ and
$0<c_0\le c_1/16$. Use the exterior potentials of
Lemma~\ref{ep:field}, written on the period $2\pi B_x$ in
$x=\lambda(t)X$ as
\[
 E_0(t,x,Y)=\Psi_0^\sharp(t,x/\lambda,Y),\qquad
 \widehat B=b_*/\nu,\qquad
 \widehat E_1(t,k,Y)=\mathfrak c_t(\Psi_1;k)
\]
in the convention of \eqref{ep:sample}. Thus $E_1$ is the
periodization of the actual compact potential on the separated
bands. Only these bands are used when evaluating it. The Fourier
series have counting measure on $\mathcal L$. The integer frequencies of a frozen profile
belong to this lattice. We use the full-line vertical multipliers
of \eqref{nl:linear} evaluated on the horizontal lattice.
For fixed $a>0$,
\begin{equation}\label{nl:scale}
 Q^a(d^{-q}+D^{-2q/5}+e^{-l^{1/10}})=o(\epsilon^a),\qquad
 Q^a\epsilon=o(1),\qquad Q^a e^{al}r_e=o(\epsilon^a).
\end{equation}
Indeed $\sqrt l=L^{2/5}$, $l^{1/10}=L^{2/25}$, and
$r_e=L^{-78}e^{-c_0 L}$. We fix the total order $M\ge2$.
We use $M=14$ for the moving packet and $M=5$ for the first strip.
Write
\begin{equation}\label{nl:order}
 |f|_{M,*}
   =\sum_{i+j\le M}\|(\lambda\partial_x)^i\partial_y^j f\|_\infty .
\end{equation}

\paragraph{Composition.}
The following argument works also with $K=\infty$ and on the
first-strip lattice. For the complex discs $D_\pm$ of radius $1/4$ about $\pm1$,
let a coefficient family $E_*(s,k,Y)$ be holomorphic in their
interiors and continuous up to the boundaries. If
\[
 \sum_{k\in\mathcal L}\sup_s e^{\rho(s)m_K(k)}P_{\omega(s)}(k)^m
        \sup_{D_+\cup D_-}|E_*(s,k,Y)|\le A ,
\]
then the potential with these coefficients evaluated at
$Y=y+F(s,x,y)$ has norm \eqref{nl:mass} with weight one at most
$C_m A$, provided $[F]_{m,\omega,I'}(1)$ is sufficiently small.
For a difference of evaluations the bound is $C_m A$ times
the norm of the difference of the graphs, also with any common
positive time weight on that difference and the output.
Indeed for $y\in E$ the circle of radius $1/8$ is in the
corresponding disc since $\varepsilon\le1/10$. The Taylor coefficient of degree $n$ has
$C^m$ norm bounded by $C_m(n+1)^m8^n\sup|E_*|$ by Cauchy's
formula. The product estimates and telescoping give a convergent
power series after weighting at the same time as in
\eqref{nl:mass}. The difference bound also follows with the
displayed hypothesis imposed only on the vertical derivative
of the potential by integration along the segment between the
two arguments. A horizontal constant of the potential itself
can thus be removed from the base evaluation after projection
onto nonzero outputs. Its vertical derivative must still be
included in all composition differences.

\subsection{The slowly varying graph}

Throughout this subsection use $m_\infty(k)=|k|$ in \eqref{nl:mass}.
All modes of $\mathcal L$ enter the slow equation. The support
restriction $|\lambda k|\le 2\Xi$, $\Xi=C_\Xi M_a^2/d$, applies
only to the prescribed $E_0$.

\begin{lemma}\label{nl:slow}
With $\Psi=\Psi_0^\sharp$ there is a real odd graph $f_b$ solving
\eqref{nl:graph} on $[0,T]$ with $f_b(0)=0$.
For every fixed $m\ge1$, $a\ge0$ and $l$ sufficiently large
depending on these orders,
\begin{equation}\label{nl:bslow}
 \sum_{k\in\mathcal L}\sup_{0\le t\le T}
 e^{2\rho_0|k|}P_{\lambda(t)}(k)^a
 \|\widehat f_b(t,k)\|_{C^m}\le C_{a,m}\epsilon^3 .
\end{equation}
In particular $W_b$ defined by \eqref{nl:profile} satisfies
$\|W_b-b\|_{C_b^m}\le\epsilon^2$ at all times, for $l$ sufficiently
large. The graph varies continuously with the input paths at fixed
scales in the norms \eqref{nl:bslow} with the order restrictions above.
\end{lemma}
\begin{proof}
Let $\bar\lambda(t)=\min_{0\le u\le t}\lambda(u)$.
The hypotheses give $\bar\lambda\le\lambda\le l^2\bar\lambda$ and
$\bar\lambda\ge\lambda_f/l^2$. Set
\[
 \rho_b(t)=Q^{-2C_M-1}d\bar\lambda(t),\qquad
 \rho(t)=(2-t/T)\rho_b(t),\qquad
 \|f\|_{b,m}=[f]_{m,\bar\lambda,[0,T]}(1)
\]
with this radius and lattice counting measure. For
$\mathcal I g(t)=\int_0^t\lambda\partial_x g\,du$ one has
\begin{equation}\label{nl:duhamel}
 \|\mathcal I g\|_{b,m}\le Q^C d^{-1}\|g\|_{b,m}.
\end{equation}
Indeed $\rho(u)-\rho(t)\ge T^{-1}\int_u^t\rho_b(v)\,dv$
when $u\le t$. The polynomial weight is nonincreasing,
$\lambda\le l^2 Q^{2C_M+1}d^{-1}\rho_b$, and
\[
 \int_0^t \rho_b(u)|k|
       \exp\left(-\frac{|k|}{T}\int_u^t\rho_b(v)\,dv\right)du\le T .
\]
Integration without differentiation costs at most $T$.

Subtract from the bracket in \eqref{nl:graph} its terms
$\nu\mathcal D_{\lambda,d}(0)-b_* y^2/2$, which give zero.
On the ball $\|f\|_{b,m}\le\epsilon^3$ the remaining potential,
apart from $E_0(t,x,y)$, vanishes at zero and has Lipschitz
constant at most $Q^C$ in this norm. In fact
$A_{m,\lambda}\le l^{2m} A_{m,\bar\lambda}$, so the series in
\eqref{nl:total} converges with this extra factor on each input.
We have $|\nu|+|b_*|\le Q^C$ by the data, and the composition
difference uses \eqref{ep:field0}. On its frequency support
$\lambda|k|\le 2\Xi$, both $P_{\bar\lambda}^m$ and $e^{\rho|k|}$
are bounded uniformly since $\rho|k|\le4 C_\Xi/Q$.
For the base term, by \eqref{ep:field0} and Cauchy's formula,
$\|\lambda\partial_x E_0(t,x,y)\|_{b,m}\le Q^C D^{-2q/5}$.
Thus the integrated map sends zero to a point of norm at most
$Q^C D^{-2q/5}$ and has Lipschitz constant at most $Q^C/d$
by \eqref{nl:duhamel}. Both are smaller than $\epsilon^3/4$
for sufficiently large $l$. This gives a unique fixed point in
the ball, preserving oddness and reality. The spaces are nested
in $m$, so this fixed point agrees with the one at order one.
The estimates at each fixed $m$ require no common lower threshold
for $l$ across all orders.

Since $\rho_b\ge Q^{-2C_M-1}d\lambda_f/l^2$ and
$\lambda/\rho_b\le l^2 Q^{2C_M+1}/d$, the spare exponential
weight gives \eqref{nl:bslow}, with any fixed larger radius in
place of $2\rho_0$. Thus the integral equation can be differentiated
in time and the Fourier series gives a classical graph.
For the profile, the inverse label differs from $Y$ by
$O_m(\epsilon^3)$ through order $m$ on the images of the graphs,
by implicit differentiation. The corresponding bound for
$W_b-b$ in the gaps follows from flatness at the endpoints.

For continuity fix the scales and take converging data. Each
Picard iterate converges in the sum of the uniform norms
of $C^m$ coefficients. Indeed truncate the frequency sums
at a fixed large frequency, truncating the degree of the series
first. At bounded frequencies the form estimates, continuity
of $\lambda$ in the data and the exterior potential estimates
give convergence by telescoping. The input tails of a fixed
degree are uniformly small by \eqref{nl:bslow} at larger fixed
radius and higher horizontal moment, valid for all iterates.
The contribution of degrees above the cutoff is uniformly small
by the convergent majorants in the contraction estimate.
The Picard error in the unweighted norm tends uniformly to zero
because each varying norm dominates it. This proves convergence
in that norm. The same uniform tail estimates upgrade it to
\eqref{nl:bslow}, since $\lambda$ has a common finite upper
bound at the fixed scales.
\end{proof}

\subsection{The projected moving correction}

Here is the calculation before inserting a spatial cutoff. It
identifies which potential must be estimated and the two frequency
shifts that enter the first-strip contraction as well. The moving
strip used later comes from Theorem~\ref{pk:late}, where the
corrections are localized separately.

On $[s_0,0]$ identify $t$ with $s=s(t)$ and return to the finite
cap $K$. Use \eqref{ev:weights}--\eqref{ev:source} and
\eqref{nl:degree}. Write $\ell$ for the real graph with coefficient
at $1$ given by Proposition~\ref{ev:wave}, its conjugate at $-1$,
and zero elsewhere. Put
\[
 \zeta_2=Z^\circ-rZ_1,\qquad
 F=\ell+\zeta_2,\qquad Z_0=f_b+F,\qquad Z=Z_0+z .
\]
Write $D_1,\mathcal Q$ at $(\lambda,d)$, $D_1^\infty$ at
$(\lambda,\infty)$, and $D_1^f,\mathcal Q^f$ at
$(\lambda_f,\infty)$. Set $E_i[G]=E_i(t,x,y+G)$.

\begin{theorem}[Moving equation with a projected source]\label{nl:late}
For fixed $M\ge2$ and sufficiently large $l$ there is a real odd
graph $Z$ on $[s_0,0]$ satisfying \eqref{nl:graph} for
$\Psi_0^\sharp(t,X,Y)+E_1(t,\lambda X,Y)$ up to an additive term of size
$Q^C e^{-\rho_0K/2}$ in $|\cdot|_{M-1,*}$ in physical time at
fixed $x$. Its spatial derivatives through order $M$ and the time
derivative are continuous. It satisfies
\begin{equation}\label{nl:latebound}
 \begin{aligned}
 |Z|_{M,*}&\le\epsilon^2 &&(s\in I),\\
 |Z-rZ_1|_{M,*}&\le L^{-75}r+\epsilon^2,\qquad
       |\partial_s Z|_{M-1,*}\le C(M) r_0 &&(s\in J).
 \end{aligned}
\end{equation}
The initial difference $Z(s_0)-f_b(s_0)$ is smooth with
$C_b^m(x,y)$ norms at most $Q^{C_m}r_e$ for each $m$.
At fixed scales the graph is continuous in the data in the
uniform $C_b^M(x,y)$ norm in the clock $s$ with constant left
extension. The initial difference is continuous in every
$C_b^m(x,y)$ norm.
\end{theorem}
\begin{proof}
Subtract the equations of $f_b,\ell,\zeta_2$, using
\eqref{nl:truncated}. Solve
\begin{equation}\label{nl:z}
 z_s=\lambda\partial_x\big(
       D_1^\infty z-Byz+\mathcal P_{\le K}N(z)\big)
\end{equation}
with the potential
\begin{equation}\label{nl:source}
\begin{aligned}
 N(z)={}&(D_1-D_1^\infty)(\ell+z)+(B-\widehat B)y(\ell+z)
       +(D_1-\tfrac{\lambda_f}{\lambda}D_1^f)\zeta_2\\
 &-\widehat B\big(y\zeta_2+f_b(F+z)+\tfrac12(F+z)^2\big)\\
 &+\mathcal Q(Z_0+z)-\mathcal Q(f_b)
             -\tfrac{\lambda_f}{\lambda}\big(\mathcal Q^f(Z^\circ)
                                                    -E^\circ\big)\\
 &+\nu^{-1}\big(E_0[Z_0+z]-E_0[f_b]+E_1[Z_0+z]\big).
\end{aligned}
\end{equation}
The sign of the defect follows from
$\partial_s\zeta_2=\lambda_f\partial_x(
 D_1^f\zeta_2+\mathcal Q^f(Z^\circ)-E^\circ)$.
All products and controls are taken on the whole lattice.
Projection in \eqref{nl:z} leaves precisely the additive term
$-\nu\lambda\partial_x(1-\mathcal P_{\le K})N(z)$ in the graph
equation in physical time.

Let $\mathcal K(z)$ be the output of Theorem~\ref{ev:linear}
for $N(z)$. Work in the ball $\|z\|_{\mathcal Z}\le L^{-B_*}$
of real odd graphs supported at $0<|k|\le K$.
By size $w$ on an interval we mean a bound by a constant in
\eqref{nl:mass} with $\omega=1$, $m=M$ and this time weight.
Strong size uses $H_M$ from \eqref{nl:strong} instead.
By \eqref{nl:bslow}, \eqref{ev:wavebounds} and
\eqref{nl:wavebound} the following are strong sizes,
\begin{equation}\label{nl:background}
\begin{array}{c|cc}
 & I & J\\ \hline
 f_b &\epsilon^3&\epsilon^3\\
 \ell & Q^C r_e & r\\
 \ell-rZ_1 & Q^C r_e &Q^{-1/4}r\\
 \zeta_2 & Q^C r_e^2 & L^2r^2 .
\end{array}
\end{equation}
Use the slow estimate through order $M+1$, since
$\lambda\ge\lambda_f$ in this clock. The ordinary size of $z$
is $w_M\|z\|_{\mathcal Z}$. This is bounded by $Q^Cr_e$ on $I$
and by $C L^{A_*-B_*}r+Q^C r_e$ on $J$.
On $I$ a change to scale $\lambda$ costs at most $Q^C$ per
input, absorbed by smallness. On $J$ the change costs a constant.
The composition bounds for $\nu^{-1}\partial_Y E_0$ are
$o(\epsilon^a)$ for any fixed $a>0$ by \eqref{ep:field0},
\eqref{nl:scale} and Lemma~\ref{ev:clock}. The bounds for
$\nu^{-1}E_1$ are at most $e^{-c_1L/2}$ by \eqref{ep:field1}.
We have $|\widehat B-B|+d^{-q}=o(\epsilon^a)$ and
$|\widehat B|\le Q^C$ on $I$, $|\widehat B|\le C/Q$ on $J$.

\paragraph{Residual at zero.}
For $N(0)$ we have
\begin{equation}\label{nl:zero}
 \sum_k\left(a+\sum_{j=0}^M a^j\right)
    \le Q^{-1/6}+C L^{-38(p_*-1)},\qquad
 \sum_k a_I\le\epsilon .
\end{equation}
Indeed the ordinary size on $I$ is bounded by
$Q^C((\epsilon^3+r_e)r_e+e^{-c_1L/2})$.
For the linear terms use the $d^{-q}$ gain on $\ell$ and bound
the two operators on $\zeta_2$ separately. The nonlinear
difference leaves at least one $F$ and one further $F$ or $f_b$.
Use $r\le r_e$ for the frozen terms. Division by $\omega_e$
gives $o(\epsilon)$ since $c_0\le c_1/16$.

On $J$ the linear and shear terms in \eqref{nl:source} at zero
have size $C(\epsilon^3r+Q^{-1/2} L^2r^2)$ by
Lemma~\ref{nl:one} and \eqref{ev:lambda}. For the nonlinear
difference first separate the mixed terms with $f_b,F$,
of size $C\epsilon^3r$. Changing $F$ to $Z^\circ$ costs
$C Q^{-1/4}r^2$ by \eqref{nl:quad}, and changing $\lambda,d$
and the prefactor costs $C Q^{-1/2}r^2$. The exterior terms have
size $C(\epsilon^3r+e^{-c_1L/2})$. Finally \eqref{nl:defect}
bounds the omitted potential by $C r^2 L^{-38(p_*-1)}$.
These estimates hold with suprema before summation, using
$r^{j-2}\le r_0^{j-2}$ for the amplitude coefficients of degree
$j\ge2$. Divide by $r_0r$ to control all late source bounds
because $w_j\ge r$. Apart from the defect this costs at most
\[
 C\big(\epsilon^3/r_0+L^2Q^{-1/2}+Q^{-1/4}
                        +e^{-c_1L/2}/(r_0r_e)\big)=o(Q^{-1/6}).
\]
This proves \eqref{nl:zero}.

\paragraph{Difference of two sources.}
For $\zeta=z_1-z_2$ the controls of $N(z_1)-N(z_2)$ satisfy
\begin{equation}\label{nl:diff}
\begin{aligned}
 a(k)&\le C\big(\zeta^v(k-1)+\zeta^v(k+1)\big)+a'(k),
 &\sum_k a'&\le L^{-70}\|\zeta\|_{\mathcal Z},\\
 \sum_k\sum_{j=0}^M a^j&\le C\|\zeta\|_{\mathcal Z},
 &\sum_k a_I&\le\epsilon\|\zeta\|_{\mathcal Z}.
\end{aligned}
\end{equation}
Here $\zeta^v$ includes $P^M$ and excludes $\varpi$.
On $I$ the difference has a factor $\zeta$ of size
$Q^C r_e\|\zeta\|_{\mathcal Z}$ and a coefficient of size
$Q^C\epsilon^3$ by \eqref{nl:background} and the exterior
bounds. Dividing by $\omega_e$ gives the early estimate.

On $J$ separate $\mathcal T(Z_0)\zeta$ with
$\mathcal T=\mathcal Q'$.
By \eqref{nl:quad} the nonlinear remainder has size
$C L^{-B_*}w_M^2\|\zeta\|_{\mathcal Z}$. All terms other than
the nonlinear difference have size at most
$C(\epsilon^3 w_M+Q^{-1}w_M^2)\|\zeta\|_{\mathcal Z}$.
In the shear product we used that $F$ has size $Cr$ and $w_M\ge r$.
Thus outside $\mathcal T(Z_0)\zeta$ each summed late control,
after division by $\|\zeta\|_{\mathcal Z}$ for a nonzero difference,
is at most
\begin{equation}\label{nl:smallterms}
 C\big(Q^C\epsilon^3/r_0+Q^{-1}L^{2A_*}+L^{2A_*-B_*}\big)
           =o(L^{-70}),
\end{equation}
using $w_M/r\le Q^C$ and \eqref{ev:wratio}.

For $\mathcal T(Z_0)\zeta$ keep $\zeta$ as the free input in
\eqref{nl:strong}. The other factors have strong size
$C(r+\epsilon^3)$. A vertical derivative of order $j$ requires
orders $i\le j$ on $\zeta$ with $w_i\le w_j$, so the bounded
ratio $(r+\epsilon^3)/r_0$ gives the estimate on $a^j$.
In the energy control $2D_2(\ell,\zeta)$ gives the two shifts
in \eqref{nl:diff} since $w_v/r_0\le2$. All other quadratic
terms and all higher degrees give a sum bounded by
\[
 C\sup_J\frac{(\epsilon^3+L^2r^2)w_v}{r_0 r}
        \sum_k\zeta^v(k)
 \le C\big(Q^C\epsilon^3/r_0+L^2r_0\big)L^5\|\zeta\|_{\mathcal Z}.
\]
The factor $L^5$ accounts for the missing $\varpi$, and
$L^7r_0=L^{-71}$. This proves \eqref{nl:diff}.

\paragraph{Contraction and error.}
The potential of a real odd graph is real and even by
\eqref{nl:D}, with parity under simultaneous reflection.
The same symmetry holds for the shear and exterior terms.
The linear choice therefore preserves the graph symmetry.
By \eqref{nl:degree}, \eqref{nl:zero} and \eqref{ev:linn},
$\|\mathcal K(0)\|_{\mathcal Z}\le L^{-2B_*}$ for large $l$.
If $k\in\mathfrak T$, then $k\pm1\notin\mathfrak T$.
Translation by an integer preserves counting measure on
$\mathcal L$, so \eqref{nl:diff} and \eqref{ev:linn} give
the Lipschitz constant
\[
 C\big(L^{-1}+L^{-17}L^5+L^{-70}+L^{-37}+Q^{C_8}\epsilon\big)
           \le 1/4
\]
for large $l$. There is a unique fixed point in the ball.
The potential coefficient paths are continuous by the absolutely
summable bounds above. The selected system \eqref{nl:z} has only
finitely many horizontal equations and therefore holds classically.
The same estimates give $\|N(z)\|_{\mathcal Y}\le 1$.
Equation~\eqref{ev:discard} and $\nu+\lambda\le Q^C$ bound the
additive term in the theorem, since one horizontal derivative
reduces the total order by one.

The ordinary size of the correction on $J$ is at most
$C L^{A_*-B_*}r+Q^C r_e$. Here $A_*-B_*<-76$.
Use $L^2 r^2\le L^{-76}r$ in \eqref{nl:background}.
On $I$ changing the derivative scale to $\lambda$ costs $Q^C$
on the corrections and the integer modes, and
\eqref{nl:bslow} already uses the correct scale.
This proves the spatial estimates in \eqref{nl:latebound}.
For the time derivative on $J$ use the graph equation in $s$.
The base term $\nu^{-1}E_0(t,x,y)$ is used only after one
horizontal derivative, when \eqref{ep:field0} applies.
Every other horizontally varying potential term costs at most
$C(M)r_0$ in total order $M$ before differentiation, by
\eqref{nl:total} and the composition bounds. This also gives
continuity of the time derivative.

The selected initial correction has support $|k|\le7/2$ and
\[
 \sum_k\|\widehat z(s_0,k)\|_{C^m}
    \le Q^{C_m}\omega_e L^5\|z\|_{\mathcal Z}
\]
by Theorem~\ref{ev:linear}. For the initial principal wave,
use \eqref{ev:wavebounds} only at order zero and then the
initial line estimate of Lemma~\ref{ev:trace} in every order.
Use \eqref{nl:carriertrace} for the remaining polynomial.
Thus these initial estimates at all orders have a common lower
threshold and use no additional derivatives of $f_b$.

\paragraph{Continuity.}
For converging data at fixed scales, the initial times $t_0,s_0$
converge by the strict decrease of $\lambda$ at the crossing
and convergence of its paths. The inverse clocks converge
uniformly after constant left extension by the positive lower
bound for $\nu$ on the moving interval. To compare contractions,
identify the intervals $I$ by increasing affine maps fixing
$s_e$ and use the identity on $J$. These maps tend uniformly
to the identity with slopes tending to one. The norms of the
correction spaces pulled back to the limiting interval differ
from the limiting norm by factors tending uniformly to one,
since the cap is fixed and the weights on $I$ agree under this
identification. The limiting fixed point lies in the inner half
of its ball, so it can serve as input to all nearby contractions.

On this input the potentials converge in the sum of uniform
$C^M(E)$ coefficient norms. Use \eqref{nl:bslow},
Lemma~\ref{ep:field} and Lemma~\ref{ev:cont} on the prescribed
data. The amplitude polynomial has fixed coefficients. For
each finite multilinear expression use Lemma~\ref{nl:one}
and telescope its arguments. The omitted degrees are uniformly
small by the convergent majorants above. This convergence gives
$L^1_s C^M(E)$ convergence of each source with zero left extension,
as the omitted or added interval has length tending to zero.
Lemma~\ref{ev:cont} now gives convergence of the selected outputs
on the limiting input. Uniform contraction gives convergence of
the fixed points, also with constant left extensions.
For initial convergence in every $C_b^m$ interpolate uniform
convergence with the initial bound one order higher on the two
components of $E$. This proves the asserted continuity.
\end{proof}

\subsection{All horizontal frequencies of the first strip}

Here take $\lambda_f$ from \eqref{fs:lambda}, $s=t-T$,
$T=L^{40}$, $M\ge2$ fixed, and set
\begin{equation}\label{nl:period}
\begin{gathered}
 A_*=40d_0(M+1),\qquad B_0=10(A_*+100),\\
 N_1=\lceil L^{(3B_0+500)/q}\rceil,\qquad
 \delta_1=\lambda_f/N_1,\qquad \mathsf L=2\pi/\delta_1 .
\end{gathered}
\end{equation}
These are the first-strip parameters of \eqref{st:firstscales}
when $M=5$. The use of the full line root here keeps the
selected linear step unchanged. The periodic defect of the
potential will be part of the source. All frequencies in
$N_1^{-1}\mathbb Z$ have mass one. Here $K=\infty$.
Only the polynomial of Theorem~\ref{nl:wave} uses the integer
sublattice. Take its degree from \eqref{nl:degree} at the
present order, so $B_*=B_0$.

\begin{theorem}\label{nl:first}
Let $\Psi_1$ be real and even with \eqref{st:perfield} and
the continuity of Lemma~\ref{st:periodic} at the scales
\eqref{nl:period}. Its Fourier coefficients are assumed continuous
in time and holomorphic on neighborhoods of the discs $D_\pm$. In particular these hypotheses hold for the
first-strip data when $M=5$. For sufficiently large $L$ there
is a real odd graph $Z$,
$2\pi N_1$-periodic in $x$, solving
\begin{equation}\label{nl:pergraph}
 Z_s=\lambda_f\partial_x\bigl(\mathcal D^{\rm per}(Z)
          +\Psi_1(t,x/\lambda_f,y+Z)\bigr)\quad(-T\le s\le0).
\end{equation}
The graph is $C^1$ with continuous bounded spatial derivatives
through order $M$, and
\[
 |Z-rZ_1|_{M,*}\le L^{-75}r_0,\qquad
 |\partial_s Z|_{M-1,*}\le C(M)r_0 .
\]
The initial graph is smooth with all derivative bounds uniform
over the data at fixed scales. The graph is continuous in the
data in the uniform spatial $C^M$ norm and the initial graph
is continuous in every $C^m$ norm.
\end{theorem}
\begin{proof}
Write $Z=Z^\circ+z$ with the polynomial from Theorem~\ref{nl:wave}.
Use the first-strip norm and selected solution of
Theorem~\ref{ev:linear} on $[-T,0]$.
With $\mathcal R=\mathcal D^{\rm per}-\mathcal D_{\lambda_f,\infty}$
the equation for $z$ is \eqref{nl:z} at $B=0$, $\lambda=\lambda_f$,
with source
\[
 \begin{aligned}
 N(z)=P_{\ne0}\big[&\mathcal Q^f(Z^\circ+z)-\mathcal Q^f(Z^\circ)
             +\mathcal R(Z^\circ+z)\\
 &{}+\Psi_1(t,x/\lambda_f,y+Z^\circ+z)+E^\circ\big].
 \end{aligned}
\]
The plus sign is forced by the minus sign of the omitted
potential in \eqref{nl:truncated}. In particular the full defect
enters the correction. The projection deletes the constant
coefficient after composition with the exterior potential.
There is no high-frequency projection. Work on
the ball of real odd graphs of zero horizontal mean with
$\|z\|_{\mathcal Z}\le L^{-B_0}$. Since $r\asymp r_0$ and
$w_M=r_0 L^{A_*}$, \eqref{nl:wavebound} and the radius bound
give ordinary size $C r_0$ for $Z^\circ+z$ on this ball.

At zero the sum of the controls $a,a^j$ over the lattice is at most
\[
 C\left(r_0^{-1}\mathsf L^{-q}+r_0^{-2}e^{-c_1L/2}
                        +L^{-38(p_*-1)}\right)=o(L^{-B_0}).
\]
Indeed $\mathcal R(0)$ is independent of $x$, so
\eqref{nl:perdiff} bounds the periodic difference after removing
its mean. Use \eqref{st:perfield} for the exterior contribution,
and \eqref{nl:defect} with $r\le r_0$ for the last term.
Here $r_0^{-1}\mathsf L^{-q}\le C L^{78-3B_0-500}$.
The exponent defining
$N_1$ is fixed once $M$ and $\alpha$ are chosen. For two inputs with difference
$\zeta$, the linear contribution $\mathcal T(Z^\circ)\zeta$
obeys the estimates in \eqref{nl:diff} with $a_I=0$.
Indeed, as there, the leading term is
$2D_2^f(rZ_1,\zeta)$ and the energy cost of the remaining terms
is bounded by $CL^2 r_0 L^5\|\zeta\|_{\mathcal Z}$.
The jet estimates use \eqref{nl:strong} with the stronger bound
$Cr_0$ for $Z^\circ$. The term quadratic in the corrections costs
at most $C L^{2A_*-B_0}\|\zeta\|_{\mathcal Z}$ in the sum of
all integrated controls by \eqref{nl:quad}. The periodic and
exterior differences together cost at most
\[
 C r_0^{-1} L^{A_*}
        \big(\mathsf L^{-q}+e^{-c_1 L/2}\big)\|\zeta\|_{\mathcal Z}.
\]
Both coefficients are $o(L^{-70})$ by \eqref{nl:period}.
The shift argument following \eqref{nl:diff} applies to counting
measure on the whole lattice. Hence the map has Lipschitz
constant at most $1/4$ and maps zero to a point of norm at most
$L^{-B_0}/4$.

The full lattice equation holds classically. Indeed both
$z$ and $N(z)$ have summable suprema of continuous $C^M(E)$
coefficients with weight $e^{\rho_0|k|/2}$, by $K=\infty$,
$\rho\ge\rho_0/2$ and the bounds just proved. The $C^M(E)$
operator norm of $D_1^f$ is uniformly bounded in $k$ by
\eqref{nl:linear}, placing vertical derivatives on $p\widehat z$
in the convolution. Thus summation after multiplication by
$|k|$, or by any fixed power of $|k|$, still converges uniformly
without the exponential weight. The coefficient equation gives
termwise time differentiation. Adding \eqref{nl:truncated}
recovers \eqref{nl:pergraph} exactly.

After subtracting $rZ_1$ the error is bounded by
$C(L^2r_0^2+r_0 L^{A_*-B_0})$. The total order estimates in the
equation give the time derivative bound. The initial correction
has only frequencies $|k|\le7/2$, and for each fixed $a,m$,
\[
 \sum_k P(k)^a\|\widehat z(-T,k)\|_{C^m}
 \le C_{a,m}r_0L^5\|z\|_{\mathcal Z}
 \le C_{a,m}r_0L^{5-B_0}
\]
by Theorem~\ref{ev:linear}. Use \eqref{nl:carriertrace} for the
polynomial to obtain the initial bounds at every order. For
convergence at fixed scales use \eqref{st:perfield} on differences
of exterior potentials, the uniform contraction and
Lemma~\ref{ev:cont}. Convergence in $\mathcal Z$ gives uniform
$C^M$ convergence by the summed total derivative weights, and
the initial estimate for differences gives the all-order initial
continuity. This proves the theorem.
\end{proof}

\section{Local strip estimates and the first periodic strip}\label{st:sec}

We give the estimates used by the moving frames in the finite
construction. The geometry follows Silvestre \cite{Silvestre} and
Xu \cite[Sections~5--6]{Xu}. For each moving strip we need a
localized profile with a small residual and matching spatial
traces at the change of clock. The first strip is periodic in both
directions. Its graph equation will be solved exactly.

\subsection{Parameters and data}\label{st:data}
Fix $1<\alpha<2$ and $q=\alpha-1$. Take the profile from
Section~\ref{fs:sec} with $\varepsilon\le 1/10$. Choose the
profile bump and cutoff of Gevrey class two as in
Section~\ref{gb:sec}. Use $G$, $G_d$ and
$K_d=J\nabla G_d*$ from Section~\ref{nl:sec}. Here $d$ always denotes
the cutoff scale, distinct from the constant $d_\alpha$ in
\eqref{fs:kernels}. Let
\[
 L=l^{5/4},\qquad H=QH_p,\qquad 1\le H_p\le H\le Q^3,
 \qquad 0<T\le L^{40}.
\]
Use \eqref{ev:scales} and set
\begin{equation}\label{st:scales}
\begin{gathered}
 D=e^{(\alpha/100)\sqrt l},\qquad R_b=DQ^{1000},\qquad
 M_a=Q^{C_M},\\
 d=D^{1-q/20},\qquad
 \varepsilon_*=e^{-L^{1/15}},\qquad \rho_0=\lambda_f/16 .
\end{gathered}
\end{equation}
All estimates are for $l$ sufficiently large. Fix
$0<c_H\le1\le C_H$, $0<\tau\le1$, $0<\gamma\le1/16$,
$C_V\ge1$, $0<c_1\le1$, $0<c_0\le c_1/16$, $C_M,C_p\ge1$.
Take $\tau l^{40}/H_p\le T$. Constants in bounds below may depend
on these fixed numbers and on $\alpha$, the profile and the fixed
cutoffs, never on the input paths. Constants with derivative indices
may depend on the indices. For every fixed $a,b>0$,
\[
 L^a=o(Q^b),\qquad Q^a\varepsilon_*^b=o(1),\qquad
 Q^a(D^{-b}+d^{-b}+e^{-l^{1/10}})=o(\varepsilon_*^b),
 \qquad Q^ae^{al}=o(e^{bL}).
\]
The datum consists of the following four paths.
\begin{itemize}
\item[(H1)] $M(t)$ is continuous and trace free on $[0,T]$,
$|M|\le C_H H_p$ in the entrywise maximum norm. For $F'=MF$,
$F(0)=\mathrm{Id}$, put
\[
 g=|Fe_1|,\quad R=g(T),\quad e=Fe_1/g,\quad
 \chi=e\cdot Me,\quad b_*=e\cdot MJe+Je\cdot Me .
\]
Require $e^{c_Hl}\le R\le e^{C_Hl}$ and
$g(u)\le l g(t)$ for $0\le u\le t\le T$.
\item[(H2)] On $[T-\tau l^{40}/H_p,T]$ require
$c_HH_p l^{-39}\le\chi\le C_HH_p l^{-39}$,
$c_HH_p\le b_*\le C_HH_p$. On that interval $b_0$ is Lipschitz,
$|b_*-b_0|\le2e^{-l^{1/10}}$ and
$|b_0'|\le C_HH_p^2 l^{-78}$ almost everywhere.
\item[(H3)] On $\mathsf B=[-2R_b,2R_b]^2$ the odd divergence-free
field $V_0$ is continuous in time into $C^\infty(\mathsf B)$ and
\[
 |\partial^\beta V_0|\le C_V^{n+1}(n!)^2d^{-n}D^{-q/2},
 \qquad n=|\beta| .
\]
\item[(H4)] $\vartheta\in C([0,T];L^1(\mathbb R^2))$ is real
and even, with
\[
 \operatorname{supp}\vartheta(t)\subset
   \{|X|\le Q^{C_p},\ |Y|\le l^{-30}\},\qquad
 \|\vartheta(t)\|_1\le Q^{C_p} e^{-c_1L}.
\]
Support here is up to null sets at each time. Use $V_1=K_d\vartheta$
only on the separated bands $1/2\le|Y|\le3/2$.
\end{itemize}

Since $g'=\chi g$ and $l^{-1}\le g\le lR$, Lemma~\ref{ev:clock}
applies with $A_1=2010/\alpha$. Write
\[
 \lambda=\lambda_f R^2/g^2,\quad \nu=H(g/R)^\alpha,\quad
 s(t)=-\int_t^T\nu(u)\,du,\quad
 \mathcal A=\partial_t+(2\chi X+b_*Y)\partial_X .
\]
Let $t_0$ be the time given there, so $\lambda(t_0)=Q^{A_1}$,
and use $I,J$ as in \eqref{ev:scales}. The topology on the datum
is the product of uniform convergence of $M,b_0$ and uniform-in-time
convergence in the indicated spaces for $V_0,\vartheta$.

Here $M(t)$ is a matrix, distinct from the integer order $M$ in
the graph estimates. The scalar $A_1$ in the choice of clock
is also distinct from the periodic velocity gradient $A_1(t)$
below.

\begin{theorem}[One moving strip]\label{st:S}
For sufficiently large $l$ and each $w>0$ the data in (H1)--(H4)
admit an assignment $(M,b_0,V_0,\vartheta)\mapsto (W,q^0,A)$
with the following properties.
\begin{itemize}
\item[(S1)] $W$ is even in space, $0\le W\le1$, equal to one
for $|Y|\le.85$ and zero for $|Y|\ge1.15$. Its spatial derivatives
through order eight are jointly continuous on
$[0,T]\times\mathbb R^2$ and bounded by a constant independent
of $C_M$. Its time derivative through spatial order six is continuous
on each of $[0,t_0]$ and $[t_0,T]$, with separate one-sided values
at $t_0$. On each interval,
\begin{equation}\label{st:residual}
 \|\mathcal AW+(\nu K_dW+V_0+V_1)\cdot\nabla W\|_
              {C_b^8(\{|X|\le R_b\})}\le e^{-250M_a}.
\end{equation}
The products with the exterior fields are evaluated on the
separated bands and extended by zero.
\item[(S2)] The vertical drift satisfies
\[
 \int_0^T\sup_{X\in\mathbb R,\,|Y|\le.65}
             |\nu(K_dW)_2|\,dt\le L^{-37}\le\gamma/8 .
\]
\item[(S3)] $q^0\in C_c^\infty(\mathbb R^2)$ is even, between $0$
and $1$, supported in $|z_1|\le R_bw$, $|z_2|\le 5w/4$, and equal
to $1$ when $|z_1|\le R_bw/2$, $|z_2|\le3w/4$. It satisfies
\[
 |q^0(z)-W(0,z/w)|\le e^{-2M_a}\quad (|z_1|\le R_bw/2).
\]
For every integer $m\ge0$ there is $l(m)$ such that $w^i\|D^iq^0\|_\infty\le C_i$
for $i\le m$ and $l\ge l(m)$. At fixed scales all orders are bounded by
$w^i\|D^iq^0\|_\infty\le C_{i,L}$. Here $C_i$ may be taken independent
of all exterior constants, and $C_{i,L}$ depends only on $i,L,C_M$
and the fixed cutoffs.
\item[(S4)] $A(t)=D(K_dW)(t,0)$ is continuous and trace free. With
$\beta_0$ from \eqref{fs:shear}, for every $n$ and $s(t)\le s_e$,
\[
 \left|A(t)-\begin{pmatrix}0&\beta_0\\0&0\end{pmatrix}\right|
      \le C_n Q^{-n}.
\]
For $s=s(t)\in J$,
\begin{equation}\label{st:matrix}
\begin{gathered}
 c_A\le A_{12}\le C_A,\qquad |A_{11}|\le C_A r(s)+L^{-400},\\
 c_A r(s)-L^{-400}\le A_{21}\le C_A r(s)+L^{-400},\qquad
 |\partial_s A|\le C_A L^{-78}.
\end{gathered}
\end{equation}
The positive constants $c_A,C_A$ depend only on $\alpha$ and
the profile with the fixed cutoff, before the exterior constants
are chosen.
\item[(S5)] At fixed scales the assignment to $(q^0,A)$ is continuous
in $C^\infty(\mathbb R^2)\times C([0,T];\mathbb R^{2\times 2})$.
\end{itemize}
\end{theorem}

\begin{proof}
The construction and the estimates are proved below. Specifically,
Lemma~\ref{ep:field} prepares the two potentials, and
Corollary~\ref{ep:slow} gives a slow profile $W_b$ with $W_b(0)=b$.
The slow equation \eqref{ep:sloweq} uses all horizontal harmonics
on the lattice in \eqref{ep:lattice}. Theorem~\ref{pk:late}
localizes the perturbation of this profile and supplies the
trace for Theorem~\ref{ep:tail}. Corollary~\ref{ep:inner} then
gives (S1), (S2), (S4) and the matrix continuity in (S5).
In particular the equality at the joining time is an equality of
spatial traces. The estimates on each side suffice for
\eqref{st:residual}. Lemma~\ref{ep:glue} gives (S3) and the
continuity of $q^0$ in (S5), since the function $G^0$ there is
$W(0)$ for $|X|\le R_b/2$. The support statement
\eqref{ep:compact} and the stronger initial estimate
\eqref{ep:match} will also be used in the global comparison.
\end{proof}

\subsection{Two kernel calculations}

The function $J\nabla G_d$ need not be integrable even on a fixed
ball. We use two estimates uniform in $d\ge8$. For $f\in H^1(\mathbb R^2)$,
\begin{equation}\label{st:pv}
 \|K_df\|_2\le C\|f\|_2^{1-q}\|\nabla f\|_2^q,\qquad
 \left|\int f\,a\cdot K_df\right|
 \le C(\|a\|_\infty+\|\nabla a\|_\infty)\|f\|_2^2
\end{equation}
in the second of which $a$ is bounded Lipschitz and $f$ is real.
Indeed, $k_d=J\nabla G_d$ off zero is odd and
$|k_d(z)|\le C|z|^{-2-q}$. The integral over $|z|\le h$ uses
$f(\cdot-z)-f$ and has $L^2$ norm bounded by
$Ch^{1-q}\|\nabla f\|_2$. The outer integral is bounded by
$Ch^{-q}\|f\|_2$. Optimize in $h$ with zero cases by limits.
This also proves convergence of the symmetric truncations to $K_df$
by the integration by parts in Lemma~\ref{nl:level} and density.
For the second bound, on a symmetric truncation twice the integral
is the double integral with integrand
\[
 f(x)f(y)\big(a(x)-a(y)\big)\cdot k_d(x-y).
\]
Use the integrable majorant for the coefficient
$C\min(|x-y|,1)|x-y|^{-2-q}$ times the two indicated norms of
$a$. The same splitting at $h=1$ gives
$\|K_df\|_{C_b^i}\le C_i\|f\|_{C_b^{i+1}}$. These bounds distinguish
the two inequalities $q<1$ at zero and $q>0$ at infinity.
The $C_b^i$ estimate can also be used locally by taking the input
norm on the closed $d$-neighborhood in the maximum norm.

We give the second calculation also for observations translated
along the strip. It will determine the coefficient of the velocity
gradient in the comparison of trajectories.

\begin{lemma}[Gradient on the central line]\label{st:centerlemma}
Suppose $0\le W\le1$ on the plane is measurable, one on $|Y|\le.85$
and zero on $|Y|\ge1.15$. For $d\ge8$,
\begin{equation}\label{st:center}
 D(K_dW)(X,0)=D(K_db)(0)+\int_{\mathbb R^2}
    Dk_d(r',-Y')\big(W(X-r',Y')-b(Y')\big)\,dr'dY' .
\end{equation}
Only the upper right entry of $D(K_db)(0)$ can be nonzero,
and this entry is $\beta_0+O(d^{-1-\alpha})$. Also,
\[
 \sup_{|Y|\le.65}|(K_d W)_2(X,Y)|
       \le C\sup_{|X'-X|\le d,\,Y'}|W(X',Y')-b(Y')| .
\]
Assume further that $W$ is given for $|X'-X|\le d$ by
\eqref{nl:profile} with displacement $Z$ satisfying the hypotheses
of Lemma~\ref{nl:level} at a fixed time. Write $\|\cdot\|_{\rm loc}$
for the supremum over $(\lambda X',y)$ in this region, $y\in E$. Then
\begin{equation}\label{st:centralexp}
\begin{aligned}
 D(K_dW)(X,0)-D(K_db)(0)
    &=\int_{\mathbb R}\!\int_E p(y)Dk_d(r',-y)
                    Z(\lambda(X-r'),y)\,dy\,dr'\\
    &\quad+O(\|Z\|_{\rm loc}^2).
\end{aligned}
\end{equation}
In particular for $Z=rZ_1+Z_{\rm err}$ the lower left entry is
\begin{equation}\label{st:centralmode}
\begin{aligned}
 \partial_X(K_dW)_2(X,0)
    &=\beta_1(\lambda,d)r\cos(\lambda X)
                   +O(\|Z_{\rm err}\|_{\rm loc}+\|Z\|_{\rm loc}^2),\\
 \beta_1(\lambda,d)&=2\lambda^2\int_E
                p(y)G_{\lambda,d}(y)\operatorname{Re}e_+(y)\,dy,\\
 G_{\lambda,d}(y)&=\int_{\mathbb R}e^{-i\lambda r'}G_d(r',y)\,dr'.
\end{aligned}
\end{equation}
These identities apply with $d=\infty$ as well, with omitted
kernel errors zero. For $\lambda$ in a fixed compact subinterval
of $(0,\infty)$ containing $\lambda_f$,
\[
 \beta_1(\lambda,d)=2\lambda_f^2(G_{\lambda_f}*(p e_+))(0)
                    +O(d^{-q}+|\lambda-\lambda_f|).
\]
The leading term is real and bounded above and below by fixed
positive constants.
\end{lemma}

\begin{proof}
The base velocity is $(U_d(Y),0)$ with
$U_d(Y)=\int_{\mathbb R}\int_E G_d(r',Y-y)p(y)\,dy\,dr'$.
On $E$ the vertical cutoff is identically one. The error in
$U_d'(0)$ relative to \eqref{fs:shear} is bounded by the integral
of $C|r'|^{-2-\alpha}$ over $|r'|\ge d/2$. For the difference
$W-b$ subtract the velocities on the central plateau. Its support
is separated by at least $.20$ from $|Y|\le.65$, and the kernel
and its derivatives are uniformly integrable on this separated
set. This proves \eqref{st:center} and the vertical velocity
estimate, with all integrals interpreted as ordinary integrals.

For \eqref{st:centralexp} the difference of the two indicators
in \eqref{nl:profile} integrates $Dk_d(r',-Y')$ from $y$ to
$y+Z(\lambda(X-r'),y)$. The horizontal integral of the supremum
of $|D^2k_d|$ over all these vertical segments is bounded by
a fixed constant. The first-order expansion follows. In the
lower left entry integrate $\partial_{r'}^2 G_d$ by parts twice.
The resulting factor $-\lambda^2$ cancels the minus sign of
$Z_1$ in Section~\ref{nl:sec}. The imaginary part of $e_+$ is
even and $p$ is odd, so the sine coefficient vanishes. This
gives \eqref{st:centralmode}, also for the uncut kernel by decay.
For the last assertion the omitted tail in $G_{\lambda,d}$
is bounded by $Cd^{-q}$ on $E$ by absolute integration.
The heat formula \eqref{fs:kernels} gives a bounded
$\lambda$ derivative of $G_\lambda$ on this frequency and
distance range. Apply \eqref{fs:sign}.
\end{proof}

\subsection{The first strip on the torus}
Here $\lambda_f$ is the full-line root of \eqref{fs:lambda} and
$\rho_0=\lambda_f/16$. The order of the graph estimate in the
physical construction will be $M=5$.
We retain the full period correction in the graph equation to
admit all the fractional harmonics of the exterior data. Put
\begin{equation}\label{st:firstscales}
\begin{gathered}
 L=L_1,\qquad T=L^{40},\qquad s=t-T,\qquad
 d_0=\lceil4+2/(2-\alpha)\rceil,\qquad
 B_0=10(40d_0(5+1)+100),\\
 N_1=\lceil L^{(3B_0+500)/q}\rceil,\qquad
 \delta_1=\lambda_f/N_1,\qquad a_1=\delta_1^\alpha,\qquad
 \mathsf L=2\pi/\delta_1 .
\end{gathered}
\end{equation}
In particular $N_1\le L^{1+(3B_0+500)/q}$ and $r(s)\asymp r_0$.

For the next lemma only, one may more generally take
\eqref{nl:period} at \emph{any} fixed integer $M\ge2$, with
$B_0=10(40d_0(M+1)+100)$. Use its values of $N_1,\delta_1$
and $\mathsf L$, including in the support condition below.
Take $D_\pm=\{Y\in\mathbb C: |Y\mp1|\le1/4\}$ and let
$\mathcal D_{\rm ext}$ be their union with the real intervals
$1/2\le |Y|\le3/2$. Take a smooth even cutoff $\zeta(Y)$ supported
inside these real bands and equal to one on $.7\le|Y|\le1.3$.
Allow any real even $\vartheta\in C([0,T];L^1(\mathbb T^2))$ bounded by
$e^{-c_1L}$ in absolute value and supported in $|z_2|\le2\gamma\delta_1$
in the central period cell, up to null sets at each time.

\begin{lemma}[Periodic potential estimates]\label{st:periodic}
Let $G_{\mathbb T^2}$ be the zero-average Green function for
$\Lambda^{\alpha-2}$ with area convolution. Set
$G^{\rm per}(z)=\delta_1^\alpha G_{\mathbb T^2}(\delta_1z)$,
$d=\mathsf L/8$. For $|r|\le\mathsf L/2$, $|v|\le4$ and $\mathsf L$
sufficiently large,
\begin{equation}\label{st:perdiff}
 |\partial_r^i\partial_v^j(G^{\rm per}-G_d)(r,v)|
       \le C_i C^j j!\,\mathsf L^{-\alpha-i-j}.
\end{equation}
At the origin the difference is given its smooth extension.
The kernel bound applies to every sufficiently large period.
For the exterior estimate take any fixed $M\ge2$ and
the corresponding period of \eqref{nl:period}. Use period-$\mathsf L$
convolution to form
\[
 \Psi_1=\delta_1^{-\alpha}G^{\rm per}*
                 [\vartheta(t,\delta_1\,\cdot)] .
\]
Write its horizontal Fourier coefficients with basis
$e^{i\lambda_f kX}$, $k\in N_1^{-1}\mathbb Z$. They extend
holomorphically to a neighborhood of $\mathcal D_{\rm ext}$ in the vertical
variable. For every fixed $m$ and sufficiently large $L$,
\begin{equation}\label{st:perfield}
 \sum_{k\in N_1^{-1}\mathbb Z}(1+|k|)^m e^{\rho_0|k|}
 \sup_{\substack{t\in[0,T]\\Y\in\mathcal D_{\rm ext}}}\big(|\widehat\Psi_1(t,k,Y)|
             +|\partial_Y\widehat\Psi_1(t,k,Y)|\big)
 \le e^{-c_1L/2}.
\end{equation}
The transform depends continuously on $\vartheta$ in these norms
at fixed scales.
\end{lemma}
\begin{proof}
For clarity, on a torus of unit period the kernel is given by
\[
 \frac1{\Gamma(1-\alpha/2)}
 \int_0^\infty t^{-\alpha/2}\bigl(H_t(z)-1\bigr)\,dt ,
 \qquad
 H_t(z)=\sum_{n\in\mathbb Z^2}(4\pi t)^{-1}
                     e^{-|z+n|^2/(4t)} .
\]
Indeed the small-time integral converges in $L^1$ and the large-time
part converges smoothly by the Fourier expansion of $H_t$ with
frequencies $2\pi n$ and coefficients $e^{-4\pi^2t|n|^2}$.
Taking Fourier coefficients gives the claimed multiplier. The
term $n=0$ integrated for all times is $G$. Near zero the
difference from $G$ is analytic, since the noncentral images at
$t\le1$ converge normally with exponential decay in $1/t$ on a fixed
complex ball, and the large-time heat difference and the removed
Gaussian tail converge normally there. Off the lattice, the same
argument gives analyticity without subtracting $G$. Complex squares
in these continuations are sums of squares without conjugation.

Scaling to period $\mathsf L$ multiplies by $\mathsf L^{-\alpha}$
and replaces the argument by $z/\mathsf L$. In the central cell
the difference from $G$ has a uniformly bounded holomorphic
extension in the scaled variables to a fixed neighborhood, by
the preceding compactness argument. For the cutoff difference
the vertical cutoff is identically one on the required real
interval, and the remaining horizontal cutoff changes only away
from the singularity. Consequently the unit-scale difference from
the cutoff kernel has a common vertical complex neighborhood,
with bounded horizontal derivatives of each fixed order there.
Cauchy's formula now gives \eqref{st:perdiff}.

For $|Y'|\le2\gamma$, $Y$ near $\mathcal D_{\rm ext}$ and
$|\operatorname{Im}X|\le1/8$, the real part of
$(X-X')^2+(Y-Y')^2$ is bounded below by a fixed positive number
for real $X'$. Choosing a central real horizontal difference in
a period, the bound on the difference from $G$ above shows that
$G^{\rm per}(X-X',Y-Y')$ is holomorphic there with bound $C$.
At the seam the extensions agree by periodicity. The source in the
scaled cell has $L^1$ norm at most $4\gamma\mathsf L e^{-c_1L}$.
Shifting the horizontal contour by
$-i\operatorname{sgn}(k)/8$ and using Cauchy's estimate in $Y$
bounds each summand before its weight by
$C\delta_1^{-\alpha}\mathsf L e^{-c_1L}e^{-\lambda_f|k|/8}$.
The zero mode obeys the same estimate without a shift.
After weighting, summation costs $O_m(N_1)$ by comparison
with the integral of $(1+u)^m e^{-cu}$ on $u\ge0$, since
$\lambda_f$ stays bounded below by a positive constant.
The net prefactor is
$O_m(\delta_1^{-\alpha}\mathsf L N_1)=O_m(N_1^{2+\alpha})$.
For every fixed $M$ the exponent $(3B_0+500)/q$ in the definition
of $N_1$ is fixed independently of $L$. Thus this prefactor is
at most $e^{c_1 L/2}$ for sufficiently large $L$, with a threshold
allowed to depend on $M,m,\alpha,c_1$. This proves
\eqref{st:perfield} for each of the asserted periods.
For a difference replace the source bound
by $\delta_1^{-2}\sup_t\|\vartheta(t)-\vartheta'(t)\|_1$.
This gives the continuity assertion, including time continuity.
\end{proof}

\begin{theorem}[First strip]\label{st:S1}
For the scales in \eqref{st:firstscales} and the preceding
exterior data at $M=5$, every sufficiently large $L$ admits
an assignment $\vartheta\mapsto W_1$ as follows.
It is $C^1$ in space and time and smooth in space, even, between
zero and one, equal to one on $|z_2|\le.85\delta_1$ and zero for
$1.15\delta_1\le |z_2|\le\pi$. With
$\mathcal U=J\nabla\Lambda^{\alpha-2}$,
\[
 \partial_t W_1+(a_1\mathcal U W_1+\mathcal U\vartheta)
                      \cdot\nabla W_1=0 .
\]
Here the product with $\mathcal U\vartheta$ is evaluated on the
transition bands and extended by zero. Moreover
\[
 \int_0^T\sup_{|z_2|\le.65\delta_1}|(a_1\mathcal UW_1)_2|\,dt
 \le\gamma\delta_1/8,\qquad
 \delta_1^i\|D^iW_1\|_\infty\le C\quad(0\le i\le 5).
\]
For every $i$, $\|D^i W_1(0)\|_\infty\le C_{i,L}$ independently of
the input. The matrix $A_1=a_1D(\mathcal U W_1)(t,0)$ is trace
free and satisfies \eqref{st:matrix} throughout $[-T,0]$ with
the additive errors removed. The assignment to $(W_1(0),A_1)$
is continuous in $C^\infty(\mathbb T^2)\times C([0,T];\mathbb R^{2\times2})$.
\end{theorem}

\begin{proof}
Write $z=\delta_1(X,Y)$, $W(t,X,Y)=W_1(t,z)$.
The equation in these coordinates is transport by
$K^{\rm per}W+J\nabla\Psi_1$, where
$K^{\rm per}=J\nabla G^{\rm per}*$. Indeed changing variables in
the area convolution gives
\[
 a_1\mathcal U W_1(\delta_1\,\cdot)=\delta_1 K^{\rm per}W,
 \qquad
 \mathcal U\vartheta(\delta_1\,\cdot)=\delta_1 J\nabla\Psi_1
\]
on the transition bands. Apply Theorem~\ref{nl:first} with total
order $5$ and the estimates of Lemma~\ref{st:periodic}. Here
$\lambda_f\mathsf L=2\pi N_1$, so the graph is periodic in $X$
with period $\mathsf L$. In the correction to $Z^\circ$ the omitted potential
$E^\circ$ enters with a plus sign by \eqref{nl:truncated}. Projection
onto nonzero frequencies is applied after evaluation of the full
potentials on the graphs. It has no effect on their horizontal
derivative. Every nonzero frequency participates, so
\eqref{nl:pergraph} and the periodic form of Lemma~\ref{nl:level}
with $\chi=b_*=0$ and $\nu=1$ give the stated scalar equation
without a residual. We obtain a $C^1$ profile bounded in $C_b^5$
in scaled space. Its graph satisfies
\[
 \|Z(t-T,\lambda_f X,y)-r(t-T)Z_1(\lambda_f X,y)\|_{C_b^2(X,y)}
      \le C L^{-75} r_0 .
\]
In particular the range, symmetry, plateau, support and all five
derivative bounds hold, since the graph displacement has size
at most $1/32$ and the transition intervals have half-width
$\varepsilon\le1/10$.

At $s=-T$ the polynomial $Z^\circ$ is bounded in every fixed
$C^m$ by $C_m r_0$ by \eqref{nl:carriertrace}. For the selected
correction, written here as $z_{\rm c}$, Theorem~\ref{ev:linear}
gives for all integers $a,m\ge0$,
\[
 \sum_k (1+|k|)^a\|\widehat z_{\rm c}(-T,k)\|_{C^m(E)}
       \le C_{a,m}r_0L^5\|z_{\rm c}\|_{\mathcal Z}
       \le C_{a,m}r_0L^{5-B_0}.
\]
The initial support lies in $|k|\le7/2$, and the energy weight
is at least $L^{-5}$. No factor depending on the lattice spacing
is needed. The same bounds on differences give continuity at
every order by Lemma~\ref{ev:cont} and the contraction of
Theorem~\ref{nl:first}. Lemma~\ref{nl:level} and
\eqref{nl:profilediff} transfer these bounds and continuity
to the initial profile. Each physical derivative costs $\delta_1^{-1}$.

We justify persistence of spatial smoothness, since the exterior
datum was only assumed to be continuous in $L^1$. In the scaled
cell take $\mathcal E=J\nabla(\zeta\Psi_1)$ with the fixed
cutoff above, extending $\zeta\Psi_1$ by zero off the bands and
then periodically. This divergence-free field is smooth in space
with time-continuous derivatives of every order by the separated
kernel estimates in Lemma~\ref{st:periodic}. It agrees with the
prescribed exterior velocity on $\operatorname{supp}\nabla W$.
For this paragraph all constants may depend on the fixed period
and interval. Let $P_n$ be the orthogonal Fourier cutoff to
frequencies of length $\le n$, $n\ge1$, and solve
\[
 \partial_t w_n+P_n\big((K^{\rm per}w_n+\mathcal E)\cdot\nabla w_n\big)=0,
 \qquad w_n(0)=P_n W(0).
\]
These finite systems exist throughout $[0,T]$ by conservation of
their $L^2$ norms. Put $v_n=P_n W$. Its error in the projected
equation is
\[
 -P_n\big((K^{\rm per}W+\mathcal E)\cdot\nabla(W-v_n)
                   +K^{\rm per}(W-v_n)\cdot\nabla v_n\big).
\]
This is $O(n^{-4})$ in $L^2$, because
$\|(1-P_n)W\|_{H^1}\le C n^{-4}\|W\|_{H^5}$,
$K^{\rm per}:H^1\to L^2$ is bounded and the known first derivatives
and velocities are uniformly bounded. For $e_n=w_n-v_n$ the
transport term with velocity $K^{\rm per}w_n+\mathcal E$ is skew
in the energy integral, since $P_n e_n=e_n$. The remaining term
has the form $\int e_n\nabla v_n\cdot K^{\rm per}e_n$ and uses
the second inequality of \eqref{st:pv} with $a=\nabla v_n$.
Its periodic version follows by adding the smooth kernel away
from the central singularity, using \eqref{st:perdiff} locally.
The $C^2$ bound on $P_nW$ follows from its $H^4$ bound. Gronwall gives
$\|w_n-P_nW\|_2\le C n^{-4}$, hence $\|w_n\|_{H^4}\le C$ by
the Fourier support.

For any integer $m\ge5$, differentiation and the same top-order
commutator estimate give
\[
 \frac{d}{dt}\|w_n\|_{H^m}^2
 \le C_m(1+\|w_n\|_{H^4})\|w_n\|_{H^m}^2
\]
using the equivalent sum of squared derivative norms.
Indeed when $1\le i\le m-1$ derivatives hit $K^{\rm per}w_n$
in an order-$m$ product, the Fourier factors for the two inputs
at $a,b$ obey
\[
 |a|^{i+q}|b|^{m-i+1}
 \le C\big(\langle a\rangle^2\langle b\rangle^m
       +\langle a\rangle^m\langle b\rangle^2\big)
\]
by splitting at $|a|=|b|$, with
$\langle a\rangle=(1+|a|^2)^{1/2}$.
The same bound covers all lower orders with intermediate splits.
Young's inequality and
$\sum_a\langle a\rangle^2|\widehat w_n(a)|
 \le C\|w_n\|_{H^4}$ prove the estimate.
Terms from $\mathcal E$ have bounded coefficients at each fixed order.
Thus all orders are bounded uniformly in $n$ by the smooth initial
trace. Passing to the $L^2$ limit and interpolating proves continuity
in every spatial Sobolev norm for $W$.

For the velocity and matrix estimates extend $W$ periodically in
$X$ and by zero off the central cell in $Y$ when evaluating the
plane kernel. Replacing $G^{\rm per}$ by $G_d$ for $|Y|\le1.15$
costs $O(\mathsf L^{-\alpha})$ in the velocity and its first
derivatives by \eqref{st:perdiff}. Indeed the integration range
has horizontal length $\mathsf L$ and bounded vertical height.
This error is $o(L^{-75}r_0)$ by \eqref{st:firstscales}.
Apply Lemma~\ref{st:centerlemma} with $\lambda=\lambda_f$.
We obtain
\[
 \begin{gathered}
 (K^{\rm per}W)_2=O(r_0)\quad(|Y|\le.65),\qquad
 (A_1)_{12}=\beta_0+O(r_0),\qquad \\
 (A_1)_{11}=O(r_0),\qquad
 (A_1)_{21}=\beta_1(\lambda_f,d)r+O(L^{-75}r_0+r_0^2).
 \end{gathered}
\]
Here the derivative at the origin is unchanged by the rescaling.
Also $(A_1)_{22}=-(A_1)_{11}$ by the divergence identity.
Since $r\asymp r_0$, \eqref{fs:sign} gives the asserted positive
lower bound on $(A_1)_{21}/r$. Using $Tr_0=L^{-38}$ and the
factor $\delta_1$ in the physical velocity proves the integral
bound. The graph bounds imply
$|\partial_X W|\le C r_0$, $|\partial_YW|\le C$ and
$\|W-b\|_{C_b^1}\le C r_0$ on the central cell.
Indeed use \eqref{nl:profilediff} with the zero graph.
The $C_b^1$ to $C_b^0$ bound for $K_d$ following \eqref{st:pv},
\eqref{st:perfield} and the smooth periodic correction bound
the vertical velocity by $Cr_0$ on the support of the gradient,
while the horizontal velocity is bounded. Thus
$|\partial_t W|\le C r_0$. At the origin the derivative kernel is
integrable off the plateau with uniformly bounded integral, and
differentiation there gives $|\partial_t A_1|\le C r_0$.
Take common $c_A,C_A$ by decreasing the lower and increasing the
upper constant in the two theorems.

Graph continuity gives uniform convergence of profiles at fixed
scales and smooth convergence of their initial values as shown
above. The derivative of the kernel on the complement of the
plateau gives uniform matrix convergence by \eqref{st:center}
and the smooth periodic correction.
\end{proof}

\section{Exterior fields on a common horizontal lattice}\label{ep:sec}

We use a circle in the graph coordinate $x=\lambda X$ to prepare
the exterior fields and the slow profile. The localized perturbation
will occupy only a small part of the central cell. On returning to
the plane we use one copy of that perturbation and retain the periodic
extension of the slow profile.

\subsection{Data and length scales}\label{ep:data}
Use (H1)--(H4), $L,l,Q,D,R_b,M_a,\varepsilon_*,t_0,\rho_0$ and
$\lambda,\nu,\mathcal A$ of Section~\ref{st:data}. Take
$q=\alpha-1$, $\beta=2-\alpha$, and use the Gevrey class two
cutoff $\varrho$ in $G_d$. The kernel scale $d$ in (H3) and the
radii for the packet are
\begin{equation}\label{ep:scales}
 \begin{gathered}
 d=D^{1-q/20},\qquad R_-=D^{1-q/25},\qquad
 \Delta=D^{1-q/30},\\
 R_+=D^{1-q/40},\qquad R_{\rm out}=D^{1-q/60}.
 \end{gathered}
\end{equation}
The ratios of successive radii in $d,R_-,\Delta,R_+,R_{\rm out},D$
dominate every fixed power of $Q$. For the young scalar in (H4) put
\[
 \Psi_1=G_d*\vartheta,\qquad V_1=J\nabla\Psi_1=K_d\vartheta
        \quad \text{on }\mathcal B=\{1/2\le |Y|\le3/2\}.
\]
Products of these fields with functions supported inside the bands
are extended by zero. Fix an even smooth cutoff $0\le\zeta(Y)\le1$
supported inside $\mathcal B$ and equal to one on
$.7\le|Y|\le1.3$. Use $D_\pm=\{|Y\mp1|\le1/4\}$ in the complex
plane and let $\mathcal D_{\rm ext}$ be their union with the two real
intervals $1/2\le|Y|\le3/2$.

Set
\begin{equation}\label{ep:lattice}
 B_x=\left\lceil e^{(4C_H+20)l}\right\rceil,\qquad
 \mathcal L=B_x^{-1}\mathbb Z,\qquad
 K=M_a^2,\qquad m_K(k)=\min(|k|,K).
\end{equation}
We use Fourier series $\sum_{k\in\mathcal L}\widehat F(k)e^{ikx}$
on the circle of length $2\pi B_x$. For a plane function of compact
horizontal support we first sum its translates of period
$2\pi B_x/\lambda$ in $X$ and then express it in $x=\lambda X$.
Its coefficients are
\begin{equation}\label{ep:sample}
 \mathfrak c_t(f;k)=\frac{\lambda(t)}{2\pi B_x}
        \int_{\mathbb R}e^{-i\lambda(t)kX}f(t,X)\,dX .
\end{equation}
The notation suppresses any vertical argument. Let
$E_1(t,x,Y)$ denote the periodization of $\Psi_1$ in this convention.
By (H1) and $\lambda=\lambda_f R^2/g^2$,
\[
 \lambda_f/l^2\le\lambda\le e^{(2C_H+1)l},\qquad
 B_x/\lambda\gg R_b .
\]
The statements below concerning physical norms use $(X,Y)$.
All fixed-order estimates hold for $l$ above a threshold depending
on the order, uniformly in the data at the indicated scales.

\begin{lemma}[Prepared potentials]\label{ep:field}
There is a real even stream function $\Psi_0^\sharp$, periodic
in $X$ with period $2\pi B_x/\lambda$, polynomial in $Y$, such
that $V_0^\sharp=J\nabla\Psi_0^\sharp$ satisfies
\begin{equation}\label{ep:v0}
 \|V_0^\sharp-V_0\|_{C^m(|X|\le R_b,\,|Y|\le3/2)}
                         \le e^{-50000M_a}.
\end{equation}
Put $E_0(t,x,Y)=\Psi_0^\sharp(t,x/\lambda,Y)$.
Its coefficients vanish for $|\lambda k|>2\Xi$,
$\Xi=C_\Xi M_a^2/d$, and satisfy
\begin{equation}\label{ep:field0}
 \sum_{k\in\mathcal L}\sup_{0\le t\le T,\, |Y|\le2}
    \left(|\lambda k\widehat E_0(t,k,Y)|
               +|\partial_Y\widehat E_0(t,k,Y)|\right)
                       \le Q^C D^{-2q/5}.
\end{equation}
The supremum in $Y$ is on the complex disc. The potential used
for the young scalar on the plane is the exact one,
\begin{align}
 \Psi_1^\sharp=\Psi_1,\qquad V_1^\sharp=V_1
                    &\quad\text{on }\mathcal B,\label{ep:v1}\\
 \Psi_1=0,\qquad V_1=0
                    &\quad\text{on }\mathcal B\cap\{|X|\ge R_-\}.
                                                    \label{ep:v1tail}
\end{align}
The coefficients of $E_1$ are holomorphic near $\mathcal D_{\rm ext}$.
For every fixed $m\ge0$ one has
\begin{equation}\label{ep:field1}
 \sum_{k\in\mathcal L}(1+|k|)^m e^{\rho_0 m_K(k)}
 \sup_{\substack{t_0\le t\le T\\Y\in\mathcal D_{\rm ext}}}\nu^{-1}
  \sum_{i=0}^m|\partial_Y^i\widehat E_1(t,k,Y)|
                         \le e^{-c_1L/2}.
\end{equation}
For the physical fields at all times,
\begin{equation}\label{ep:physical}
 \|\zeta V_0^\sharp\|_{C_b^m}\le Q^C D^{-2q/5},\qquad
 \|\zeta V_1\|_{C_b^m\cap H^m}\le C_m Q^{C_p} e^{-c_1L}.
\end{equation}
At fixed scales the coefficient paths depend continuously on the
data in the indicated sums, also after changing to $s$ on the late
interval and extending to the left by the values at $s_0$.
The physical fields in \eqref{ep:physical} depend continuously on the
data in local uniform convergence with their spatial derivatives.
\end{lemma}

\begin{proof}
Form a primitive of $V_{0,2}\,dX-V_{0,1}\,dY$ by integration
from zero on radii. It is even by oddness of $V_0$ and has the
prescribed gradient by the divergence condition. Multiply by an
even Gevrey class two cutoff in $X/R_b$ equal to one on
$[-5/4,5/4]$ and zero outside $(-7/4,7/4)$.
The resulting function $\widetilde\Psi$ satisfies
\[
 |\partial^\gamma\widetilde\Psi|
       \le C^{n+1}(n!)^2 R_bD^{-q/2} d^{-n},
 \qquad n=|\gamma|,\quad |Y|\le2,
\]
by (H3), $d\le R_b$ and the product rule.
Take $N=\lceil10^5M_a\rceil$ and
$g_j=\partial_Y^j\widetilde\Psi(\cdot,0)$. Let $P_\Xi$ be real,
smooth, even, supported on $[-2\Xi,2\Xi]$, equal to one on
$[-\Xi,\Xi]$ and between zero and one. Use
\[
 \widehat E_0(t,k,Y)=P_\Xi(\lambda k)
       \sum_{j=0}^{N}\frac{Y^j}{j!}\mathfrak c_t(g_j;k).
\]
At real $Y$ this series represents a real even function of $(x,Y)$.
The unfiltered series represents the periodization of the vertical
Taylor polynomial, which in $|X|\le R_b$ agrees with that
polynomial. Set $a=4CN^2/d$. Fix $C_\Xi$ so
$a\le e^{-2}\Xi$ and take $l$ large so $\Xi\le1$.
For derivatives of the Taylor remainder with $i$ horizontal and
$j$ vertical derivatives and $i+j\le m+1$, the bound is
\[
 C R_bD^{-q/2}a^{N+1+i}(3/2)^{N+1-j}/(N+1-j)! ,
\]
since the highest derivative used is
$\partial_X^i\partial_Y^{N+1}\widetilde\Psi$ of order at most $2N$.
For $0\le j\le N$ and $\xi=\lambda k\ne0$, integration by parts
$N$ times gives
\[
 |\mathfrak c_t(g_j;k)|\le
       C\frac{\lambda}{B_x}R_b^2D^{-q/2}a^j(a/|\xi|)^N.
\]
The step of the frequency lattice in $\xi$ is $\lambda/B_x\ll\Xi$.
For fixed $b\ge0$, $N>b+2$, the decreasing summand gives
\[
 \frac{\lambda}{B_x}\sum_{|\lambda k|\ge\Xi}
  (1+|\lambda k|)^b(a/|\lambda k|)^N\le C_b e^{-2N}.
\]
Indeed the endpoint term is bounded by $C_b(\lambda/B_x)e^{-2N}$,
and the integral after setting $|\xi|=\Xi v$ is at most
$C_b\Xi e^{-2N}\int_1^\infty v^{b-N}\,dv$.
Apply this estimate with $b=m+1$ and sum the differentiated
Taylor weights, using $\sum_{h\ge j} a^h(3/2)^{h-j}/(h-j)!\le e^2$.
The resulting error is bounded by $C_m R_b^2 e^{-2N}$.
This and the Taylor bound prove \eqref{ep:v0} since
$\log R_b=o(M_a)$.

For \eqref{ep:field0} integrate by parts once on the horizontal
derivative. Each gradient coefficient on $|Y|\le2$ is bounded by
\[
 C(\lambda/B_x) R_b^2 D^{-q/2} a
                      \mathbf1_{\{|\lambda k|\le2\Xi\}},
\]
using $|\partial_X g_j|+|g_{j+1}|\le C R_bD^{-q/2} a^{j+1}$
and summing the Taylor weights. Write $\lambda_{\min}$ and
$\lambda_{\max}$ for the extreme values over time. Including
the zero coefficient separately gives
\[
 \sum_{k\in\mathcal L}\sup_t\frac{\lambda}{B_x}
                 \mathbf1_{\{|\lambda k|\le2\Xi\}}
 \le\frac{\lambda_{\max}}{B_x}
       +4\Xi\left(1+\log(2+2\Xi B_x/\lambda_{\min})\right)
 \le C(1+l)\Xi .
\]
Here the nonzero coefficients use $\lambda\le2\Xi/|k|$.
The combined bound is
$Q^C(R_b/d)^2D^{-q/2}\le Q^{C'}D^{-2q/5}$. Higher fixed
derivatives on the real bands follow by $2\Xi\le2$ and Cauchy's
estimate, proving the first part of \eqref{ep:physical}.

The support of $\Psi_1$ on the bands lies in
$|X|\le d+Q^{C_p}<R_-$, proving \eqref{ep:v1tail}. Separation
from the source gives the second estimate of \eqref{ep:physical}
directly. Indeed all fixed derivatives of the kernel on
$|Y-Y'|\ge1/3$ are bounded in $L^\infty\cap L^2$ uniformly for
$d\ge8$ by the power law and the cutoff bounds. Use the $L^1$
bound on $\vartheta$ and Young's inequality. This argument gives
the same pointwise derivative bounds also for $|Y|\ge1/2$
without the upper restriction on $|Y|$.

To estimate $\widehat E_1$, use \eqref{ep:sample} with $f=\Psi_1$.
For $|Y'|\le l^{-30}$ replace the vertical cutoff by its constant
value one when continuing $Y$ to a fixed complex neighborhood of
$\mathcal D_{\rm ext}$. There $\operatorname{Re}((Y-Y')^2)>1/10$ for large
$l$. The horizontal Fourier integral of $G(\cdot,Y-Y')$ is
bounded by $C_i e^{-|\xi|/8}$ also after $i$ vertical derivatives.
Indeed shift the horizontal contour by
$-i\operatorname{sgn}(\xi)/8$ and use the integrable majorant
$C(1+|\operatorname{Re}X|)^{-\alpha}$ and Cauchy's estimate in $Y$.
For the removed horizontal tail,
\begin{equation}\label{ep:gev}
 \left|\partial_Y^i
 \int_{\mathbb R}e^{-i\xi r}
       (1-\varrho(r/d))G(r,Y-Y')\,dr\right|
       \le C_i d^{1-\alpha}e^{-c\sqrt{d|\xi|}} .
\end{equation}
To see this put $r=du$. Apart from $d^{-\alpha}$ the function
of $u$ is $(1-\varrho(u))c_\alpha
(u^2+((Y-Y')/d)^2)^{-\alpha/2}$.
After $n$ derivatives in $u$ and $i$ in $Y$ its $L^1(du)$ norm
is at most $C_i C^{n+1}(n!)^2$. Indeed use the cutoff bounds
and Cauchy's estimate on discs of radius $c|u|$ in $u$ when
$|u|\ge1/2$. At infinity the resulting majorant is
$C_i C^{n+1}n!|u|^{-\alpha-n}$. Integration by parts with
$n=\lfloor c'\sqrt{d|\xi|}\rfloor$ for small $c'$ proves
\eqref{ep:gev}, including the trivial estimate for $n=0$.
Consequently
\[
 |\partial_Y^i\widehat E_1(t,k,Y)|
 \le C_i\frac{\lambda}{B_x}\|\vartheta(t)\|_1
       \big(e^{-|\lambda k|/8}+e^{-c\sqrt{d|\lambda k|}}\big).
\]
For $t\ge t_0$, $\lambda\ge\lambda_f$ and
\[
 \rho_0m_K(k)\le|\lambda k|/16,\qquad
 \rho_0m_K(k)\le(c/2)\sqrt{d|\lambda k|}.
\]
For the latter use $m_K(k)\le\sqrt{K|k|}$ and $K/d\to0$.
The exponentials with halved rates and $\lambda_f$ in place
of $\lambda$ have sums against $(1+|k|)^m$ bounded by
$C_m B_x$, by counting the lattice points in each unit interval.
Since $\lambda+\nu^{-1}\le Q^C$ on this interval this proves
\eqref{ep:field1}, including the term $k=0$.

At fixed scales each coefficient is continuous in time and data
by its integral formula, using the $L^1$ topology for $\vartheta$
and finitely many derivatives for $V_0$. For \eqref{ep:field0}
only a common finite set of frequencies occurs. For
\eqref{ep:field1} the preceding summable majorant is uniform.
The clocks vary continuously by the fundamental matrix equation,
strict crossing of $\lambda=Q^{A_1}$ and the positive lower bound
on $\nu$ at each fixed scale. This proves the stated continuity,
including at the moving left endpoint. Returning from $x$ to $X$
gives local uniform convergence. For the one physical copy of
$V_1$ one can also use the separated kernel estimate directly.
\end{proof}

\begin{corollary}[Slow profile]\label{ep:slow}
The data of Lemma~\ref{ep:field} give the graph $f_b$ of
Lemma~\ref{nl:slow} on $\mathcal L$, with \eqref{nl:bslow}
at every fixed pair of orders for $l$ sufficiently large.
Its profile $W_b$ on the plane is real, even, $W_b(0)=b$, and
satisfies
\begin{equation}\label{ep:sloweq}
 \mathcal A W_b+(\nu K_dW_b+\zeta V_0^\sharp)\cdot\nabla W_b=0,
 \qquad \|W_b-b\|_{C_b^m}\le\varepsilon_*^2 .
\end{equation}
It equals one on $|Y|\le.86$ and zero on $|Y|\ge1.14$.
At fixed scales it depends continuously on the data locally in
space, uniformly in time, with the indicated derivatives.
\end{corollary}
\begin{proof}
In Lemma~\ref{nl:slow} use the full exponential weight at radius
$(2-t/T)\rho_b(t)$, with $\rho_b=Q^{-2C_M-1}d\bar\lambda$,
$\bar\lambda(t)=\min_{0\le s\le t}\lambda(s)$.
On the frequencies of $E_0$ this radius times $|k|$ is at most
$4C_\Xi/Q$. The integrated value at zero costs
$Q^C D^{-2q/5}$ by \eqref{ep:field0}. The Lipschitz bound
is $Q^C/d$ by \eqref{nl:duhamel}. Both are $o(\varepsilon_*^n)$
for every fixed $n$. The slow construction therefore applies on
the common lattice, with no projection of its frequencies.
Use Lemma~\ref{nl:level} on the periodic extension. The graph
displacement has size at most $1/32$ and $\varepsilon\le1/10$,
so $\zeta=1$ on the support of the gradient. This proves
\eqref{ep:sloweq} and the margins.
\end{proof}

\section{A late wave packet with compact support}\label{pk:sec}

We localize the perturbation of the slow graph. Its equation uses the
actual potential of the younger strips on the transition bands.
Only finitely many horizontal frequencies require a moving linear
selection. The nonlinear products retain the full Fourier lattice.
We keep the high frequencies omitted by the selection in a separate
physical error estimate. In particular no spatial decay of the
selected inverse is required.

Use Lemma~\ref{ev:clock}, the exterior data of
Section~\ref{ep:data} and $0<c_0\le c_1/16$. With $q=\alpha-1$ and $C_M\ge1$ fixed put
\begin{equation}\label{pk:scales}
\begin{gathered}
 M=14,\quad M_a=Q^{C_M},\quad D=e^{(\alpha/100)\sqrt l},\quad
 d=D^{1-q/20},\quad \Delta=D^{1-q/30},\\
 R_-=D^{1-q/25},\qquad R_+=D^{1-q/40},\qquad
 N=\lceil10^5 M_a\rceil,\qquad K=M_a^2,\\
 B_x=\lceil e^{(4C_H+20)l}\rceil,\qquad
 \mathcal L=B_x^{-1}\mathbb Z,\qquad
 \rho_0=\lambda_f/16,\qquad m_K(k)=\min(|k|,K).
\end{gathered}
\end{equation}
Each successive ratio among $d,R_-,\Delta,R_+,B_x$ dominates every
fixed power of $Q$. The circle of length $2\pi B_x$ is in the
variable $x=\lambda X$. Use counting measure on $\mathcal L$.
The integer frequencies belong to this lattice. All Fourier
multipliers of \eqref{nl:linear} use the full horizontal kernel
acting on periodic inputs.

Write $\epsilon=\varepsilon_*=e^{-L^{1/15}}$,
$\widehat B=b_*/\nu$, $E_0(t,x,Y)=\Psi_0^\sharp(t,x/\lambda,Y)$.
Use the slow graph $f_b$ of Corollary~\ref{ep:slow}, with the
uncapped \eqref{nl:bslow} through order $M+1$. On the plane let
$\Psi_1=G_d*\vartheta$ on the transition bands. For the calculation
on the circle let $E_1$ be the periodization of
$\Psi_1(t,x/\lambda,Y)$ in $x$. We use
\begin{equation}\label{pk:field}
\begin{aligned}
 \sum_{k\in\mathcal L} P(k)^{M+1}e^{\rho_0m_K(k)}
 \sup_{\substack{s_0\le s\le0\\Y\in D_+\cup D_-}}
       \nu^{-1}|\widehat E_1(s,k,Y)|&\le e^{-c_1L/2},\\
 \operatorname{supp}_x E_1(s,\cdot,Y)&\subset
             \{|x|\le\Delta/8\}\quad\text{in the central cell}.
\end{aligned}
\end{equation}
Here $D_\pm$ are the discs of radius $1/4$ about $\pm1$.
The coefficient bound is \eqref{ep:field1} with $m=M+1$.
The support assertion follows from
$\lambda(d+Q^{C_p})\le\Delta/8$ on this clock.

\begin{theorem}[Compact late packet]\label{pk:late}
For sufficiently large $l$ there is a real odd graph $Z(s,x,y)$
on the plane for $s_0\le s\le0$. In the norm of \eqref{nl:order},
\begin{equation}\label{pk:graph}
\begin{aligned}
 |Z|_{M,*}&\le\epsilon^2 &&(s\in I),\\
 |Z|_{M,*}&\le C(r+\epsilon^2),\qquad
 |\partial_s Z|_{M-1,*}\le C r_0 &&(s\in J),\\
 |Z-rZ_1|_{M,*;\,|x|\le\lambda R_-}
       &\le L^{-75}r+\epsilon^2 &&(s\in J).
\end{aligned}
\end{equation}
The profiles $W_\ell,W_b$ of $Z,f_b$ by \eqref{nl:profile} are
even, in $[0,1]$, one for $|Y|\le3/4$ and zero for $|Y|\ge5/4$.
Their spatial derivatives through order twelve and their time
derivatives through spatial order ten are continuous. Their
spatial $C_b^{12}$ norms have a bound independent of $C_M$,
allowing the threshold for $l$ to depend on $C_M$. Uniformly,
\begin{align}
 \|W_\ell-W_b\|_{C_b^{12}(|X|\ge R_+)}
 +\|\partial_t(W_\ell-W_b)\|_{C_b^{10}(|X|\ge R_+)}
                  &=0,\label{pk:tail}\\
 \big\|\mathcal A W_\ell+
  (\nu K_dW_\ell+J\nabla(\Psi_0^\sharp+\Psi_1))\cdot\nabla W_\ell
     \big\|_{C_b^{10}(\mathbb R^2)}&\le e^{-2000M_a} .
                              \label{pk:error}
\end{align}
Exterior products are used only on the bands. The initial graph
difference $Z(s_0)-f_b(s_0)$ is smooth with bounds $Q^{C_m}r_e$
in every $C_b^m(x,y)$. The initial profile difference has the
same bound in $C_b^m(X,Y)$ whenever \eqref{nl:bslow} holds through
order $m+1$. At fixed scales the assignment is continuous in the
uniform spatial $C_b^{12}$ graph norm with clock $s$ and constant
left extension, and in every $C_b^m$ norm of the initial graph
difference. In physical $(t,X,Y)$ use local convergence after
affine rescaling of the time interval.
\end{theorem}

\subsection{Cutoffs on the moving circle}
In \eqref{nl:mass}, \eqref{ev:norm} and \eqref{ev:source} use
$e^{\rho(s)m_K(k)}$ on this clock. It is submultiplicative under
addition of frequencies and nonincreasing in $s$. Thus the
product estimates of Section~\ref{nl:sec} and the composition
estimates of Section~\ref{nl:construction} apply on the full lattice.
The linear estimate \eqref{ev:absorb} will only be used through
$|k|\le K$, where the original weight is unchanged.

Let $\eta_i$, $0\le i\le N$, be the periodic convolution of the
indicator of $[-(i+2)\Delta,(i+2)\Delta]$ with a fixed even
nonnegative Gevrey-two bump scaled to $[-\Delta/8,\Delta/8]$
and normalized to integral one in $dx$. Thus $0\le\eta_i\le1$.
With $|g|_a=\sum_k e^{\rho_0m_K(k)}P(k)^a|\widehat g(k)|$,
for every fixed $a\ge0$,
\begin{equation}\label{pk:cut}
\begin{aligned}
 |\eta_i|_a&\le C_a(1+\log(i+2)),\qquad
 |\eta_i'|_a\le C_a/\Delta,\\
 \sum_{|k|\ge1/4} e^{\rho_0m_K(k)}P(k)^a|\widehat\eta_i(k)|
         &\le C_a e^{-c\sqrt\Delta}.
\end{aligned}
\end{equation}
Indeed the transform of the indicator and integration by parts
on the bump at order $\lfloor c'\sqrt{\Delta|k|}\rfloor$, with
$c'$ small, give
\[
 |\widehat\eta_i(k)|
 \le C B_x^{-1}\min((i+2)\Delta,|k|^{-1})e^{-c\sqrt{\Delta|k|}}
\]
with the first branch at zero. Since $K/\Delta\to0$, at least
half the decay remains after the exponential weight. Up to
$((i+2)\Delta)^{-1}$ the first branch sums to $O(1)$, including
zero. From there to $\Delta^{-1}$ use the harmonic sum. Beyond
that point put $u=\Delta|k|$ and compare to the integral of
$u^{-1}(1+u)^a e^{-c\sqrt u/2}$. For $\eta_i'$ the factor $|k|$
cancels $|k|^{-1}$, leaving $O_a(\Delta^{-1})$ by the same change
of variables. Keeping a fraction of the decay for $|k|\ge1/4$
proves the tail bound. The physical cutoffs satisfy the exact
separation
\begin{equation}\label{pk:separation}
 \operatorname{supp}\eta_i\subset\{|x|\le(i+2+1/8)\Delta\},
 \qquad \eta_{i+1}=1\quad\text{on } |x|\le(i+2+1/4)\Delta
 \quad (i<N).
\end{equation}

Use $\mathcal Z_*$ for \eqref{ev:norm} with the above weight
and with $\varpi$ replaced by $\varpi_*$, equal to $L^{-5}$ on
$\mathfrak T$, one for $||k|-1|\ge2\mu$, and affine between.
For $F$ use the source norm $\mathcal Y$ on the right of
\eqref{ev:linn} without its leading constant, taking the smallest
controls in \eqref{ev:source} at \emph{all} frequencies, including
zero. Set
\[
 \|F\|_{\mathcal W}=[F]_{M,1,I}(r_e)+[F]_{M,1,J}(r).
\]
On the actual interval $[s_0,0]$ these three norms are comparable
up to factors $Q^C$ by \eqref{ev:weights} and
$\tau(f)\le\sqrt2\|f\|_\infty$. Indeed the time weights are
comparable to $r_e$ on $I$ and to $r$ on $J$ up to such factors.
Put $A_d=D_{1,\lambda,d}-By$ and $A_\infty=D_{1,\lambda,\infty}-By$.
Their $\mathcal W$ bounds are $Q^C$ by Lemma~\ref{nl:one}
and \eqref{ev:lambda}.

\begin{lemma}[Finite horizontal selection]\label{pk:inverse}
Let $\Pi_K=\mathcal P_{\le K}$ as in \eqref{ev:cutoff}. For each
source $F$ with continuous coefficient paths and finite $\mathcal Y$
norm one can choose $V=\Pi_K V$ satisfying
\begin{equation}\label{pk:primitive}
\begin{aligned}
 V_s&=\lambda(A_\infty V_x+\Pi_K F),\\
 \|V_x\|_{\mathcal Z_*}&\le C\|F\|_{\mathcal Y},\qquad
 \|V\|_{\mathcal W}+\|V_s\|_{\mathcal W}\le Q^C\|F\|_{\mathcal Y}.
\end{aligned}
\end{equation}
For a real even $F$, $V$ is real even under simultaneous reflection.
The initial traces of $V,V_x$ are supported in $|k|\le7/2$ and
bounded in every $C_b^m(x,y)$ by $Q^{C_m}r_e\|F\|_{\mathcal Y}$.
Uniformly for $0\le i\le N$,
\begin{align}
 \|\partial_x(\eta_i V)\|_{\mathcal Z_*}
 &\le C(1+\log(N+2))\|F\|_{\mathcal Y},\label{pk:invnorm}\\
 \|A_d\partial_x(\eta_i V)-\eta_i A_\infty V_x\|_{\mathcal Y}
 &\le Q^C(d/\Delta+d^{-q})\|F\|_{\mathcal Y}.\label{pk:comm}
\end{align}
\end{lemma}
\begin{proof}
Use Theorem~\ref{ev:linear} for $V_x$ and divide by $ik$ at
$0<|k|\le K$. The graph bound follows because
$\varpi_*\le\varpi$. At zero put
\[
 \widehat V(s,0)=\int_{s_0}^s\lambda(u)\widehat F(u,0)\,du .
\]
This gives the equation in \eqref{pk:primitive} at every frequency.
The mean does not affect $V_x$, but it contributes
$\eta_i'\widehat V(s,0)$ to $\partial_x(\eta_i V)$.
Omitting it would leave the additional term $\eta_{i+1}\widehat F_i(s,0)$
in the residual update. Division of the selected odd graph, together
with the formula at zero, gives the stated symmetry for real even
sources.

The division at the initial trace costs at most $Q$ when
$|k|\ge Q^{-1}$, with at most $L^5$ further loss on undoing the
energy weight. For $0<|k|\le Q^{-1}$ the factor $|k|$ in
\eqref{ev:tiny} exactly pays for the division. Thus the trace
estimates follow on summing, independently of $B_x$. The
$\mathcal W$ bound on $V_s$ follows directly from the equation.
Integrating gives the bound on $V$, since the clock interval has
length at most $Q^2$, the radius decreases and the weight equal
to $r_e$ on $I$ and $r$ on $J$ is nondecreasing.

For multiplication of $V_x$ by $\eta_i$ use
\[
 \varpi_*(k)\le\varpi_*(k-\xi)(1+L^5\mu^{-1}|\xi|).
\]
The first moment in \eqref{pk:cut} absorbs the additional term.
The product $\eta_i' V$ costs $Q^C\Delta^{-1}\|F\|_{\mathcal Y}$
in $\mathcal W$, proving \eqref{pk:invnorm}. For \eqref{pk:comm}
separate this derivative term, then use Lemma~\ref{nl:one}
on $\eta_i(A_d-A_\infty)V_x$, gaining $d^{-q}$. In the remaining
commutator with $A_d$ the translated input in \eqref{nl:multi}
carries the difference $\eta_i(x-\lambda r')-\eta_i(x)$, where
$r'$ is the kernel variable. The multiplier
$|e^{-i\lambda r'\xi}-1|\le Q^C d|\xi|$ and \eqref{pk:cut}
give $Q^C d/\Delta$ by the same order-one kernel estimate,
since vertical derivatives pass through the cutoff.
\end{proof}

\subsection{The polynomial carrier and the nonlinear estimates}

Write $E_i[G]=E_i(t,x,y+G)$ and $\mathcal Q=\mathcal Q_{\lambda,d}$.
For $Z=f_b+U_x$ define the potential residual by
\begin{equation}\label{pk:potential}
\begin{aligned}
 \mathfrak R(U)&=A_d U_x+\mathcal N(U_x)-\lambda^{-1}U_s,\\
 \mathcal N(v)&=(B-\widehat B)yv-\widehat B(f_bv+v^2/2)
          +\mathcal Q(f_b+v)-\mathcal Q(f_b)\\
 &\qquad+\nu^{-1}\big(E_0[f_b+v]-E_0[f_b]+E_1[f_b+v]\big).
\end{aligned}
\end{equation}
In fact subtracting the slow equation shows that the error on
the right of \eqref{nl:graph}, in physical time at fixed $x$, is
$-\nu\lambda\partial_x\mathfrak R(U)$.

Let $\ell$ have the graph coefficient of Proposition~\ref{ev:wave}
at $1$, its conjugate at $-1$ and zero elsewhere. Its zero-mean
primitive $P_\ell$ satisfies $(P_\ell)_s=\lambda A_\infty\ell$.
Use $A_*,B_*,p_*$ in \eqref{nl:degree} at $M=14$.
For the coefficients $B_j=D_1^f Z_j+Q_j$ and
$P_j=\lambda_f B_j/(jh)$ in \eqref{nl:primitive} put
\begin{equation}\label{pk:mean}
 U^{(0)}=\eta_0 P_\ell+\sum_{j=2}^{p_*}(r\eta_0)^j P_j,\qquad
 v_0=\partial_x U^{(0)} .
\end{equation}
The identity $(P_j)_x=Z_j$ is unaffected by the mean of $B_j$.
We retain that mean because the potential identity is
\begin{equation}\label{pk:cancel}
 \lambda^{-1}U^{(0)}_s
    =\eta_0 A_\infty\ell+
             (\lambda_f/\lambda)\sum_{j=2}^{p_*}(r\eta_0)^j B_j .
\end{equation}

\begin{lemma}\label{pk:initial}
One has $\|\mathfrak R(U^{(0)})\|_{\mathcal Y}\le L^{-2B_*}$.
For $\|z_i\|_{\mathcal Z_*}\le L^{-B_*}$ one has
\begin{equation}\label{pk:lip}
 \|\mathcal N(v_0+z_1)-\mathcal N(v_0+z_2)\|_{\mathcal Y}
        \le C L^{-1}\|z_1-z_2\|_{\mathcal Z_*}.
\end{equation}
\end{lemma}
\begin{proof}
On either interval, size $w$ will mean a bound by a constant in
\eqref{nl:mass} with $\omega=1$, order $M$, cap $K$, weight $w$.
Strong size replaces $A_{M,1}$ by \eqref{nl:strong}. By
\eqref{nl:bslow}, \eqref{ev:wavebounds}, \eqref{nl:wavebound} and
\eqref{pk:cut} we have the following strong sizes, with
$Z_{\rm tail}=\sum_{j=2}^{p_*}(r\eta_0)^j Z_j$.
\[
\begin{array}{c|cc}
 & I & J\\ \hline
 f_b &\epsilon^3&\epsilon^3\\
 \eta_0\ell &Q^C r_e&r\\
 \eta_0(\ell-r Z_1)&Q^C r_e&Q^{-1/4}r\\
 Z_{\rm tail}&Q^C r_e^2&L^2 r^2\\
 v_0-\eta_0\ell-Z_{\rm tail}
       &Q^C\Delta^{-1}r_e& Q^C\Delta^{-1}r .
\end{array}
\]
For the last two rows, any fixed cost $C_\circ^j$ in the
finite sum is allowed by \eqref{nl:tail} and \eqref{nl:primitive}.
The $Z_j$ terms give $C(r^2+\mu^{-2}r^3)$ since $r/\mu\le L^{-38}$
and the fundamental has no quadratic correction. The $P_j$ terms
give $C\mu^{-1}r^2\le CL^{-38}r$ before the gain from the cutoff
derivative. The corresponding $B_j$ sum costs only $Cr^2$. The time supremum is inside each sum,
using $r^{j-2}\le r_0^{j-2}$ on $J$ and $\le r_e^{j-2}$ on $I$.
On $I$ changing to the norm at scale $\lambda$ costs at most
$Q^C$ per input, absorbed by the smallness of each graph there.
The scales are comparable on $J$. By \eqref{ep:field0} and
\eqref{pk:field} the composition constants of
$\nu^{-1}\partial_Y E_0$ and $\nu^{-1}E_1$ cost at most
$C\epsilon^3$ and $C e^{-c_1L/2}$ respectively. Here
$\nu^{-1}\le Q^{A_1}$, and the $E_0$ support has
$\lambda|k|\le 2\Xi$. We also use
$|B-\widehat B|\le\epsilon^3$ and
$|\widehat B|\le Q^C$ on $I$, $\le C Q^{-1}$ on $J$.

\paragraph{Residual.}
In $D_{m',\lambda,d}$ with inputs $\eta_0^{j_i}a_i$, extracting
$\eta_0^{\sum j_i}$ at the output costs an error bounded by
\eqref{nl:total} on the $a_i$ with the additional factor
\begin{equation}\label{pk:commseries}
 Q^C(d/\Delta)\,C_\circ^{\sum j_i}.
\end{equation}
Indeed in each input difference take out the cutoff at $x$.
The extra term has a translated input times
$\eta_0^{j_i}(x)-\eta_0^{j_i}(x-\lambda r')$. By
\eqref{pk:cut} its cutoff majorant, summed with all required
horizontal weights, is at most $C_\circ^{j_i}\lambda|r'|/\Delta$.
When this input is free use $|r'|\le d$. Otherwise keep
$|r'|\le |(r',y-y')|$ for the required first difference.
All other nonfree inputs still supply a first difference.
The resulting kernel majorant is the integrable one in
Lemma~\ref{nl:one}. This proves \eqref{pk:commseries} by
telescoping at finite $d$, with the polynomial derivative counts
absorbed in the constants. More explicitly, set
$\Omega=\max(1,\sup\lambda)$ on the interval under consideration.
For each unmarked cutoff of power $j$, retaining the factor
$1+\lambda|\xi|$ on its frequency shift gives a cost at most
$C^j(1+j\Omega/\Delta)\le(2C)^j$. Here $\Omega\le\Delta$.
The marked shift uses the extra moment in \eqref{pk:cut} and
the sum over the choices of mark costs at most $\sum j_i$.
The remaining fixed number of derivatives costs a fixed power
of $\Omega$. In the formal summation one can also pay a factor
$\Omega$ on each input. This is bounded on $J$, and on $I$
it is absorbed before summation by the small graph factors.

Subtract \eqref{pk:cancel} in \eqref{pk:potential}. On $I$ the
linear term on $\eta_0\ell$ costs $Q^C(d/\Delta+d^{-q})r_e$
by \eqref{pk:commseries} and Lemma~\ref{nl:one}. Each nonlinear
difference with $f_b$ contains one factor $v_0$ and at least
one further graph. The remaining terms are bounded directly by
the table and the exterior bounds. Thus the size on $I$ is
\[
 Q^C\big((\epsilon^3+r_e+d/\Delta+d^{-q})r_e+e^{-c_1L/2}\big).
\]
On $J$ terms involving $f_b$ cost $C\epsilon^3 r$, and removing
the cutoff derivatives from $v_0$ costs $Q^C\Delta^{-1}r$.
In the nonlinear term replace $\eta_0\ell$ by $\eta_0 rZ_1$,
at cost $C Q^{-1/4}r^2$ by \eqref{nl:quad}.
Extract all cutoff powers from the finite-range operators by
\eqref{pk:commseries}, with total cost $Q^C(d/\Delta)r$.
For this summation the absolute polynomial at $C_\circ r$ has
size $Cr$ by \eqref{nl:tail}, and \eqref{nl:total} then sums
over the multilinear degree. The principal linear term uses
$A_d-A_\infty$ as on $I$. In the other extracted terms pass to
$\lambda_f,\infty$ with prefactor $\lambda_f/\lambda$, using
Lemma~\ref{nl:one} and \eqref{ev:lambda}. These terms cost
$C Q^{-1/2} L^2 r^2$ for the change, including the shear on
the tail. Through degree $p_*$ the frozen terms now give exactly
the sum in \eqref{pk:cancel}. At higher degrees
\eqref{nl:defect} bounds the remaining terms, including the
costs of $\eta_0^j$. The total size on $J$ is at most
\[
 C\Big((\epsilon^3+Q^C(d/\Delta+d^{-q}))r+e^{-c_1L/2}
    +(Q^{-1/4}+L^2Q^{-1/2}+L^{-38(p_*-1)})r^2\Big).
\]
Divide these bounds by $\omega_e$ on $I$ and by $r_0r$ on $J$
since $w_j\ge r$. With the weights in \eqref{ev:linn} we get
$\|\mathfrak R(U^{(0)})\|_{\mathcal Y}
\le Q^{-1/6}+C L^{-38(p_*-1)}\le L^{-2B_*}$, using
$c_0\le c_1/16$ and the degree choice.

\paragraph{Differences.}
Let $\zeta=z_1-z_2$ and divide the estimates by
$\|\zeta\|_{\mathcal Z_*}$, with the zero case immediate.
On $I$, $\zeta$ costs $Q^C r_e$ after this division and all
coefficients of the difference cost at most $Q^C\epsilon^3$.
Hence $\sum a_I\le\epsilon$ for large $l$.

On $J$ an input $z$ has size $w_M\|z\|_{\mathcal Z_*}$, with
$w_M\le L^{A_*}r+Q^C r_e$ and $w_M^2\le4L^{2A_*}r_0r$.
Separate $\mathcal Q'(f_b+v_0)\zeta$. By \eqref{nl:quad} the
remaining nonlinear difference after division has size at most
$C L^{-B_*} w_M^2$. The shear and exterior terms have size at most
$C(\epsilon^3w_M+Q^{-1}w_M^2)$. Their combined contribution to
the sum of all late controls, including the nonlinear remainder, is
\[
 C\big(L^{2A_*-B_*}+Q^C\epsilon^3/r_0+Q^{-1}L^{2A_*}\big)
       =o(L^{-70}).
\]
For the separated linearization keep $\zeta$ free, using
\eqref{nl:strong} on the background of strong size
$C(r+\epsilon^3)$. In a vertical derivative of order $j$ the
free input uses $w_i\le w_j$ for $i\le j$. Thus the sum of the
jet controls is bounded by $C\sup_J (r+\epsilon^3)/r_0\le C$.
For the energy control remove the term $2D_2(\eta_0\ell,\zeta)$.
The other terms have an extra factor $O(r+\epsilon^3)$ or a
background of strong size $C(\epsilon^3+L^2r^2)$.
Since $\sum_k\zeta^v(k)\le L^5\|\zeta\|_{\mathcal Z_*}$,
their contribution to $\sum a$ is at most
\[
 C L^5\sup_J\frac{(\epsilon^3+L^2r^2)w_v}{r_0 r}
       \le C L^5(Q^C\epsilon^3/r_0+L^2 r_0)=o(L^{-70}).
\]

For the leading quadratic term the energy majorant before
division is, using $w_v/r_0\le2$,
\[
 C\sum_{\pm}\sum_{\xi\in\mathcal L}
 e^{\rho_0m_K(\xi)}P(\xi)^{M+1}|\widehat\eta_0(\xi)|
                  \,\zeta^v(k\pm1-\xi).
\]
If $k\in\mathfrak T$ and $|\xi|\le1/4$, the shifted input has
$\varpi_*=1$. The sum on $\mathfrak T$ after division is at most
$C(1+L^5 e^{-c\sqrt\Delta})$ by \eqref{pk:cut}. On the complement,
including zero, it is at most $CL^5$. These translations preserve
counting measure on the full lattice. The two energy weights
$L^{-1},L^{-17}$ in \eqref{ev:linn}, the jet weight $L^{-37}$
and $Q^{C_8}\epsilon$ on $I$ give \eqref{pk:lip}.
\end{proof}

\subsection{Finite iteration and passage to the plane}

\begin{proof}[Proof of Theorem~\ref{pk:late}]
Set $F_0=\mathfrak R(U^{(0)})$. For $0\le i<N$ solve
\eqref{pk:primitive} for $F_i$, obtaining $V_i$. Write
$v_i=\partial_x U^{(i)}$ and define
\begin{equation}\label{pk:recur}
\begin{aligned}
 U^{(i+1)}&=U^{(i)}+\eta_{i+1}V_i,\\
 F_{i+1}&=A_d\partial_x(\eta_{i+1}V_i)-\eta_{i+1}A_\infty(V_i)_x
            +\mathcal N(v_{i+1})-\mathcal N(v_i),\\
 D_i^{\rm err}&=\eta_{i+1}(1-\Pi_K)F_i .
\end{aligned}
\end{equation}
Only $F_{i+1}$ enters the next selection. By Lemma~\ref{pk:initial}
and induction,
\begin{equation}\label{pk:iteration}
 \|F_i\|_{\mathcal Y}\le 2^{-i}L^{-2B_*},\qquad
 \|v_i-v_0\|_{\mathcal Z_*}\le L^{-B_*}
          \qquad(0\le i\le N).
\end{equation}
Indeed, given the first estimate through $i$, sum
\eqref{pk:invnorm} to get the second through $i+1$ since
$C(1+\log(N+2))L^{-2B_*}=o(L^{-B_*})$. By \eqref{pk:comm}
and \eqref{pk:lip} the factor for the next source is at most
\[
 Q^C(d/\Delta+d^{-q})+C L^{-1}(1+\log(N+2))\le1/2
\]
because $\log(N+2)=O_{C_M}((\log L)^2)$. The initial primitive
is real even. The potential of an odd graph is even by
\eqref{nl:D}, and the exterior potentials are even as well.
The cutoffs, the projection and Lemma~\ref{pk:inverse} therefore
give real even $F_i,U^{(i)}$ and real odd $v_i$ throughout.

The supports of $U^{(i)},U^{(i)}_s$ are inside
$|x|\le(i+2+1/8)\Delta$ by \eqref{pk:separation}.
In \eqref{pk:potential} the differences with $f_b$ enlarge
support by at most $\lambda d\le\Delta/8$, and the independent
forcing satisfies \eqref{pk:field}.
In \eqref{pk:recur} every full-range term is multiplied by
$\eta_{i+1}$. Thus
$\operatorname{supp} F_i\subset\{|x|\le(i+2+1/4)\Delta\}$ and
$\eta_{i+1}F_i=F_i$ for $i<N$. There is no wraparound since
$(N+4)\Delta\ll B_x$. Substituting \eqref{pk:primitive} in
\eqref{pk:recur} now gives the exact identity
\begin{equation}\label{pk:discard}
 \mathfrak R(U^{(i)})=F_i+\sum_{j<i}D_j^{\rm err}.
\end{equation}
In fact the update subtracts $\eta_{i+1}\Pi_K F_i$, leaving
$D_i^{\rm err}$ from the old source. This identity includes any
low frequencies created by multiplying the discarded part by
the spatial cutoff.

By \eqref{ev:discard} and the uniform physical $C^M$ bounds on
the cutoffs,
\[
 \sup_s\|D_i^{\rm err}\|_{C^M(x,y)}
     \le Q^C e^{-\rho_0 K/2}\|F_i\|_{\mathcal Y}.
\]
This uses decay in the ordinary spatial norm. The exponential
weight in the source norm itself is constant above $K$.
Consequently \eqref{pk:iteration} and \eqref{pk:discard} yield
\[
 \sup_s\|\mathfrak R(U^{(N)})\|_{C^M(x,y)}
       \le Q^C\big(2^{-N}+e^{-\rho_0K/2}\big)
       \le e^{-60000M_a}.
\]
Here $10^5\log 2>60000$ and $K=M_a^2$.

On the plane take one copy of $U^{(N)}$ from the central cell
extended by zero and put $Z=f_b+\partial_x U^{(N)}$, using the
periodic slow graph. The circle and plane equations agree on
$|x|\le(N+3)\Delta$ and the kernel there samples only the
central cell. Beyond this interval the single young potential
and the entire perturbation seen by the kernel vanish. The slow
equation holds there. Since $(N+4)\Delta\ll\lambda_f R_+$,
the perturbation vanishes on a neighborhood of $|X|\ge R_+$
at every time. This proves \eqref{pk:tail}, including the time
derivative.

On $J$ the correction $v_N-v_0$ has size at most
$L^{-B_*} w_M\le L^{A_*-B_*}r+Q^C r_e$.
On $I$ its size is at most $Q^C r_e$. Using the table in
Lemma~\ref{pk:initial} and \eqref{nl:bslow}, and
$\eta_0=1$ for $|x|\le\lambda R_-$, gives the spatial bounds
of \eqref{pk:graph}, since $L^2r^2\le L^{-76}r$.
Converting to scale $\lambda$ on $I$ costs at most $Q^C$ on
the perturbation. The graph equation in $s$ gives the
time derivative estimate on $J$ by the identity
\[
 \partial_s Z=\partial_s f_b+
 \lambda\partial_x(A_d v_N+\mathcal N(v_N)-\mathfrak R(U^{(N)})).
\]
The potential terms in parentheses have $C^M$ norms $O(r_0)$
on $J$ by Lemma~\ref{nl:one}, the composition estimates and
the preceding bounds. In the slow equation $E_0[0]$ is used after horizontal
differentiation by \eqref{ep:field0}. The difference
$E_0[f_b]-E_0[0]$ is bounded using $\partial_Y E_0$.

The coefficient paths and the differentiated equations are
continuous through the required orders. Indeed the selected
increments in \eqref{pk:primitive} have finite horizontal spectra,
the cutoffs are smooth, and the slow equation uses the uncapped
radius. The graph error in physical time has $C_b^{M-1}(X,y)$ norm at
most $e^{-55000M_a}$ after applying $-\nu\lambda\partial_x$,
since $\nu+\lambda\le Q^C$.
By Lemma~\ref{nl:level} the scalar error is the negative of
the graph error at the inverse label times $(W_\ell)_Y$.
The inverse and all its required derivatives are bounded by
implicit differentiation, since $1+Z_y\ge1/2$. Flatness of
$b$ gives matching across the edges. This proves \eqref{pk:error}
and the stated regularity, support and range bounds.

At $s_0$ the initial packet is a finite combination of smooth
coefficients. Use Lemma~\ref{ev:trace} and the early energy estimate
for $\ell$, and \eqref{nl:carriertrace} with $r(s_0)\le r_e$, to
bound its differentiated trace in every $C_b^m$ by $Q^{C_m}r_e$.
For the remaining terms use the initial trace estimate in
Lemma~\ref{pk:inverse}, the uniform physical cutoff bounds at
each fixed order and the geometric sum in \eqref{pk:iteration}.
This gives the asserted bounds without any higher derivatives
of the slow graph. For the profile trace use
\eqref{nl:profilediff} after conversion to $(X,y)$, with the
slow estimates through order $m+1$.

For continuity, fix the scales and extend all coefficient paths
by their left endpoint values, extending $s$ derivatives by their
own endpoint values. The finite cap bounds the exponential factor
by a scale-dependent constant. On actual intervals all the graph
products are absolutely convergent in the stated total-order
norms. After extension this remains true by bounding the added
portion by $e^{\rho_0 K}$ times the unweighted endpoint norms.
The estimates of Lemma~\ref{nl:one} and the composition estimates
give uniform summable degree tails, also at those endpoints.
Thus convergence of the input paths gives convergence of
$U^{(0)},v_0,F_0$ in the sum of the uniform coefficient
$A_{M,1}$ norms by \eqref{pk:mean}, \eqref{pk:cancel},
Lemmas~\ref{ep:field} and \ref{ev:cont}, and
Corollary~\ref{ep:slow}.
At every step the finitely many selected modes converge by
Lemma~\ref{ev:cont}, using the varying interval indicator for
the source. The zero coefficient converges by integration.
Multiplication by the fixed cutoffs and the same product estimates
give convergence through \eqref{pk:recur} by induction. In
particular $Z$ converges uniformly with its required derivatives
in $(x,y)$, also after restriction to one copy. At the moving
initial time interpolate convergence of the difference in order
zero with its uniform bounds one order above each desired order.
Finally the time changes and $x=\lambda X$ converge on compact
sets after affine rescaling of time. This gives the stated
physical convergence.
\end{proof}

\section{Returning the localized packet to time zero}
\label{ep:back}
\subsection{A regularized equation with the prescribed trace}

Take a real even joining profile $W_*$ with values in $[0,1]$,
equal to one on $|Y|\le.86$ and zero on $|Y|\ge1.14$. Require
\begin{equation}\label{ep:join}
 \begin{gathered}
 u_*=W_*-W_b(t_0),\qquad
 \operatorname{supp}u_*\subset\{|X|\le R_+\},\\
 \|u_*\|_{C_b^m}\le Q^{C_m}r_e
                 \qquad(l\ge l(m)).
 \end{gathered}
\end{equation}
Assume continuous dependence of $W_*$ on the data in local
uniform convergence at fixed scales. The thresholds in
\eqref{ep:join} may depend on the fixed order $m$.

\begin{theorem}[Early profile]\label{ep:tail}
For the data in Section~\ref{ep:data} and \eqref{ep:join} there
is an assignment $W_e=W_b+u$ on $[0,t_0]\times\mathbb R^2$
with $W_e(t_0)=W_*$. It is real and even, takes values in $[0,1]$,
is one on $|Y|\le.85$ and zero on $|Y|\ge1.15$. It depends
continuously on the data locally uniformly after linear rescaling
of the interval to $[0,1]$. For each fixed integer $i\ge0$ and
$l\ge l(i)$, the spatial derivatives through order $i$ of
$W_e,\partial_t W_e$ are jointly continuous, with one-sided
time derivatives at the endpoints, and
\begin{gather}
 \sup_{0\le t\le t_0}\|u(t)\|_{H^i(\mathbb R^2)}
      \le e^{-c_0L/2},\label{ep:small}\\
 \operatorname{supp}u(t)\subset
      \{|X|\le R_{\rm out}/2,\ .85\le |Y|\le1.15\},
                                                \label{ep:uout}\\
 \sup_{0\le t\le t_0}
 \|\mathcal AW_e+
    (\nu K_dW_e+V_0+V_1)\cdot\nabla W_e\|_{C_b^i\cap H^i(\{|X|\le R_b\})}
      \le e^{-250M_a}.\label{ep:error}
\end{gather}
In \eqref{ep:error} the exterior terms are evaluated on $\mathcal B$
and extended by zero in $Y$.
\end{theorem}

\begin{proof}
We smooth only the kernel acting on the unknown perturbation,
at a fixed radius for each scale. The corresponding error and a
horizontal cutoff error will both be included in \eqref{ep:error}.

\paragraph{The two kernels.}
Choose a smooth radial $\psi$ vanishing on the ball of radius
$1/2$ and equal to one off the unit ball. Put
\[
 \epsilon_c=\exp(-10^5M_a/\beta),\qquad
 k_c=J\nabla\big[\psi(\cdot/\epsilon_c)G_d\big],
 \qquad K_c f=k_c*f .
\]
The kernel $k_c$ is smooth, odd, divergence free and supported
in $[-d,d]^2$. Uniformly for $d\ge8$ it satisfies
$|k_c(z)|\le C|z|^{-2-q}$, including on the annulus where the
inner cutoff varies. The same bound holds off zero for
$k_d=J\nabla G_d$. Both kernels annihilate constants on
symmetric truncations. For $K_d$ the resulting principal value
agrees with the derivative of the potential by the integration
by parts in Lemma~\ref{nl:level}. Subtracting the value at the
center at distances below one gives
\begin{equation}\label{ep:pv}
\begin{aligned}
 \|K_c f\|_{C_b^j}+\|K_d f\|_{C_b^j}
     &\le C_j\|f\|_{C_b^{j+1}},\\
 \|(K_d-K_c)f\|_{C_b^j}
     &\le C_j\epsilon_c^\beta\|f\|_{C_b^{j+1}} .
\end{aligned}
\end{equation}
In the difference integrate only to radius $\epsilon_c$.
Both assertions hold locally using the closed $d$-neighborhood
in the maximum norm on the right.

\paragraph{The characteristic construction.}
Let $R_0=R_{\rm out}/(100l^2)$ and
$\xi(X)=\xi_0(X/R_0)$ with a fixed smooth even cutoff
$0\le\xi_0\le1$ equal to one on $[-1,1]$ and zero outside $(-2,2)$.
Write
\begin{equation}\label{ep:transport}
 \begin{aligned}
 B_b&=\nu K_d W_b+\zeta(V_0^\sharp+V_1),\\
 v&=(2\chi X+b_*Y,0)+ B_b+\nu \xi K_c u,\\
 (\partial_t+v\cdot\nabla)W_e&=0,\qquad W_e(t_0)=W_* .
 \end{aligned}
\end{equation}
For every fixed $m$ the known drift has
$\|B_b\|_{C_b^m}\le C_m(\nu+\varepsilon_*)$ for large $l$,
by \eqref{ep:pv}, \eqref{ep:sloweq} and \eqref{ep:physical}.

On the complete space of bounded jointly continuous functions
$W:[0,t_0]\times\mathbb R^2\to[0,1]$ use the distance induced by
\[
 \|W\|_\sigma=\sup_{t,z} e^{-\sigma(t_0-t)}|W(t,z)|.
\]
In \eqref{ep:transport} replace $u$ by $W-W_b$ and let
$\Gamma^W_{t,s}$ be the flow of this velocity from $t$ to $s$.
For fixed scales it is uniformly Lipschitz in space on bounded
time intervals, since $k_c$ and its first derivatives are integrable
and $W$ is bounded. The velocity is jointly continuous by the
compact support of $k_c$ and has at most linear growth. Thus the
flow exists on the entire interval. Set
$\mathcal T W(t,z)=W_*(\Gamma^W_{t,t_0}z)$.
Comparison of two flows starting at the same point, followed by
the Lipschitz bound on $W_*$, gives
\[
 |\mathcal T W(t,z)-\mathcal T\widetilde W(t,z)|
 \le A\|W-\widetilde W\|_\sigma
                \int_t^{t_0}e^{\sigma(t_0-s)}\,ds .
\]
Indeed the difference of the velocities at time $s$ at a common
point costs at most $\nu\|k_c\|_1 e^{\sigma(t_0-s)}
\|W-\widetilde W\|_\sigma$, and Gronwall's factor is bounded
at fixed scales. Here $A$ can be arbitrarily large but is
independent of $\sigma$ and uniform over the data at those scales.
With $\sigma=2A+1$ the map is a contraction in the displayed
distance. Its fixed point $W_e$ is even by reflection and
uniqueness. In particular $0\le W_e\le1$.

For any fixed $m\ge6$ take $l$ sufficiently large for the bounds
through $m+2$ on $W_b$ and $m+1$ on $W_*$. The derivatives
of $K_c u$ may all be taken on $k_c$. Thus the velocity has
continuous spatial derivatives through $m+1$, bounded at positive
orders, and its flow and $W_e$ have the corresponding spatial
regularity. This follows by differentiating the integral
equation of the flow successively, solving a linear variation
equation at each order. The flow identity gives
\eqref{ep:transport} and continuity of the spatial derivatives
through $m$ of the time derivative of $W_e$. No bound uniform
in $\epsilon_c$ has been used in these existence arguments.

At fixed scales rescale $t/t_0$ to $[0,1]$. Starting from zero,
each iterate is continuous in the data locally uniformly. For
the convolution one uses local convergence on a compact set
enlarged by $[-d,d]^2$. For the flow one uses the uniform linear
growth bound to enclose the trajectories of points of a fixed
compact set in a larger compact set, then the uniform Lipschitz
bound and Gronwall's inequality there. The rescaled initial
time and endpoint cause no difficulty since $t_0$ varies
continuously. The uniform contraction factor and
$e^{\sigma t_0}\le e^{\sigma T}$ give convergence uniform in
the data at the fixed scales. This proves the asserted continuity
of the assignment without imposing any continuity in time into
a uniform norm over the entire plane.

Put $D_v=\partial_t+v\cdot\nabla$. By subtraction of
\eqref{ep:sloweq},
\begin{equation}\label{ep:diff}
 D_v u=-(\zeta V_1+\nu \xi K_cu)\cdot\nabla W_b,\qquad
 u(t_0)=u_* .
\end{equation}
The source on the right has support in a fixed rectangle, by the
supports of $\zeta V_1,\xi$ and $\nabla W_b$ in the corresponding
variables. The trace is compactly supported by \eqref{ep:join}.
Integration along characteristics and the linear growth bound
therefore put all the $u(t)$ in a common compact set at fixed
scales, provisionally depending on $\epsilon_c$. This suffices
for all the following integrations by parts.

\paragraph{Weights for the backward estimate.}
Use $\lambda_0=\lambda(t_0)=Q^{2010/\alpha}$ and define
\begin{equation}\label{ep:weights}
 \begin{gathered}
 p_b=\lambda_0/\lambda,\qquad
 \pi_*(t)=1+\int_t^{t_0}2|\chi(s)|p_b(s)^{-1}\,ds,\\
 K_*=p_b\pi_*,\qquad N_*=Q^5,\\
 w_{ij}=p_b^{\,i-1/2}(N_*\pi_*)^{-j}.
 \end{gathered}
\end{equation}
Then $p_b'=2\chi p_b$, $\pi_*'\le0$, and $K_*'\le2\chi K_*$.
From $(p_b^{-1})'=-2\chi p_b^{-1}$ and $p_b(t_0)=1$ we
obtain $\pi_*\ge p_b^{-1}$. Also $p_b(t)/p_b(s)\le l^2$
for $t\le s\le t_0$ by (H1), hence
\[
 p_b\le l^2,\qquad
 1\le K_*\le l^2(1+4C_H H_p T)\le Q^4
\]
since $|\chi|\le2C_H H_p$. All $w_{ij}$ with $i+j\le m$ and their reciprocals
are bounded by $e^{C_m l}$. The useful small coefficient is
\begin{equation}\label{ep:gain}
 \nu(N_*\pi_*)^q
   =H\lambda_f^{\alpha/2}Q^{-1005}
           N_*^q K_*^q p_b^{\beta/2}\le Q^{-990}.
\end{equation}
This uses $q=\alpha-1$ and $\alpha/2-q=\beta/2>0$.

Choose a smooth $\varpi_b$ equal to zero on the negative half-line
with $0\le\varpi_b'\le1$ and $\varpi_b(s)\ge s-1$, by integrating
a smooth step on $[0,1]$. Put
\begin{equation}\label{ep:space}
 \begin{gathered}
 \phi(t,X)=\varpi_b\left(\frac{|X|/K_*(t)-4R_+}{d}\right),
 \qquad \omega=e^\phi ,\\
 E_m^2=\sum_{i+j\le m}w_{ij}^2
            \|\omega\,\partial_X^i\partial_Y^j u\|_2^2 .
 \end{gathered}
\end{equation}
The function $\phi$ vanishes near the origin and
$|\nabla\phi|\le1/d$. Since $K_*\ge1$, $\omega=1$ on the
support of $u_*$ and on the support of the known source
$\zeta V_1\cdot\nabla W_b$. Moreover
$(\partial_t+2\chi X\partial_X)\phi\ge0$ by the inequality
for $K_*'$.

Consider a terminal subinterval on which
$E_m\le 2b_L$, where $b_L=e^{-3c_0L/4}$. Such a subinterval
exists since $E_m(t_0)\le Q^{C_m}\sqrt{R_+}\,r_e=o(b_L)$
by \eqref{ep:join}. There
$\|u\|_{H^m}\le C_m e^{C_m l}E_m$, so that $\|u\|_{C_b^2}=o(1)$
by Sobolev embedding. By \eqref{ep:pv} the vertical speed is
at most $C(\nu+\varepsilon_*)$, whose integral on the early
interval is less than $1/100$ by Lemma~\ref{ev:clock}.
Transport of $W_*$ gives the claimed plateau and support
margins for $W_e$ throughout this subinterval.
Consequently $|Y|\le1.15$ on the support of $u$, so that
\begin{equation}\label{ep:driftweight}
 |v_1-2\chi X|\le Q^4,\qquad
 D_v\phi\ge-Q^4/d\qquad\text{on }\operatorname{supp}u .
\end{equation}

\paragraph{Estimates for the weighted kernel.}
For $\|z\|_\infty\le d$ and a spatial point $x'$ we have
$|\omega(x')/\omega(x'-z)-1|\le C|z|/d$.
It follows by integration of
$C d^{-1}|z|^{-1-q}$ over $[-d,d]^2$ and Young's inequality
that for compactly supported smooth $f$,
\begin{equation}\label{ep:weightedcomm}
 \|\omega K_c f-K_c(\omega f)\|_2
                  \le C d^{-q}\|\omega f\|_2 .
\end{equation}
For a bounded Lipschitz vector field $a$ and real $F\in L^2$, twice
$\int F a\cdot K_cF$ is the double integral with integrand
\[
 F(x') F(y')\,(a(x')-a(y'))\cdot k_c(x'-y')
\]
by oddness. The coefficient is controlled by the integrable
majorant $C\|a\|_{C_b^1}\min(1,|z|)|z|^{-2-q}$ with
$z=x'-y'$. Taking $F=\omega f$ and using
\eqref{ep:weightedcomm} gives
\begin{equation}\label{ep:weightedtop}
 \left|\int\omega^2 f\, a\cdot K_c f\right|
        \le C\|a\|_{C_b^1}\|\omega f\|_2^2 .
\end{equation}
Only the indicated Lipschitz and integrability bounds are needed,
so these inequalities apply to the finite derivatives below.

For $F\in H^1$, subtraction of
its value at the center to radius $h\le1$ and the outer integral
give
\[
 \|K_cF\|_2\le C h^{1-q}\|\nabla F\|_2+C h^{-q}\|F\|_2 .
\]
Indeed translations by $z$ change the function in $L^2$ by at
most $|z|\|\nabla F\|_2$. For $f=\partial_X^i\partial_Y^ju$,
$i+j<m$, take $F=\omega f$. Then
\[
 w_{ij}\|\nabla F\|_2
 \le (p_b^{-1}+N_*\pi_*+d^{-1})E_m
 \le 3N_*\pi_* E_m .
\]
Use $h=(N_*\pi_*)^{-1}$ and \eqref{ep:weightedcomm} to conclude
\begin{equation}\label{ep:weightedlower}
 w_{ij}\|\omega K_c f\|_2\le C(N_*\pi_*)^q E_m .
\end{equation}

\paragraph{Energy inequality.}
For $\gamma=(i,j)$ of order at most $m$ write
$f=\partial^\gamma u$. Direct differentiation gives
\[
 \tfrac12\partial_t\big(w_{ij}^2\|\omega f\|_2^2\big)
 =w_{ij}^2\int\omega^2
 \left[fD_v f+
 \left((\log w_{ij})'+D_v\phi+\tfrac12\operatorname{div}v\right)f^2
 \right].
\]
The coefficients and the perturbation have the regularity for
this identity by the characteristic construction, and all the
integrations involve a common compact set at fixed scales.
We list the terms in the resulting upper bound on $-E_m'$.
\begin{itemize}
\item Commuting with the affine drift contributes $-2i\chi f$
and $-j b_*\partial_X^{i+1}\partial_Y^{j-1}u$ to $D_v f$,
with the latter term absent for $j=0$. The first contribution
and the volume term $\chi$ cancel $(2i-1)\chi$ from
$(\log w_{ij})'$. The remaining coefficient
$-j\pi_*'/\pi_*$ is nonnegative, so it can be dropped for the
backward estimate. The shear and \eqref{ep:driftweight} cost
$C_m(Q^3/(N_* K_*)+Q^4/d)E_m$. The remaining divergence is
$\operatorname{div}B_b+\nu\nabla\xi\cdot K_cu$,
bounded by $C_m(\nu+\varepsilon_*)$ on the subinterval.
\item Suppose the derivatives of multi-index $(i',j')\le(i,j)$
with $i'+j'\ge1$ fall on $B_b$ in the commutator. The ratios of the output weight to
the two possible input weights are
\[
 p_b^{i'-1}(N_*\pi_*)^{-j'},\qquad
 p_b^{i'}(N_*\pi_*)^{1-j'} .
\]
They are at most $Q^9l^{2m}$, using $1\le K_*\le Q^4$,
$p_b\le l^2$ and $N_*=Q^5$. In particular the second ratio
when $j'=0$ contains $N_*K_*p_b^{i'-1}$. These terms cost
$C_m Q^9 l^{2m}(\nu+\varepsilon_*)E_m$.
\item For $|\gamma|>0$ the two terms containing $K_cf$ from
\eqref{ep:diff} and the transport commutator combine with
coefficient $-\nu\xi\nabla(W_b+u)$. When $\gamma=0$ the
coefficient is $-\nu\xi\nabla W_b$ since the transport term
has already been integrated by parts. Equation~\eqref{ep:weightedtop}
bounds their cost by $C_m\nu E_m$, using the bound on
$\|u\|_{C_b^2}$ and $R_0\ge1$. In the remaining linear terms
the kernel input $\partial^{\gamma'}u$ has $\gamma'\le\gamma$
and $|\gamma'|<|\gamma|$. The ratio of weights is at most
$l^{2m}$, including when derivatives fall on $\xi$. Use
\eqref{ep:weightedlower} and the bounds on derivatives of $W_b$
to get $C_m l^{2m}\nu(N_*\pi_*)^q E_m$.
\item The remaining quadratic terms, after bounded factors from
$\xi$, have factors $K_c\partial^{\gamma'}u$ and
$\nabla\partial^{\gamma''}u$ where
$|\gamma'|+|\gamma''|\le m$ and both orders are strictly
less than $m$. The case of no derivatives on the velocity was
included in transport. Count the two costs as $|\gamma'|+1$
and $|\gamma''|+1$. Each is at most $m$, and the smaller
is at most $m-2$ for $m\ge6$. Estimate that factor in unweighted
$L^\infty$ by \eqref{ep:pv} and $H^2\hookrightarrow L^\infty$,
the other in weighted $L^2$ by the energy or
\eqref{ep:weightedlower}. Including all weights and $\nu$ costs
at most $e^{C_m l}E_m^2$.
\item For the derivatives of $\zeta V_1\cdot\nabla W_b$ the
spatial weight equals one on their support. Thus
\eqref{ep:physical} gives a cost at most $e^{C_m l}e^{-c_1L}$.
\end{itemize}
Division by the energy at zero can be avoided by integrating
first with $(E_m^2+\epsilon^2)^{1/2}$ and taking
$\epsilon\downarrow0$. Put
\[
 a_m=C_m\left(\frac{Q^3}{N_*}+\frac{Q^4}{d}
    +Q^9l^{2m}(\nu+\varepsilon_*)+l^{2m}\nu(N_*\pi_*)^q\right).
\]
Then $\int_0^{t_0}a_m\le Q^{-1}$ by \eqref{ep:gain},
$\sup_{[0,t_0]}\nu\le Q^{-1001}$ and $T\le L^{40}$.
Because $c_0\le c_1/16$ and $l=o(L)$, the terminal norm
and the integral of the known source together are at most
$b_L$ for large $l$. We have proved
\[
 E_m(t)\le b_L+\int_t^{t_0}
                 (a_m E_m+e^{C_m l}E_m^2)\,ds.
\]
At a first contact with $2b_L$ going backwards, the right side
would be at most $b_L(1+2Q^{-1}+4Te^{C_m l}b_L)<2b_L$.
This proves the estimate on the full interval. Removing the
weights gives \eqref{ep:small} for $i\le m$ and the vertical
margins now hold throughout. The fixed point in
\eqref{ep:transport} is independent of the differentiation
order. Thus taking larger $l(m)$ proves the estimates for
the same assignment at any prescribed finite order.

\paragraph{Support and error in the original equation.}
At any point where $u(t)$ is nonzero, the characteristic of
$v$ reaches either the support of $u_*$ at $t_0$ or the support
of the source in \eqref{ep:diff} at some later time $s$.
In both cases $|X(s)|\le2R_0$ since $R_++d+Q^{C_p}<R_0$.
On the intervening segment $|Y|\le1.2$ by the displacement
bound, so $|(\lambda X)'|\le \lambda Q^4$ by \eqref{ep:transport}.
Hence
\[
 |X(t)|\le l^2(2R_0+TQ^4)<R_{\rm out}/2
\]
using $\lambda(s)/\lambda(t)\le l^2$ at all later times.
Taking closures proves \eqref{ep:uout}.

The cutoff of the nonlinear velocity is effective only where
the perturbation is already much smaller. Indeed on $|X|\ge R_0-2d$,
\[
 \phi(t,X)\ \ge\
 \frac{R_0-2d}{Q^4 d}-\frac{4R_+}{d}-1\ \ge\ 10^5M_a .
\]
The last bound uses that both $R_{\rm out}/R_+$ and
$R_{\rm out}/d$ dominate every fixed power of $Q$. On the unit
ball around any point with $|X|\ge R_0-d$ this lower bound holds
throughout. The energy at order $m\ge\max(6,j+2)$ bounds each
ordinary $L^2$ derivative through order $j+2$ there by
$e^{C_m l-10^5M_a}E_m$. Local Sobolev embedding, or multiplication
by a translated smooth cutoff supported on the ball before
applying the plane estimate, gives
\[
 \|u(t)\|_{C_b^j(|X|\ge R_0-d)}\le e^{-90000M_a}.
\]
No high derivatives of the spatial weight are required.

On the support of the gradient the residual in \eqref{ep:error}
is precisely
\[
 \big[(V_0-V_0^\sharp)+\nu(K_d-K_c)u+
                         \nu(1-\xi)K_cu\big]\cdot\nabla W_e .
\]
Use \eqref{ep:v0} for the first term and \eqref{ep:pv} with
$\epsilon_c^\beta=e^{-10^5M_a}$ for the second. For the last
term take $j=i+1$ in the tail estimate and apply the local
version of \eqref{ep:pv} on $|X|\ge R_0$. The derivative norms
of $W_e$ through order $i+1$ are bounded by
\eqref{ep:sloweq}, \eqref{ep:small} and Sobolev embedding, taking
$m\ge\max(6,i+3)$ in the energy proof. Thus the residual has
$C^i$ norm at most $e^{-49000M_a}$ on $|X|\le R_b$. It is
supported there in a region of area $O(R_b)$, and
$\log R_b=o(M_a)$. This proves \eqref{ep:error}.
\end{proof}

\subsection{Initial data and central observables}

In the initial data, write $\eta_0$ for a fixed even Gevrey class
two cutoff taking values in $[0,1]$, independent of the moving cutoffs,
equal to one on $[-.6,.6]$ and zero outside $(-.9,.9)$.
Define
\begin{equation}\label{ep:base}
 B^0(X,Y)=\eta_0(X/R_b)b(Y),\qquad G^0=B^0+u(0).
\end{equation}

\begin{lemma}[Initial matching]\label{ep:glue}
For every $w>0$ one can assign a real even
$q^0\in C_c^\infty(\mathbb R^2)$ with values in $[0,1]$,
supported in $|z_1|\le wR_b,\ |z_2|\le5w/4$ and equal to one on
$|z_1|\le wR_b/2,\ |z_2|\le3w/4$, such that
\begin{equation}\label{ep:match}
 \|q^0(w\,\cdot)-G^0\|_{C_b^8\cap H^8(\mathbb R^2)}
                         \le e^{-100M_a}.
\end{equation}
For each integer $m\ge0$ and $l\ge l(m)$ one has
$w^i\|D^i q^0\|_\infty\le C_i$ for $i\le m$, with $C_i$
independent of the exterior constants. At fixed scales one has
$w^i\|D^i q^0\|_\infty\le C_{i,L}$ for every $i$ and the
assignment is continuous in the smooth topology.
\end{lemma}

\begin{proof}
Since $W_b(0)=b$ and $\eta_0=1$ on the support of $u(0)$ in
scaled arguments, $G^0=\eta_0(X/R_b)W_e(0)$. Thus $G^0$
has the required range, is one on $|X|\le.6R_b,\ |Y|\le.85$,
and vanishes for $|X|\ge.9R_b$ or $|Y|\ge1.15$.
Take a fixed smooth even nonnegative mollifier $\omega_0$ of
integral one supported in the unit ball. Put
\[
 a=e^{-200M_a},\qquad \omega_a(z)=a^{-2}\omega_0(z/a),
 \qquad q^0(z)=(\omega_a*G^0)(z/w).
\]
The margins give the support and plateau. For each fixed $i$,
\eqref{ep:small} with order $i+2$ gives $\|u(0)\|_{C_b^i}\le1$
for large $l$. Consequently $\|G^0\|_{C_b^i}\le C_i$ by
\eqref{ep:base} with constants depending only on $i,b,\eta_0$.
Use order nine to get the error $C a$ through order eight by
the mean value theorem. Its support has area $O(R_b)$, giving
\eqref{ep:match} and, in particular, (S3) since
$G^0=W_e(0)$ on $|X|\le R_b/2$.
At fixed scales, differentiation on the mollifier instead
gives $C_{i,L}=\|D^i\omega_0\|_1 e^{200iM_a}$ for all $i$.
Local uniform convergence in the data from
Theorem~\ref{ep:tail} gives uniform convergence of $G^0$ on
its common compact support, hence convergence of $q^0$ with
every derivative. The bounds at increasing orders hold for the
same assignment since neither the regularized transport nor the
mollification depends on the order.
\end{proof}

\begin{corollary}[Central strip estimates]\label{ep:inner}
Use the late profile of Theorem~\ref{pk:late} and put
$W_*=W_\ell(t_0)$. Set $W=W_e$ on $[0,t_0]$ and
$W=W_\ell$ on $[t_0,T]$. The two traces agree on the entire
plane. Spatial derivatives through order eight are jointly
continuous and bounded by a fixed constant independent of
$C_M$. The time derivative through spatial order eight is
continuous on each interval, with separate one-sided values
at $t_0$. The profile is even, has values in $[0,1]$, equals
one on $|Y|\le.85$ and vanishes on $|Y|\ge1.15$. Uniformly
for $0\le t\le T$,
\begin{equation}\label{ep:compact}
 \operatorname{supp}(W-W_b)(t)
 \subset\{|X|\le R_{\rm out}/2,\ .85\le|Y|\le1.15\}.
\end{equation}
The residual of $W$ for the true prescribed fields in
\eqref{ep:error} has $C_b^8$ norm at most $e^{-250M_a}$ on
$|X|\le R_b$ on each interval. Moreover
\begin{equation}\label{ep:drift}
 \int_0^T\sup_{X\in\mathbb R,\,|Y|\le.65}
                    |\nu(K_dW)_2|\,dt\le L^{-37}.
\end{equation}
The matrix $A=D(K_dW)(t,0)$ and the profile $q^0$ of
Lemma~\ref{ep:glue} satisfy (S4) and (S5).
\end{corollary}

\begin{proof}
Lemma~\ref{ep:field} gives \eqref{pk:field}, since in particular
$\lambda(d+Q^{C_p})\le\Delta/8$ for $t\ge t_0$ by the clock
bounds. The trace estimate of Theorem~\ref{pk:late} and
\eqref{pk:tail} give \eqref{ep:join} at each fixed order,
using \eqref{nl:bslow} through one additional order.
The graph bound \eqref{pk:graph} gives $|Z|\le1/32$, hence
the margins $.86$ and $1.14$ by \eqref{nl:profile}.
Use Theorem~\ref{ep:tail} with $i=8$ and Theorem~\ref{pk:late},
including \eqref{pk:tail}, for the common trace, regularity and
support. On the early interval
\eqref{ep:small} at order ten bounds the correction in $C_b^8$
by one for large $l$, giving the claimed independence of
$C_M$ in the size bound. On the late interval use
\eqref{pk:error}, \eqref{ep:v0} and the identity \eqref{ep:v1}
for the residual. Only the threshold for $l$ may depend on
$C_M$ in these low-order bounds.

For \eqref{ep:drift} use Lemma~\ref{st:centerlemma} to get
$|(K_d W)_2|\le C\|W-b\|_\infty$ on $|Y|\le.65$.
The late graph bounds imply
$\|W-b\|_\infty\le C\varepsilon_*^2$ on $I$ and
$\|W-b\|_\infty\le C(r+\varepsilon_*^2)$ on $J$.
Using $\nu\,dt=ds$ and Lemma~\ref{ev:clock}, the three
contributions sum to at most
$C(Q^{-1000}+Q^2\varepsilon_*^2+r_0/h)\le L^{-37}$.

For the matrix, \eqref{st:center} gives the absolutely convergent formula
\begin{equation}\label{ep:center}
 A=D(K_d b)(0)+\int_{\mathbb R^2}Dk_d(-X',-Y')
                  \big(W(t,X',Y')-b(Y')\big)\,dX'dY' .
\end{equation}
By Lemma~\ref{st:centerlemma} the base matrix has only the upper
right entry $\beta_0+O(d^{-1-\alpha})$. On $s(t)\le s_e$
the difference $W-b$ is $O(\varepsilon_*^2)$ by the preceding
bounds, \eqref{ep:sloweq} and \eqref{ep:small}. Thus the
matrix differs from the prescribed shear by at most $C_n Q^{-n}$
for every fixed $n$.

On $J$ the region $|X|\le 2d$ is contained in $|X|\le R_-$.
Use Lemma~\ref{st:centerlemma} at zero with the graph estimate
\eqref{pk:graph}. From \eqref{st:centralexp} and
\eqref{st:centralmode} we obtain
\[
 \begin{aligned}
 A_{21}&=\beta_1(\lambda,d)r+
                      O(L^{-75}r+\varepsilon_*^2+r^2),\\
 |A_{11}|+|A_{12}-\beta_0|
       &\le C(r+\varepsilon_*^2+d^{-1-\alpha}).
 \end{aligned}
\]
Here $\beta_1$ is bounded above and below by fixed positive
constants by \eqref{fs:sign}, \eqref{ev:lambda} and the estimate
for $\beta_1$ in that lemma.

To control the derivative, use \eqref{pk:graph} and the local
version of \eqref{nl:profilediff} to get
\[
 \|W_\ell-b\|_{C_b^1(|X|\le2d)}
       \le C(r+\varepsilon_*^2).
\]
The constant here depends only on $\alpha$ and the profile,
since the central graph estimate has coefficient one and $Z_1$
is uniformly bounded through two derivatives by \eqref{fs:graph-mode}
and its following bounds. Consequently $|(K_dW_\ell)_2|\le
C(r+\varepsilon_*^2)$ for $|X|\le d$ by \eqref{ep:pv}.
The horizontal component of $K_dW_\ell$ there is bounded by a
fixed constant. On $J$ we have $\nu^{-1}\le2$ and
$(|\chi|+|b_*|)/\nu\le1$ by the clock bounds for large $l$.
On the support of the gradient in this box $\zeta=1$, so
(H3) and \eqref{ep:physical} bound the exterior fields by $r_0$.
Dividing the late transport equation with its residual by $\nu$
at fixed $X,Y$ thus gives
$|\partial_s W_\ell|\le C(1+|X|)r_0$ for $|X|\le d$.
This derivative is supported in $.85\le |Y|\le1.15$, where
$(1+|X|)|Dk_d|$ has uniformly bounded integral.
Differentiating \eqref{ep:center} gives $|\partial_s A|\le C r_0$,
completing \eqref{st:matrix}. Only the lower threshold on $l$
in these matrix bounds needs to depend on the exterior constants.

The matrix is trace free by the divergence identity for the
velocity. Converging data at fixed scales give local uniform
convergence of the profiles after rescaling the separate time
intervals by Theorems~\ref{pk:late} and \ref{ep:tail}. Since
$t_0$ varies continuously and the traces coincide, the same
convergence holds on the whole interval. In \eqref{ep:center}
one integrates over a fixed compact set separated from zero on
the support of the difference. This gives continuity of $A$ in
time and uniform convergence of the matrices. Lemma~\ref{ep:glue}
gives the remaining continuity in (S5).
\end{proof}

\section{Motion and derivatives inside the preceding plateau}\label{os:sec}

We work in physical variables $x\in\mathbb T^2$ and write
$\mathcal U=J\nabla\Lambda^{\alpha-2}$. We give estimates for the
whole support of a new strip. Its horizontal coordinate in the
preceding frame is allowed to travel through many wavelengths. This
requires comparing the growth along arbitrary paths with the actual
growth at the origin, including its leading coefficient in the
exponent.

\subsection{Inputs and notation}

Fix $1<\alpha<2$. Use the sequence of matrices and estimates in
\eqref{ot:matrix} and \eqref{ot:stretch}, with the following widths for
$i\ge2$ and cutoff radii in the scaled planes,
\begin{equation}\label{os:widths}
 \begin{gathered}
 w_i=\exp(-L_{i-1}^{9/10}),\qquad
 D_i=\exp((\alpha/100)\sqrt{L_{i-1}}),\qquad
 d_i=D_i^{1-q/20},\qquad q=\alpha-1,\\
 \delta_i=w_i/g_{i-1},\qquad
 a_i=H_i(w_i/R_{i-1})^\alpha,\qquad
 \nu_i=a_i/\delta_i^\alpha=H_i(g_{i-1}/R_{i-1})^\alpha .
 \end{gathered}
\end{equation}
These amplitudes agree with the assigned $\widetilde a_i$ in the
finite construction. The normalized rates $\nu_i$ and the stretching
calculation are independent of the widths. At $i=1$ use
\eqref{st:firstscales}, $O_1=\mathrm{Id}$, $\lambda_1=\lambda_f$,
$\nu_1=g_0=1$, $M_0=0$ and $d_1=\mathsf L/8$.
For the local coordinates write
$Z_i=(X_i,Y_i)=\delta_i^{-1}O_i^t x$. When $i=1$ take the horizontal
coordinate modulo $\mathsf L$. Write $U_i=a_i\mathcal U q_i$,
$U_{\le i}=\sum_{n\le i}U_n$ and $U_{<1}=0$.

Fix $j\ge2$ and put $p=j-1$, $l=L_p$, $L=L_j=l^{5/4}$,
$Q=Q_j$. Write $s_i(t)$ for the scaled time on strip $i$. The
physical wave intervals are $J_1=[0,T]$ and
$J_i=\{t:s_{e,i}\le s_i(t)\le0\}$ for $i\ge2$. In integrals
with respect to $ds_i$ we use their images under $s_i$.
Fix $0<T'\le T$.
Except for the prescribed frames and strip profiles, all inputs and
conclusions in this section may be restricted to $[0,T']$. We assume
$L_1$ sufficiently large depending on the fixed parameters. The
exponents in the bounds by powers of $Q$ below, and the constant $c$
in the exponential gains for higher derivatives, are independent of
$C_M$ in $M_{a,i}=Q_i^{C_M}$, though the lower threshold for $L_1$
may depend on $C_M$.

For $i\le p$ assume $q_i$ is continuous in time into $L^1$,
even, $0\le q_i\le1$, and set
$\bar q_i(t,Z)=q_i(t,\delta_i O_i Z)$. In these coordinates $W_i$
denotes the corresponding local profile of Section~\ref{st:sec},
using the localized version of Corollary~\ref{ep:inner} at $i\ge2$
and the rescaling of Theorem~\ref{st:S1} at $i=1$.
Our local assumptions are
\begin{equation}\label{os:plateau}
 \begin{gathered}
 \bar q_i=1\quad (|X_i|\le\sqrt{d_i},\ |Y_i|\le1/2),\\
 \|\bar q_i-W_i\|_{L^2(\{|Z_i|_\infty\le\sqrt{d_i}\})}
       \le e^{-M_{a,i}},\qquad
 |DU_{\le i}(t,0)-M_i(t)|\le 2e^{-L_i^{1/10}} .
 \end{gathered}
\end{equation}
At $i=1$ the first two conditions use the entire horizontal period.
It is enough here that $M_{a,i}\ge Q_i$. Only the profile expansions
used in Lemma~\ref{st:centerlemma} and its proof are needed. More explicitly,
on the indicated square the profile is $b(Y_i)+O_N(Q_i^{-N})$
before $J_i$ for every fixed $N$. On $J_i$ it is given by
\eqref{nl:profile} with
\[
 Z(s_i,\lambda_i X_i,y)
   = r_i^{\rm w} Z_{1,i}(\lambda_i X_i,y)
      +O(L_i^{-75}r_i^{\rm w})+O_N(Q_i^{-N}),\qquad
 r_i^{\rm w}=L_i^{-78} e^{h_i s_i}.
\]
Here $s_1=t-T$ and $s_i=s_i(t)$ for $i\ge2$. The mode $Z_{1,i}$ uses the sign in Proposition~\ref{ev:wave}.
At $i=1$, $r_1^{\rm w}\asymp L_1^{-78}$ and the corresponding
first-strip expansion suffices. For $i\ge2$ the expansion on $J_i$
follows from \eqref{pk:graph} because $\sqrt{d_i}\le R_-$ in
the notation of \eqref{pk:scales}. For $i\ge2$ and
$s_i(t_{0,i})\le s_i(t)\le s_{e,i}$ use the first estimate of
\eqref{pk:graph}. For $0\le t\le t_{0,i}$ use
\eqref{ep:small} at order two,
$H^2(\mathbb R^2)\subset C_b^0(\mathbb R^2)$ and
$\|W_b-b\|_\infty\le C\varepsilon_*^2$ from \eqref{ep:sloweq}.
Both $\varepsilon_*^2$ and $e^{-c_0 L_i/2}$ are smaller
than every fixed inverse power of $Q_i$. The velocities of bounded
profiles can be interpreted distributionally. All pointwise
statements about $U_i$ below are in open constant regions of $q_i$,
where the subtracted kernel is smooth.

For $0<a<1$ write $K_a^O$ for convolution on the torus by $J\nabla$
of the following periodic potential. In the central cell use
\[
 G(x)\varrho((O^t x)_1/a)\varrho((O^t x)_2/a)
\]
with $G$ as in Section~\ref{nl:sec}. This is the rotated cutoff
formula of that section at a physical radius.
Use a cutoff $\varrho$ with
$\|\varrho^{(m)}\|_\infty\le C^{m+1}(m!)^2$. Such a cutoff is obtained
by integrating and normalizing a translated product of two copies of
$\mathbf1_{x>0}\exp(-1/x)$, one reflected. The derivative bound for
the latter function follows from Cauchy's estimate on the complex
circle of radius $x/2$ and
$x^{-m}\exp(-c/x)\le C^m m!$.
For an even scalar $\theta_{\ge j}$, continuous in time into $L^1$
and bounded by $2a_j$, let
\begin{equation}\label{os:ext}
 V_{\rm ext}=U_{\le p}+V_{\rm f},\qquad
 V_{\rm f}=(\mathcal U-K_{\delta_j d_j}^{O_j})\theta_{\ge j}.
\end{equation}
This includes $V_{\rm f}=0$. No derivative of $\theta_{\ge j}$
will enter these estimates. Bounds are uniform over the times on
which the inputs hold. Put
\[
 {\cal P}_p(t)=\{|X_p|\le Q_p^{C_{\rm P}},\
                           |Y_p|\le l^{-30}\}
\]
with any fixed $C_{\rm P}\ge1$. For $p=1$ allow the whole horizontal
period. We use lifts to the plane for segments and trajectories
in this set.

\subsection{Spatial derivative bounds}

From the frame estimates $g_i\ge g_{i-1}/2$, $g_i\ge1/2$
and $g_i(t)\le 2R_i$ we have
\begin{equation}\label{os:separation}
 \nu_i\le4H_i,\qquad
 \delta_i/\delta_{i-1}\le e^{-(9/10)L_{i-1}^{9/10}}
       \quad(i\ge2),\qquad
 \sum_{n\le i}H_n\le 2H_i .
\end{equation}
The ratio estimate follows by inserting $w_i/w_{i-1}$
and using $L_{i-2}=L_{i-1}^{4/5}$, with the polynomial first
scale treated separately. In particular for $p\ge2$ the
$2\delta_p$-neighbourhood of $\mathcal P_p$ is well inside
all earlier plateaux in \eqref{os:plateau}.

\begin{lemma}\label{os:high}
On $\mathcal P_p$ we have $\|DV_{\rm ext}\|\le C H_p$, and, for
$m\ge2$,
\begin{equation}\label{os:gevrey}
 \delta_j^{m-1}\|D^m V_{\rm ext}\|
 \le C^{m+1}(m!)^2
    \left[H_p(\delta_j/\delta_p)^{m-1}
                  +\nu_j d_j^{-q-m}\right]
 \le Q^{Cm}(m!)^2 e^{-c\sqrt l(m-1)} .
\end{equation}
In the whole torus, for $m\ge0$,
\[
 \delta_j^{m-1}\|D^m V_{\rm f}\|_\infty
    \le C^{m+1}(m!)^2\nu_j d_j^{-q-m}.
\]
\end{lemma}

\begin{proof}
The periodic velocity kernel is the periodization of $J\nabla G$.
Indeed its heat integral differentiates away the constant mode.
Off the lattice the absolute heat integral of a single differentiated
Gaussian with the fractional weight is bounded by
$C|x|^{-1-\alpha}$, which is summable over the distant translates
because $\alpha>1$. At zero subtract the constant test value by
oddness and use $\alpha<2$. This proves the identity with the
principal value interpretation. For $x\ne0$, Cauchy's estimate on
a complex polydisc of radius $c|x|$ gives
\[
 |D^m J\nabla G(x)|\le C^{m+1}m!|x|^{-1-\alpha-m}.
\]
In the difference with $K_a^O$, $0<a<1$, the central translate
cancels for $|x|<a/2$. On the cutoff annulus its derivatives
satisfy the same bound with $m!$ replaced by $(m!)^2$ by the
product rule, since all derivatives of the cutoff are supported
where $|x|\asymp a$. Integrating over the annulus and the complement
and summing the translates gives the $L^1$ bound
$C^{m+1}(m!)^2a^{-q-m}$ for the differentiated difference kernel.
Multiplication by $2a_j$ proves the estimate for $V_{\rm f}$.

For $i\le p$ and any point of $\mathcal P_p$, $q_i$ equals one
in a ball of radius $\delta_i/4$ about the point. Subtract one
on the whole torus. Then differentiation under the integral gives
\[
 \|D^m U_i\|\le C^{m+1} m! a_i\delta_i^{-q-m}
       =C^{m+1} m!\nu_i\delta_i^{1-m}.
\]
Summing for $m\ge1$ gives the remaining assertions by
\eqref{os:separation}. The $V_{\rm f}$ derivative with $m=1$
is smaller than every fixed inverse power of $Q$.
\end{proof}

\subsection{The wave over the plateau}

For this subsection abbreviate $Z=Z_p=(X,Y)$, $\nu=\nu_p$,
$O=O_p$, $\delta=\delta_p$, $\lambda=\lambda_p$ and
$r=r_p^{\rm w}$. Write $g_-=g_{p-1}$ and
$M_-=M_{p-1}$. Let $U=G_0*p_{\rm b}$ be the horizontal shear
from Section~\ref{fs:sec}, where $p_{\rm b}=-b'$.
Define $\beta_1$ by taking $\lambda_f$ and the uncut kernel in
the coefficient in \eqref{st:centralmode},
\[
 \beta_1=2\lambda_f^2\int_E p_{\rm b}(y)
                G_{\lambda_f}(y)\operatorname{Re}e_+(y)\,dy .
\]
Here $\lambda_f$ and $e_+$ belong to the $p$-th strip.
The coefficient stays between two fixed positive constants.
Use the small error $\mathfrak e=Q_p^{-500}$ for $p\ge2$
and $\mathfrak e=l^{-500}$ for $p=1$.

\begin{lemma}[Velocity at arbitrary horizontal positions]\label{os:plateauder}
On $\mathcal P_p$ define
\[
 B(t,Z)=\delta^{-1}O^t\big(V_{\rm ext}(t,\delta O Z)
                                     - M_-\delta O Z\big).
\]
It is odd. Before $J_p$,
\[
 \|D_Z(B-\nu(U(Y),0))\|\le C\mathfrak e .
\]
On $J_p$ we have
\begin{equation}\label{os:expanded}
\begin{aligned}
 \nu^{-1} B &= (U(Y),0)+O(r+\mathfrak e),\\
 \nu^{-1}D_Z B
 &=\begin{pmatrix}
 O(r+\mathfrak e) & \beta_0+O(l^{-30})\\
 \beta_1 r\cos(\lambda X)+O(l^{-30}r+\mathfrak e)
                      & O(r+\mathfrak e)
 \end{pmatrix}.
\end{aligned}
\end{equation}
The same matrix expansion at $Z=0$ holds with
$O^t(M_p-M_-)O/\nu$ on the left. The last assertion follows
also from the strip wave expansion and \eqref{ot:matrix}.
\end{lemma}

\begin{proof}
For $p\ge2$, the proof of Lemma~\ref{os:high} gives
$\|D^2U_{<p}\|\le C H_{p-1}/\delta_{p-1}$ on $\mathcal P_p$.
By \eqref{os:plateau}, \eqref{os:separation} and the mean value theorem,
\[
 \|D U_{<p}-M_-\|
 \le 2e^{-L_{p-1}^{1/10}}
   +C H_{p-1} Q_p^{C_{\rm P}}\delta_p/\delta_{p-1}.
\]
Both terms are smaller than any fixed power of $Q_p^{-1}$.
For $p=1$ this difference vanishes. The far field has the same
smallness in derivative by Lemma~\ref{os:high}. These odd field
errors in $B$ itself cost at most an extra factor $|Z|$, bounded by
a fixed power of $Q_p$, also on a centred first period. On $J_p$
we may divide by $\nu$ as $\nu\ge H_p/2$.

For the $p$-th contribution change variables to its scaled period.
The scaled field $\delta^{-1}O^t U_p$ carries a factor $\nu$.
The comparison with the uncut plane field of $W_p$ on $\mathcal P_p$
costs, in the scaled field and its first derivatives, at most
\[
 C\nu\big(e^{-M_{a,p}}+d_p^{-q/2}\big).
\]
Indeed both profiles are one near each observation point.
On the ball of radius $\sqrt{d_p}/4$ subtract the two profiles and
use Cauchy--Schwarz with the kernel off a ball of radius $1/4$.
Outside the larger ball the absolute kernel integrals are
$O(d_p^{-q/2})$, also for the periodic copies. At $p=1$ extend
$W_p$ periodically in $X$ and by zero in the vertical direction
off the central period. This argument is local on the horizontal
circle. By \eqref{st:firstscales}, $d_1^{-q/2}=o(l^{-500})$.
Before $J_p$ use the same splitting for the stated approximation
by the shear, choosing $N$ sufficiently large to cover the factor
$\nu\le4H_p$.

For the late estimate use the graph expansion in \eqref{nl:profile}.
We may take the whole leading periodic wave in this calculation,
since a change outside the comparison square costs only the same
tail estimate. For the field and its first derivatives the error
after linearization is $O(l^{-75}r+r^2+\mathfrak e)$ after
division by $\nu$. This follows by integrating the kernel over the
vertical segments from each $y$ to $y+Z(t,\lambda X',y)$ in graph
notation. The integrals of two kernel derivatives in the horizontal
variable are uniformly bounded for the vertical separations involved.
Here $Z(t,\cdot,\cdot)$ denotes the graph displacement, as distinct
from the pair of spatial coordinates. The linear contribution to
the bottom left entry at $Y=0$ is
\[
 2r\lambda^2\operatorname{Re}
   \left(e^{i\lambda X}\int_E p_{\rm b}(y)G_\lambda(y)e_+(y)\,dy\right).
\]
This is \eqref{st:centralmode} with the full kernel.
The integral is real because $\operatorname{Im}e_+$ is even.
Changing $Y$ from zero costs $O(r|Y|)$, and changing $\lambda$
in the coefficient to $\lambda_f$ costs $O(r|\lambda-\lambda_f|)$
by the heat formula on a compact range away from zero. On $J_p$
the latter cost is $O(l^{-30}r)$ by \eqref{ev:lambda}, with
no change at $p=1$. The other linear terms cost $O(r)$,
and $U'(Y)=\beta_0+O(|Y|)$. This proves \eqref{os:expanded}.
At zero the difference between $DV_{\rm ext}$ and $M_p$ is
bounded by \eqref{os:plateau} and Lemma~\ref{os:high}, which proves
the central assertion.
\end{proof}

\subsection{A common bound for all paths}

Let $\mathsf D(t)$ be any bounded measurable selection from the
closed convex hull of
\[
  \{DV_{\rm ext}(t,x),\,DU_{\le p}(t,x):x\in\mathcal P_p(t)\}.
\]
This choice permits an independent position on each
piece of a trajectory and the averaged derivative on a segment
joining two trajectories.

\begin{proposition}[Comparison with central stretching]\label{os:prop}
Let $P(t,u)$ denote the fundamental matrix for $\dot v=\mathsf D v$.
For every $0\le u\le t\le T'$,
\begin{equation}\label{os:propbound}
  \|P(t,u)\|=\|P(u,t)\|
          \le Q^5\,g_p(t)/g_p(u)
\end{equation}
in the Euclidean operator norm. In particular the constant in this
estimate is independent of the number of pieces in the path.
\end{proposition}

\begin{proof}
The trace is zero, so $P$ has determinant one and the singular
values are reciprocal. It suffices to estimate the forward propagator.
Put $w=g_-^{-1}O^tv$, $\chi_-=(\log g_-)'$,
$b_-=(O^t M_- O)_{12}+(O^t M_- O)_{21}$. Then
\[
  w'=\left[\begin{pmatrix}0&b_-\\0&-2\chi_-\end{pmatrix}
                   + O^t(\mathsf D-M_-)O\right]w.
\]
The centre vector $v_c=g_-^{-1}O^t F_p e_1$ has the analogous
equation with $M_p$ replacing $\mathsf D$. Recall from the proof
of \eqref{ot:stretch} that before $J_p$,
$|v_c-e_1|\le Q_p^{-470}$, and on $J_p$,
\begin{equation}\label{os:central}
 v_{c,1}>0,\qquad z=v_{c,2}/v_{c,1}\ge-l^{-350},\qquad
 |v_c|=g_p/g_- .
\end{equation}
For clarity the lower slope bound follows directly since on
$[-l^{-200},0]$ the right side of the slope equation is at least
$-Cl^{-400}$, the initial slope is at least $-2Q_p^{-470}$
(or zero at $p=1$), and $J_p$ has $s_p$-length $O(l^{41})$.
The upper bound by $C(\sqrt r+l^{-150})$ from that equation keeps
the first component positive.

Before $J_p$ use the triangular part of the equation for $w$,
including the full upper right entry of
$O^t(\mathsf D-M_-)O$. This additional entry is bounded by $C H_p$
by Lemma~\ref{os:high}. Its diagonal propagator entries are $1$ and
$(g_-(u)/g_-(t))^2\le4$, while the upper right is at most
$C H_p T\le Q_p^3$ for large $l$ since $H_p\le Q_p^{25/9}$.
The remaining entries are $O(Q_p^{-500})$ by
Lemma~\ref{os:plateauder}. Duhamel's formula gives a bound $2Q_p^3$
for the propagator in $w$ over this interval, by absorbing a term
bounded by $C Q_p^3 T Q_p^{-500}$ times its supremum.

On $J_p$ use $s=s_p$ and write $w_s=Cw$, $v_{c,s}=C_c v_c$.
The triangular contribution after division by $\nu$ is
$O(H_{p-1}/H_p)=O(Q_p^{-1})$ or zero in the first strip. Thus
\[
 \begin{gathered}
 |C_{11}|+|C_{22}|\le C'(r+l^{-400}),\qquad
 |C_{12}-\beta_0|\le C'l^{-30},\\
 |C_{21}|\le \beta_1 r+C'(l^{-30}r+l^{-400}),\qquad
 |(C_c)_{21}-\beta_1 r|\le C'(l^{-30}r+l^{-400}).
 \end{gathered}
\]
The first two inequalities apply to $C_c$ as well. Importantly,
the coefficient $\beta_1$ is the same in the two estimates for
the lower left entries.

Set
\[
 \eta=\sqrt{(\beta_1r+l^{-200})/\beta_0},\qquad
 d_*=l^{-30}\eta+r+l^{-100},\qquad N=(\eta^2 w_1^2+w_2^2)^{1/2}.
\]
Then $\eta$ is nondecreasing,
$c l^{-100}\le\eta\le C'l^{-39}$, and
$\int_{J_p}d_*\,ds=O(l^{-29})$ since
$\int\sqrt r\,ds\le C'l$ and $\int r\,ds\le C'l^{-38}$.
For nonzero solutions,
\[
 (\log N)_s
  \le \eta_s/\eta+\max(|C_{11}|,|C_{22}|)
        +\tfrac12|\eta C_{12}+\eta^{-1}C_{21}|
  \le \eta_s/\eta+\beta_0\eta+C'd_*.
\]
For the central solution take $m_c=\eta v_{c,1}+v_{c,2}$.
By \eqref{os:central} it is positive and comparable to
$\eta v_{c,1}+|v_{c,2}|$. Subtracting $\beta_0\eta m_c$ from
its derivative gives
\[
 \big(\eta_s+\eta(C_c)_{11}+(C_c)_{21}-\beta_0\eta^2\big)v_{c,1}
 +\big(\eta((C_c)_{12}-\beta_0)+(C_c)_{22}\big)v_{c,2}.
\]
The first parenthesis is at least $-C'd_*\eta$, since
$l^{-200}\le C'l^{-100}\eta$. The second has size at most
$C'd_*$. Hence $(\log m_c)_s\ge\beta_0\eta-C'd_*$.

Integrating on any subinterval of $J_p$ cancels
$\int\beta_0\eta\,ds$ between the two inequalities. Converting $N$
and $m_c$ to Euclidean norms and using the endpoint ratio of $\eta$
costs only a power of $l$. Thus for $u\le t$ there,
\[
 |w(t)|\le l^{C'} |w(u)|\,|v_c(t)|/|v_c(u)|.
\]
Together with the earlier interval and \eqref{os:central}, the loss
is at most $C'Q_p^3 l^{C'}\le Q^5$. Restoring $g_-$ proves
\eqref{os:propbound}.
\end{proof}

\subsection{Confinement of supports and inverse images}

\begin{proposition}[Perturbed paths]\label{os:trajectories}
Consider a path in the torus on $[0,t]$, $t\le T'$, absolutely
continuous on each of finitely many pieces, with jumps at the
division times. Suppose that on the open pieces
$\dot x=U_{\le p}(u,x)+F(u)$, and
\begin{equation}\label{os:budget}
 \frac{|x(0)|}{\delta_j(0)}
  +\int_0^t\frac{|F(u)|}{\delta_j(u)}\,du
  +\sum_{0<u\le t}\frac{|x(u+)-x(u-)|}{\delta_j(u)}
     \le \exp(l^{17/20}).
\end{equation}
At a terminal jump the outgoing value is the endpoint. A jump at
zero is incorporated into $x(0)$ by taking its outgoing value.
One may charge instead the sum of the incoming distance to zero and
the initial jump size, by the triangle inequality. Use the
shortest lifts for the initial position and jumps. Then throughout,
including both sides of jumps,
\begin{equation}\label{os:support}
 \begin{array}{ll}
 |X_p|+|Y_p|\le e^{-(7/10)l^{9/10}}
       &\text{before }J_p,\\
 |X_p|\le l^6,\quad |Y_p|\le l^{-37}
       &\text{on }J_p .
 \end{array}
\end{equation}
This applies to paths of $V_{\rm ext}$ with additional forces and
jumps within half the budget in \eqref{os:budget}. It applies to
the true flow provided its velocity beyond $U_{\le p}$ obeys
$|F|\le Q^C\delta_j$ on the path and the initial position is
within half that budget.
\end{proposition}

\begin{proof}
We work up to a possible first exit from $\mathcal P_p$ and use
continuous lifts on the open pieces. In the $p$-th frame,
\[
 Z'=\begin{pmatrix}2\chi_-&b_-\\0&0\end{pmatrix} Z
                +B(t,Z)+\delta^{-1}O^t F
\]
where $B$ uses the zero choice for $V_{\rm f}$. The sum of the
initial size, integrated forcing and jump sizes in this frame is
at most
\[
 e^{-(9/10)l^{9/10}+l^{17/20}}
       \le e^{-(8/10)l^{9/10}}
\]
by \eqref{os:separation}. Before $J_p$, include
$\nu U(Y)/Y$ in the upper right entry, taking $\nu U'(0)$ at zero.
The remaining term from $B$ is bounded by
$C Q_p^{-500}|Z|$ by oddness and Lemma~\ref{os:plateauder}.
For $Z/g_-^2$ the triangular part therefore has diagonal
$0,-2\chi_-$ and upper right bounded by $C H_p$. Its propagator
is bounded by $2Q_p^3$ just as in Proposition~\ref{os:prop}.
Including the linear error along the path costs at most another
factor two. Since $g_-\ge1/2$, variation of constants, including
the jumps, gives
\[
 |Z|\le C Q_p^3 g_-^2 e^{-(8/10)l^{9/10}} .
\]
Here $g_-\le2e^{C_H l^{4/5}}$. This proves the first estimate with
room to spare, also at the beginning of the late interval.
For $p=1$ that interval begins at time zero.

On $J_p$, the second component of \eqref{os:expanded} and
$\nu\,dt=ds_p$ give
\[
 |Y|\le 2e^{-(7/10)l^{9/10}}
           +C\int_{J_p}(r+\mathfrak e)\,ds_p\le l^{-37}.
\]
Also $\nu^{-1}(|\chi_-|+|b_-|)\le C/Q_p$ on the late interval,
with zero left side at $p=1$. By $|U(Y)|\le C|Y|$ and
$|J_p|_{s_p}\le C l^{41}$, integration of the horizontal equation
gives $\sup|X|\le C(1+l^{41}l^{-37})\le l^6$.
The bounds persist through an exit jump since its entire size is
included. They preclude an exit, including a wrap in the first
period because $l^6\ll\mathsf L$. The two applications follow from
Lemma~\ref{os:high} and $T Q^C=o(\exp(l^{17/20}))$.
\end{proof}

\subsection{Admissibility of the smooth exterior field}

\begin{corollary}\label{os:H3}
Suppose additionally that $DU_{\le p}(t,0)=M_p(t)$ on the prefix.
Put $R_b=D_jQ^{1000}$ and define
\[
 V_0^\circ(t,Z)=
  \delta_j^{-1}O_j^t\big(
 V_{\rm ext}(t,\delta_j O_j Z)-M_p(t)\delta_j O_j Z\big)
       \qquad (|Z|_\infty\le 2R_b).
\]
This field satisfies (H3) with $D=D_j$, $d=d_j$ and a constant
$C_V$ depending only on the kernel, the fixed cutoff and the fixed
plateau margin $\gamma=1/16$. The lower threshold on $l$ may depend
on the other fixed constants.
\end{corollary}

\begin{proof}
The whole box lies in $\mathcal P_p$ by \eqref{os:separation}.
The field is odd and divergence free by symmetry and zero trace.
Continuity in time with all spatial derivatives on the box follows
by the subtracted integral in Lemma~\ref{os:high}, separating off
the common plateau at each time. Indeed for a fixed strip the
minimum plateau radius in physical space on the time interval is
positive. The kernel can be smoothly cut off inside that radius
when acting on $q_i-1$. The far part is a smooth kernel depending
continuously on the frame and the positive cutoff radius.

At derivative order $m\ge0$ put $a=\max(2,m)$ for this proof.
Taylor's formula at zero and the exact equality for the first
derivative give the following bound on the contribution of
$U_{\le p}-M_p x$,
\[
 C^{m+1}(m!)^2 H_p R_b^{a-m}
                   (\delta_j/\delta_p)^{a-1}.
\]
For $m\ge2$ this is the older part of \eqref{os:gevrey}.
The use of the exact derivative is relevant because the side of
the box increases with $l$. By \eqref{os:separation},
\[
 H_p R_b^{a-m} d_j^m D_j^{q/2}
                  (\delta_j/\delta_p)^{a-1}\le 1
\]
for all $m\ge0$ once $l$ is sufficiently large. Indeed the
logarithm is bounded above by $C'a\sqrt l-(9/10)(a-1)l^{9/10}$.
For the far contribution use Lemma~\ref{os:high} and
$\nu_j d_j^{-q}\le 4Q^3 D_j^{-q(1-q/20)}\le D_j^{-q/2}$.
Thus
\[
 \|D_Z^m V_0^\circ\|_\infty\le
       C_V^{m+1}(m!)^2d_j^{-m}D_j^{-q/2}.
\]
Only the kernel and cutoff derivative bounds and the fixed
separation from the older gradients enter the base $C_V$.
\end{proof}

\section{A global comparison profile for a moving strip}\label{gb:sec}

We use the moving strip frame of \cite[Section~6]{Xu}, based on
\cite{Silvestre}. Our comparison on the whole torus has two
parts. A transported transverse coordinate controls the self-interaction
of a long unmodulated strip. The localized wave changes this profile only
in a central box. We use a local energy estimate only between
fields whose velocities have already been bounded.

Fix a moving strip $j\ge2$, let $p=j-1$, and write $g=g_p$,
$R=g(T)$, $\delta=w/g$, $a=a_j=H(w/R)^\alpha$ and
$\nu=a\delta^{-\alpha}$. Throughout this section $1<\alpha<2$,
$q=\alpha-1$, $\beta=2-\alpha$,
\[
 w=e^{-l^{9/10}},\qquad D=e^{(\alpha/100)\sqrt l},\quad
 d=D^{1-q/20},\qquad R_b=DQ^{1000},\qquad M_a=Q^{C_M}.
\]
Choose the bump in the definition of the strip profile $b$ and the
cutoff $\eta_0$ of \eqref{ep:base} of Gevrey class two. For instance one can
rescale the product of $e^{-1/t}{\bf1}_{t>0}$ and
$e^{-1/(1-t)}{\bf1}_{t<1}$ to a prescribed interval. Integrals,
products and fixed dilations preserve the derivative bounds
$C^{m+1}(m!)^2$. The bounds for the exponential at zero follow from
Cauchy's inequality on the circle of radius $t/2$ and
$\sup_{t>0}t^{-m}e^{-c/t}\le c^{-m}m!$.
Use $0\le\eta_0\le1$, even, with
\[
 \eta_0=1\text{ on }[-.6,.6],\qquad
 \operatorname{supp}\eta_0\subset[-.9,.9].
\]
The initial value of the
unmodulated strip in physical coordinates is
\begin{equation}\label{gb:initial}
 B^0(z)=\eta_0(z_1/(wR_b)) b(z_2/w),
\end{equation}
extended periodically from the central period cell.

Fix $C_M\ge8$. Work on a prefix $[0,T']$ with $0<T'\le T$,
under the hypotheses of Section~\ref{os:sec}, including
\eqref{ot:stretch} for the prescribed frames on $[0,T]$,
\eqref{os:plateau} and the stated profile expansions on the
prefix, and $|a q_j+\theta_{>j}|\le2a$. All actual scalar fields
are even and continuous in time into $C^\infty$ on the whole
torus on this prefix. Their smooth norms may be arbitrarily large.
Every lower threshold on $l$ in this section can depend on $C_M$
and the fixed parameters, uniformly in $T'$ and in these histories.
We use $K=K_{\delta d}^{O}$ for the compact physical kernel and $K_d$
for the corresponding scaled kernel. Let $V_{\rm ext}$ be the actual
exterior field in \eqref{os:ext}, namely
\[
 V_{\rm ext}=U_{\le p}+(\mathcal U-K)(a q_j+\theta_{>j}).
\]
This odd divergence-free field is continuous in time into
$C^\infty$ at fixed scales, by differentiating the potential
convolutions on the inputs. We construct the global profile only
after the smooth histories have been supplied. The map choosing
the initial data uses \eqref{gb:initial} and the local packet.

\subsection{Test directions along the exterior flow}

Write $\Phi_{t,u}$ for the map from time $t$ to time $u$ of
$V_{\rm ext}$, and $\mathcal S(t)=\Phi_{0,t}(\operatorname{supp} B^0)$.
By Lemma~\ref{os:high}, the initial radius in units of $w$ and
the integral of $|V_{\rm f}|/\delta$ are bounded in sum by
$2R_b+TQ^C$. Proposition~\ref{os:trajectories} therefore puts
the whole support in the tube $\mathcal P_p(t)$ and gives
\eqref{os:support}. Put
\[
 h=\exp(l^{1/3}),\qquad Y_t(z)=(\Phi_{t,0}z)_2/w .
\]
Only $dY_t$ will be used. This one-form is independent of the
choice of a local lift. Its pullback by $\Phi_{s,t}$ equals $dY_s$.

For $z,z'\in\mathcal S(t)$ with $|z-z'|\le2h\delta(t)$,
\begin{equation}\label{gb:geometry}
 \delta(t)|dY_t(z)|\le Q^5,\qquad
 \delta(t)|dY_t(z)-dY_t(z')|\le e^{-c\sqrt l}.
\end{equation}
In fact, the backward first variation from $t$ to $s\le t$
has norm at most $Q^5\delta(s)/\delta(t)$ by \eqref{os:propbound},
and $\delta(0)=w$. For the second estimate take the two backward
paths in the central lift of the tube. The bound \eqref{os:support}
ensures that their final difference is the short lift, even at
$p=1$ since $l^6\ll\mathsf L$.
Their difference solves the linear equation with $DV_{\rm ext}$
averaged on the joining segment, which stays in the convex lifted
tube. Thus the distance at $s$ is at most $2hQ^5\delta(s)$.
By \eqref{os:gevrey} the coefficient matrices along the two paths
differ by at most $h Q^C e^{-\tilde c\sqrt l}$. The variation of
constants formula for the difference of the first variations
places this error between two backward propagators with product
of norms at most $Q^{10}w/\delta(t)$. Integrating for at most
$T\le Q$ and dividing by $w$ proves \eqref{gb:geometry}.

Let $P(s,u)$ run over the propagators of
Proposition~\ref{os:prop}, from $u$ to $s$. Define
\begin{equation}\label{gb:future}
 E_t=\bigcup_{t\le u\le T',\,P} P(t,u)\delta(u)\overline B(0,1),
 \qquad
 \mathcal V_t(z)=hE_t\cap\{v:|dY_t(z)v|\le1\}.
\end{equation}
These sets are balanced, meaning they are invariant under sign
change and contraction towards zero. The inclusion of $u=t$ and
\eqref{os:propbound} give
$\delta(t)\overline B(0,1)\subset E_t\subset
Q^5\delta(t)\overline B(0,1)$. Concatenating at $t$ with a support
trajectory on $[s,t]$ gives $D\Phi_{t,s}(z)E_t\subset E_s$.
Consequently, for $z\in\mathcal S(t)$,
\begin{equation}\label{gb:contract}
 \begin{gathered}
 Q^{-5}\delta(t)\overline B(0,1)\subset \mathcal V_t(z)
       \subset hQ^5\delta(t)\overline B(0,1),\\
 D\Phi_{t,s}(z)\mathcal V_t(z)\subset \mathcal V_s(\Phi_{t,s}z) \qquad (s\le t).
 \end{gathered}
\end{equation}
For the points in \eqref{gb:geometry} we also have
\begin{equation}\label{gb:parallel}
 \mathcal V_t(z)\subset (1+\epsilon_l)\mathcal V_t(z'),\qquad
 \epsilon_l=e^{-c_2\sqrt l}.
\end{equation}
Indeed, pairing $dY_t(z')-dY_t(z)$ with a test vector costs at most
$hQ^5 e^{-c\sqrt l}$. The set $E_t$ is independent of the base point.

\subsection{Transport and self-interaction}

Write $V=V_{\rm ext}$. All functions tested below are smooth in
space. We need only orders $m\le Q^{C_M+1}$. In particular
$\log m=O_{C_M}((\log L)^2)=o(l^{1/3})$ for $m\ge1$.
Define
\[
 [f]_{k,t}=\sup_{z\in\mathcal S(t),\,v_i\in \mathcal V_t(z)}
              |D^k f(z)[v_1,\dots,v_k]|,\qquad
 \|f\|_{m,t}=\max_{0\le k\le m}\frac{[f]_{k,t}}{A^k(k!)^\sigma},
 \quad A=Q^{C_{\rm a}},\quad \sigma=4.
\]
We may take $C_{\rm a}=7$, independently of $C_M$.
For scalar inputs supported in $\mathcal S(t)$, this controls ordinary derivatives
on the whole torus by the first inclusion in \eqref{gb:contract}. In particular a fixed
low derivative costs $\delta^{-k}Q^{C_k}$. By \eqref{gb:contract} and $Y_0=z_2/w$,
at time zero a test vector has vertical component of length at most $w$
and horizontal component of length at most $hQ^5w$. Since $R_b\gg
hQ^5$, the Gevrey-two bounds on the two factors of $B^0$ give
$\|B^0\|_{m,0}\le1$.

First, for $f$ supported in $\mathcal S(u)$, $u\le t$,
\begin{equation}\label{gb:propagate}
      \|f\circ\Phi_{t,u}\|_{m,t}\le 2\|f\|_{m,u}.
\end{equation}
Here is a direct jet estimate. Write $F(s)=f\circ\Phi_{s,u}$.
Propagate any $k$ test vectors at $z\in\mathcal S(t)$ back along
$x(s)=\Phi_{t,s}z$ by $v_i'=DV(s,x(s))v_i$.
They stay in $\mathcal V_s(x(s))$ by \eqref{gb:contract}. Differentiating the equation
$(\partial_s+V\cdot\nabla)F=0$ gives
\[
 \frac{d}{ds}D^kF(s,x(s))[v_1,\ldots,v_k]
  =-\sum_{I\subseteq\{1,\ldots,k\},\ |I|\ge2}
   D^{k-|I|+1}F[D^{|I|}V[v_I],v_{I^c}].
\]
Terms with one derivative on the drift cancel against $v_i'$.
For $r=|I|\ge2$, \eqref{os:gevrey} and the two ball bounds in \eqref{gb:contract} give
$D^rV[v_I]\in e^{-c_2\sqrt l(r-1)}\mathcal V_s(x(s))$. The norm
denominators increase with the order. With
$M=\sup_{u\le s\le t}\|F(s)\|_{m,s}$, finite by smoothness at
fixed scales, integrate this identity from $u$ to each endpoint
in the interval to get
\[
 M\le\|f\|_{m,u}+
 TM\sum_{r=2}^m m^r e^{-c_2\sqrt l(r-1)}\le\|f\|_{m,u}+M/2 .
\]
The last inequality holds uniformly up to the allowed order. This
proves \eqref{gb:propagate}.

Second, define the dimensionless potential and bracket at each fixed time,
with $O=O_j(t)$, by
\[
 \mathcal P_t f(z)=\int_{\mathbb R^2}G_d(O^t X) f(z-\delta X)\,dX,
 \qquad
 \mathcal B_t(f,g)=\delta^2 J\nabla\mathcal P_t f\cdot\nabla g .
\]
Thus $aKf\cdot\nabla g=\nu\mathcal B_t(f,g)$ for the physical
kernel $K$, by homogeneity of $G$ and the two spatial derivatives.
For $f,g$ supported in $\mathcal S(t)$ one has
\begin{equation}\label{gb:power}
 [\mathcal P_t f]_{k,t}
   \le C h^{2-\alpha} A^k(k!)^\sigma \|f\|_{m,t}
                          \qquad(1\le k\le m),
\end{equation}
\begin{equation}\label{gb:bracket}
 \|\mathcal B_t(f,g)\|_{m-1,t}
   \le C Q^C h^{1-\alpha} A^2m^{2\sigma}
                 \|f\|_{m,t}\|g\|_{m,t} \qquad(m\ge1).
\end{equation}

To prove \eqref{gb:power}, split the kernel in $X$ using a radial Gevrey-two cutoff
equal to one on $|X|\le h$, zero for $|X|\ge2h$. Here $2h<d/2$.
The near kernel has $L^1$ norm at most $Ch^{2-\alpha}$.
Pass the derivatives to $f$ at fixed $X$. Wherever its derivatives
are nonzero, $z-\delta X\in\mathcal S(t)$, so \eqref{gb:parallel}
costs at most $(1+\epsilon_l)^k\le2$. The far kernel $G^{\rm f}$
satisfies
\[
     \|D^k G^{\rm f}\|_1
          \le C^{k+1}(k!)^2 h^{2-\alpha-k}\qquad (k\ge1).
\]
This follows by the cutoff product rule on annuli of sizes $h,d$
and integration of $r^{1-\alpha-k}$ over $r\ge h$. The latter
integral is finite at $k=1$ since $\alpha>1$.
Integrate by parts on the far term. Each direction costs at most
$hQ^5$ in the $X$ variable, canceled in its power of $h$ by
one kernel derivative. Taking $C_{\rm a}$ large proves \eqref{gb:power}. No estimate
for the zeroth derivative of the far potential is needed.

For the determinant in \eqref{gb:bracket}, at any fixed $z$ take orthogonal unit
vectors $e_T,e_N$ with $dY_t(z)e_T=0$. Both
\[
       h\delta e_T,\qquad
       \delta e_N/(1+\delta|dY_t(z)|)
\]
belong to $\mathcal V_t(z)$. Thus for any two covectors $\xi,\zeta$,
\[
 \delta^2|\det(\xi,\zeta)|
   \le 2(1+\delta|dY_t|)h^{-1}
           \sup_{v\in \mathcal V_t(z)}|\xi(v)|\sup_{v\in \mathcal V_t(z)}|\zeta(v)|.
\]
Use this inequality \emph{after} differentiating the bracket in constant
directions. Each term pairs two covectors, obtained by freezing all
but the last slot in derivatives of orders $r+1,k-r+1$ of the two
factors. For $k\le m-1$ gain $C Q^C/h$ by \eqref{gb:geometry}, then use \eqref{gb:power}.
The two extra derivative weights cost at most $A^2m^{2\sigma}$.
The remaining sum is bounded by
$\sum_{r=0}^k\binom{k}{r}^{1-\sigma}\le C$.
This proves \eqref{gb:bracket} and shows the exact use of the exponent
$(2-\alpha)-1=1-\alpha<0$.

\subsection{Finite expansions of the global unmodulated profile}

For a physical function write
\[
 |f|_{m,\delta}=\max_{|\gamma|\le m}
          \delta^{|\gamma|}\|\partial^\gamma f\|_\infty.
\]
We use spatial derivatives only in this notation.
\begin{proposition}\label{gb:bare}
For all sufficiently large $l$ there is a spatially smooth even
profile $B$ with $B(0)=B^0$, continuous in time with all
spatial derivatives and $C^1$ in time, such that
\begin{gather}
 \operatorname{supp}B(t)\subset\mathcal S(t),\qquad
 |B(t)|_{40,\delta(t)}\le Q^{C_{\rm b}},\label{gb:regular}\\
 \left|\partial_t B+(V_{\rm ext}+a KB)\cdot\nabla B
          \right|_{40,\delta(t)}\le e^{-50000M_a}.
 \label{gb:residual}
\end{gather}
Here $C_{\rm b}$ is independent of $C_M$. On any open set where
$B^0$ is constant, $B(t)$ takes that same value on the image of
the set under $\Phi_{0,t}$.
\end{proposition}

\begin{proof}
Set $n=\lceil M_a\rceil$, $m_*=41+n$, and write
$T_{t,u}f=f\circ\Phi_{t,u}$. Recursively set
\[
 \begin{split}
 B_0(t)&=T_{t,0}B^0,\\
 B_i(t)&=-\int_0^t \nu(u) T_{t,u}
          \sum_{r+s=i-1}\mathcal B_u(B_r(u),B_s(u))\,du
                         \qquad(1\le i\le n).
 \end{split}
\]
All time integrations are of ordinary smooth spatial functions
with continuous time dependence at fixed scales. The bracket
vanishes off the support of the second argument. Induction gives
$\operatorname{supp} B_i(t)\subset\mathcal S(t)$. On the advected image
of any open set where $B^0$ is constant, $B_i=0$ for $i\ge1$,
since the second argument is spatially constant there. Oddness of
the drift and evenness of the potential give evenness of every
coefficient.

For $b_i=\sup_{0\le t\le T'}\|B_i(t)\|_{m_*-i,t}$, \eqref{gb:propagate} and \eqref{gb:bracket}
give $b_0\le2$ and
\[
 b_i\le P\sum_{r+s=i-1} b_r b_s,\qquad
 P=C Q^C(1+T) H A^2m_*^{2\sigma}h^{-q}
        \le e^{-q l^{1/3}/2}.
\]
The last inequality holds for fixed $C_M$ once $l$ is large.
There is no regularity requirement on the time variation of the norms.
One estimates the integral tested at each fixed endpoint with the
uniform bounds on the integrands. The Catalan recursion, using $\frac1{i+1}\binom{2i}{i}\le4^i$, gives
$b_i\le2(8P)^i$.

Put $B=\sum_{i=0}^n B_i$. Its order-41 norm stays bounded by four.
Its residual in the bare equation is exactly
\[
  (\partial_t+V\cdot\nabla)B+a K B\cdot\nabla B
      =\nu\sum_{0\le r,s\le n,\ r+s\ge n}\mathcal B_t(B_r,B_s).
\]
By \eqref{gb:bracket} the order-40 norm is at most
$4P(n+1)^2(8P)^n$. Converting to ordinary derivatives scaled by
$\delta(t)$ costs at most $Q^{C_{40}}$, independently of $C_M$.
This yields the required $e^{-50000M_a}$ residual, because
$-\log(8P)\to\infty$, and gives the scaled low derivatives
$Q^{C_{40}}$.
\end{proof}

\subsection{Central comparison of the two unmodulated profiles}

Let $Z=(X,Y)$, put $\bar B(t,Z)=B(t,\delta O Z)$ with periodic
lifting, and assume that on the prefix the prescribed exterior
field $V_0$ in the strip equations is
\begin{equation}\label{gb:extension}
 V_0(t,Z)=\delta^{-1}O^t
       (V_{\rm ext}(t,\delta O Z)-M_p(t)\delta O Z)
        \qquad(|X|,|Y|\le 2R_b)
\end{equation}
and satisfies (H3). Let $W_b$ be the slow profile of
Corollary~\ref{ep:slow}. In particular $W_b(0)=b$ and its
spatial derivatives through order forty are bounded by a fixed
constant for large $l$.

\begin{lemma}\label{gb:central}
On the prefix, for all sufficiently large $l$ and $C_M\ge8$,
\[
 \begin{split}
 \bar B(t,Z)&=1\qquad(|X|\le4D,\ |Y|\le1/2),\\
 \|\bar B(t)-W_b(t)\|_{C^{12}(\{|Z|_\infty\le4D\})}
       &\le e^{-15000M_a}.
 \end{split}
\]
\end{lemma}
\begin{proof}
For the first statement follow the $V_{\rm ext}$ trajectory
backwards. In the strip variables it obeys
$\dot X=2\chi X+b_*Y+(V_0)_1$ and $\dot Y=(V_0)_2$ as long as
it is in the box of \eqref{gb:extension}. There the change of $Y$
is at most $T C_V D^{-q/2}<1/10$. The variation of constants
formula for $X$, with $g(u)^2/g(t)^2\le4$ for $u\le t$, gives
$|X(u)|\le16D+C T(1+H_p)<R_b/2$. These strict bounds continue
the trajectory in the box back to time zero. The initial point
lies in the open plateau of $B^0$, so Proposition~\ref{gb:bare}
applies.

For the comparison let $e=\bar B-W_b$. The residual estimate
\eqref{gb:residual}, transformed to the
strip variables, and the slow equation \eqref{ep:sloweq} give
on $|X|,|Y|\le R_b$
\begin{equation}\label{gb:local}
 \big(\mathcal A+(V_0+\nu K_d\bar B)\cdot\nabla\big)e
     =-\nu(K_d e)\cdot\nabla W_b+\mathcal R,\qquad
 |\mathcal R|\le e^{-49000M_a}.
\end{equation}
Here $\zeta=1$ wherever $\nabla W_b\ne0$.
Indeed $\delta'/\delta=-\chi$ and
$O'=(J\mathbf e\cdot M_p \mathbf e)JO$ for $\mathbf e=Oe_1$. Subtracting $M_p z$ from the physical
velocity gives $\mathcal A$ for the remaining affine drift,
and $\delta^{-1}O^t a(K B)(\delta O Z)=\nu K_d\bar B(Z)$ by
scaling. Here $K_d$ is applied on the plane. Its compact kernel
samples only the central period cell in this calculation since
$\delta R_b\le2wR_b=o(1)$. The residual bound follows from
\eqref{gb:residual} and \eqref{ep:v0}, the latter needed only
where $\nabla W_b\ne0$. The velocity in the transport term here
has the known bound
\[
 \|K_d\bar B\|_\infty\le C\|\bar B\|_{C_b^1}\le Q^C .
\]
Indeed subtract the value at the center for distances below
one. At greater distances the absolute kernel integral is bounded
uniformly since $\alpha>1$.

Define
\[
 B_*(t)=g(t)^2/R^2+Q^3\int_t^T g(t)^2/g(u)^2\,du,\qquad
 \Omega_\xi(t)=\{|X|\le B_*(t)\xi,\ |Y|\le\xi\}.
\]
Thus $B_*'=2\chi B_*-Q^3$ and $1\le B_*\le Q^4$.
For the lower bound differentiate $(B_*-1)/g^2$ and use
$2|\chi|<Q^3$. Let $n=\lceil 10000 M_a\rceil$,
$\Delta=D/n$ and $\xi_i=6D-i\Delta$, $0\le i\le n$.
Let $\phi_i$ be a product of two fixed smooth nonincreasing
cutoff functions valued in $[0,1]$, one on $(-\infty,0]$ and
zero on $[1/2,\infty)$, applied to
$(|X|/B_*-\xi_i)/\Delta$ and $(|Y|-\xi_i)/\Delta$.
We have $\mathcal A\phi_i\le0$. In fact where the horizontal
factor varies and the other factor is positive,
\[
 \mathcal A(|X|/B_*)=
 B_*^{-1}\big(Q^3 |X|/B_*+\operatorname{sgn}(X)b_*Y\big)\ge0 .
\]
Moreover $|\nabla\phi_i|\le C/\Delta$,
$\phi_i=1$ on $\Omega_{\xi_i}$ and the entire closed
$d$-neighborhood of its support in the maximum norm is in
$\Omega_{\xi_{i-1}}$ for $i\ge1$, since $nd/D=o(1)$.
All these boxes lie in $|Z|_\infty\le R_b/2$.

For $E_i=\delta^2\int_{\Omega_{\xi_i}}e^2$ we claim
\[
 E_i(t)\le e^{-90000M_a}
       +Q^4\int_0^t E_{i-1}(u)\,du,\qquad 1\le i\le n.
\]
Indeed the transport derivative of $\delta^2\int\phi_i e^2$
has no volume term since $(\delta^2)'=-2\chi\delta^2$.
The part with the derivative of the cutoff is bounded above by
$CQ^C E_{i-1}/\Delta\le E_{i-1}$. For the principal value term
use oddness on symmetric truncations to get
\[
 \begin{split}
 2\int \phi_i e\,\nabla W_b\cdot K_d e
   &=\iint e(Z)e(Z')\,k_d(Z-Z')\cdot
                      (\mathfrak a(Z)-\mathfrak a(Z'))\,dZ'\,dZ,
 \\
 \mathfrak a&=\phi_i\nabla W_b .
 \end{split}
\]
Both arguments are in $\Omega_{\xi_{i-1}}$ wherever the integrand
is nonzero. The integrable majorant for the coefficient is
$C\min(1,|Z-Z'|)|Z-Z'|^{-1-\alpha}$, since the Lipschitz norm
of $\mathfrak a$ is bounded. Convolution bounds this term by
$C\delta^{-2}E_{i-1}$. The residual contributes at most
$E_{i-1}+C e^{-98000M_a}$ after multiplying by $\delta^2$, since
the physical areas are bounded. At time zero the cutoff supports
lie in $|X|\le B_*(0)(6D+\Delta/2)<R_b/2$. Thus
\eqref{gb:initial} and $W_b(0)=b$ give zero initial energy.
Using $\nu\le4H\le4Q^{25/9}$ in the coefficient of $E_{i-1}$
and integrating from zero proves the claim.

We have $\sup_t E_0\le Q^C$. Iteration now gives
\[
 E_n(t)\le e^{-90000M_a} e^{Q^4 T}
             +Q^C (Q^4 T)^n/n!\le e^{-80000M_a}.
\]
We used $Q^4T=o(M_a)$ and $n!\ge(n/e)^n$.
Since $\delta^{-1}\le e^{Cl}$, the unweighted $L^2$ norm on
$|Z|_\infty\le5D$ is at most $e^{-39000M_a}$.
On any ball of radius two centered in $|Z|_\infty\le4D$ the
$C^{40}$ bound from Proposition~\ref{gb:bare} and the slow
profile is at most $Q^C$. After multiplication by a smooth local
cutoff, interpolation from $L^2$ to $H^{40}$ gives the asserted
estimate by $H^{14}(\mathbb R^2)\subset C_b^{12}(\mathbb R^2)$.
\end{proof}

\subsection{Joining the local wave to the global profile}

Assume also that the actual younger scalar $\theta_{>j}$ is
supported in the physical image of
$\{|X|\le Q^{C_p},\ |Y|\le l^{-30}\}$ and that its scaled version
$\vartheta=\delta^{-\alpha}\theta_{>j}(t,\delta O Z)$, extended
by zero from the central period cell, is the input of
Lemma~\ref{ep:field}. Here the smooth younger scalar is supported
strictly inside the cell. Hence $V_1=K_d\vartheta$ is defined on
the entire plane, including the support of its input. In the
central box the physical $K\theta_{>j}$ becomes $V_1$ after scaling
the velocity by $\delta^{-1}O^t$. On the torus its support is
contained in the physical image of $|Z|_\infty\le Q^{C_p}+2d$.
On $|Y|\ge1/3$ the derivatives of $V_1$ through any fixed
order are bounded by $C_m\|\vartheta\|_1$, by the distance from
the input. This assertion about derivatives is used only away
from the support of the younger scalar.

\begin{proposition}[Global profile]\label{gb:glue}
Under the preceding assumptions let $W$ be the local wave of
Corollary~\ref{ep:inner}, and take the initial datum $q^0$ of
Lemma~\ref{ep:glue} with the same cutoff as in \eqref{gb:initial},
extended periodically from the central cell.
With the added term extended by zero from the central cell, put
\begin{equation}\label{gb:profile}
 G_j(t,\delta O Z)=\bar B(t,Z)
       +W(t,Z)-W_b(t,Z).
\end{equation}
The profile is even, continuous in time through eight spatial
derivatives, and piecewise continuously differentiable in time
through six spatial derivatives. It satisfies
\begin{gather}
 |G_j(t)|_{8,\delta(t)}\le Q^{C_G},\qquad
 |G_j(0)-q^0|_{8,w}\le e^{-90M_a},\label{gb:gnorm}\\
 \left|\partial_t G_j+
  (V_{\rm ext}+aK G_j+K\theta_{>j})\cdot\nabla G_j
                  \right|_{6,\delta(t)}\le e^{-80M_a}.
       \label{gb:gres}
\end{gather}
The constant $C_G$ is independent of $C_M$. In particular
the initial and residual errors are at most $e^{-40M_a}$ also
in the normalized spatial $H^6$ norm
$(\sum_{|\gamma|\le6}\delta^{2|\gamma|-2}\|\partial^\gamma f\|_2^2)^{1/2}$.
Furthermore
\begin{equation}\label{gb:gcenter}
 \begin{split}
 G_j(t,\delta O Z)&=1\qquad (|X|\le 2D,\ |Y|\le1/2),\\
 \|G_j(t,\delta O\,\cdot)-W(t)\|_{C^8(|Z|_\infty\le2D)}
         &\le e^{-100M_a}.
 \end{split}
\end{equation}
The support of $G_j$ stays within the bounds \eqref{os:support}
in the preceding frame and has distance at least $\delta_i/10$
from the complement of every older plateau rectangle in
\eqref{os:plateau}, $i<j$.
\end{proposition}

\begin{proof}
By \eqref{ep:compact}, the added term is supported in
$|X|\le R_{\rm out}/2<D$, $|Y|\le5/4$.
For this term \eqref{os:support} follows directly from
\eqref{os:separation}, since multiplying $\delta_j/\delta_p$
by $2D$ still gives $o(e^{-(7/10)l^{9/10}})$.
For $B$ use Proposition~\ref{os:trajectories} on
$\mathcal S(t)$ as in the proof of \eqref{gb:geometry}. This gives
the asserted margin for $i=p$,
and for $i<p$ use \eqref{os:separation} again. The trace
match on the entire plane in Corollary~\ref{ep:inner} gives a
continuous global profile at the joining time. The remaining
regularity and the size bound follow from that corollary and
Proposition~\ref{gb:bare}. Since $W_b(0)=b$, the initial estimate
is \eqref{ep:match} on the central period.

On the box $|Z|_\infty\le3D$ set
\[
 J_*=\bar B-W_b,
 \qquad G_j(t,\delta O Z)=W+J_*.
\]
By Lemma~\ref{gb:central},
\[
 \|J_*\|_{C^8(|Z|_\infty\le3D)}\le e^{-400M_a},\qquad
 J_*=0\quad\text{if } |Y|\le1/2
                 \text{ in this box}.
\]
This proves \eqref{gb:gcenter}. For a spatial function $f$
on a box, the $C^m$ norm of $K_d f$ on the box inset by $d$
is bounded by $C_m$ times the $C^{m+1}$ norm of $f$ on the
original box. Indeed one may differentiate on the input and
subtract the center value at distances below one as in the
local form of \eqref{ep:pv}.

On $|Z|_\infty\le 2D$, set $v=W-W_b$ and write
\[
 \mathfrak R(F)=\mathcal A F+(V_0+\nu K_dF)\cdot\nabla F,\qquad
 \mathfrak R_1(F)=\mathfrak R(F)+V_1\cdot\nabla F .
\]
Expanding the scaled residual on either side of the joining time gives
\[
 \begin{aligned}
 \mathfrak R_1(\bar B+v)
  &=\mathfrak R(\bar B)+\mathfrak R_1(W)-\mathfrak R(W_b)\\
  &\quad +(V_1+\nu K_d v)\cdot\nabla J_*+
                    \nu(K_d J_*)\cdot\nabla v .
 \end{aligned}
\]
The first three terms have $C^6$ norm at most $e^{-240M_a}$
each by \eqref{gb:residual}, Corollary~\ref{ep:inner} and
\eqref{ep:sloweq} with \eqref{ep:v0}, respectively.
In particular $\mathfrak R(W_b)=(V_0-V_0^\sharp)\cdot\nabla W_b$.
For the last two terms the local kernel bound only enlarges the
box by $d<D$. Derivatives of $V_1$ enter only where $|Y|\ge1/2$
because $J_*$ vanishes on the central band. By the estimates
above, the full residual has $C^6$ norm at most $e^{-150M_a}$.
Outside the physical image of the box the
correction to $B$ and its compact kernel velocity vanish,
as does $K\theta_{>j}$. Hence \eqref{gb:residual} gives the
remaining estimate. The fixed-order rotation factors are
bounded, and passage from the supremum norm to the normalized
spatial Sobolev norm costs at most $C\delta^{-1}\le e^{Cl}$.
This proves \eqref{gb:gres} and its stated consequences.
\end{proof}

\section{Recovery of the physical strips}\label{gc:sec}

We compare transported profiles on the whole torus. The support
margins control derivatives of the other velocities precisely where
the comparison requires them.

\subsection{Matrix estimates}
Use the scales and frame of \cite[Section~6]{Xu}, following
\cite[Sections~3--5]{Silvestre}. Write
\[
 L_j=L_{j-1}^{5/4},\quad Q_j=e^{(\log L_j)^2},\quad
 H_1=1,\quad H_j=Q_jH_{j-1},\quad T=L_1^{40}.
\]
For $j\ge2$, subscript $p$ refers to $j-1$ and unsubscripted
$l,L,Q,H$ mean $L_{j-1},L_j,Q_j,H_j$. At step $j$ we write
$S_j$ for the value of $S$ in \eqref{ev:scales} at $L=L_j$
and use the same indexing for the other wave parameters.
Write $M_{a,j}=Q_j^{C_M}$, where $C_M$ is fixed below.
We have $H\le Q^{25/9}$ and $H_p\le Q^{16/9}$ by summing the
geometric series for the logarithms. Each fixed power of $L$ is
$o(Q)$, and each fixed power of $Q$ is $o(e^{\eta\sqrt l})$ for
every fixed $\eta>0$. The lengths $L_j^{41}/H_j$ are summable
since the consecutive ratio is $L_j^{41/4}/Q_{j+1}$.

For a continuous trace-free matrix $M_i$ write
$F_i'=M_iF_i$, $F_i(0)=\mathrm{Id}$, $g_i=|F_ie_1|$,
$R_i=g_i(T)$ and $O_{i+1}=(e_i^*,Je_i^*)$ with
$e_i^*=F_ie_1/g_i$. Here $e_1$ is the first standard basis vector.
For $j\ge2$ the frame and scales are
\[
 \begin{gathered}
 M=M_{j-1},\quad O=O_j,\quad
 w_j=e^{-l^{9/10}},\quad \delta_j=w_j/g_{j-1},\\
 \nu_j=H_j(g_{j-1}/R_{j-1})^\alpha,\quad
 \widetilde a_j=H_j(w_j/R_{j-1})^\alpha .
 \end{gathered}
\]
At the first strip take \eqref{st:firstscales}, $O_1=\mathrm{Id}$,
$M_0=0$, $g_0=\nu_1=1$, $\widetilde a_1=a_1$ and
$d_1=\mathsf L/8$. Fix $\gamma=1/16$ and $r_i=\gamma\delta_i$.
Use \eqref{ep:scales} at $j\ge2$, in particular
$d_j=D_j^{1-q/20}$ with $q=\alpha-1$.

We recall the matrix estimates with the exponent dependence made
explicit. Use $\tau=\min(1/2,1/(4C_\lambda))$, with
$0<c_\lambda\le\lambda_f\le C_\lambda$, and let
$I_j=[T-\tau L_j^{40}/H_j,T]$. These intervals are nested.
For continuous trace-free matrices $A_j$ satisfying the wave estimates in (S4) and their
first-strip version, put
\begin{equation}\label{ot:matrix}
 \widehat M_j=M_{j-1}+\nu_j O_j A_jO_j^t,\qquad
 M_j=\widehat M_j+\mathcal R_j .
\end{equation}
The trace-free errors $\mathcal R_j$ have entries bounded by
$\rho_j=\tfrac12e^{-L_j^{1/10}}$ everywhere, Lipschitz with constant
$\Lambda_j=H_j^2 L_j$ on $I_j$. In (H2) for the next strip take
\[
 b_{0,j}=e_j^*\cdot\widehat M_jJe_j^*
                         +Je_j^*\cdot\widehat M_je_j^* .
\]
\begin{lemma}[Stretching]\label{gc:stretch}
The stretching argument of \cite[Section~6, Stretching]{Xu}
then yields (H1)--(H2) for the next strip. Both $M_j$ and
$\widehat M_j$ are Lipschitz on $I_j$, and
\begin{equation}\label{ot:stretch}
\begin{gathered}
 |M_j(T)|\ge c_H H_j,\quad
 |\widehat M_j'|\le C H_j^2\ \text{a.e.\ on } I_j,\quad
 g_j(u')\le 2g_j(t)\quad (u'\le t),\\
 g_j\ge \tfrac12g_{j-1},\qquad
 e^{-2C_Hl}\le\delta_j\le2e^{-l^{9/10}},\qquad
 \delta_j/r_{j-1}\le e^{-9l^{9/10}/10} \quad(j\ge2).
\end{gathered}
\end{equation}
In particular, on $I_j$ we have
\begin{equation}\label{gc:log}
 c_H H_j L_j^{-39}\le (\log g_j)'\le C_H H_j L_j^{-39}.
\end{equation}
For $j\ge2$ and $0\le t\le T-2S_j/H_j$,
$|g_j(t)/g_{j-1}(t)-1|\le Q_j^{-470}$.
\end{lemma}
\begin{proof}
To check the argument in this range, in the parent frame the vector
$v=g_{j-1}^{-1}O_j^t F_je_1$ solves
\[
 v'=\left[
 \begin{pmatrix}0&b_*\\0&-2\chi\end{pmatrix}
       +\nu_j A_j+O_j^t\mathcal R_jO_j
       \right]v.
\]
Here $\chi$ and $b_*$ are formed from $M_{j-1}$ as in (H1).
The triangular matrix follows from $g_{j-1}'=\chi g_{j-1}$ and
$O_j'=((O_j^t M_{j-1} O_j)_{21})J O_j$.
The first strip has only the last two terms and $v=F_1e_1$.
For $j=1$ set $s_1=t-T$ and use the entire interval $[-T,0]$
as the wave interval, with no preceding shear interval. The
rest of this paragraph concerns $j\ge2$.
If $g_{j-1}(u')\le2g_{j-1}(t)$ for $u'\le t$, then
$\nu_j\le 4H$. On the last $2S/H$ units of time,
$1-L^{42}/Q\le\nu_j/H\le1$, since this interval lies in $I_{j-1}$
and $\nu_j'=\alpha\chi\nu_j$. Thus $[s_e,0]$ lies in the range
of $s$. Here the earlier part means the entire interval $s\le s_e$,
which contains $t\le T-2S/H$. On it the triangular propagator obtained by
replacing $A_j$ by its shear and dropping $\mathcal R_j$ has norm
at most $2Q^3$. Its diagonal entries are $1$ and
$(g_{j-1}(u')/g_{j-1}(t))^2$, and its upper right entry has size at
most $4T(C H_p+4\beta_0 H)$. It fixes $e_1$. The $O(Q^{-500})$
error in (S4) and variation of constants give
$|v-e_1|\le Q^{-470}$ on the earlier part for large $L_1$.

On $[-T,0]$ for $j=1$ and $[s_e,0]$ for $j\ge2$, the entries of the
matrix $\mathcal C$ governing $v$ in $s$ time satisfy
\[
 \mathcal C_{12}\asymp1,\quad
 |\mathcal C_{11}|+|\mathcal C_{22}|\le C r+4L^{-400},\qquad
 c r-2L^{-400}\le\mathcal C_{21}\le Cr+2L^{-400}.
\]
Here $r=L^{-78}e^{hs}$ is the wave size of \eqref{ev:scales},
distinct from the physical radii $r_i$. The parent and error terms
after division by $\nu_j$ cost $O(Q^{-1})$. The ratio $z=v_2/v_1$
satisfies
\[
 z_s=\mathcal C_{21}+(\mathcal C_{22}-\mathcal C_{11})z
                                   -\mathcal C_{12}z^2 .
\]
At $z=K(\sqrt r+L^{-150})$ the right hand side is negative for
fixed large $K$. On $[-L^{-200},0]$ it is bounded below by
$-CL^{-400}$. Since $S=O(L^{41})$, this gives
$-L^{-350}\le z\le K(\sqrt r+L^{-150})$.
For $j\ge2$, on the last $1/h$ units of $s$ the right hand side
is at least
$cL^{-78}$ until $z$ reaches a sufficiently small fixed multiple
of $L^{-39}$. This takes at most $CL^{39}$ time, and $z$ stays
above that level thereafter. In particular this lower bound holds
on $I_j$ since there $-s\le \tau L^{40}\le 1/(4h)$.
For $j=1$ the whole interval has
length $L_1^{40}$, $r\asymp L_1^{-78}$ and $z$ starts at zero,
so $z$ reaches $cL_1^{-39}$ in at most $CL_1^{39}<T/2$ units
of time and stays above it on the final half.

Integrate $(\log v_1)_s=\mathcal C_{11}+\mathcal C_{12}z$.
The ratio estimates ensure that $v_1$ cannot reach zero.
The integral of $\sqrt r$ is $O(L)$, the integral of $r$ is
$O(L^{-38})$, and the final positive lower bound contributes at
least $cL$. Thus $\log |v(T)|\asymp L$ and
$|v(u')|\le(1+L^{-10})|v(t)|$ for $u'\le t$. Use
$g_j=g_{j-1}|v|$ and $\prod_i(1+L_i^{-10})\le2$.
On $I_j$, $z\asymp L^{-39}$ and $|z_s|\le C L^{-78}$. This gives
$\chi_j\asymp H_j L_j^{-39}$ by differentiating $\log g_j$.
Rotating the matrix $A_j$ through the angle $\arctan z$ changes the
sum of its off-diagonal entries to $A_{j,12}+O(L^{-78})$.
On $I_j$ the assigned $A_j$ is Lipschitz by the differentiable
wave construction and (S4), with its first-strip analogue at
$j=1$. For $j\ge2$ the parent $M_{j-1}$ is Lipschitz there by
induction since $I_j\subset I_{j-1}$. Thus $\widehat M_j$ and
$M_j$ are Lipschitz there by \eqref{ot:matrix}. Differentiating
the rotation formula uses the derivative of the angle, of size
at most $CH_j L_j^{-78}$, and (S4). The parent terms cost
$O(H_p^2 l+H_pH)$ by induction, and the derivative of $\nu_j$
costs $O(H_pH)$. This proves $|b_{0,j}'|\le C H_j^2 L_j^{-78}$
and $|\widehat M_j'|\le C H_j^2$ on $I_j$. The error changes
the off-diagonal sum by at most $2\sqrt2\rho_j$. The lower bound
on $|M_j(T)|$ follows from $A_{j,12}\ge c_A$. As in the cited
argument, the parent contributions to the latest bounds are smaller
by a factor tending to zero, so $c_H,C_H$ may first be fixed from
the wave constants. Finally the width ratio is at most
$2\gamma^{-1}e^{-l^{9/10}+l^{18/25}}$ for $j\ge3$, while
$\delta_1^{-1}$ grows polynomially in $L_1$. This proves
\eqref{ot:stretch}.
\end{proof}

\subsection{Global stability at the current width}

In physical coordinates put
\[
 \|f\|_{m,\delta}^2=
   \sum_{|\beta|\le m}\delta^{2|\beta|-2}
                         \|\partial^\beta f\|_{L^2(\mathbb T^2)}^2,
 \qquad
 |f|_{m,\delta}=\max_{|\beta|\le m}
                         \delta^{|\beta|}\|\partial^\beta f\|_\infty .
\]
Here we integrate against Lebesgue area. After writing $x=\delta X$
we obtain the $H^m$ and $C^m$ norms on a torus of period $2\pi/\delta$.
In particular $\delta^{-2}\int |f(x)|^2\,dx=\int |f(\delta X)|^2\,dX$,
with no further division by the area of the enlarged cell.
We use $0<\delta\le1$. In these coordinates Sobolev embedding
$H^{m+2}\hookrightarrow C^m$ has a uniform constant. For example,
Fourier Cauchy--Schwarz costs the square root of
\[
 (2\pi/\delta)^{-2}\sum_{n\in\mathbb Z^2}
                              (1+|\delta n|^2)^{-2}\le C
\]
by comparison on unit annuli. Rotating the coordinates only changes
derivative norms by constants depending on the order.

Write $K=K_{\delta d}^O$ as in Section~\ref{os:sec} and scale
either $\mathcal U$ or $K$ by the factor $\delta^q$ under this
change of variables. Denote either scaled operator by $D$ in the
following estimates only. Its odd kernel $k$ satisfies
\[
 |k(z)|\le C |z|^{-1-\alpha},\qquad
 \int |k(z)|\min\{1,|z|\}\,dz\le C
\]
on a centred scaled period cell. The second inequality uses
$1<\alpha<2$ and is uniform in the period, $d$ and the rotation.
The bounds follow from the kernel estimates of
Lemma~\ref{os:high} and the cutoff product rule. In particular
\begin{equation}\label{gc:operator}
 \|D f\|_{L^2}\le C\|f\|_{H^1},\quad
 \|D f\|_\infty\le C\|f\|_{C^1},\quad
 \left|\int f\,a\cdot D f\right|
     \le C\|a\|_{C^1}\|f\|_{L^2}^2 .
\end{equation}
Subtract the constant in the principal value and use translation
differences bounded by
$C\min(1,|z|)\|f\|_{W^{1,p}}$ in $L^p$ for $p=2,\infty$.
For the last estimate replace $a(x)$ by
$(a(x)-a(x-z))/2$ in the double integral by antisymmetry.
The difference makes the integral absolutely convergent. There is
no spatial weight in this estimate.

\begin{lemma}[Stability on a common time interval]\label{gc:energy}
Let $j\ge2$ and set $\delta=\delta_j$, $a=a_j$ with
$a\delta^{-\alpha}=\nu=\nu_j$. Let $q_j$ solve
\[
 \partial_t q_j+(U_{<j}+a\mathcal U q_j+U_{>j})\cdot\nabla q_j=0,
 \qquad U_{>j}=\mathcal U\theta_{>j},
\]
and let $G$ solve, up to a residual $\mathfrak r$,
\begin{equation}\label{gc:model}
 \partial_t G+
 \big(U_{<j}+a(\mathcal U-K)q_j+aK G+U_{>j}\big)\cdot\nabla G
 =\mathfrak r .
\end{equation}
The two exterior velocities $U_{<j},U_{>j}$ and $q_j$ are
smooth, and the velocities are divergence free. Assume $G$ is
piecewise $C^1$ in time into $C^6$ and continuous into $C^8$ on
each closed piece with one-sided traces. Write $e=q_j-G$. Assume throughout an interval $[0,t_*]$
that $|G|_{8,\delta}\le Q^B$ for a fixed $B\ge1$, and on
$\operatorname{supp} e(t)$ that
\begin{equation}\label{gc:margin}
 \max_{1\le m\le6}\delta^{m-1}
 \left(|D^m U_{<j}|+|D^m U_{>j}|\right)\le C H_j .
\end{equation}
Here and in \eqref{gc:margin} $D^m$ denotes ordinary derivatives.
Allow a finite partition with jumps $[G]=G(t+)-G(t-)$ at interior
division points. Use the right trace at zero and the left trace at
$t_*$. If a distinct final value is prescribed, include its difference
from the left trace as a last jump. Suppose
\begin{equation}\label{gc:budget}
 \|e(0)\|_{6,\delta(0)}
 +\sum_{t\le t_*}\|[G](t)\|_{6,\delta(t)}
 +\int_0^{t_*}\|\mathfrak r(t)\|_{6,\delta(t)}\,dt
 \le e^{-30M_a}.
\end{equation}
If $C_M>B+10$, then $\|e\|_{6,\delta}\le e^{-20M_a}$ on this
interval, including both traces at each jump.
\end{lemma}

\begin{proof}
The true transport and the residual give
\[
 \partial_t e+(U_{<j}+a\mathcal U q_j+U_{>j})\cdot\nabla e
            =-a K e\cdot\nabla G-\mathfrak r.
\]
Differentiate in physical space before rescaling each integral.
The principal transport term vanishes upon integration by parts on
the torus. There is no cutoff commutator. The time derivatives of
the norm weights cost at most $C|\delta'/\delta|\|e\|_{6,\delta}^2$
in the derivative of the squared norm, and
$|\delta'/\delta|\le C H_p$. We describe the other terms using
ordinary derivatives in the scaled coordinates at the time in
question. Set $E=\|e\|_{6,\delta}$.

Each commutator with the exterior velocities has at least one
derivative on the velocity. The factor against which it is paired
is a derivative of $e$ and vanishes off $\operatorname{supp}e$.
Thus \eqref{gc:margin} bounds these terms by $C H_j E^2$.
All terms using $a\mathcal U$ or $a K$ now carry the common factor
$\nu=a\delta^{-\alpha}$. For the terms from $K e\cdot\nabla G$
at order $\beta$, when all the derivatives fall on $e$ apply
the last estimate in \eqref{gc:operator} with
$f=\partial^\beta e$ and coefficient $\nabla G$. When at most five
fall on $e$, use the first estimate there and the $C^7$ bound on
$G$. The terms from the transport commutator with
$\mathcal U G$ use the second estimate and at most seven derivatives
of $G$. Together these contributions cost $C\nu Q^B E^2$.

It remains to bound the transport commutator with $\mathcal U e$.
With all $|\beta|$ derivatives on the velocity use
\eqref{gc:operator} with $f=\partial^\beta e$ and coefficient
$\nabla e$, using $\|e\|_{C^2}\le C E$. With $k$ derivatives on
the velocity, $1\le k<|\beta|\le6$, use its $L^\infty$ bound
$C E$ for $k\le3$, since $k+1\le4$. For $4\le k\le5$ use its
$L^2$ bound $C E$ and put the other factor in $L^\infty$, since
$|\beta|+1-k\le3$. This gives $C\nu E^3$.
For $E\le1$ we have proved
\[
 E'\le Q^{B+4} E+\|\mathfrak r\|_{6,\delta}.
\]
One may first use $(E^2+\epsilon^2)^{1/2}$ and take
$\epsilon\downarrow0$. The norm at a jump increases by at most
the corresponding term of \eqref{gc:budget}. Consequently, as
long as $E\le1$, integration gives
$E\le\exp(TQ^{B+4}-30M_a)\le e^{-20M_a}$, also just after any
jump from such an interval. Since $T\le L^{40}$ and $C_M>B+10$,
continuity between jumps proves the assertion.
\end{proof}

\subsection{A finite product and causal projections}

Take $c_a=\alpha c_H/2$, $C_a=2\alpha C_H$,
$c_1=\min(1,c_a/4)$ and $c_0=c_1/16$. Use the fixed Gevrey profile
and the assignments for the first strip and for the localized
packet, including the initial smoothing.
Choose the cutoff constant $C_V$ from the kernel bounds and
$\gamma$, as checked below. We use a fixed power $Q^B$ for the
order-eight bound on the global comparison in
Section~\ref{gb:sec}. Increase $B\ge1$ to include the low-order
bounds on the local profile and the initial profiles if necessary.
This exponent is independent of $C_M$. Choose
\[
 C_*=B+3,\qquad C_M>B+10 ,
\]
and finally $L_1$ sufficiently large for the finite list of
bounds used below. All constants in the estimates through recovery
are independent of the number of strips.

For each $N\ge1$ let $\mathcal X_N$ consist of the initial
profiles $q_i^0$, $1\le i\le N$, and the amplitudes
\begin{equation}\label{gc:amplitudes}
 e^{-C_a L_{i-1}}\le a_i\le e^{-c_a L_{i-1}}\qquad (2\le i\le N).
\end{equation}
The profiles are real, even and smooth with values in $[0,1]$.
Impose only $q_i^0(0)=1$ and the following derivative bounds
in addition to these conditions. Put $w_1=\delta_1$ and require
\[
 w_i^m\|D^m q_i^0\|_\infty\le K_m\qquad (m\ge0).
\]
Here $K_m\ge1$ is chosen independently of $i,N$, after the
first scale has been fixed, to include all the initial profiles
output by Theorem~\ref{st:S1} and Lemma~\ref{ep:glue}. Indeed,
for fixed $m$, the latter lemma gives a common bound once
$L_{i-1}\ge l(m)$ and uniform bounds at each of the finitely many
earlier levels. The profiles $q_i^0\equiv1$ show nonemptiness.
Each constraint is closed and convex. The bounds at all orders at
every fixed index give compactness in the smooth topology by
Arzel\`a--Ascoli and a diagonal argument. Thus $\mathcal X_N$ is
a compact convex metrizable subset of a locally convex space.
For all $i\le N$,
\begin{equation}\label{gc:small}
 \bar a_i=\sum_{i<m\le N}a_m
       \le 2e^{-c_aL_i},\qquad \bar a_i/a_i\le e^{-2c_1 L_i}.
\end{equation}
Indeed the first amplitude is only polynomially small in $L_1$,
and $C_a L_{i-1}=o(L_i)$ for $i\ge2$.

For each $x\in\mathcal X_N$ suppose we are given a path of
odd area-preserving smooth diffeomorphisms $\Phi_t$ on $[0,T]$,
starting at the identity, with $t\mapsto\Phi_t^{\pm1}$ continuous
in the smooth spatial topology. Suppose the inverse maps depend
continuously on the data, uniformly in time in the smooth spatial
topology. Set
\[
 q_i(t)=q_i^0\circ\Phi_t^{-1},\quad
 \theta=\sum_{i\le N}a_i q_i,\quad
 \theta_{>j}=\sum_{j<i\le N}a_i q_i,\quad
 P_j=\sum_{i\le j}a_i(q_i-1).
\]
The image of the origin is fixed by reflection and therefore
belongs to a finite set. By continuity it remains the origin.
All profiles remain even.
The assignment is defined for arbitrary relative positions of
the supports.
With $\mathcal U=J\nabla\Lambda^{\alpha-2}$, write
$U_i=a_i\mathcal U q_i$ and use the same summation convention for
velocities. A \emph{physical prefix} is an interval $[0,T']$ on
which $\Phi$ is the flow of $u=\mathcal U\theta$.
On such an interval all $q_i$ solve the classical transport
equation with this velocity. In particular, they are smooth also
in time, by successive differentiation of the equation and
continuity of $\mathcal U$ in the smooth spatial topology.
The data map below is defined even if the path is physical on
no positive time interval.

At each step observe directly the true spatial derivative of the
trial velocity at the centre,
\begin{equation}\label{gc:observed}
 M_j^\circ(t)=D\mathcal U P_j(t,0)=DU_{\le j}(t,0).
\end{equation}
This is trace-free, and it depends continuously on the trial by
continuity of the multiplier in the smooth spatial topology.
To retract a continuous scalar entry, first clip
it to $[-\rho_j,\rho_j]$ to obtain $f$. On $I_j=[a,T]$ put
\[
 f_-(t)=\inf_{a\le s\le t}\big(f(s)+\Lambda_j(t-s)\big),\qquad
 f_+(t)=\sup_{a\le s\le t}\big(f_-(s)-\Lambda_j(t-s)\big).
\]
Use $f_+$ there and $f$ before $a$. The pieces agree at $a$.
Both envelopes preserve the range and are nonexpansive for the
uniform norm. The running infimum gives
$f_-(t)-f_-(s)\le\Lambda_j(t-s)$ for $s\le t$. Therefore later
points added in the supremum defining $f_+(t)$ contribute at most
$f_+(s)+\Lambda_j(t-s)$, while the earlier ones give precisely
$f_+(s)-\Lambda_j(t-s)$ as their supremum. This proves the
two-sided Lipschitz bound. Both envelopes agree with $f$ throughout
any initial segment of $I_j$ on which $f$ is already
$\Lambda_j$-Lipschitz. Use this operation for three independent
entries and restore the trace constraint. The resulting projection
$\Pi_j$ fixes every prefix on which the original size and Lipschitz
bounds hold, irrespective of the later values.

For the first strip, apply Theorem~\ref{st:S1} with
$\vartheta=\theta_{>1}1_{\{|x_2|\le2\gamma\delta_1\}}$ on the
central cell. Denote the physical profile in that theorem by
$W_1^{\rm ph}$ and its scaled version by $W_1(t,Z)=W_1^{\rm ph}(t,\delta_1 Z)$.
Use $\widetilde q_1^0=W_1^{\rm ph}(0)$ and $A_1$ from that theorem,
and define the first matrices by \eqref{ot:matrix} with
$\mathcal R_1=\Pi_1(M_1^\circ-\widehat M_1)$.

At step $j\ge2$ use the parent frame and $\widetilde a_j$ already
specified. Write $\delta=\delta_j$, $O=O_j$, $K=K_{\delta d}^O$,
$M=M_{j-1}$ and $z=\delta O Z$. On $\mathsf B=[-2R_b,2R_b]^2$ take
\begin{equation}\label{gc:exterior}
 V_0^\circ(t,Z)=\delta^{-1}O^t\big[
 U_{<j}(t,z)+(\mathcal U-K)(a_jq_j+\theta_{>j})(t,z)-Mz\big] .
\end{equation}
These trial fields are smooth in space because all the profiles in
this finite construction are smooth. They are odd and divergence
free. At each time project the field to the nearest point in spatial
$L^2(\mathsf B)$ among odd divergence-free fields satisfying the
bounds in (H3). This set is nonempty and convex and is compact
in $C^\infty$ by the all-order bounds. Its two topologies coincide
by compactness. The Hilbert projection is continuous and fixes
every admissible input. Use the projected field $V_0$ and take
\begin{equation}\label{gc:younger}
 \vartheta(t,Z)=\delta^{-\alpha}\theta_{>j}(t,\delta O Z)
          1_{\{|X|\le Q,\ |Y|\le L^{-30}\}} .
\end{equation}
By \eqref{gc:small} and $|\log\delta|\le C l$,
$\|\vartheta\|_1\le4 Q L^{-30}\delta^{-\alpha}\bar a_j
\le Q^2e^{-c_1L}$. Since $L^{-30}\le l^{-30}$ this meets (H4)
in Section~\ref{ep:data} with $C_p=2$.
The box in \eqref{gc:younger} has physical image inside the central
cell. Use Corollary~\ref{ep:inner} for $W_j,A_j$. Take
$\widetilde q_j^0$ to be the periodic extension of the $w=w_j$
output of Lemma~\ref{ep:glue} from the central cell. The support
is strictly inside the cell since $w_j R_{b,j}=o(1)$.
Apply \eqref{ot:matrix} with
$\mathcal R_j=\Pi_j(M_j^\circ-\widehat M_j)$.
Lemma~\ref{gc:stretch} allows the next step.

The assignment $x\mapsto(\widetilde q_1^0,
(\widetilde a_j,\widetilde q_j^0)_{2\le j\le N})$ takes
$\mathcal X_N$ to itself, since
$e^{-C_al}\le H_j(w_j/R_{j-1})^\alpha\le e^{-c_a l}$ for
large $L_1$. It is continuous. At each fixed step the frames and
radii depend continuously on the preceding matrices and have
positive lower width bounds. The operator $\mathcal U$ acts
continuously on smooth fields by its symbol, and the truncated
operator depends continuously on its positive scale and rotation
in the smooth topology by moving derivatives onto the input.
Formula \eqref{gc:younger} is continuous into $C([0,T];L^1)$ by
uniform convergence on the fixed box. The corresponding fact on
the first strip is immediate. Continuity follows inductively
using the two projections and the continuity of the strip
assignments.

For clarity, one can apply the Schauder--Tychonoff argument here
using just finite-dimensional Brouwer. Denote the assignment by
$\mathfrak F$. For $m\ge1$, cover the compact set $\mathcal X_N$
by finitely many balls of radius $1/m$ in the product $C^m$ norm,
including the amplitudes, with centres in $\mathcal X_N$.
Use a continuous partition of unity on $\mathcal X_N$ subordinate
to these balls to form the convex average $P_m$ of their centres.
Then $P_m\mathfrak F$ has a fixed point $x_m$ on the convex hull
of the centres by Brouwer, and
$\|x_m-\mathfrak F(x_m)\|_{C^m}\le1/m$. A convergent subsequence
in the smooth topology yields a fixed point. At any such point
\begin{equation}\label{gc:fix}
 q_i^0=\widetilde q_i^0,\qquad a_i\delta_i^{-\alpha}=\nu_i .
\end{equation}

At a fixed point the output conditions now hold. The first
profile has the initial support and plateau of Theorem~\ref{st:S1}.
For $i\ge2$ the initial profile is one on
$|x_1|\le R_{b,i}w_i/2$, $|x_2|\le3w_i/4$ and is supported in
$|x_1|\le R_{b,i}w_i$, $|x_2|\le5w_i/4$ in the central cell, by
(S3). Every younger support lies in the unit plateau of every
older profile by the initial inclusions and common transport.

\subsection{Recovery on a physical prefix}

\begin{theorem}[Finite recovery]\label{gc:finite}
For every $N$ the preceding construction has a fixed point.
At each fixed point, throughout every physical prefix $[0,T']$,
the following bounds and identities hold for $1\le i\le N$.
With $Z_i=(X_i,Y_i)$ and $\bar q_i$ as in Section~\ref{os:sec},
\begin{gather}
 M_i=DU_{\le i}(t,0),\qquad
                    |q_i|_{4,\delta_i}\le Q_i^{C_*},\label{gc:recover}\\
 \bar q_i=1
     \quad (|X_i|\le\sqrt{d_i},\ |Y_i|\le1/2),\qquad
 \|\bar q_i-W_i\|_{L^2(|Z_i|_\infty\le\sqrt{d_i})}
                   \le e^{-M_{a,i}},\label{gc:local}\\
 \operatorname{supp}\theta_{>i}
   \subset\{|X_i|\le Q_i,\ |Y_i|\le L_i^{-30}\}.
 \label{gc:supp}
\end{gather}
The first strip in \eqref{gc:local} and \eqref{gc:supp} uses the
whole horizontal period. The matrices satisfy
\eqref{ot:stretch} and \eqref{gc:log} on their full stated
intervals. For each $i$ and $t\le T'$,
\begin{equation}\label{gc:gap}
 \left|\{ |X_i|\le 1,\ 3/2\le Y_i\le2,\ \bar q_i\le 1/2\}\right|
       \ge 1/2
\end{equation}
in scaled area. None of the constants depend on $N$, $T'$ or the
choice of the supplied flows.
\end{theorem}

\begin{proof}
On a prefix $[0,t_*]\subset[0,T']$ assume the profile bound
in \eqref{gc:recover}, \eqref{gc:local} and \eqref{gc:supp}.
The matrix equality is not assumed. At time zero the profile
bound holds strictly by \eqref{gc:fix}, Theorem~\ref{st:S1}
and Lemma~\ref{ep:glue} with the fixed derivative order four.
The support and plateau inclusions hold with room to spare by
the initial conditions, since
$R_{b,i+1}w_{i+1}/\delta_i(0)\le e^{-(4/5)L_i^{9/10}}$.
All later supports are nested inside the next support.
The first local error is zero, and the others are at most
$C\sqrt{d_i} e^{-2M_{a,i}}$ by (S3). These estimates persist
on a short prefix by continuity, using the transport of the
closed supports of $q_i$ and $1-q_i$ and the agreement of
the two spatial traces of $W_i$ at the joining time. We prove
strict improvements on any such prefix.

\paragraph{Uniform bounds for the younger velocities.}
By \eqref{gc:operator} and \eqref{gc:fix} we have
$\|U_i\|_\infty\le C \nu_i\delta_i Q_i^{C_*}$. Hence
\begin{equation}\label{gc:youngspeed}
 \sum_{k\ge i}\|U_k\|_\infty\le \delta_i Q_i^{C_*+4},
 \qquad
 \sum_{k>i}\|U_k\|_\infty\le \delta_i e^{-(7/10)L_i^{9/10}}.
\end{equation}
Indeed $\nu_i\le4 Q_i^{25/9}$ and successive terms
$\delta_k Q_k^{C_*+3}$ decrease by factors at most
$e^{-(4/5)L_k^{9/10}}$ by \eqref{os:separation}. Here and below
all sums end at $N$.

\paragraph{The first strip.}
The support condition removes the cutoff of $\theta_{>1}$ in
the first input. Thus $e=q_1-W_1^{\rm ph}$ starts from zero
and solves
\[
 \partial_t e+u\cdot\nabla e=-a_1\mathcal U e\cdot\nabla W_1^{\rm ph}.
\]
In this equation the true younger velocity can be used everywhere
since it multiplies the gradient of the profile on the transition
bands and multiplies zero elsewhere. The $L^2$ energy inequality
from \eqref{gc:operator} gives $e=0$. This proves the strict
improvements of the profile bounds at $i=1$.

\paragraph{Time control of the measured matrices.}
We claim that on the bootstrap prefix
\begin{equation}\label{gc:observedtime}
 |(M_i^\circ)'|\le C H_i^2 .
\end{equation}
First, in the flat torus distance to the origin,
\begin{equation}\label{gc:radial}
 |U_k(t,z)|\le C\nu_k(t)|z|.
\end{equation}
For $|z|\le\delta_k/4$, the plateau and oddness give this by
differentiating the kernel against $q_k-1$, supported outside
the ball of radius $\delta_k/2$. Indeed the integral of the
absolute differentiated kernel at distances at least $\delta_k/4$
is at most $C\delta_k^{-\alpha}$. For $k=1$ elsewhere, the
first-strip equality and \eqref{gc:operator} give
$\|U_1\|_\infty\le C\nu_1\delta_1$.

For $k\ge2$ abbreviate $\delta=\delta_k$ and $d=d_k$. On
$\delta/4\le |z|\le\delta\sqrt d/2$ estimate $U_k/(\nu_k\delta)$
in scaled coordinates, with kernel bounded by $C|y|^{-1-\alpha}$.
For $|y|\le h=\exp(-M_{a,k}/4)$ subtract the central value in
the convolution. This costs $C Q_k^{C_*}h^{2-\alpha}\le1$ by
the assumed derivative bound. For $h\le |y|\le1$ replace the
input by $W_k$. The cost of the replacement is at most
$C h^{-\alpha}e^{-M_{a,k}}$ by Cauchy--Schwarz and
\eqref{gc:local}, since the translated annulus lies inside
the comparison box.
The contribution of $W_k$ there is bounded by a
constant by oddness and the uniform $C^1$ bound in
Corollary~\ref{ep:inner}. Outside the unit ball the scaled
kernel has bounded absolute mass. Finally, for $|z|\ge
\delta\sqrt d/2$ use the crude bound
$C\nu_k\delta Q_k^{C_*}$ and $Q_k^{C_*}=o(\sqrt d)$.
This proves \eqref{gc:radial} without using equality of the
measured and prescribed matrices.

In particular $|U_{\le i}(t,z)|\le C H_i|z|$ by
\eqref{os:separation}. On $|z|\ge\delta_k/2$ for $k\le i$,
\eqref{gc:youngspeed} gives $|U_{>i}|\le C\delta_i\le C|z|$.
Differentiate \eqref{gc:observed}, using
$\partial_t P_i=-\operatorname{div}(uP_i)$. The integration
by parts is away from the origin since each summand of $P_i$
vanishes near zero, locally uniformly in time. The bound
$|D^2 k_{\mathbb T}(z)|\le C|z|^{-3-\alpha}$ on the periodic
velocity kernel follows by differentiating the periodization
off zero as in Lemma~\ref{os:high}. We obtain
\[
 |(M_i^\circ)'|
 \le C\sum_{k\le i}a_k
      \int_{|z|\ge\delta_k/2}|z|^{-3-\alpha}|u(t,z)|\,dz
 \le C H_i\sum_{k\le i}a_k\delta_k^{-\alpha}
 \le C H_i^2 .
\]

\paragraph{The projections on the prefix.}
We prove $M_i=M_i^\circ$ by induction in $i$. At $i=1$ we have
$M_1^\circ=\widehat M_1$ by the first-strip equality. At step
$i\ge2$ use $M_{i-1}=M_{i-1}^\circ$ and the scaled formula
$A_i=D(K_{d_i}W_i)(t,0)$. The physical kernel difference
$\mathcal U-K_{\delta_i d_i}^{O_i}$ applied to $a_iq_i$ costs
at most $C\nu_i d_i^{-\alpha}$ in its derivative, by
Lemma~\ref{os:high}. For the truncated kernel the two scaled
profiles agree in the ball of radius $1/2$. In
$|Z_i|_\infty\le\sqrt{d_i}$ their difference costs at most
$C e^{-M_{a,i}}$ after applying the differentiated kernel at
zero by Cauchy--Schwarz off that ball. Outside the box the
absolute differentiated kernel integral costs at most
$C d_i^{-\alpha/2}$. Hence on the whole prefix
\[
 |M_i^\circ-\widehat M_i|
     \le C\nu_i(e^{-M_{a,i}}+d_i^{-\alpha/2})<\rho_i .
\]
On the part in $I_i$ the Lipschitz constant of this difference
is at most $C H_i^2<\Lambda_i$ by \eqref{gc:observedtime} and
\eqref{ot:stretch}. Causality of $\Pi_i$ gives the induction
claim, even when the prefix ends inside $I_i$.

For every $j\ge2$ we now have \eqref{os:plateau} with
$DU_{\le p}(t,0)=M_p(t)$ exactly. Since
$0\le a_j q_j+\theta_{>j}\le 2a_j$ by \eqref{gc:small},
Corollary~\ref{os:H3} gives (H3) for \eqref{gc:exterior} on
the full box. The projection therefore fixes $V_0^\circ$.
Condition \eqref{gc:supp} also makes the cutoff in
\eqref{gc:younger} inactive, when the source is extended by
zero from the central period cell. All these conclusions concern
only the prefix. The strip assignments may still depend on
the rest of the input paths.

\paragraph{Improving the support bound.}
For $j\ge2$ and $p=j-1$, each point of
$\operatorname{supp}\theta_{>p}$ is on a true trajectory issuing
from a point of norm at most $2R_b w_j$, by nesting of the
initial supports. Apply Proposition~\ref{os:trajectories}
with $F=U_{\ge j}$ evaluated on that trajectory. The left
side of \eqref{os:budget} is at most
\[
  2R_b+T Q^{C_*+4}<\exp(l^{17/20})
\]
by \eqref{gc:youngspeed}. We conclude
$|X_p|\le l^6$ and $|Y_p|\le l^{-37}$ throughout the prefix,
with the choice of lifts of \eqref{os:support}. This improves
\eqref{gc:supp} strictly. At the last index the younger support
is empty.

\paragraph{Global comparison.}
Fix $j\ge2$ and suppress the index on its scales. Apply
Proposition~\ref{gb:glue} on $[0,t_*]$ with the true histories
and the assigned profiles. The exterior identities just proved
and the definition \eqref{os:ext} show that \eqref{gb:gres}
is exactly \eqref{gc:model} up to its stated residual. Indeed
the younger term is
$(\mathcal U-K)\theta_{>j}+K\theta_{>j}=U_{>j}$.
By \eqref{gc:fix} the true initial profile is
$q_j(0)=q_j^0=\widetilde q_j^0$. The initial comparison error
$\|G_j(0)-q_j^0\|_{6,w_j}$ is at most $e^{-40M_a}$.
The bound on $G_j$ and \eqref{gc:budget}
follow from \eqref{gb:gnorm}--\eqref{gb:gres} since
$(1+T)e^{-40M_a}\le e^{-30M_a}$. These profiles have no
jumps. Their construction may depend on $t_*$.

We check \eqref{gc:margin}. The support of
$e=q_j-G_j$ is contained in the union of their supports.
For every $i<j$ this union has distance at least $\delta_i/10$
from the complement of the $i$-th plateau rectangle.
For $G_j$ this is part of Proposition~\ref{gb:glue}, and for
$q_j$ it follows from \eqref{gc:supp} applied to $i$, since
$Q_i=o(\sqrt{d_i})$ at $i\ge2$ and the first rectangle uses
the entire period. Thus the same subtracted kernel integral
as in Lemma~\ref{os:high} gives, for $1\le m\le6$,
\[
 \delta^{m-1}|D^m U_{<j}|
     \le C_m \sum_{i<j}\nu_i(\delta/\delta_i)^{m-1}
     \le C_m H_p
          \qquad\text{on }\operatorname{supp} e .
\]
Both profiles equal one on the $j$-th plateau rectangle by
\eqref{gc:local} and \eqref{gb:gcenter}. Its interior is
therefore disjoint from $\operatorname{supp}e$. By
\eqref{gc:supp} the distance from this support to
$\operatorname{supp}\theta_{>j}$ is at least $\delta/4$.
Consequently, on the same support,
\[
 \delta^{m-1}|D^m U_{>j}|
   \le C_m\bar a_j\delta^{-\alpha}\le C_m\nu_j .
\]
This estimate uses only the distance to the scalar support
and the amplitude bound \eqref{gc:small}.

Lemma~\ref{gc:energy} gives
$\|q_j-G_j\|_{6,\delta}\le e^{-20M_a}$. In particular
$|q_j|_{4,\delta}\le Q^B+C e^{-20M_a}<\frac12 Q^{C_*}$, and
\eqref{gb:gcenter} gives
\begin{equation}\label{gc:accurate}
 \|\bar q_j-W_j\|_{C^4(|Z|_\infty\le2D)}\le e^{-19M_a}.
\end{equation}
The local $L^2$ error is then less than
$\frac12e^{-M_a}$, because $\log d=o(M_a)$.

\paragraph{Exact enlargement of the plateau.}
Smallness of the error alone does not give the desired plateau.
For $j\ge2$ follow a true trajectory backwards from time
$t\le t_*$ and $|X(t)|\le2\sqrt d$, $|Y(t)|\le .55$.
As long as $|X|\le d^{3/4}$, $|Y|\le .65$, the scaled equations
are
\[
 \dot X=2\chi X+b_*Y+\mathcal V_1,\qquad
 \dot Y=\mathcal V_2,\qquad
 \mathcal V=V_0+\nu K_d\bar q_j+
         \delta^{-1}O^t(K\theta_{>j})(t,\delta O Z).
\]
Indeed differentiating the moving frame produces the triangular
affine drift, and the remainder uses the recovered exterior
identity \eqref{gc:exterior}. On this box
\[
 |\mathcal V-\nu K_d W_j|
     \le C_V D^{-q/2} + C\nu e^{-19 M_a}
                   + e^{-(7/10)L^{9/10}}+C\nu d^{-q}.
\]
The first term is (H3). The second uses \eqref{gc:accurate}
and the constant subtraction in \eqref{gc:operator}, since
the entire integration region for $K_d$ lies within the
comparison box. For the last two terms use \eqref{gc:youngspeed}
and Lemma~\ref{os:high} for
$(\mathcal U-K)\theta_{>j}$. The right side is $o(Q^{-m})$
for every fixed $m$.

By \eqref{ep:drift} the time integral of the supremum of
$|\mathcal V_2|$ on this box is less than $.01$, and
$\sup|\mathcal V|\le Q^4$ by Corollary~\ref{ep:inner}.
Thus $|Y|\le .56$. Since $\chi=(\log g_p)'$ and
$g_p(u)\le2g_p(v)$ when $u\le v$, backward integration of
the first equation gives
\[
 |X(u)|\le4 |X(t)|+4T(C H_p+Q^4)<d^{3/4}/2 .
\]
These bounds preclude a backward exit, so the starting point
at time zero lies in the prescribed initial plateau. This
proves exact equality to one on the enlarged rectangle. At
$i=1$ we already have the larger plateau from Theorem~\ref{st:S1}.

\paragraph{Completion of the argument.}
The assumed bounds pass to the supremal prefix by continuity.
For support inclusions one can follow each point of the initial
closed support. For exact equality one can use the continuous
scaled profiles on the indicated closed rectangles. At that
prefix all the strict improvements have just been proved,
including a positive distance to the transported support of
$1-q_i$ for each original plateau rectangle. Since $N$ is
finite, the prefix extends unless its endpoint is $T'$.
This proves \eqref{gc:recover}--\eqref{gc:supp}. For
\eqref{gc:gap} the rectangle has scaled area one, and $W_i$
vanishes there. The assertion follows from \eqref{gc:local}
by Chebyshev's inequality. The matrix bounds are those of
Lemma~\ref{gc:stretch}.
\end{proof}

\begin{corollary}[A common direction]\label{gc:direction}
There are constants $c,c'>0$ independent of the truncation such
that, under Theorem~\ref{gc:finite}, on each physical prefix
\[
 \partial_2 (U_i)_1(t,z)\ge c\nu_i(t)
          \qquad (|z|\le c'\delta_i(t),\ 1\le i\le N).
\]
In particular $\partial_2 u_1(t,0)\ge c\sum_{i\le N}\nu_i(t)$.
\end{corollary}
\begin{proof}
The angle from $O_i$ to $O_{i+1}$ is bounded in absolute value
by $C L_i^{-39}$ by the slope bounds and the estimate before the
wave interval in the proof of Lemma~\ref{gc:stretch}.
Thus $\|O_i-\mathrm{Id}\|\le C\sum_{k\ge1}L_k^{-39}=o(1)$
as $L_1\to\infty$. By (S4) and its first-strip version
$(O_iA_iO_i^t)_{12}$ stays bounded below by a fixed positive
constant. In the recovery proof the bound on
$M_i^\circ-\widehat M_i$ was $o(\nu_i)$ uniformly, and zero
for $i=1$. This gives the assertion at zero. On
$|z|\le\delta_i/4$ subtract one from $q_i$ in the kernel
integral to obtain $|D^2 U_i|\le C\nu_i/\delta_i$. Taking $c'$
sufficiently small proves the result.
\end{proof}

\begin{corollary}[Compactness and a contradiction argument]\label{gc:compact}
The set of scalars
$\sum_{i=1}^N a_i q_i^0$ with arbitrary $N$ and data in
$\mathcal X_N$ is precompact in $C^\infty$. After subtracting
the mean, at least one point of its closure has a finite maximal
smooth lifetime at most $T$.
\end{corollary}
\begin{proof}
For any fixed $m$ the initial $C^m$ tails are uniformly summable.
Indeed for $i\ge2$ the $i$-th summand is bounded
by
\[
 C_m K'_m \exp\big(-c_a L_{i-1}+m L_{i-1}^{9/10}\big)
\]
in this norm, where $K'_m=\max_{j\le m}K_j$.
Precompactness follows by
Arzel\`a--Ascoli and diagonal extraction. Subtracting the mean
is continuous and leaves the velocity unchanged.

In applying the local theory take each datum with its mean
subtracted. If one of the finite initial scalars fails to have a
smooth solution through $T$, the assertion follows directly from
Theorem~\ref{lt:local}. Otherwise take the true flows of all the
finite data in the construction of Theorem~\ref{gc:finite}.
These flows are odd by uniqueness and preserve area. They depend
continuously with all spatial derivatives on the closed time
interval by Theorem~\ref{lt:local} and the integral equations
for the flow and its inverse. Choose a fixed point at each
level $N$. Every prefix through $T$ is physical, so
\[
 |D u_N(T,0)|=|M_N(T)|\ge c_H H_N\longrightarrow\infty .
\]
Take a convergent subsequence of the initial scalars. If its
limit generated a smooth solution through $T$, continuous
dependence there would force the displayed derivatives to stay
bounded. This gives a single datum in the closure. In this
argument the limit need not satisfy any fixed point equation.
\end{proof}

\section{A common terminal time and a single smooth datum}\label{lm:sec}

Here is a way of retaining information about the singular trajectory
when using a fixed point. The only construction needed in this section
is a finite-level one on \emph{prefixes} of the time interval. The
initial datum will be a limit of finite-level fixed points. A proof by
negating universal survival alone would give no reason for the resulting
trajectory to have the estimates below.

\subsection{Extending the histories used in the fixed point}

We use the idea of modifying the time variable for large norms,
as in X.~Xu \cite[Section~3.4]{XX} for planar SQG. For the finite
problem below we will choose the threshold before taking a fixed
point and prove that the threshold is never reached at that point.

\begin{lemma}[A clock for a finite family]\label{lm:clock}
Let $1<\alpha<2$, $T>0$ and $B>0$. On the space of smooth real even
periodic data there is a continuous assignment of an odd,
area-preserving flow of smooth diffeomorphisms, starting at the
identity and defined on $[0,T]$. The transported field is the true
solution up to and including its first attainment of $H^4$ norm $B$
if its initial norm is below $B$. If there is no attainment and the
initial norm is below $B$, the solution is smooth through $T$.
The topology in this assertion uses all spatial derivatives uniformly
in time, for both the maps and their inverses.
\end{lemma}

\begin{proof}
Let $\theta_f$ be the maximal solution of Theorem~\ref{lt:local}.
Evenness is preserved by uniqueness, since composition with the central
reflection changes the vector field by the same reflection.
Use a smooth nondecreasing function $a:[0,\infty)\to[1,\infty)$
equal to one up to $B^2$ and equal to $1+r$ for $r\ge 2B^2+1$.
For true times $0\le s<T_*(f)$ set
\[
  \mathcal C_f(s)=\int_0^s a\big(\|\theta_f(v)\|_{H^4}^2\big)\,dv .
\]
The range is $[0,\infty)$. Indeed $\mathcal C_f(s)\ge s$, and at
a finite endpoint the $H^4$ norm is not time integrable, by the
continuation criterion. Consequently its square is not integrable
either. Let $\sigma_f=\mathcal C_f^{-1}$ and take the true flow at
time $\sigma_f(t)$. This is an odd area-preserving flow. Its scalar
is $\theta_f(\sigma_f(t))$, since that identity holds at each true
time. While the norm stays below $B$ the two clocks agree.

For continuity at $f$, choose $b<T_*(f)$ with
$\mathcal C_f(b)>T$. Nearby data have true solutions through $b$
converging with all spatial derivatives. Their clocks converge
uniformly there and have slope at least one, so their inverses
converge uniformly on $[0,T]$. The true velocities converge with all
spatial derivatives on $[0,b]$. Applying the integral equation and
Gronwall's inequality first to the flow and then successively to
its spatial derivatives gives continuous dependence. The same
argument applied backwards gives it for the inverses. Composition
with the inverse clocks finishes the proof.
\end{proof}

In particular the clock does not require a global solvability
hypothesis. It is only used to define continuous maps on trial data.
We next specify the output of the finite construction needed to pass
to a genuine singular trajectory.

\subsection{Uniform estimates and the limit}

Write $L_{i+1}=L_i^{5/4}$, $Q_i=\exp((\log L_i)^2)$,
$H_1=1$, $H_{i+1}=Q_{i+1}H_i$ and $T=L_1^{40}$. Set
$w_i=\exp(-L_{i-1}^{9/10})$ for $i\ge2$. All comparisons below have
constants independent of the truncation level $N$. Quantities
indexed by $i\le N$ are allowed to depend on $N$.

\begin{theorem}[Passage from the finite estimates]\label{lm:pass}
Suppose for each $N$ there is a smooth solution
$\theta_N=\sum_{i=1}^N a_i q_i$ on $[0,T]$ with the following
properties.
\begin{enumerate}
\item Each $q_i$ is even with $0\le q_i\le1$. The first width
$\delta_1$ is fixed, $a_1=\delta_1^\alpha$. For $i\ge2$,
\[
 \delta_i=w_i/g_{i-1},\quad R_i=g_i(T),\quad
 a_i=H_i(w_i/R_{i-1})^\alpha,\quad
 \nu_i=a_i\delta_i^{-\alpha}.
\]
Here $R_1=g_1(T)$ and $\nu_1=1$. The positive functions $g_i$ start
at one and satisfy
\begin{equation}\label{lm:scale}
 \begin{gathered}
 g_i(u)\le 2g_i(t)\quad(0\le u\le t\le T),\qquad
 cL_i\le\log R_i\le CL_i,\\
 cH_i L_i^{-39}\le(\log g_i)'\le CH_i L_i^{-39}
 \quad (T-\tau_0L_i^{40}/H_i\le t\le T).
 \end{gathered}
\end{equation}
Here $0<\tau_0\le1$ is fixed and the log stretches are absolutely
continuous. For $i\ge2$ assume $g_i(t)\le 2g_{i-1}(t)$ if
$T-t\ge C L_i^{41}/H_i$.
\item For all $0\le k\le 4$,
$\delta_i^k\|\nabla^k q_i\|_\infty\le C Q_i^C$.
For every fixed $m$, the initial data $\theta_N(0)$ are uniformly
bounded in $C^m$.
\item There are constants $c,C>0$ such that $q_i=1$ on
$B(0,c\delta_i)$, and $q_i\le1/2$ on a set of area at least
$c\delta_i^2$ in $B(0,C\delta_i)$, at every time.
\end{enumerate}
Then a subsequence of the initial data converges in $C^\infty$.
After subtracting its mean, the limit generates a unique smooth
solution with maximal lifetime exactly $T$. It has a continuous
terminal trace with
\begin{equation}\label{lm:holder}
 \theta\in C([0,T];C^{1,\alpha-1-\epsilon}),\qquad
 u\in C([0,T];C^{1-\epsilon})
 \qquad(0<\epsilon<\alpha-1).
\end{equation}
At the spatial maximum $0$, put
$Z(t)=-\operatorname{curl}u(t,0)=\Lambda^\alpha\theta(t,0)$.
Then
\begin{equation}\label{lm:order}
 \lim_{t\uparrow T}(T-t)Z(t)=+\infty,\qquad
 \liminf_{t\uparrow T}\frac{\log Z(t)}{\log(1/(T-t))}=1,\qquad
 \limsup_{t\uparrow T}\frac{\log Z(t)}{\log(1/(T-t))}=\frac{25}{16}.
\end{equation}
The terminal scalar fails to be $C^{1,\alpha-1}$ and the terminal
velocity fails to be Lipschitz in every neighbourhood of the origin.
\end{theorem}

\begin{proof}
We work first without subtracting constants. By compactness and
diagonal extraction $\theta_N(0)$ converges along a subsequence
with all derivatives to a smooth function $f$. Fix any $b<T$.
For all sufficiently large $i$ the last condition of part 1 holds
through $b$. Hence there $g_i\le 2g_{i-1}\le4R_{i-1}$.
For $i\ge3$ large, uniformly for $N\ge i$ and $t\le b$, this gives
\[
 \log\delta_i^{-1}\le L_{i-1}^{9/10}+O(L_{i-2})=o(L_{i-1}),
 \qquad \log a_i\le -c' L_{i-1}
\]
with $c'>0$. Since $\log Q_i=O((\log L_{i-1})^2)$, the
terms $a_i q_i$ are summable uniformly in $C^4$ on this prefix.
The finitely many exceptions have uniform $C^4$ bounds as well.

The maximal solution from $f$ therefore exists through $b$.
Indeed it is the smooth limit on every common shorter interval
by continuous dependence. If it failed at or before $b$, its
$H^4$ norm would still be bounded up to failure by the uniform
bounds just proved, contradicting continuation. This applies to each
$b<T$. We denote the resulting solution by $\theta$.

Next work on the full closed interval. For $i\ge2$ we have
$\delta_i\le2w_i$, $\nu_i\le 2^\alpha H_i$ and
$\log H_i=O((\log L_i)^2)$. For $0<\epsilon<\alpha-1$, interpolation
and the compensated kernel formula give
\begin{equation}\label{lm:one}
 \|a_i q_i\|_{C^{1,\alpha-1-\epsilon}}
 +\|a_i\mathcal U q_i\|_{C^{1-\epsilon}}
 \le C_\epsilon Q_i^C\nu_i\delta_i^\epsilon.
\end{equation}
Indeed for $k=0,1$ one has
$\|a_i\nabla^k\mathcal U q_i\|_\infty
\le C Q_i^C\nu_i\delta_i^{1-k}$.
Use the difference of the $k$-th derivatives at separations below
$\delta_i$, with radial integral $\int_0^{\delta_i} r^{1-\alpha}\,dr$,
and the size bound above $\delta_i$, with integral
$\int_{\delta_i}^\infty r^{-\alpha}\,dr$. The scalar estimate follows
directly from its first two derivative bounds. Both series in
\eqref{lm:one} are uniformly summable.

In particular the scalar equation bounds $\partial_t\theta_N$
uniformly in $C^0$. Passing to a further subsequence gives uniform
convergence on the full slab. Interpolate with the estimate for
$\epsilon/2$ to obtain convergence in the stated scalar norm.
Velocity convergence in $C^0$ follows from scalar convergence in
$C^1$ by the compensated integral, and interpolation again gives
the claimed velocity norm. Thus the limits at $T$ are the continuous
traces from the left. The mean is constant in time, and subtracting
it leaves both the velocity and the derivative estimates unchanged.

The sign in the curl identity follows from
$\Delta\Lambda^{\alpha-2}=-\Lambda^\alpha$ on every mode.
For a smooth periodic $v$ constant near $x$,
\begin{equation}\label{lm:positive}
 \Lambda^\alpha v(x)=b_\alpha
 \int_{\mathbb R^2}\frac{v(x)-v(x-z)}{|z|^{2+\alpha}}\,dz,\qquad
 b_\alpha^{-1}=\int_{\mathbb R^2}\frac{1-\cos z_1}{|z|^{2+\alpha}}\,dz>0 .
\end{equation}
This follows by testing the symmetrized second difference on Fourier
modes and changing scale and direction. For general smooth $v$, the
symmetrization makes the integrals absolutely convergent, with a bound
by $C_\alpha\|v\|_{C^2}$, justifying the Fourier limit. In particular
the normalization retains its vanishing at $\alpha=2$. Each plateau
in part 3 contributes with the same sign. The size bounds and the
two sets there give, also on $|x|\le c_0\delta_i$ for fixed small $c_0$,
\begin{equation}\label{lm:curl}
 c\nu_i\le a_i\Lambda^\alpha q_i(t,x)\le C\nu_i,\qquad
 Z_N(t):=\Lambda^\alpha\theta_N(t,0)\asymp\sum_{i\le N}\nu_i(t).
\end{equation}
For the upper bound remove the ball of radius $c_0\delta_i$ in
the integral. For the lower bound use the prescribed area at distance
at most $(C+c_0)\delta_i$. This argument requires no choice of
alignment between the different frames.

Put $\tau=T-t$, $b_i=L_i^{39}/H_i$ and
$c_i=\tau_0L_i^{40}/H_i$. These sequences decrease to zero after
a finite initial segment. Integrating \eqref{lm:scale} and using
quasi-monotonicity before $T-c_i$ gives
\begin{equation}\label{lm:windows}
 \begin{aligned}
 &\nu_{i+1}(T-\tau)\asymp H_{i+1}
                 &&(0\le\tau\le b_i),\\
 &\nu_{i+1}(T-\tau)\le C H_{i+1}e^{-cL_i}
                 &&(c_i\le\tau\le T)
 \end{aligned}
\end{equation}
for all large $i<N$. The second bound is summable in $i$.
Take $N\to\infty$ for a fixed $\tau>0$, using the smooth
convergence before the endpoint. In the range $b_j<\tau\le b_{j-1}$,
the $j$-th term gives
$\tau Z(T-\tau)\ge c b_j H_j=c L_j^{39}$.
This proves the first assertion of \eqref{lm:order}, implying failure
of smooth continuation and a lower logarithmic order at least one.

For $c_j\le\tau<c_{j-1}$ the same argument using the upper bound
in \eqref{lm:windows} gives
$Z(T-\tau)\le C(1+\sum_{i\le j}H_i)\le C' H_j$.
At $\tau=c_j$ this proves the reverse bound on the lower
logarithmic order. Indeed
\[
 \log H_j=\sum_{k=2}^j(\log L_k)^2,\qquad
 \frac{\log H_j}{\log H_{j-1}}\longrightarrow (5/4)^2,\qquad
 \log b_j^{-1}\sim\log c_j^{-1}\sim\log H_j .
\]
For arbitrary $c_j\le\tau<c_{j-1}$ these formulas give the
upper logarithmic order at most $25/16$. At $\tau=b_{j-1}$ the
lower bound $cH_j$ gives the reverse inequality.

We finally check the terminal endpoint regularity. Write
$\delta_{i,N}^*=\delta_i(T)$ to display the dependence on $N$.
By \eqref{lm:scale}, for large $i$ uniformly in $N\ge i$,
\[
 \exp(-C L_{i-1})\le\delta_{i,N}^*\le \exp(-c L_{i-1}).
\]
Pass to a diagonal subsequence to make each of these widths converge
to some $\delta_i^*>0$. The widths are eventually strictly decreasing
and all earlier widths exceed $\delta_{i,N}^*$ for large $i$. By
part 3 there are $x_{i,N}$ at distance at most $C\delta_{i,N}^*$
from zero at which
\[
 \theta_N(T,0)-\theta_N(T,x_{i,N})
 \ge \tfrac12 a_i=\tfrac12H_i(\delta_{i,N}^*)^\alpha .
\]
Take accumulation points for each $i$. Evenness and differentiability
force the gradient of the terminal trace at zero to vanish.
The inequality contradicts the Taylor remainder bound for
$C^{1,\alpha-1}$, since $H_i\to\infty$.

For the velocity take the circle of radius
$r_{i,N}=c_0\delta_{i,N}^*$ with centre zero.
The circulation of $\sum_{k\le i}a_k\mathcal U q_k$ has magnitude
at least $c H_i r_{i,N}^2$ by Stokes' theorem and
\eqref{lm:curl}, since these terms all have the same curl sign on
the disk. The tail contributes at most
\[
 C r_{i,N}\sum_{k>i} Q_k^C H_k e^{-c L_{k-1}}
     =o(H_i r_{i,N}^2)
\]
uniformly in $N\ge i$. This uses $L_{i-1}=o(L_i)$ and the order-zero
velocity estimate above. By uniform convergence this circulation
bound passes to the circle of radius $c_0\delta_i^*$. For a Lipschitz
velocity, subtracting its value at the centre would bound the
circulation by a fixed multiple of the squared radius. This proves
the last claim.
\end{proof}

\begin{corollary}\label{lm:kinetic}
Under the hypotheses of Theorem~\ref{lm:pass}, the velocity kinetic
energy is bounded uniformly for $0\le t<T$ and has a finite limit
at $T$. The equation holds in classical first derivatives up to the
left face of $T$.
\end{corollary}
\begin{proof}
The square integral converges by uniform convergence on a finite
cell. The right hand side $-u\cdot\nabla\theta$ extends continuously
to $T$ by \eqref{lm:holder}. Integrating the scalar equation identifies
it with the one-sided derivative there. The velocity law at $T$
follows frequency by frequency.
\end{proof}

\begin{proposition}[Strain at a scalar maximum]\label{lm:disk}
Let $1<\alpha<2$, let $f$ be real, smooth and periodic, and put
$u=J\nabla\Lambda^{\alpha-2}f$. At a global maximum $x$ of $f$ set
$M=Du(x)$ and $Z=\Lambda^\alpha f(x)=-\operatorname{curl}u(x)$.
For every Euclidean unit vector $e$, write $\chi=e\cdot Me$ and
$\omega=Je\cdot Me$. Then
\[
  \chi^2+(\omega+Z/2)^2
       \le \left(\frac{2+\alpha}{2\alpha}Z\right)^2,
  \qquad
  \frac Z2\le \|M\|_{2\to 2}\le (1+1/\alpha)Z .
\]
In particular all three conclusions of \eqref{lm:order} hold with
$Z(t)$ replaced by the norm of the full velocity derivative at zero.
\end{proposition}

\begin{proof}
Use the periodic lift and put
$N_\alpha=\int_{\mathbb R^2}(1-\cos z_1)|z|^{-2-\alpha}\,dz$.
The compensated velocity kernel gives
\[
 u(x)=-\frac{1}{\alpha N_\alpha}\int_{\mathbb R^2}
  (f(x-z)-f(x))\frac{Jz}{|z|^{2+\alpha}}\,dz .
\]
Differentiate the scalar difference. Its derivative is $O(|z|)$ at
zero uniformly in the base point, giving an integrable majorant.
At the maximum $\nabla f(x)=0$. The differentiated difference in
direction $e$ is therefore the $z$-derivative in direction $e$ of
$G(z)=f(x)-f(x-z)$. Integrate by parts on
$\{\varepsilon<|z|<R\}$. Since $G(z)=O(|z|^2)$ near zero and is bounded
at infinity, the boundary terms are $O(\varepsilon^{2-\alpha})$ and
$O(R^{-\alpha})$. Writing $n=z/|z|$ gives
\[
 Me=\int_{\mathbb R^2}J\bigl(e-(2+\alpha)(n\cdot e)n\bigr)\,d\mu(z),
 \qquad
 d\mu(z)=\frac{G(z)}{\alpha N_\alpha |z|^{2+\alpha}}\,dz .
\]
The measure is nonnegative with total mass $Z/\alpha$ by the
symmetrized fractional Laplacian formula. For $p=n\cdot e$ and
$q=n\cdot Je$ the two components of the vector integrand in the
basis $(e,Je)$ are $(2+\alpha)pq$ and $1-(2+\alpha)p^2$.
Since $p^2+q^2=1$, this pair lies on the circle of radius
$(2+\alpha)/2$ centered at $(0,-\alpha/2)$. Integrating gives the
disk inequality, hence the upper norm bound. The lower bound follows
from $Z=M_{12}-M_{21}$. At a persistent maximum with $Z(t)>0$ near
the terminal time, the two logarithms differ by a bounded function,
which proves the last assertion.
\end{proof}

\begin{corollary}[Sharpness and realization]\label{lm:realise}
Fix a Euclidean unit vector $e$. Vary $f$ among the nonconstant
smooth real mean-zero periodic scalars with a global maximum at $0$.
Then $(\chi/Z,\omega/Z)$ ranges over the entire open disk of
centre $(0,-1/2)$ and radius $(2+\alpha)/(2\alpha)$. This remains
true with the requirements of a unique maximum and vanishing of
every positive-order derivative there. Both constants bounding
$\|M\|_{2\to 2}/Z$ in Proposition~\ref{lm:disk} are optimal.
\end{corollary}

\begin{proof}
The nonnegative density in the proof of Proposition~\ref{lm:disk}
has positive mass on an open set, so $Z>0$. The integrand divided
by $\alpha$ moves around the entire indicated circle as $n$ varies.
It is nonconstant on every open arc. The triangle inequality for
the average is therefore strict after subtraction of the centre.

Fix $n$ and choose a nonnegative smooth bump of integral one
supported in the open unit ball. For $0<\lambda<1/4$ dilate the bump
to radius $\lambda^2$ with unit mass, centre it at $-\lambda n$
and periodize it. Use its negative as scalar and subtract its mean.
The local contribution to the mass of $\mu$ is comparable to
$\lambda^{-2-\alpha}$, while the other lattice translates together
contribute $O(1)$. On the local support the directions $z/|z|$
converge uniformly to $n$. The corresponding normalized pairs
consequently approach the selected point of the circle.
These scalars are constant near zero. To arrange uniqueness,
subtract also the fixed smooth function
$\exp[-1/(2-\cos x_1-\cos x_2)]$, extended by zero at the origin,
and centre again. This changes the mass and the two unnormalized
components by $O(1)$ and preserves flatness.

Rescale each datum by its positive $1/Z$. Convex combinations of
the resulting data preserve all the required properties, and the
pairs combine linearly. Any point inside the circle lies strictly
inside a triangle with vertices on the circle. Sufficiently accurate
approximations to its three vertices still enclose the point.
This proves exact realization. At the centre of the disk, in the
oriented basis $(e,Je)$, incompressibility and the curl identity
give $M=-ZJ/2$. Approaching the point of the circle farthest
from zero makes $|Me|/Z$ approach $1+1/\alpha$.
\end{proof}

\subsection{Applying finite recovery}\label{lm:apply}

\begin{proposition}\label{lm:realize}
For each fixed $1<\alpha<2$ the finite construction of
Theorem~\ref{gc:finite} gives the sequence in Theorem~\ref{lm:pass}.
The limiting initial scalar is even, has a unique maximum on the
torus, at zero, and all its derivatives of positive order vanish
there.
\end{proposition}
\begin{proof}
Fix all constants through $L_1$ as in Section~\ref{gc:sec}.
At level $N$ take $d'_1=\delta_1$ and
$d'_i=e^{-2 C_H L_{i-1}}$ for $i\ge2$.
The lower bounds $\delta_i(t)\ge d'_i$ in \eqref{ot:stretch}
hold for all the trial paths. Let $C_4$ be a fixed constant in
$\|v\|_{H^4}\le C_4\max_{|\beta|\le4}\|\partial^\beta v\|_\infty$
on the angular torus. Choose $B_N$ strictly above both
\[
  \max_{x\in\mathcal X_N}
       \Big\|\sum_{i\le N} a_i q_i^0\Big\|_{H^4}
 \quad\text{and}\quad
 C_4\sum_{i\le N} Q_i^{C_*}\big(1+(d'_i)^{-4}\big).
\]
This takes place before making the fixed point map. The first
maximum exists by compactness. The second bound uses $a_i\le1$.
Neither quantity has to be bounded as $N$ increases.

Apply Lemma~\ref{lm:clock} to the initial scalars in
$\mathcal X_N$ with this threshold. The resulting flow family
has exactly the continuity and symmetry used in
Theorem~\ref{gc:finite}. Take one fixed point. At a first
attainment of $B_N$ the closed prefix up to that time is physical.
By \eqref{gc:recover} the norm there is bounded by the second
displayed quantity, a contradiction. Thus this fixed point has a
physical flow and a true smooth solution through $T$. This argument
uses the prefix assertion for the particular trial family just
chosen. No assumption is made on survival through $T$ at the other
points of $\mathcal X_N$.

Now \eqref{gc:fix}, \eqref{ot:stretch}, \eqref{gc:log} and
Lemma~\ref{gc:stretch} give part 1 of Theorem~\ref{lm:pass}, since
$S_i\le C L_i^{41}$. Its second part follows from
\eqref{gc:recover} and the initial summability in the proof of
Corollary~\ref{gc:compact}. The third follows from
\eqref{gc:local} and \eqref{gc:gap}, by rotation and dilation.
In particular every constant in the limit argument is independent
of $N$.

Each finite initial sum is even and constant in some ball about zero.
All its positive-order derivatives there vanish. These facts at the
origin pass to the smooth limit. For a fixed nonzero point of the
torus choose a single index $i\ge2$ so large that its initial
support misses that point for all $N\ge i$. This is possible since
$w_i R_{b,i}\to0$. The initial drop from the value at zero is
at least $a_i\ge e^{-C_a L_{i-1}}$, uniformly in $N\ge i$, since
no term has a negative drop. This proves strictness, also after
centering.
\end{proof}

\section{Spatial regularity away from the origin and the distribution of the velocity gradient}\label{oc:sec}

We use the finite solutions of Theorem~\ref{lm:pass} obtained from
Theorem~\ref{gc:finite} on physical intervals $[0,T]$. In particular
each $q_i$ is transported by the common smooth velocity.
At a fixed point the initial support bounds follow from
Theorem~\ref{st:S1} and (S3), as recorded after \eqref{gc:fix}.
We retain the
subsequence and the traces from Theorem~\ref{lm:pass}. The initial
profiles, amplitudes, widths and velocities $U_i=a_i\mathcal U q_i$
may depend on $N$.

\begin{theorem}\label{oc:regularity}
For every compact set $K\subset\mathbb T^2\setminus\{0\}$, the
scalar and velocity extend to $T$ in $C([0,T];C^\infty(K))$.
Here this means uniform convergence of all spatial derivatives on
$K$ as $t\uparrow T$, with smooth spatial traces off the origin.
The origin is the unique spatial singular point of each terminal
field. For every $1\le p<\infty$,
\begin{equation}\label{oc:lp}
 u\in C([0,T];W^{1,p}(\mathbb T^2)),\qquad
 \Lambda^\alpha\theta=-\operatorname{curl}u
           \in C([0,T];L^p(\mathbb T^2)).
\end{equation}
At $T$ the gradient and curl are weak derivatives, represented by
the classical derivatives off the origin. Their values at the origin
do not affect any spatial integral or distribution bound.
With $|Du|$ the Euclidean matrix norm and
$Z_*(x)=-\operatorname{curl}u(T,x)$, there are $c,C>0$ such that
for every sufficiently large $\lambda$,
\begin{equation}\label{oc:tails}
 \begin{aligned}
 e^{-\exp(C\sqrt{\log\lambda})}
 &\le \big|\{x:Z_*(x)>2\lambda\}\big|\\
 &\le \sup_{0\le t\le T}\big|\{x:|Du(t,x)|>\lambda\}\big|
 \le e^{-\exp(c\sqrt{\log\lambda})}.
 \end{aligned}
\end{equation}
In particular, for all sufficiently large $p$,
\begin{equation}\label{oc:moments}
 e^{c(\log p)^2}
 \le \|Z_*\|_{L^p}
 \le 2\sup_{0\le t\le T}\|Du(t)\|_{L^p}
 \le e^{C(\log p)^2},
\end{equation}
with constants adjusted if needed. All spatial measures here are
Lebesgue measures.
\end{theorem}

\begin{proof}
\textbf{Separation of the derivative supports.}
For $i\ge2$ put $d_i=D_i^{1-(\alpha-1)/20}$, with
$D_i=\exp((\alpha/100)\sqrt{L_{i-1}})$. By the lower threshold
on $L_1$ we may use $Q_i+1\le\sqrt{d_i}$ for all $i\ge2$,
and $L_i^{-30}\le1/8$ for all $i$. The plateau in
\eqref{gc:local} contains the closed $\delta_i/4$-neighbourhood
of the support box in \eqref{gc:supp} in its interior. Indeed the
vertical margin is at least $1/2-1/8$, and the horizontal margin
is at least one in the $i$ coordinates. At $i=1$ the entire
horizontal circle is used. For the other strips these enlarged
boxes fit inside the central cell, since
$\delta_i\sqrt{d_i}\le 2 w_i\sqrt{d_i}=o(1)$.
All amplitudes are positive and all profiles nonnegative, so for
$k>i$,
\begin{equation}\label{oc:distance}
 \operatorname{dist}\big(\operatorname{supp}q_k,
                     \operatorname{supp}(1-q_i)\big)
          \ge\delta_i/4 .
\end{equation}
The support of every positive-order derivative of $q_i$ lies in
$\operatorname{supp}q_i\cap\operatorname{supp}(1-q_i)$. In particular
the derivative supports of different strips are disjoint.

For every fixed $i$, the width and amplitude are bounded below by
positive constants independent of $N\ge i$ and $t\in[0,T]$.
For $i\ge2$ one can use
\[
 \delta_i\ge \tfrac12 w_i e^{-C L_{i-1}},\qquad
 a_i\ge H_i (w_i e^{-C L_{i-1}})^\alpha
\]
by \eqref{lm:scale}. For $i=1$ the parameters are fixed. Also
$\sum_{k\le N}a_k$ is uniformly bounded by the amplitude estimates.
Here we use the finite sums $\theta_N$ before subtraction of
the mean. For a fixed $i$ write $g=\sum_{j\le i} a_jq_j$ and
$h=\theta_N-g$. By \eqref{oc:distance} there is $r_i>0$
independent of $N,t$ such that $h$ vanishes within distance $2r_i$
of $\operatorname{supp}\nabla g$. Delete the kernel of
$\mathcal U$ smoothly at distances below $r_i$, restoring it
by $2r_i$, and apply the resulting operator to $h$ to give $V$.
The derivatives of $V$ through every fixed order are bounded
by constants depending on $i$ and the order, since $\sum a_j$
is uniformly bounded. On $\operatorname{supp}\nabla g$ one has
$V=\mathcal U h$. Since $g$ is transported by the same velocity as each of its summands,
\[
 \partial_t g+(\mathcal U g+V)\cdot\nabla g=0 .
\]
The bound \eqref{gc:recover} gives a uniform $H^4$ bound on $g$.
Initially all fixed Sobolev norms are bounded by the smooth
bounds on $\theta_N(0)$ and the disjointness of the derivative
supports.

\par\smallskip\noindent\textbf{Higher energies of a fixed prefix.}
Set $\rho_p=1+|p_1|+|p_2|$, $W_k=(1+|k|^2)^m$ and
$E_m(g)=\sum_k W_k|\widehat g(k)|^2$.
The absolute contribution of $V$ to the derivative of $E_m(g)$
is at most
\[
 (2m+1)2^m
 \left(\sum_{p\in\mathbb Z^2}\rho_p^{m+1}
       (|\widehat V_1(p)|+|\widehat V_2(p)|)\right)E_m(g).
\]
Indeed, exchange the two scalar frequencies $q,r$ in each
component of the Fourier sum, keeping $p+q+r=0$. For
$|q|\le |r|$, the paired coefficient satisfies
\[
 |W_r q_j+W_q r_j|
 \le |q|(W_r-W_q)+|p|W_q
 \le (2m+1)|p|W_r
 \le (2m+1)2^m\rho_p^{m+1}\sqrt{W_q W_r}.
\]
The middle estimate follows from $|r|^2-|q|^2\le 2|p||r|$
and the difference of $m$th powers. The last uses
$1+|r|^2\le 4\rho_p^2(1+|q|^2)$. Apply Cauchy--Schwarz
in $q$ for fixed $p$. This also accounts for a possible
nonzero divergence of $V$. The displayed series is uniformly
bounded by the derivative bounds on $V$ through order $m+5$.

The estimate \eqref{lt:energy} applies to the self-interaction of $g$,
by absolute convergence of the differentiated Fourier sums.
Together with the external-field estimate and $A_\alpha(g)\lesssim\|g\|_{H^4}$,
this gives $E_m'(g)\le C_{i,m}E_m(g)$. Gronwall's inequality
therefore yields for every fixed prefix and every integer $m\ge0$
\begin{equation}\label{oc:fixed}
 \sup_{N\ge i}\sup_{0\le t\le T}
 \left\|\sum_{j\le i}a_j q_j(t)\right\|_{H^m}\le C_{i,m}.
\end{equation}

For $j\ge2$, the support of $\theta_{>j}$ is contained in the ball
of radius $2\delta_j Q_j\le4w_j Q_j$ about zero by \eqref{gc:supp}.
Given a compact set $K$ off zero, choose a larger compact
neighbourhood $K'$ still off zero and then a fixed $j$ for which
this ball is separated from $K'$ by a fixed positive distance.
On $K'$ all spatial derivatives of the sum through $j$ and
its velocity are bounded uniformly in $N\ge j,t$ by
\eqref{oc:fixed}, Sobolev embedding and \eqref{gc:operator}.
The younger scalar vanishes there, and all spatial derivatives
of its velocity are bounded by integrating the differentiated
kernel against a uniformly bounded mass. The full scalar and
velocity converge uniformly on the closed slab by
Theorem~\ref{lm:pass}, with the scalar mean subtracted. Applying
spatial interpolation to their differences after multiplication by
a smooth cutoff supported in $K'$ and equal to one near $K$ gives
uniform convergence of every spatial derivative on $[0,T]\times K$.
For instance one can interpolate the $L^2$ difference with its
uniform $H^{2m+4}$ bound and use $H^{m+2}\subset C^m$.
The failures of endpoint regularity at zero in
Theorem~\ref{lm:pass} now give the asserted uniqueness of the
spatial singular point.

\par\smallskip\noindent\textbf{Uniform integrability of the gradients.}
Put $x_i=\log L_i$ and $\beta=18/25$. For $i\ge2$ the physical
area $\mathfrak a_i$ of $\operatorname{supp} q_i(t)$ satisfies
\begin{equation}\label{oc:mass}
 \mathfrak a_i\le 5R_{b,i}w_i^2
       \le \exp(-L_{i-1}^{9/10})=\exp(-e^{\beta x_i}).
\end{equation}
Transport preserves area, and the first inequality follows from the
initial rectangle. The second follows from
$\log R_{b,i}=(\alpha/100)\sqrt{L_{i-1}}+1000x_i^2
=o(L_{i-1}^{9/10})$. At $i=1$ use the area of the whole torus.

For $1\le p\le\infty$ the argument of \eqref{lm:one} gives
\begin{equation}\label{oc:strip}
 \|DU_i(t)\|_p\le C Q_i^C \nu_i\,\mathfrak a_i^{1/p}.
\end{equation}
Indeed the difference of two translates of $\nabla q_i$ at
separation $r$ has $L^p$ norm at most
\[
 C Q_i^C \mathfrak a_i^{1/p}
          \min(\delta_i^{-1},r\delta_i^{-2}).
\]
Use the triangle inequality for the first bound, and integrate
the second derivatives along the translating segment for the
second. Each derivative is supported on the original support
before translation. The principal value therefore costs at most
\[
 C a_i Q_i^C \mathfrak a_i^{1/p}
 \left(\delta_i^{-2}\int_0^{\delta_i}r^{1-\alpha}\,dr+
       \delta_i^{-1}\int_{\delta_i}^\infty r^{-\alpha}\,dr\right)
       \le C_\alpha Q_i^C\nu_i \mathfrak a_i^{1/p}.
\]
Here we used the periodic kernel bound on a centred cell.
The constants are independent of $p$.

For a sufficiently large constant $A$ this yields
\begin{equation}\label{oc:split}
 \|DU_i\|_p\le \exp(A x_i^2-p^{-1}e^{\beta x_i})\quad(i\ge2),
 \qquad \|DU_1\|_\infty\le\exp(A x_1^2),
\end{equation}
since $\nu_i\le 4H_i\le 4Q_i^{25/9}$. Use $p^{-1}=0$ at infinity.
For each fixed finite $p$ the right hand side is summable in $i$.
This gives a uniform $L^p$ bound on $Du_N$, where
$u_N=\mathcal U\theta_N$. The bound for $2p$ implies
\[
 \sup_{N,t}\|\mathbf 1_{B(0,r)} Du_N(t)\|_p\le C_p r^{1/p}.
\]
Together with the uniform convergence off zero just proved, this
gives convergence in $C([0,T];L^p)$ of the gradients. Uniform
convergence of the velocities identifies the limit as the weak
gradient, including at $T$. The curl identity passes to the limit
on each Fourier coefficient and proves \eqref{oc:lp}.

\par\smallskip\noindent\textbf{Upper and lower distribution bounds.}
For large $\lambda$ take the largest $j$ with
$x_j\le(\log\lambda/(4A))^{1/2}$. Since $x_{i+1}=5x_i/4$,
$j=O(\log\log\lambda)$. By \eqref{oc:split} at $p=\infty$ the
first $j$ gradients together have supremum norm at most
$j\lambda^{1/4}<\lambda/2$. For the rest use \eqref{oc:split} at
$p=1$. Uniformly in $N$ and $t$,
\[
 \sum_{j<i\le N}\|DU_i(t)\|_1
       \le 2\exp\big(-\tfrac12 e^{\beta x_{j+1}}\big).
\]
Indeed each term is at most $\exp(-e^{\beta x_i}/2)$ for large $i$,
and this majorant decreases by at least a factor two at each step.
Chebyshev's inequality gives the upper bound in \eqref{oc:tails}
for $Du_N$, for any fixed sufficiently small $c>0$ and large
$\lambda$. Pointwise convergence off the origin gives the same
bound for $Du$ by Fatou's lemma.

For the lower bound fix a large $i$ and use the terminal widths
$\delta_{i,N}^*$ in the proof of Theorem~\ref{lm:pass}.
Uniformly for $N\ge i$ these are smaller than all previous widths,
and at least $\exp(-C L_{i-1})$. By \eqref{lm:curl}, on
$B(0,c_0\delta_{i,N}^*)$ one has
\[
 -\operatorname{curl}\sum_{k\le i}U_k(T)\ge c' H_i ,
\]
using $\nu_i(T)=H_i$ and the common sign on that disk.
The total $L^1$ norm of the younger curls is at most
$4\exp(-e^{\beta x_{i+1}}/2)$ by the preceding estimate.
Since $e^{\beta x_{i+1}}=L_i^{9/10}$ and
$L_{i-1}=L_i^{4/5}$, this is $o(H_i(\delta_{i,N}^*)^2)$
uniformly in $N\ge i$. Removing at most half the disk by
Chebyshev's inequality therefore leaves a set of area at least
$\exp(-C' L_{i-1})$ on which
$-\operatorname{curl}u_N(T)\ge c'H_i/2$.
The strong $L^1$ convergence at $T$ yields
\[
 \big|\{Z_*>c'H_i/4\}\big|\ge \exp(-C'L_{i-1}).
\]
To see this directly, the part of each of the preceding sets
where $Z_*\le c'H_i/4$ has area bounded by
$4\|Z_*+\operatorname{curl}u_N(T)\|_1/(c'H_i)$, which tends
to zero at fixed $i$.

Choose the least sufficiently large $i$ with $c'H_i/4\ge2\lambda$.
For large $\lambda$ we have
$e^{x_{i-1}^2}\le H_{i-1}<8\lambda/c'$. Thus
$C'L_{i-1}\le\exp(C\sqrt{\log\lambda})$, giving the left inequality
in \eqref{oc:tails}. The middle one uses
$|\operatorname{curl}u|\le2|Du|$.

Finally \eqref{oc:split} for $x_i\le2\beta^{-1}\log p$ sums to
at most $\exp(C(\log p)^2)$ for large $p$. For larger $x_i$
one has $p^{-1}e^{\beta x_i}\ge e^{\beta x_i/2}$, giving a
uniformly summable remainder. For the reverse bound use
$\lambda=\exp(a(\log p)^2)$ in \eqref{oc:tails} with
$0<a<(2C)^{-2}$, where $C$ is the constant in its lower bound.
The $p$-th root of the resulting lower bound on the area is at
least $\exp(-p^{-1/2})$. This proves \eqref{oc:moments}.
\end{proof}

\section{The terminal flow and the direction of the velocity gradient}
\label{tf:sec}

Keep the solution of Proposition~\ref{lm:realize}, with terminal
time $T$, and the convergent subsequence of finite solutions in
Theorem~\ref{lm:pass}. Write $\Phi_t$ for the flow from time zero
of the limiting solution, and $f$ for its initial scalar after
centering. We use the flat distance on the torus.

\begin{theorem}[The terminal map]\label{tf:map}
As $t\uparrow T$ the maps $\Phi_t$ converge uniformly to an
area-preserving homeomorphism $\Phi_T$. It fixes zero and is a
smooth diffeomorphism of the punctured torus. The terminal scalar
has a unique maximum at zero and satisfies
$\theta(T)=f\circ\Phi_T^{-1}$.
The inverse $\Phi_T^{-1}$ has no positive H\"older exponent at zero.
\end{theorem}

\begin{proof}
The uniform velocity bound in \eqref{lm:holder} makes the flow
uniformly Lipschitz in time. Its uniform limit $\Phi_T$ is
continuous and fixes zero by oddness. For any continuous $h$,
\[
 \int_{\mathbb T^2} h(\Phi_T(x))\,dx
     =\lim_{t\uparrow T}\int_{\mathbb T^2}h(\Phi_t(x))\,dx
     =\int_{\mathbb T^2}h(x)\,dx .
\]
Thus $\Phi_T$ preserves area and is onto, since the complement of
its compact image is open and has zero area. Transport and uniform
convergence give
\begin{equation}\label{tf:transport}
 \theta(T,\Phi_T(x))=f(x).
\end{equation}
By Proposition~\ref{lm:realize}, $f$ has a unique maximum at zero.
Hence the unique maximum of $\theta(T)$ is $\Phi_T(0)=0$, and
$\Phi_T^{-1}(\{0\})=\{0\}$.

Each trajectory with nonzero initial point now stays a positive
distance from zero on the closed interval, by compactness and
injectivity of the smooth flow before $T$. On such a trajectory
Theorem~\ref{oc:regularity} gives a neighbourhood with continuous
velocity and continuous spatial derivatives of every order up to
$T$. Backward uniqueness there prevents two trajectories from
meeting at $T$. Thus $\Phi_T$ is a continuous bijection of the
compact torus and hence a homeomorphism. Smooth dependence on the
initial position on the punctured torus follows by differentiating
the flow integral equation on these neighbourhoods. The same
argument run backwards gives smoothness of the inverse.

For the final assertion use the terminal gaps in the proof of
Theorem~\ref{lm:pass}. There are positive $\delta_i^*\to0$ and
points $y_i$ with
\[
 0<\operatorname{dist}(y_i,0)\le C\delta_i^*,\qquad
 \theta(T,0)-\theta(T,y_i)\ge \tfrac12 H_i(\delta_i^*)^\alpha .
\]
Indeed, at fixed $i$ take limits of the finite gap points along
the subsequence on which the terminal widths converge. The other
strips have nonnegative drops and the convergence of scalars is
uniform. If $\operatorname{dist}(\Phi_T^{-1}(y),0)\le C
\operatorname{dist}(y,0)^\beta$ near zero for some $\beta>0$,
choose an integer $m$ with $m\beta>\alpha$. All positive-order
derivatives of $f$ vanish at zero. Taylor's formula and
\eqref{tf:transport} would bound the same drops by
$C_m(\delta_i^*)^{m\beta}$, a contradiction.
\end{proof}

\subsection{A limiting shear at the origin}

Use column vectors, $e_2=Je_1$, and let
$P(v)=v(Jv)^{\mathsf t}$ for a unit vector $v$. This matrix has
rank one, $P(v)^2=0$ and $P(v)_{12}-P(v)_{21}=1$. Write
\[
 e(t)=\frac{D\Phi_t(0)e_1}{|D\Phi_t(0)e_1|},\qquad
 Z(t)=-\operatorname{curl}u(t,0)\qquad(0\le t<T).
\]
The definition of $e(t)$ uses the true flow at smooth times.

\begin{theorem}[Direction and rate]\label{tf:direction}
There is a unit vector $e_T$ such that
\begin{equation}\label{tf:limit}
 \lim_{t\uparrow T}e(t)=e_T,\qquad
 \lim_{t\uparrow T}\frac{Du(t,0)}{Z(t)}=P(e_T).
\end{equation}
More precisely, put
\[
 \omega(\tau)=\exp\!\left(-\frac{117}{5}
                  \sqrt{\log(1/\tau)}\right)\qquad(0<\tau<1).
\]
Each of $|e(t)-e_T|$ and
$\|Du(t,0)/Z(t)-P(e_T)\|$ is at most $C\omega(T-t)$ near $T$.
Along the same sequence of times tending to $T$, each is at least
$c\omega(T-t)$.
\end{theorem}

\begin{proof}
We use the Frobenius matrix norm. To indicate dependence on the
truncation, write $M_{i,N},F_{i,N},g_{i,N},O_{i,N}$ for the
matrices, fundamental solutions, lengths and rotations of
Section~\ref{gc:sec}. For $1\le i\le N$ put
\[
 v_{1,N}=e_1,\qquad
 v_{i+1,N}=\frac{F_{i,N}e_1}{g_{i,N}}.
\]
We set $g_{0,N}=1$. By definition of the parent frame,
$O_{i,N}=(v_{i,N},Jv_{i,N})$ for $1\le i\le N$.
Let $e_N=v_{N+1,N}$. By \eqref{gc:recover},
$M_{N,N}(t)=Du_N(t,0)$, and zero is a fixed point. Thus $F_{N,N}$
is precisely the derivative at zero of the full finite flow.
Smooth convergence on $[0,b]$ for every $b<T$ gives $e_N\to e$
there by the variational equation.

\paragraph{Control of the rotations.}
The slope estimate in Lemma~\ref{gc:stretch} gives
\begin{equation}\label{tf:angle}
 \sup_{[0,T]}|v_{i+1,N}-v_{i,N}|\le C L_i^{-39},\qquad
 |v_{i+1,N}(T)-v_{i,N}(T)|\ge c L_i^{-39}.
\end{equation}
Indeed the vector $g_{i-1,N}^{-1}O_{i,N}^{\mathsf t}F_{i,N}e_1$
has positive first component. Its slope is $O(Q_i^{-470})$
before the wave interval for $i\ge2$ and $O(L_i^{-39})$ throughout,
with a positive lower bound $c L_i^{-39}$ at $T$. Normalizing this
vector gives the next direction in the current frame. The first
strip has the same final slope bounds. In particular for $2\le m\le N$,
\[
 \sup_{[0,T]}|e_N-v_{m,N}|\le C\sum_{i\ge m}L_i^{-39}
                      \le C' L_m^{-39}.
\]
At a fixed index $m$, $v_{m,N}$ is the normalized first column
of $F_{m-1,N}$. Writing $v=v_{m,N}$ gives
$v'=(\mathrm{Id}-vv^{\mathsf t})M_{m-1,N}v$ and hence
$|v'|\le C H_{m-1}$ by (H1). Consequently
\begin{equation}\label{tf:drift}
 |e_N(t)-e_N(s)|\le C\big(L_m^{-39}+H_{m-1}|t-s|\big).
\end{equation}
First choosing $m$ large and then $|t-s|$ small gives
equicontinuity on $[0,T]$, since only finitely many $N<m$ remain.
Compactness and the already determined limit on $[0,T)$ imply
uniform convergence on the closed interval. Denote the continuous
extension by $e(T)=e_T$. Estimate \eqref{tf:drift} passes to $e$.

\paragraph{Summing the gradients.}
Set $Z_N(t)=-\operatorname{curl}u_N(t,0)$ and keep the subscript
$N$ on the strip rates and waves. Telescoping \eqref{ot:matrix}
from $M_{0,N}=0$ gives the exact identity
\[
 Du_N(t,0)=\sum_{i=1}^N
       \nu_{i,N}O_{i,N}A_{i,N}O_{i,N}^{\mathsf t}
                       +\sum_{i=1}^N\mathcal R_{i,N}.
\]
In particular each parent contribution enters only once.
The sum of the norms of the errors is bounded by $C\sum_i\rho_i<\infty$.
By (S4), its first-strip version and zero trace, the matrices satisfy
\[
 A_{i,N}=\zeta_{i,N}\, e_1e_2^{\mathsf t}+B_{i,N},\qquad
 \zeta_{i,N}=(A_{i,N})_{12},\qquad
 |\zeta_{i,N}|\le C,\qquad \|B_{i,N}\|\le C L_i^{-78}.
\]
The bound before the wave interval follows by taking a fixed
inverse power of $Q_i$ in (S4).
Conjugation of $e_1e_2^{\mathsf t}$ gives $P(v_{i,N})$.
The functional $\mathcal C(B)=B_{12}-B_{21}$ equals one on
every $P(v)$, and $\mathcal C(Du_N(t,0))=Z_N$. Applying
$B\mapsto B-\mathcal C(B)P(e_N)$ to the sum replaces
$P(v_{i,N})$ by $P(v_{i,N})-P(e_N)$. This operation has bounded
norm uniformly in $e_N$. For $N\ge m\ge2$ we obtain
\begin{equation}\label{tf:compare}
 \left\|\frac{Du_N(t,0)}{Z_N(t)}-P(e_N(t))\right\|
 \le C\left(
 \frac{H_{m-1}}{Z_N(t)}+L_m^{-78}
         +\max_{m\le i\le N}|v_{i,N}(t)-e_N(t)|\right).
\end{equation}
Indeed the first $m-1$ contributions cost at most
$C\sum_{i<m}H_i\le C'H_{m-1}$, which also absorbs the summable
errors. Use the Lipschitz bound for $P$ on the unit circle and
$Z_N\asymp\sum_{i\le N}\nu_{i,N}$ from \eqref{lm:curl} for the rest.

The maximum in \eqref{tf:compare} is at most $C L_m^{-39}$
by \eqref{tf:angle}. Pass to the limit at each fixed $t<T$,
use \eqref{tf:drift} and $1/Z(t)\le T-t$ near $T$ by
\eqref{lm:order}, and put $\tau=T-t$. We obtain
\[
 |e(t)-e_T|+
 \left\|\frac{Du(t,0)}{Z(t)}-P(e_T)\right\|
 \le C\big(H_{m-1}\tau+L_m^{-39}\big) .
\]
Write $x=\log(1/\tau)$ and $a=117/5$. Choose $m$ so that
$H_{m-1}\le e^{x-a\sqrt x}<H_m$. Since
$\log H_m\le(25/9)(\log L_m)^2$, we have
$\log L_m\ge(3/5)(\sqrt x-a)$ for large $x$.
The two terms are therefore $O(e^{-a\sqrt x})$.
This proves \eqref{tf:limit} with the asserted upper bound.

\paragraph{Times of comparable deviation.}
For $j\ge2$ large set $\tau_j=L_j^{42}/H_j$ and $t_j=T-\tau_j$.
These times are independent of the finite approximation. The uniform
bound $2S_j\le C L_j^{41}<L_j^{42}$ holds for every allowed frequency.
The proof of Lemma~\ref{gc:stretch} puts $t_j$ before the $j$-th
wave interval, with
$|v_{j+1,N}(t_j)-v_{j,N}(t_j)|\le C Q_j^{-470}$.
For $N\ge j$ it follows that
\[
 \max_{j\le i\le N}|v_{i,N}(t_j)-e_N(t_j)|
     \le C(Q_j^{-470}+L_{j+1}^{-39})=o(L_j^{-39}).
\]
The drift of $v_{j,N}$ between $t_j$ and $T$ is at most
$C H_{j-1}\tau_j=O(L_j^{42}/Q_j)=o(L_j^{-39})$.
At $T$, \eqref{tf:angle} gives
$|v_{j+1,N}-v_{j,N}|\ge c L_j^{-39}$, while
$|e_N-v_{j+1,N}|\le C L_{j+1}^{-39}$.
The triangle inequality and uniform convergence imply
$|e(t_j)-e_T|\ge c' L_j^{-39}$.
By \eqref{tf:compare} with $m=j$, passing first to the limit in
$N$ at this fixed time, we have
\[
 \left\|\frac{Du(t_j,0)}{Z(t_j)}-P(e(t_j))\right\|
       =o(L_j^{-39}),
\]
since $H_{j-1}/Z(t_j)\le H_{j-1}\tau_j$.
For unit vectors $v,w$ the squared Frobenius distance
between $P(v)$ and $P(w)$ is $2(1-(v\cdot w)^2)$. Thus for
nearby vectors the matrix distance is comparable to $|v-w|$.
This proves the lower bound for the normalized gradient as well.
Finally
\[
 \log(1/\tau_j)=\tfrac{25}{9}(\log L_j)^2
                          -42\log L_j+O_{L_1}(1)
\]
by the geometric sum for $\log H_j$.
Hence $\omega(\tau_j)\asymp L_j^{-39}$, as required.
\end{proof}

\begin{corollary}[Stretch of the flow]\label{tf:stretch}
Let $F(t)=D\Phi_t(0)$, $g(t)=|F(t)e_1|$ and $\tau=T-t$.
Then $g(t)\to\infty$ and
\begin{equation}\label{tf:orders}
 \liminf_{t\uparrow T}\frac{\log\log g(t)}{\sqrt{\log(1/\tau)}}
   =\frac{12}{25},\qquad
 \limsup_{t\uparrow T}\frac{\log\log g(t)}{\sqrt{\log(1/\tau)}}
   =\frac35 .
\end{equation}
There is a finite $b_T\in\mathbb R$ such that
\[
 \lim_{t\uparrow T}\frac{F(t)}{g(t)}
      =e_T(e_1+b_Te_2)^{\mathsf t}.
\]
These assertions concern spatial derivatives taken before $T$.
\end{corollary}
\begin{proof}
Keep $\tau_j=L_j^{42}/H_j$ and put $b_j=L_j^{39}/H_j$,
$x_j=\log L_j$. For large $j$ one has $\tau_{j+1}<b_j<\tau_j$,
and $\sqrt{\log(1/r)}=(5/3)x_j+O(1)$ for $b_j\le r\le\tau_j$.
Take $\tau_{j+1}\le\tau\le\tau_j$. For $N\ge j$,
\[
 g_{N,N}(t)\asymp g_{j,N}(t),\qquad
 \log g_{j-1,N}(t)\asymp L_{j-1}.
\]
Indeed the ratios at all levels $i>j$ differ from one by at most
$Q_i^{-470}$ by Lemma~\ref{gc:stretch}, a summable loss. At level
$j-1$ the change in the logarithm from time $t$ to $T$ is at most
$C H_{j-1}\tau_j=o(1)$ by (H1). Now
$\tfrac12g_{j-1,N}(t)\le g_{j,N}(t)\le2g_{j,N}(T)$, with
$g_{j,N}(t)\le2g_{j-1,N}(t)$ at $\tau=\tau_j$.
If $\tau\le b_j$, \eqref{gc:log} shows that $\log g_{j,N}$
changes by at most a constant between $t$ and $T$.
All comparisons are uniform in $N$. Passing to $g$ at fixed $t$
therefore gives
\[
 \begin{array}{ll}
 x_{j-1}-C\le\log\log g(t)\le x_j+C
           & (b_j\le\tau\le\tau_j),\\
 \log\log g(t)=x_j+O(1)
           & (\tau_{j+1}\le\tau\le b_j).
 \end{array}
\]
At $\tau=\tau_j$ one has $\log\log g(t)=x_{j-1}+O(1)$.
Since $x_{j+1}=5x_j/4$, division by $\sqrt{\log(1/\tau)}$
proves \eqref{tf:orders}, with the two extremes attained in the
limit along $\tau_j$ and $b_j$, respectively.

As $\det F=1$, write $F e_2=g b e+g^{-1}Je$ with $e=e(t)$.
The equation $F'=Du(t,0)F$ gives, for $A=Du(t,0)$,
\[
 b'=g^{-2}\big(e\cdot AJe+Je\cdot Ae\big).
\]
By \eqref{tf:limit} and \eqref{lm:order}, $\|A\|\le C\tau^{-2}$
near $T$. Equation~\eqref{tf:orders} implies
$g^{-1}=o(\tau^m)$ for every fixed $m>0$, so $b'$ is integrable.
Taking $b_T=\lim_{t\uparrow T}b(t)$ proves the last assertion.
\end{proof}

All these conclusions persist under positive scaling of the scalar
and the corresponding change of time. In fact the flow of
$\lambda u(\lambda t,x)$ is $\Phi_{\lambda t}$, and multiplying
$\tau$ by a fixed positive number changes $\sqrt{\log(1/\tau)}$
by $o(1)$.

\section{Conclusion of the construction}\label{co:sec}

\begin{proof}[Proof of Theorem~\ref{in:main}]
Fix $1<\alpha<2$. Choose the strip profile, the constants and
then $L_1$ as above. By Proposition~\ref{lm:realize} and
Theorem~\ref{lm:pass} one smooth datum, centered by its spatial
mean, gives a solution of lifespan $T=L_1^{40}$. The strict maximum
and vanishing jets persist at every $t<T$. Indeed the odd velocity
fixes the origin, and the scalar is the composition of the initial
datum with the smooth inverse flow. Apply the chain rule and
bijectivity. Theorem~\ref{lt:local} gives uniqueness, joint
smoothness and the integral divergence. Proposition~\ref{lt:conserve}
gives the conservation statements. Corollary~\ref{lm:kinetic}
and Theorem~\ref{oc:regularity} give the remaining trace and
integrability conclusions. The quantity $Z$ is a physical derivative
of the velocity. Its divergence precludes a smooth extension even
without referring to any of the moving coordinates. Moreover,
a smooth extension of the scalar alone is excluded by the
failure of $C^{1,\alpha-1}$ at zero.

The scalar and its gradient are continuous up to the terminal
face. Since $-u\cdot\nabla\theta$ has the same continuity, integration
of the equation gives the one-sided time derivative there. The
Fourier law passes to the limit coefficient by coefficient.
Remark~\ref{lt:casimir} now extends both the scalar distribution
and the Hamiltonian identity to the terminal face.
The comparison following \eqref{lt:difference} identifies every
classical competitor on each shorter interval and hence, by
continuity, on the closed common interval. Nondifferentiability
of the terminal velocity follows from
Corollary~\ref{co:pointwise} below, whose proof uses only the
preceding strip and trace estimates.

For prescribed $S>0$ let $\lambda=T/S$ and take
$\theta^\lambda(t,x)=\lambda\theta(\lambda t,x)$,
$u^\lambda(t,x)=\lambda u(\lambda t,x)$. The velocity relation is
linear and each term of the equation is multiplied by $\lambda^2$.
The inverse transformation would carry any extension through $S$ to
one through $T$. All trace conclusions persist, and
$(S-t)Z^\lambda(t)=(T-\lambda t)Z(\lambda t)$. Adding fixed constants
to the logarithms leaves both orders unchanged.
\end{proof}

\begin{corollary}\label{co:rates}
For the constructed trajectory and $p>0$,
\[
 \int_0^S Z(t)^p\,dt<\infty\quad\Longleftrightarrow\quad p<16/25,
 \qquad
 \liminf_{\tau\downarrow0}
 \frac{\log(\tau Z(S-\tau))}{\sqrt{\log(1/\tau)}}=\frac{117}{5}.
\]
\end{corollary}
\begin{proof}
Use the original $T$ and the notation of
Theorem~\ref{lm:pass}. One has
$\log H_j=(25/9)(\log L_j)^2+O_{L_1}(1)$ exactly up to an additive
constant independent of $j$. For $b_j<\tau\le b_{j-1}$ use
$\tau Z(T-\tau)\ge c L_j^{39}$ and
$\log(1/\tau)\le\log H_j-39\log L_j$. Conversely choose
$\tau_j=A b_j\log Q_{j+1}$ with $A$ large and fixed. For large $j$
this is smaller than $c_j$. By \eqref{lm:scale},
$\nu_{j+1}(T-\tau_j)\le H_{j+1} Q_{j+1}^{-c A}\le H_j$.
The remaining sum is $O(H_j)$ by \eqref{lm:windows}. Thus
$\log(\tau_j Z)\le39\log L_j+O(\log\log L_j)$ and
$\log(1/\tau_j)\sim(25/9)(\log L_j)^2$, proving the second assertion.

On each $[b_j/2,b_j]$ in the $\tau$ variable,
$Z(T-\tau)\ge cH_{j+1}$ by \eqref{lm:windows} and
\eqref{lm:curl}. These intervals are eventually disjoint and
$H_{j+1}/H_j^{25/16}$ is a fixed positive constant.
Thus the sum of their contributions diverges for $p\ge16/25$,
including the borderline where $b_jH_{j+1}^p\asymp L_j^{39}$.
For $0<p<16/25$ apply subadditivity at each finite level.
For the $(j+1)$-st term, \eqref{lm:scale} gives exponential decay
$H_{j+1}e^{-c\tau/b_j}$ on $[0,c_j]$. By \eqref{lm:windows}
the full integral of its $p$-th power is at most
$C_p H_{j+1}^p(b_j+Te^{-cpL_j})$. The sum converges.
Use Fatou's lemma at fixed true times and finally rescale.
\end{proof}

\subsection{Envelopes for the curl and its time distribution}

Let $m(y)=|\{t\in[0,S):Z(t)>y\}|$ and $M(p)=\int_0^S Z(t)^p\,dt$.
The orders in \eqref{in:order} admit distinct corrections at the
two ends of the range. Put
\[
 p_*=\frac{16}{25},\qquad r=\frac{25}{16},\qquad
 a=\frac{117}{5},\qquad A=\frac{468}{25},\qquad B=\frac{585}{16},
 \qquad G(x)=x e^{a\sqrt{x}}.
\]
\begin{corollary}\label{co:envelopes}
For the same trajectory as in Theorem~\ref{in:main},
\begin{align*}
 0&<\liminf_{\tau\downarrow0}
 \frac{\tau Z(S-\tau)}{G(\log(1/\tau))}<\infty,&
 0&<\limsup_{\tau\downarrow0}
   \tau^r e^{-B\sqrt{\log(1/\tau)}} Z(S-\tau)<\infty,\\
 0&<\liminf_{y\to\infty}\frac{ym(y)}{G(\log y)}<\infty,&
 0&<\limsup_{y\to\infty}y^{p_*}e^{-A\sqrt{\log y}}m(y)<\infty .
\end{align*}
In particular the weak $L^{p_*}$ endpoint fails. For $\sigma\in\mathbb R$,
\[
 \int_0^S Z(t)^{p_*}\exp(-A\sqrt{\log(2+Z(t))})
                (\log(2+Z(t)))^{-\sigma}\,dt <\infty
 \quad\Longleftrightarrow\quad \sigma>0.
\]
\end{corollary}

\begin{proof}
The change to a prescribed lifespan gives $Z_\lambda(t)=\lambda Z(\lambda t)$,
$m_\lambda(y)=\lambda^{-1}m(y/\lambda)$ and
$M_\lambda(p)=\lambda^{p-1}M(p)$. Thus it suffices to prove the statements
at the original time $T$. Write $b=\log L_1$, $X_i=\log L_i$ and
$\kappa=625/144$. In the notation of Theorem~\ref{lm:pass},
\[
 b_i=L_i^{39}/H_i,\qquad \log H_i=\tfrac{25}{9}(X_i^2-b^2),\qquad
 \log H_{i+1}=\kappa X_i^2-\tfrac{25}{9}b^2 .
\]
In particular $\log(H_{i+1}/H_i)=r X_i^2$.
Put $Y(\tau)=Z(T-\tau)$. Equations~\eqref{lm:scale}
through~\eqref{lm:windows} give, for large $i$,
\begin{align*}
 Y(\tau)&\le C H_i+C H_{i+1}e^{-c\tau/b_i}
                              &&(b_i\le\tau\le T),\\
 Y(\tau)&\ge c H_i             &&(0<\tau\le b_{i-1}),\\
 Y(\tau)&\ge c H_{i+1}e^{-C\tau/b_i}
                              &&(0<\tau\le c_i).
\end{align*}
Indeed the sum up to $i$ costs $O(H_i)$, and $b_i>c_{i+1}$ puts
all terms after $i+1$ in their summable tails. For $\tau\ge c_i$ the
$(i+1)$-st term is also absorbed into the first bound. Below $c_i$
integrate the two bounds on $\log g_i$. This argument is uniform before
passing to the limit at each fixed positive $\tau$.

On $b_i<\tau\le b_{i-1}$ one has
$\tau Y(\tau)\ge c'X_i^2 L_i^{39}$. To see this take $\eta>0$ with
$C\eta<25/16$. When $\tau\ge\eta X_i^2 b_i$ use the second bound.
At smaller times the third bound applies since $X_i^2=o(L_i)$, and
$H_{i+1}e^{-C\eta X_i^2}\gg X_i^2H_i$. Since
$\log(1/\tau)\le(25/9)X_i^2$, the lower limit is positive.
At $\tau_i=D X_i^2 b_i$ with $cD>25/16$, the first bound gives
$Y(\tau_i)\le C'H_i$. Here
$\sqrt{\log(1/\tau_i)}=(5/3)X_i+O(1)$, which gives finiteness.

Let $W(\tau)=\tau^r\exp(-B\sqrt{\log(1/\tau)})$ near zero.
For each fixed $d>0$, the identity
$\log H_{i+1}=r(\log H_i+b^2)$ and $\sqrt{\log(1/(db_i))}=(5/3)X_i+O(1)$ give
$W(db_i) H_{i+1}\asymp_d1$. The lower bound for the upper
limit follows on taking $\tau=b_i$. Choose $D>1$ so that
$cD\ge40$ in the upper bound for $Y$. If
$Db_i\le\tau\le Db_{i-1}$, then $W(\tau)H_i\le C_D$ by
monotonicity. For $s=\tau/(Db_i)$ and $i$ large we have
\[
 \sqrt{\log(1/(Db_i))}-\sqrt{\log(1/\tau)}\le\log s,
 \qquad
 \frac{W(\tau)}{W(Db_i)} e^{-cDs}
 \le s^{r+B} e^{-40s}\le1.
\]
This controls the remaining term and proves the upper limit claim.

The upper bound on the distribution follows directly. On $Y(\tau)>y$
for $y$ large we have $W(\tau)y\le C$, since $Y$ is bounded on every
$[\delta,T]$ with $\delta>0$. If $\tau\ge y^{-p_*}$ then
$\sqrt{\log(1/\tau)}\le(4/5)\sqrt{\log y}$, whence
$\tau\le C' y^{-p_*}\exp(A\sqrt{\log y})$ by $4Bp_*/5=A$.
The remaining times satisfy the same bound. For the lower bound take
$y=c H_{i+1}/2$ so $m(y)\ge b_i$, and use
$b_i y^{p_*}\exp(-A\sqrt{\log y})\asymp1$.

To control the lower envelope of $m$, first observe that
for $0\le s\le t<T$,
\[
 0< Z(s)\le K Z(t).
\]
At a finite stage each summand in \eqref{lm:curl} has this property
uniformly in its index and the truncation level. Indeed its value
is between fixed positive multiples of its rate, and
$g_i(s)\le2g_i(t)$ bounds the ratio of the rates by $2^\alpha$.
Sum and pass to the limit at the two fixed times. The first strip
supplies a positive lower bound, and prescribing the lifespan
preserves the comparison.

Set $x=\log y$. With
$h=dG(x)/y$ for any fixed $d>0$ we have
$\sqrt{\log(1/h)}=\sqrt{x}-a/2+o(1)$ and
$G(\log(1/h))/G(x)\to e^{-a^2/2}$. Taking $d$ small, the pointwise
lower bound therefore gives $Z(T-\tau)>y$ on $0<\tau\le h$.
For the converse choose a sequence $h\downarrow0$ on which
$h Z(T-h)\le C G(\log(1/h))$ and take $y=K Z(T-h)$.
Then $m(y)\le h$ and $y\ge1/h$ for small $h$, proving finiteness.

Let $F$ be the integrand as a function of $Z$. At infinity,
$xF'(x)/F(x)\to p_*$. Consequently $F$ is eventually increasing,
$F(x)/x$ eventually decreases, and $F(x)/x^{p_*/2}$ eventually increases.
These monotonicities hold up to constant factors on $(0,\infty)$ since
$F(x)\asymp x^{p_*}$ near zero. In particular
$F(\sum x_j)\lesssim\sum F(x_j)$ for positive summands, by writing
the left side as $\sum x_j F(\sum x_k)/(\sum x_k)$. The upper bounds
for each layer give
\[
 \int_0^T F(\nu_{i+1}(t))\,dt
 \lesssim F(H_{i+1})(b_i+Te^{-c'L_i})\lesssim b_i F(H_{i+1}).
\]
Here use $F(u)/F(v)\lesssim(u/v)^{p_*/2}$ for $0<u\le v$ and
$F(Cv)\lesssim_C F(v)$. Sum at finite level and apply Fatou's lemma.
The disjoint intervals $[b_i/2,b_i]$ give the converse by the lower
bound. Since $b_i F(H_{i+1})\asymp X_i^{-2\sigma}$ and $X_{i+1}=5X_i/4$,
this proves the claim.
\end{proof}

\begin{remark}
The preceding comparison also identifies the size of the decreasing
rearrangement. Let $Z^*(h)=\inf\{y>0:m(y)\le h\}$, $0<h<S$. Then
\[
 K^{-1}Z(S-2h)\le Z^*(h)\le K Z(S-h)
 \qquad (0<h<S/2).
\]
For the lower inequality levels below the left-hand side are exceeded
throughout $(S-2h,S)$. For the upper inequality levels above the
right-hand side cannot be exceeded before $S-h$. Consequently both
pointwise envelope limits persist, with different constants, for
$Z^*(h)$ in place of $Z(S-h)$. The change from $h$ to $2h$ multiplies each of the two
normalizations by a factor bounded away from zero and infinity.
\end{remark}

\begin{corollary}\label{co:moments}
The subcritical moments satisfy
\[
 \liminf_{\epsilon\downarrow0}\epsilon\log M(p_*-\epsilon)=\frac{10816}{125},
 \qquad
 \limsup_{\epsilon\downarrow0}\epsilon\log M(p_*-\epsilon)=\frac{54756}{625}.
\]
\end{corollary}
\begin{proof}
Work first at $T$, with the notation of
Corollary~\ref{co:envelopes}. Its proof with $F(x)=x^p$ gives
$M(p)\asymp\sum_{i\ge i_0} b_i H_{i+1}^p$ uniformly for
$p_*/2\le p<p_*$. With $f(x)=39x-\kappa x^2$ this says
\[
 \epsilon\log M(p_*-\epsilon)=\max_{i\ge i_0} f(\epsilon X_i)+o(1).
\]
Indeed for $\epsilon X_i\ge78/\kappa$ the remaining terms are
bounded by $C\exp(-39X_i)$ and there are only $O(\log(1/\epsilon))$
terms before that point. The maximum is positive for small $\epsilon$.
Let $\rho=5/4$ and $x_*=39/(2\kappa)$. If $x=\epsilon X_i$ satisfies
$x\le x_*\le \rho x$ the maximum is $\max(f(x),f(\rho x))$. Its largest
possible value is $f(x_*)$ and its smallest is
$f(2x_* /(1+\rho))=4\rho f(x_*)/(1+\rho)^2$ by solving $f(x)=f(\rho x)$.
Both are attained along sequences tending to zero by choosing
$\epsilon=x/X_i$ for the respective fixed values of $x$.
The factor $\lambda^{p-1}$ contributes $o(1)$ to the normalized
logarithm when the lifespan is rescaled.
\end{proof}

\subsection{The scale of the scalar variation}

\begin{corollary}\label{co:zoom}
For the solution of Theorem~\ref{in:main} define
\[
 D(t,r)=r^{-\alpha}
 \max_{|x|\le r}\big(\theta(t,0)-\theta(t,x)\big),\qquad
 \ell(r)=\log\log(1/r),\qquad 0<r<e^{-1}.
\]
At the terminal time,
\begin{equation}\label{co:osc}
 \liminf_{r\downarrow0}D(S,r)=0,\qquad
 \limsup_{r\downarrow0}\frac{\log(1+D(S,r))}{\ell(r)^2}
  =\left(\frac{25}{12}\right)^2.
\end{equation}
The same two identities hold with $\sup_{0\le t\le S}D(t,r)$
in place of $D(S,r)$.

Let $\tau=S-t$ and let $r=r(t)\to0$. If
\begin{equation}\label{co:threshold}
 \limsup_{t\uparrow S}\frac{\ell(r(t))}{\sqrt{\log(1/\tau)}}
       <\frac{12}{25},
\end{equation}
then
\[
 \frac{\tau}{r^\alpha}
 \big(\theta(t,ry)-\theta(t,0)\big)\longrightarrow 0
 \quad\text{locally uniformly in }y\in\mathbb R^2 .
\]
The threshold is sharp. There exist $t_i\uparrow S$ and $r_i\to0$
with the ratio in \eqref{co:threshold} converging to $12/25$ and
$(S-t_i)D(t_i,r_i)\to\infty$.
\end{corollary}

\begin{proof}
By scaling we can work at the original time $T$. Put
$x_i=\log L_{i-1}$ for $i\ge2$, and $A=(25/12)^2$. Then
$\log H_i=A x_i^2+O(1)$. Denote by $c_0$ the inner ball
constant of Theorem~\ref{lm:pass}. For all sufficiently large $i$
and all $N\ge i$,
\[
 e^{-C e^{x_i}}\le\delta_{i,N}^*
       \le e^{-c e^{x_i}},\qquad
 a_i=H_i(\delta_{i,N}^*)^\alpha,\qquad
 \delta_i(t)\ge\tfrac12\delta_{i,N}^* .
\]
The $i$-th strip is constant on $B(0,r)$ if
$r<c_0\delta_{i,N}^*/2$. Otherwise its contribution to $D$ is
at most $(2/c_0)^\alpha H_i$. Write $s=\log(1/r)$.
For $e^{x_i}\le 2s/c$ the sum of these bounds is at most
$C\exp(A(\log s)^2+C\log s)$ by the geometric growth of $x_i$.
For $e^{x_i}>2s/c$ bound the contribution by
$H_i\exp(-c\alpha e^{x_i}/2)$. The latter bounds have finite sum.
Finitely many initial strips are constant on a common neighborhood
of zero. Passing to the limit uniformly gives the desired upper
bound for all $t$. For the lower limit take
$r=\exp(-2C L_{i-1})$. All strips through $i$ are then constant
on the ball for large $i$, and the sum starting at $i+1$ is bounded
by a tail of the convergent series just used, since
$L_i/L_{i-1}\to\infty$.

For the opposite bound in the upper limit take $r_i=C_1\delta_i^*$
using the diagonal limits from the proof of Theorem~\ref{lm:pass}.
For fixed $i$ and large $N$, $\delta_{i,N}^*$ is within a factor
two of $\delta_i^*$. At $t=T$ and also at $t_i=T-b_i$ the current
$i$-th width is comparable to $\delta_{i,N}^*$, by
\eqref{lm:windows} and $b_i\le b_{i-1}$. Thus for $C_1$ sufficiently
large the ball contains a point of deficit at least $a_i/2$ in
this strip. All other strips have nonnegative deficits.
Passing first to the limit in $N$ gives $D(T,r_i),D(t_i,r_i)
\ge c H_i$. Now $\ell(r_i)=x_i+O(1)$, $b_iH_i=L_i^{39}$ and
$\log(1/b_i)\sim A x_i^2$. This proves \eqref{co:osc}
and the sequence assertion. Finally, on $|y|\le R$, $R\ge1$
fixed, the absolute value of the rescaled difference is bounded
by $R^\alpha\tau D(t,Rr)$. The uniform upper estimate and
$\ell(Rr)=\ell(r)+o(1)$ show that this tends to zero under
\eqref{co:threshold}.
\end{proof}

In particular every power scale $r=\tau^{1/(1+a)}$, $a>-1$,
satisfies \eqref{co:threshold}. The ansatz in \cite[(1.6)]{BGM},
with $a$ their similarity parameter, would read in local coordinates
\[
 \theta(t,ry)=c(t)+\frac{r^\alpha}{\tau}\Theta(y),
\]
where we have even allowed a spatially constant offset. The limit
forces $\Theta(y)=\Theta(0)$ for all $y$, which is incompatible
with the strict spatial maximum. This argument uses only the local
rescaling and the estimates for the periodic solution.

\subsection{The spatial velocity at the peak}

\begin{corollary}\label{co:pointwise}
For this same solution, with $r=d(x,y)$ the torus distance and
$\ell(r)=\log\log(1/r)$, one has
\[
 |u(t,x)-u(t,y)|\le C r\exp\big(C\ell(r)^2\big)
\]
uniformly for $0\le t\le S$ and all sufficiently small $r>0$.
The optimal logarithmic order with one endpoint fixed at the peak is
\[
 \limsup_{x\to0}
 \frac{\log\!\left(1+|u(S,x)-u(S,0)|/d(x,0)\right)}
      {\ell(d(x,0))^2}
   =\left(\frac{25}{12}\right)^2 .
\]
The same equality holds with the supremum over $0\le t\le S$
inside the logarithm. In particular, $u(S,\cdot)$ is not
differentiable at zero.

For $s>0$ put $\Psi_s(a)=\exp(\exp((\log\max(1,a))^s))$. Both
$Y=|Du|$ and $Y=|\operatorname{curl}u|$ satisfy
\[
 \Psi_s(Y(S))\in L^1(\mathbb T^2)
   \quad\Longleftrightarrow\quad s<1/2.
\]
For $s<1/2$ the integrals are continuous on $[0,S]$. For
$s\ge1/2$ they tend to infinity as $t\uparrow S$.
\end{corollary}

\begin{proof}
Work before the change of lifespan, at terminal time $T$.
All estimates allow multiplication of the velocity by a fixed
positive constant. For $p\ge4$ and $t<T$, averaging along
segments from $x$ and $y$ to the points of
$B(x,r)\cap B(y,r)$ gives
\[
 |u(t,x)-u(t,y)|
 \le C\sum_{a=x,y}\int_{B(a,r)}
       \frac{|Du(t,z)|}{|z-a|}\,dz
 \le C r^{1-2/p}\|Du(t)\|_p .
\]
The first bound follows by polar integration, since the
intersection has area at least $\pi r^2/4$. For the second the
conjugate exponent is at most $4/3$, so the constant is uniform.
Take $p=\log(1/r)$ in \eqref{oc:moments} and pass to the
endpoint by continuity.

At finite level $N$ write $U_{i,N}=a_{i,N}\mathcal U q_{i,N}$.
Use the notation from Corollary~\ref{co:zoom}. By
\eqref{gc:radial}, $|U_{i,N}(t,x)|\le C H_i|x|$. For $i\ge2$
the size bound in the proof of \eqref{lm:one} and $\alpha>1$ give
\[
 \|U_{i,N}(t)\|_\infty
 \le C Q_i^C H_i(\delta_{i,N}^*)^\alpha\delta_{i,N}(t)^{1-\alpha}
 \le C Q_i^C H_i\delta_{i,N}^* .
\]
Write $s_0=\log(1/|x|)$. As in Corollary~\ref{co:zoom}, sum
the radial bounds divided by $|x|$ over $e^{x_i}\le2s_0/c$.
This costs at most
$C\exp(A(\log s_0)^2+C\log s_0)$, where $A=(25/12)^2$.
The rest is bounded by the convergent series
$C\sum_i Q_i^C H_i\exp(-ce^{x_i}/2)$. These uniform estimates
pass to the limit and give the required upper bound.

Take $\rho_i=\exp(-K L_{i-1})$ with $K$ larger than the
constant in the lower width estimate of
Corollary~\ref{co:zoom}. On the square
$E_i=[5\rho_i,6\rho_i]^2$ the first $i$ profiles are all on
their inner plateaux for large $i$. By \eqref{lm:curl} their
combined minus curl is at least $c' H_i$ at terminal time.
By the preceding size bound, $\delta_{k,N}^*\le e^{-cL_{k-1}}$
for $k>i$, and $L_i/L_{i-1}\to\infty$, the sum of the later velocities is $o(\rho_i)$ uniformly in the
truncation. The absolute value of the integral of their minus
curl over $E_i$ is therefore $o(\rho_i^2)$ by circulation.
Pass to the limit on this fixed square to obtain
\begin{equation}\label{co:positive}
 \int_{E_i}Z_*\ge \kappa H_i\rho_i^2,\qquad
 Z_*=-\operatorname{curl}u(T),\qquad\kappa>0 .
\end{equation}
A second application of circulation gives a point in $E_i$
with velocity of magnitude at least $\kappa H_i\rho_i/4$.
Since $u(T,0)=0$, $\ell(\rho_i)=x_i+O(1)$ and
$\log H_i=A x_i^2+O(1)$, this gives the reverse inequality.

For $s<1/2$ the upper tail in \eqref{oc:tails} makes the
family $\Psi_s(Y(t))$ uniformly integrable. Indeed the
contribution from $\exp(n)<Y\le\exp(n+1)$ is bounded by
\[
 \exp\big(\exp((n+1)^s)-\exp(c\sqrt n)\big)
\]
for all large $n$, after decreasing $c>0$. Use pointwise
continuity away from zero and truncate at a fixed level.
For the opposite direction put $\lambda_i=\kappa H_i/4$.
On $E_i\cap\{Z_*\le2\lambda_i\}$ the integral of $Z_*$ is
at most half the right side of \eqref{co:positive}. Since
$Z_*\in L^2$, Cauchy--Schwarz gives
\begin{equation}\label{co:tailin}
 \big|\{Z_*>2\lambda_i\}\big|\ge
 \frac{\kappa^2 H_i^2\rho_i^4}{4\|Z_*\|_2^2}
 \ge \exp(-C L_{i-1}).
\end{equation}
There $Y(T)>\lambda_i$. Since
$\sqrt{\log\lambda_i}=(25/12)x_i+o(1)$,
the logarithm of the resulting lower bound for the integral
at $s\ge1/2$ exceeds
$\exp((25/12)x_i+o(1))-C\exp(x_i)$, which tends to infinity.
The same inequality in the limit inferior from the left
follows from Fatou's lemma.
\end{proof}

\begin{remark}
In \eqref{oc:tails} the lower bound may be replaced by
$\exp(-C\exp(\frac35\sqrt{\log\lambda}))$ for all large
$\lambda$ and by
$\exp(-C\exp(\frac{12}{25}\sqrt{\log\lambda}))$
along a sequence tending to infinity. Indeed take the least
large $i$ with $\lambda_i\ge\lambda$ in \eqref{co:tailin}.
Then $\log L_{i-1}\le\frac35\sqrt{\log\lambda}+O(1)$, and
for $\lambda=\lambda_i$ the factor improves to $12/25$.
Likewise $\|Z_*\|_p\ge c H_i$ for all $p\ge L_{i-1}$.
Choosing $L_{i-1}\le p<L_i$ gives
$\|Z_*\|_p\ge c\exp(\frac{25}{9}(\log p)^2)$, with $25/9$
improved to $625/144$ along $p=L_{i-1}$. These are lower
bounds. The exact constant above concerns the increment
with one endpoint at zero.
\end{remark}

\begin{remark}
For a nonempty set of times $E\subset[0,S]$ containing $S$, put
\[
 Q_E(r)=1+\sup_{t\in E,\,|x|\ge r}
       \frac{|u(t,x)-u(t,0)|}{|x|},
\]
using the periodic lift. Then
\[
 \liminf_{r\downarrow0}\frac{\log Q_E(r)}{\ell(r)^2}=\frac{25}9,
 \qquad
 \limsup_{r\downarrow0}\frac{\log Q_E(r)}{\ell(r)^2}=\frac{625}{144}.
\]
In fact, for all large $i$, the radial and size bounds above give
$Q_E(r)\le C H_i$ whenever $r\ge \exp(-c L_i)$, decreasing $c>0$
to absorb the tail from layers beyond $i$. The terminal sample
gives $Q_E(r)\ge c' H_i$ for $0<r\le\exp(-K L_{i-1})$.
For the uniform upper bound take $r$ between the consecutive
cutoffs $\exp(-c L_i)$ and $\exp(-c L_{i-1})$. Then
$\ell(r)\ge\log L_{i-1}+O(1)$. For the uniform lower bound take
$r$ between $\exp(-K L_i)$ and $\exp(-K L_{i-1})$. Here
$\ell(r)\le\log L_i+O(1)$. Since
$\log H_i=\frac{25}9(\log L_i)^2+O(1)$, these bounds give the
two inequalities. Taking $r=\exp(-c L_i)$ and
$r=\exp(-K L_{i-1})$ gives their reverses.

The formal statement uses the maximum norm on pairs. Switching to
the Euclidean norm changes the slopes and the radius cutoffs by at
most fixed factors. These factors disappear after taking the
normalized logarithms, since $\ell(cr)/\ell(r)\to1$ for each $c>0$.
Near zero the torus distance is the length of the short lift.
\end{remark}

\subsection{Profiles at a terminal width}\label{zp:sec}

Let $\varrho_i=\delta_i^*$ be the limiting terminal widths in the
proof of Theorem~\ref{lm:pass}, and put $\mathfrak h_i=S/(TH_i)$. Use the
direction $e_T$ of Theorem~\ref{tf:direction}, set
$Y(y)=(Je_T)\cdot y$, and recall the flat strip $b$ and its
horizontal velocity $U=G_0*p$ from Section~\ref{fs:sec}.

\begin{proposition}\label{zp:window}
For $t_i(s)=S-s\mathfrak h_i$ and every fixed $K>0$, uniformly in $0\le s\le K$,
\begin{equation}\label{zp:pair}
\begin{aligned}
 \frac{\mathfrak h_i}{\varrho_i^\alpha}
 \big(\theta(t_i(s),\varrho_i y)-\theta(t_i(s),0)\big)
     &\longrightarrow b(Y(y))-1,\\
 \frac{\mathfrak h_i}{\varrho_i}\,u(t_i(s),\varrho_i y)
     &\longrightarrow e_T U(Y(y)).
\end{aligned}
\end{equation}
The convergence on each fixed ball is in $C^{1,\beta}$ for the
scalar and $C^{1-\epsilon}$ for the velocity, whenever
$0<\beta,\epsilon<\alpha-1$. The $s$ derivative of the first
expression tends to zero locally uniformly, including its right
derivative at zero.
\end{proposition}

\begin{proof}
We work at $S=T$. Under the change to a prescribed $S$ both
fields are multiplied by $T/S$, and $\mathfrak h_i$ is multiplied by $S/T$.
Write $d_{i,N}^*=\delta_{i,N}(T)$, displaying the truncation
index when needed. We first obtain two estimates valid at all
times, uniformly for $N\ge i$ as $i\to\infty$.

In the coordinates $z=\delta_i(t)O_i(t)Z$, $Z=(X,Y)$, one has
\begin{equation}\label{zp:one}
\begin{aligned}
 \bar q_i(t,Z)&\longrightarrow b(Y) \quad\text{in }C^2_{\rm loc},\\
 \frac{\delta_i(t)^{\alpha-1}}{a_i}O_i(t)^{\mathsf t}
 U_i(t,\delta_i(t)O_i(t)Z)&\longrightarrow e_1 U(Y)
                  \quad\text{in }C^1_{\rm loc},
\end{aligned}
\end{equation}
where $U_i=a_i\mathcal U q_i$.
Indeed $W_i\to b$ uniformly on the early interval by
\eqref{ep:sloweq}, \eqref{ep:small} and Sobolev embedding, and on
the late interval by \eqref{pk:graph} and inversion of the graphs,
since $r_0=L_i^{-78}$. The uniform derivative bounds in (S1)
give convergence through order two by interpolation.
On any fixed ball the $C^2$ difference of $\bar q_i$ and $W_i$ is
bounded by
\[
 C\big(\sigma Q_i^{C_*}+\sigma^{-3}e^{-M_{a,i}}\big),
 \qquad \sigma=e^{-M_{a,i}/8}.
\]
To see this, mollify their difference at radius $\sigma$. Use the
third derivative bound in \eqref{gc:recover} and (S1) for the
error, and \eqref{gc:local} on the ball enlarged by one for the
mollified term. The enlarged ball lies in the comparison box
for all large $i$.

By homogeneity and rotation covariance the second expression in
\eqref{zp:one} is \eqref{lt:pv} applied to the periodic lift of
$\bar q_i$ in the scaled coordinates. On a fixed integration ball,
use the first convergence in \eqref{zp:one} with the subtraction
in \eqref{lt:pv}, also after one derivative. The part outside
radius $A>1$, with a smooth radial cutoff, is bounded in value
by $C A^{1-\alpha}$ and in first derivative by $C A^{-\alpha}$.
Indeed the subtracted constant integrates to zero there, and the
derivative can be put on the cutoff kernel, using $|\bar q_i|\le1$.
This avoids any derivative bound on distant copies. For the limit
profile integrate by parts and use $b'=-p$ to get $e_1 U(Y)$.

For the strips of index $j>i$, at every time the sum of the
$C^{1,\beta}$ norms of the scalar terms and the $C^{1-\epsilon}$
norms of the velocity terms is bounded by
\begin{equation}\label{zp:tail}
 C_\eta\sum_{j>i} Q_j^C H_j(d_{j,N}^*)^\eta
      \le C_\eta e^{-c_\eta L_i},\qquad
 \eta=\min(\alpha-1-\beta,\epsilon)>0 .
\end{equation}
Here and below finite sums stop at $N$. We used \eqref{lm:one},
$a_j=H_j(d_{j,N}^*)^\alpha$ and
$\delta_j(t)\ge d_{j,N}^*/2$.
This bound is $o(a_i)$, since $a_i\ge e^{-C L_{i-1}}$.
For $j<i$ the scalar is constant on every fixed multiple of the
current $i$-th width for all large $i$, by \eqref{ot:stretch}
and the inner plateaux. In this ball $U_j(t,0)=0$ and
$|D U_j|\le C\nu_j$, by differentiating the kernel against
$q_j-1$ outside a ball of radius comparable to $\delta_j$.
The sum of these derivative bounds is at most $C H_{i-1}$.

Now $0\le T-t\le K/H_i$ lies in the last interval of
\eqref{lm:scale} for the parent, since
$K/H_i\le \tau_0 L_{i-1}^{40}/H_{i-1}$ for large $i$. In particular
\begin{equation}\label{zp:width}
 0\le\log\frac{\delta_i(t)}{d_{i,N}^*}
 =\log\frac{g_{i-1}(T)}{g_{i-1}(t)}
 \le\frac{C K}{Q_i L_{i-1}^{39}} .
\end{equation}
By \eqref{tf:angle} the first column of $O_{i,N}$ differs from
$e_N$ by at most $C L_i^{-39}$, and $e_N\to e$ uniformly through
$T$ in the proof of Theorem~\ref{tf:direction}.
For fixed $i$, $d_{i,N}^*/\varrho_i\to1$ along the chosen subsequence.
Thus \eqref{zp:width} and continuity of $e$ give
\[
 \lim_{i\to\infty}\limsup_{N\to\infty}
 \sup_{0\le T-t\le K/H_i}
 \left(\left|\frac{\varrho_i}{\delta_i(t)}-1\right|
    +\|O_{i,N}(t)-(e_T,Je_T)\|\right)=0.
\]
The two coefficients multiplying the single-strip limits
\eqref{zp:one} are respectively
\[
 (d_{i,N}^*/\varrho_i)^\alpha,\qquad
 (d_{i,N}^*/\varrho_i)^\alpha(\varrho_i/\delta_i(t))^{\alpha-1}.
\]
The earlier strips contribute at most $C_K/Q_i$ to the rescaled
velocity in $C^1$ on each fixed ball, with the constant also
depending on the ball. The later strips vanish in both norms
by \eqref{zp:tail}. These limits use the closed-interval convergence
in the proof of \eqref{lm:holder}, with constants in the scalar
cancelled by subtraction. This proves \eqref{zp:pair}.
The rescaled scalar has $s$ derivative equal to the rescaled
velocity dotted with its spatial gradient, since $u(t,0)=0$.
This also holds at $s=0$ by Corollary~\ref{lm:kinetic}.
The limiting dot product vanishes.
\end{proof}

\subsection{The two critical scales}\label{zp:scales}

For $\tau=S-t>0$ and small $r>0$ set
\[
 F_{t,r}(y)=\frac{\tau}{r^\alpha}\big(\theta(t,ry)-\theta(t,0)\big),
 \qquad V_{t,r}(y)=\frac{\tau}{r}u(t,ry).
\]
Write $\xi(t,r)=\ell(r)/\sqrt{\log(1/\tau)}$ for $\tau<1$.

\begin{theorem}\label{zp:class}
As $t\uparrow S$, $r\downarrow0$, if $\liminf\xi(t,r)>3/5$
along the chosen scales then $D(t,r)\to0$. For every
$\xi_0\in[12/25,3/5]$ there are sequences with
$\xi(t,r)\to\xi_0$ and $\tau D(t,r)\to\infty$.

Suppose along a sequence that $F_{t,r}$ has a finite, nonzero
locally uniform limit. It has the form
\begin{equation}\label{zp:forms}
       A\big(b(\kappa Y(y))-1\big),\qquad A,\kappa>0 .
\end{equation}
Along this sequence the distance of $\xi(t,r)$ from
$\{12/25,3/5\}$ tends to zero. Every profile in \eqref{zp:forms}
occurs at each of these two values. On a subsequence with $\xi\to12/25$,
$V_{t,r}\to A\kappa^{\alpha-1}e_T U(\kappa Y(y))$ locally uniformly.
On a subsequence with $\xi\to3/5$, one has
$e_1\cdot V_{t,r}(e_2)\to+\infty$ and, locally in $C^1$,
\begin{equation}\label{zp:affine}
\begin{aligned}
 \frac{V_{t,r}(y)}{\tau Z(t)} &\longrightarrow P(e_T)y ,\\
 V_{t,r}(y)-\tau Du(t,0)y &\longrightarrow
 A\kappa^{\alpha-1}e_T\big[U(\kappa Y(y))-\beta_0\kappa Y(y)\big].
\end{aligned}
\end{equation}
Here $P(e_T)=e_T(Je_T)^{\mathsf t}$ and $\beta_0=U'(0)$.
The locally uniform convergence of the velocity at $12/25$
cannot hold in $C^1$ around zero, since the negative curl there
equals $\tau Z(t)\to\infty$.
\end{theorem}

\begin{proof}
Again take $S=T$. The change of lifespan leaves $F,V$ unchanged
at corresponding times, multiplies $D$ by a fixed positive constant
and adds a constant to $\log(1/\tau)$. Write $x_i=\log L_{i-1}$.
For a finite sum, bound the maximum of the sum of the deficits
by the sum of their maxima. The $i$-th maximum divided by
$r^\alpha$ vanishes unless $r\ge c_0\delta_i(t)$ and is bounded by
$C\nu_i(t)$ in that case. The width lower bound implies
$x_i\ge\ell(r)-O(1)$ for each contributing index, and the first
such index tends to infinity. Since
\[
 \log(1/c_{i-1})=(25/9)x_i^2-40x_i+O(1),
\]
the condition $\liminf\xi>3/5$ implies $\tau\ge c_{i-1}$ for
every contributing index. The summable tail in \eqref{lm:windows}
therefore proves $D(t,r)\to0$ after passage to the limit.
For $12/25<\xi_0\le3/5$ take $r=C_1\varrho_i$ as in the proof of
Corollary~\ref{co:zoom}, $\tau=\exp(-x_i^2/\xi_0^2)$.
Then $\tau\le b_{i-1}$ for large $i$, so $D(t,r)\ge cH_i$,
and $\tau H_i\to\infty$. For the left endpoint use $\tau=b_i$.

For the classification take a sequence as in the theorem. Fix
$R$ so the limiting scalar profile is nonzero somewhere on $B_R$.
At the $k$-th member take $N\ge k+2$ along the convergent
subsequence so large that $2c_0 w_{N-1}\le Rr$, and the finite
versions of $F,V$ differ from the true ones by at most $1/k$ in
$C^2(B_k)$ and $C^1(B_k)$, respectively. This is possible by
smooth convergence at each fixed time before $T$.
Let $i$ be the first strip with $c_0\delta_i(t)\le Rr$.
It exists with $i<N$ since $\delta_{N-1}\le2w_{N-1}$ for large
$N$, and $i\to\infty$ by the width lower bounds. Set
\[
    p_k=r/\delta_i(t),\qquad A_k=\tau a_i/r^\alpha .
\]
Earlier strips give zero scalar difference on that ball. Since
$\sum_{j>i}a_j=o(a_i)$, nonvanishing gives $A_k\ge c>0$.
By the deficit in Theorem~\ref{lm:pass} there is a point at
distance at most $C/p_k$ from zero in the $y$ coordinates where
the absolute value of the finite scalar expression is at least
$A_k/2$. As $p_k\ge c_0/R$, these points remain bounded, giving
$A_k\le C$. They cannot approach zero by local uniform convergence
to a continuous function vanishing there. Thus $p_k$ is bounded
above as well.

Consequently on every fixed ball the earlier strips eventually
give zero scalar difference. The later ones give $o(1)$ by
\eqref{zp:tail}. By \eqref{zp:one} and \eqref{tf:angle} every limit
of $(A_k,p_k)$ gives \eqref{zp:forms}. The constant value outside
the band and the width of the central plateau determine $A$ and
$\kappa$ uniquely, hence $(A_k,p_k)\to(A,\kappa)$.
In particular $\tau\nu_i(t)=A_k p_k^\alpha\asymp1$.
The contribution of strip $i$ to $V$ tends to the velocity stated
in the theorem by \eqref{zp:one}, with factor $A_k p_k^{\alpha-1}$.
The later contributions vanish since $\tau/r=A_k r^{\alpha-1}/a_i$.

By \eqref{lm:windows} one must have $\tau<c_{i-1}$. Put
$z=\tau/b_{i-1}$ and $\Delta_i=\log(\delta_i(t)/d_{i,N}^*)$.
By \eqref{lm:scale},
\[
 cz\le \Delta_i\le Cz,\qquad
 \log(\tau\nu_i(t))=\log(zL_{i-1}^{39}Q_i)-\alpha \Delta_i .
\]
If $z\le1$, then $\tau H_i\asymp1$, hence $z\to0$ and
$\log(1/\tau)\sim(25/12)^2 x_i^2$. Earlier velocities contribute
at most $C_R\tau H_{i-1}=o(1)$ on each fixed ball.
If $z>1$, the identity gives
$\alpha \Delta_i=\log Q_i+39x_i+\log z+O(1)$.
Thus $z\to\infty$ and $z\asymp\log Q_i\asymp x_i^2$,
since $z<\tau_0 e^{x_i}$ and hence $\log z\le x_i+O(1)$.
Then $\log(1/\tau)\sim(25/9)x_i^2$.
Here $\tau<c_{i-1}<b_{i-2}$, so $\nu_{i-1}(t)\asymp H_{i-1}$.
Integrate Corollary~\ref{gc:direction} on the segment from zero
to $r e_2$, which lies inside the indicated balls for all $j<i$.
The first component of the earlier terms of $V(e_2)$ is at least
$c\tau H_{i-1}=czL_{i-1}^{39}\to\infty$.
In both cases $\ell(r)=x_i+O(1)$ by the width bounds and
$z=O(x_i^2)$. This proves the dichotomy.

To verify \eqref{zp:affine} on the second branch use the same
truncations. As $\tau>b_{i-1}\gg c_i$, the later
terms satisfy
\[
 \sum_{j>i}\|DU_j(t)\|_\infty
 \le C\sum_{j>i}Q_j^C H_j e^{-c L_{j-1}}=o(1)
\]
by \eqref{lm:windows} and the scaled derivative bounds in the
proof of Theorem~\ref{lm:pass}. In the inner balls of the earlier
strips another kernel derivative gives $|D^2U_j|\le C\nu_j/\delta_j$.
The sum of the local $C^1$ errors after subtracting the
linearizations of those terms in $V$ is at most
\[
 C_R\tau H_{i-1}r/\delta_{i-1}
 \le C_R L_{i-1}^{40}\delta_i/\delta_{i-1}=o(1).
\]
The single-strip convergence in \eqref{zp:one} now gives the
second line of \eqref{zp:affine}. Divide by $\tau Z(t)\to\infty$
and apply \eqref{tf:limit} to obtain the first.

For realization at $12/25$ take $r=\kappa\varrho_i$ and
$\tau=A\kappa^\alpha/H_i$ in Proposition~\ref{zp:window}.
At $3/5$, for each large $i$ and $N\ge i$ choose
$b_{i-1}\le\tau\le c_{i-1}$ such that
$\tau\nu_i(T-\tau)=A\kappa^\alpha$, and put
$r=\kappa\delta_i(T-\tau)$. The product is continuous and goes
from a value tending to infinity to one tending to zero at the
two endpoints, uniformly in $N$, by \eqref{lm:windows}.
For each fixed $i$ take accumulation points of these pairs as
$N\to\infty$ along the chosen subsequence. Their coordinates
remain positive for fixed $i$. The finite fields converge at
these varying pairs by uniform convergence and continuity.
The estimates above apply directly with $p_k=\kappa$, $A_k=A$,
since at any fixed multiple of $\delta_i$ the earlier strips
are constant for large $i$. Thus letting $i\to\infty$ gives
\eqref{zp:forms} and the second critical value.
\end{proof}

\begin{remark}
The scalar also distinguishes the two branches through its
regularity. On every sequence in Theorem~\ref{zp:class} with
$\xi\to12/25$, the convergence of $F_{t,r}$ holds locally in
$C^{1,\beta}$ for $0<\beta<\alpha-1$, while for every $R'>0$
\[
 [\nabla F_{t,r}]_{C^{\alpha-1}(B_{R'})}\longrightarrow\infty .
\]
On the branch $\xi\to3/5$ the scalar convergence holds locally
in $C^2$.

Use the same approximations as in the preceding proof.
On each fixed ball the earlier scalar terms are eventually constant,
the current term converges in $C^2$ by \eqref{zp:one}, and
\eqref{zp:tail} makes the later terms negligible in $C^{1,\beta}$,
since $\tau/r^\alpha=A_k/a_i$.

If $\xi\to12/25$, then $\tau H_i\to A\kappa^\alpha$ and
$\tau/b_i\to0$. The next strip has $\nu_{i+1}\asymp H_{i+1}$
by \eqref{lm:windows}. For the finite rescaled scalar $F_N$ there
is a gap point $y_k$ with
\[
 0<|y_k|\le C\delta_{i+1}(t)/r=o(1),\qquad
 \frac{|F_N(y_k)-F_N(0)|}{|y_k|^\alpha}
       \ge c\tau H_{i+1}\longrightarrow\infty .
\]
This follows from the common sign of the deficits and
$\delta_{i+1}/\delta_i\to0$. Both gradients vanish at zero, so
replacing $F_N$ by $F_{t,r}$ changes the quotient by at most
$C |y_k|^{2-\alpha}/k$. Taylor's formula proves the divergence.

The velocity on this branch nevertheless converges locally in
$C^{1-\epsilon}$ for $0<\epsilon<1$ and in $W^{1,p}$ for
$1\le p<\infty$. Indeed, \eqref{zp:tail} and the estimate on the
earlier strips give the first assertion (first take
$\epsilon<\alpha-1$). In a fixed ball $B_R$ the rescaled gradients
of the strips after $i$ cost at most
\[
 C_{p,R}\tau r^{-2/p} e^{-c_p L_i^{9/10}}
\]
in $L^p$, by summing \eqref{oc:split} and changing variables.
This tends to zero since $r\ge e^{-C L_{i-1}}$ and
$L_{i-1}=L_i^{4/5}$. For the earlier gradients use the bound
$C_R\tau H_{i-1}=o(1)$ again. The gradient of the current strip
converges uniformly by \eqref{zp:one}.

If $\xi\to3/5$, then $\tau>b_{i-1}$ eventually. For all $j>i$
this implies $\tau\ge C L_{j-1}^{41}/H_{j-1}$ for large $i$.
As in the proof of Theorem~\ref{lm:pass} we obtain
$\log\delta_j(t)^{-1}\le L_{j-1}^{9/10}+O(L_{j-2})$ uniformly.
The later scalar Hessians in the rescaled variables are bounded
in sum by
\[
 C\tau r^{2-\alpha}
     \sum_{j>i} a_j Q_j^C \delta_j(t)^{-2}
 \le C\tau r^{2-\alpha}\sum_{j>i} e^{-c L_{j-1}}=o(1).
\]
This gives the claimed $C^2$ convergence.
\end{remark}

\subsection{Authorship, sources and verification}\label{co:credit}

\paragraph{Sources.}
The formal development uses Lean~4.37.1 and Mathlib at
\href{https://github.com/leanprover-community/mathlib4/tree/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}
{revision \texttt{58f6e1abecd1}}.
It adapts parts of the periodic development in \cite{Xu}, including
the smooth solution framework, the flow and the stretching estimates.
We use the fixed first-version source revision listed in \cite{Xu}.
The expanded manuscript \cite{XuNew} is cited for comparison.
The project records the sources of these adaptations. The proof of Brouwer's
theorem uses five modules adapted from \cite{Harfe}, with the
original license retained. The references to \cite{Silvestre} and
\cite{Xu} follow the bylines of the cited preprints. Both preprints
describe their use of AI.

\paragraph{Contributions.}
Jianuo Xu specified the problem, the research directions and the
mathematical and formal references. OpenAI Codex (GPT-6), including
parallel agents, developed the proofs, drafted this text,
wrote the new Lean code, adapted portions of the earlier development
and carried out the computational checks. Separate agent reviews
targeted the selection, localization, geometry and finite-level
argument. No independent human verification of the new proof
is recorded.

\paragraph{Scope of the formal proof.}
In the namespace \texttt{GsqgSingular}, \texttt{main} proves existence
for every exponent in the open interval. The statement
\texttt{witnesses} gives the initial datum and a unique maximal pair
at any prescribed positive lifespan, with conservation laws, a
uniform velocity bound and the divergence criterion.
In \texttt{quantitative\_breakdown}, one solution satisfies the
full conclusion of Theorem~\ref{in:main}, including uniqueness
up to the last face and conservation there. The assertion includes
the four envelope bounds of Corollary~\ref{co:envelopes}
and the orders of the one-point velocity increments.
Its proof includes the finite strip construction, the recovery
of exact solutions and the passage to the limit.
These declarations were checked locally in Lean.
The weighted moment test in Corollary~\ref{co:envelopes},
Corollary~\ref{co:moments} and the classification of rescaled
profiles in Theorem~\ref{zp:class} are additional arguments in
the text. The formalization uses periodic lifts and, in
some estimates, different intermediate constants from those
in the text. The companion statement index details the correspondence.
The kernel checks the formal statements and proofs. The alignment of
the definitions with this paper and the additional arguments in the
text require separate assessment.

Original material is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party sources retain their own licenses.

\appendix
\section{The sharp logarithmic cost at the inactive endpoint}\label{ls:sec}

The nonlinearity vanishes at $\alpha=2$. For a related long-time
analysis using a regularized multiplier see \cite{CJNO}. We ask how much of this
cancellation survives in the instantaneous growth of a Sobolev norm.
The answer depends on the separation of the interacting frequencies.

Use Fourier coefficients normalized by the area of the torus. For a
real mean-zero field $f$ write $a_k=\widehat f(k)$ and set
\[
 W_k=(1+|k|^2)^m,\qquad L(x)=1+\log(1+x^2),\qquad
 A_\alpha(f)=\sum_{k\ne0}|k|^\alpha |a_k| .
\]
For a radial weight $B$ define
\[
 E_{m,B}(f)=\sum_k B(|k|)W_k|a_k|^2,\qquad E_m=E_{m,1}.
\]
We use $E_{m,B}$ only when the series converges absolutely.
For $B=L^\gamma$ with any real $\gamma$ this holds for every
smooth $f$, since $1\le L(x)\le 1+x^2$.

\begin{theorem}\label{ls:sharp}
Fix an integer $m\ge2$ and times $0<t<S$. For $\gamma\in\mathbb R$,
there is a constant $C>0$ such that
\begin{equation}\label{ls:target}
 \frac{d}{dt}E_m(\theta(t))
 \le C(2-\alpha) A_\alpha(\theta(t)) E_{m,L^\gamma}(\theta(t))
\end{equation}
for all $\alpha$ sufficiently close to $2$ from below and every
smooth real mean-zero solution on $[0,S]$ if and only if $\gamma\ge1$.
For $\gamma\ge1$ one may take $C=4^m$ on $1<\alpha\le2$, with
the absolute value of the derivative on the left.

More generally, the estimate with $C L^\gamma$ replaced by a fixed
radial weight $B(x)=o(\log x)$ is impossible, even if required only
when $E_{m,B}$ converges absolutely at the specified time.
\end{theorem}

\begin{proof}
Write $\delta=2-\alpha$ and $M_k=|k|^{-\delta}$ for $k\ne0$,
with $M_0=0$. For $p+q+r=0$ let $p\wedge q=p_1q_2-p_2q_1$ and put
\[
 \mathcal C(p,q,r)=(p\wedge q)
 \big[(W_r-W_q)(M_p-M_q)+(W_q-W_p)(M_r-M_q)\big].
\]
For $a_k=\widehat{\theta(t)}(k)$ the equation gives
$\dot a_k=\sum_{p+q=k}(p\wedge q)M_p a_p a_q$.
Averaging over the six permutations gives
\begin{equation}\label{ls:cycle}
 \frac{d}{dt} E_m(\theta(t))
 =\frac13\sum_{p+q+r=0}\mathcal C(p,q,r)\,
       \operatorname{Re}(a_p a_q a_r).
\end{equation}
Indeed $\overline{a_{p+q}}=a_r$, and the sum of the six coefficients
$(p\wedge q)M_p W_r$ is $\mathcal C(p,q,r)$. The factor $2$ from
differentiating the squared norm gives $2/6$. Joint smoothness on
the compact interval gives rapid decay of both $a$ and $\dot a$
uniformly in time, justifying differentiation and rearrangement.

\paragraph{Upper bound.}
The coefficient is symmetric and vanishes if any frequency is zero.
Order the lengths as $1\le x=|p|\le y=|q|\le z=|r|$. Since
$z-y\le x$ and $z\le2y$, one has
\[
 0\le W_r-W_q\le(4^m-1)\frac{x}{y}W_q.
\]
In fact $d=(1+z^2)/(1+y^2)$ satisfies $1\le d\le4$ and
$d-1\le3x/y$. Sum the geometric series for $d^m-1$.
Also,
\[
 0\le M_p-M_q\le\delta x^{-\delta}\log(y/x),\qquad
 0\le M_q-M_r\le\delta x y^{-1-\delta}.
\]
Using $|p\wedge q|\le xy$ yields
\[
 |\mathcal C(p,q,r)|\le
 \delta x^\alpha W_q\big[1+(4^m-1)\log(y/x)\big]
 \le\delta 4^m x^\alpha W_q L(y).
\]
Put $b_k=|k|^\alpha |a_k|$ and $c_k=L(|k|)W_k|a_k|^2$.
Since $2W_q L(y)|a_q a_r|\le c_q+c_r$, at any ordering we have
\[
 |\mathcal C(p,q,r)a_p a_q a_r|
 \le\frac{\delta 4^m}{2}\sum_{\rm cyc} b_p(c_q+c_r).
\]
Each of the six products sums to $A_\alpha E_{m,L}$ on the resonance
plane. This proves the absolute bound by \eqref{ls:cycle}, since
$L^\gamma\ge L$ for $\gamma\ge1$.

\paragraph{Testing a prescribed interior time.}
Every smooth real mean-zero field $f$ occurs up to a positive amplitude
factor at the chosen time $t$ of a solution smooth on $[0,S]$.
Indeed, Theorem~\ref{lt:local} gives forward solutions from $f$ and
$-f$ on a common positive interval. Negating the scalar and reversing
time in the second solution gives the backward solution from $f$.
To see joint smoothness across the joining time, restart the backward
trajectory at its left endpoint. Theorem~\ref{lt:local} extends the
resulting solution strictly beyond the regular joining time, and
uniqueness identifies it on the overlap with the forward solution.
This gives a smooth solution $F$ on $[-h,h]$ with $F(0)=f$ for some
$h>0$. For sufficiently small $a>0$, the function
$\theta(s)=a F(a(s-t))$ solves the equation throughout $[0,S]$ and
has $\theta(t)=af$. Its initial mean is zero by incompressibility.
Both sides of the proposed estimate scale by $a^3$.
Consequently we can test the cubic expression in \eqref{ls:cycle}
at $f$ itself, even for an estimate restricted to this one pair $t,S$.

\paragraph{A test at each scale.}
For an integer $n\ge1$ take
\[
 p=(1,0),\qquad q=(n,n),\qquad r=-p-q,\qquad
 y=\sqrt2\,n,\qquad z=\sqrt{2n^2+2n+1}.
\]
Let $f$ have coefficients $1$ at $\pm p$ and
$b=W_q^{-1/2}$ at $\pm q,\pm r$, with all others zero.
Since $m\ge2$, $b y^2\le1$ and $z\le2y$. Thus
\[
 \begin{aligned}
 A_\alpha(f)&=2\big(1+b(y^\alpha+z^\alpha)\big)\le12,\\
 E_m(f)&=2(2^m+1+W_r/W_q)\le H_m:=2(2^m+1+4^m).
 \end{aligned}
\]
A repeated pair of parallel inputs gives zero determinant.
For one frequency from each of the three pairs, linear independence
of $p,q$ forces all three signs to agree. The two signs and six
permutations in \eqref{ls:cycle} therefore give exactly
$4b^2\mathcal C(p,q,r)$ at $f$.

Here $p\wedge q=n$. Bernoulli's inequality and
$n(2n+1)\ge1+2n^2$ give
\[
 n(W_r-W_q)\ge m W_q,\qquad
 n(M_q-M_r)\le\delta y^{-\delta}\le\delta .
\]
Fix $n$ first and take $\alpha<2$ sufficiently close to $2$ that
$\delta\log y\le1$. For $0\le u\le1$ we have
$1-e^{-u}\ge u/(1+u)\ge u/2$. Hence
\[
 4b^2\mathcal C(p,q,r)\ge \delta(2m\log y-4).
\]
If an estimate with radial weight $B$ holds for all exponents close
enough to $2$ from below, we can choose $\alpha$ in this range as well.
Cancelling $\delta>0$ gives, for every $n\ge1$,
\begin{equation}\label{ls:necessary}
 2m\log y-4\le12 H_m\max\{0,B(1),B(y),B(z)\}.
\end{equation}
Both $y$ and $z$ lie in $[n,3n]$. Thus $B(x)=o(\log x)$ contradicts
\eqref{ls:necessary} as $n\to\infty$, without any monotonicity
assumption. This applies to $B=C L^\gamma$ whenever $\gamma<1$.
\end{proof}

The same calculation explains the failure of every vanishing
prefactor for the unweighted energy. Fix $1<\alpha<2$ first and then
take $n$ arbitrarily large with $y^{-\delta}\le1/4$. Now
$M_p-M_q\ge3/4$ and $n(M_q-M_r)\le1/4$, so that
$4b^2\mathcal C(p,q,r)\ge 3m-1\ge2m$.
After the time placement above, the resulting smooth solution satisfies
\[
 \frac{d}{dt} E_m(\theta(t))>
 \frac{m}{12H_m} A_\alpha(\theta(t)) E_m(\theta(t)).
\]
The data here depend on the exponent and frequency.
The estimate concerns the instantaneous rate at one time.

\section{Steady periodic strips with a hyperbolic point in a plateau}
\label{ss:sec}

The zero eigenvalue at the periodic threshold also gives stationary
solutions. We show that the expansion exponent at the origin is a
sharp global upper bound for the exponential rate of the derivative
of their flow. The estimates hold for both time directions. They
apply to the steady field itself and to passive transport by it.

\begin{theorem}\label{ss:steady}
Fix $1<\alpha<2$ and the profile $b$ of Section~\ref{fs:sec}.
For all sufficiently large integers $n$ and $0<r\le r_*$ there
are $\lambda=\lambda_n(r)$, $\delta=\lambda/n$ and a smooth real
steady solution $\theta_r$ of mean zero of the unforced equation
on $(\mathbb R/2\pi\mathbb Z)^2$. The constant $r_*>0$ is
independent of $n$. The function $\lambda_n$ is real analytic and
even near zero, with
\begin{equation}\label{ss:parameters}
 \lambda_n(0)=\kappa_0+O(n^{-1-\alpha}),\qquad
 \lambda_n(r)=\lambda_n(0)+O(r^2).
\end{equation}
The scalar is even in each coordinate with horizontal period $2\pi/n$,
is constant on $|z_2|\le 3\delta/4$, and differs from the steady
strip $\theta_b$ in \eqref{fs:period-scalar} at this $\delta$ by at
most $C_m r\delta^{\alpha-m}$ in $C^m$ for every integer $m\ge0$.

Let $u_r=J\nabla\Lambda^{\alpha-2}\theta_r$ and let $\Phi_t$ be
its flow. The origin is a stagnation point and
\begin{equation}\label{ss:matrix}
 \nabla u_r(0)=
 \begin{pmatrix}0&a_r\\r b_r&0\end{pmatrix},\qquad
 a_r=\beta_0+O(n^{-1-\alpha}+r),\quad b_r\asymp1,\qquad
 \sigma_r=\sqrt{r a_r b_r}\asymp\sqrt r .
\end{equation}
There are constants $c>0$ and $C_m<\infty$, independent of $n,r,t$,
such that, with
\[
 \mathcal W(t,z)=\sigma_r |t|
   -c\sqrt r\int_{\min(0,t)}^{\max(0,t)}
               (1-\cos(n(\Phi_u(z))_1))\,du ,
\]
one has for all $z$, all real $t$ and all integers $m\ge1$,
\begin{equation}\label{ss:flow}
 \|D^m\Phi_t(z)\|\le C_m\delta^{1-m}r^{-m/2}
                           \exp(m\mathcal W(t,z)).
\end{equation}
In particular for each fixed member of the family
\[
 \lim_{|t|\to\infty}\frac{\log\sup_z\|D\Phi_t(z)\|}{|t|}
  =\sigma_r,\qquad
  |D\Phi_t(0)e_1|\ge\cosh(\sigma_r t).
\]
The same solution is smooth for every time.
\end{theorem}

\subsection{Bifurcation from the neutral mode}

Use $X=z_1/\delta$, $Y=z_2/\delta$, $x=\lambda X=nz_1$ and
$\mathsf L=2\pi n/\lambda$. The scaled scalar $W$ is as in
\eqref{nl:profile}, extended periodically with period $\mathsf L$
in $Y$. Its graph is $Y=y+Z(x,y)$ with $Z$ even in $x$, odd in
$y$, and of zero horizontal mean for every $y$. Under these symmetries
$W$ and its potential are even in each coordinate.
By Lemma~\ref{nl:level}, it suffices that the potential on each graph
be independent of $x$. Let $I=E_+$, extend $g(x,\cdot)$ from $I$ evenly
to $E$, and write $Z=jg$. The nonlinear equation is
\begin{equation}\label{ss:F}
 F(\lambda,g)=
  \left.P_{\ne0}\mathcal D^{\rm per}(jg)\right|_I=0,
\end{equation}
where $P_{\ne0}$ deletes the horizontal mean. Vanishing on the other
band follows from the symmetries. All integer horizontal harmonics
in $x$ are admissible because $\lambda\mathsf L=2\pi n$.

Fix a positive number $\beta$. Use the real Banach space $\mathcal X$
of even functions of $x$ on $I$ with norm
\[
 \left\|\sum_{k\ge1}g_k(y)\cos(kx)\right\|_{\mathcal X}
   =\sum_{k\ge1} e^{2\beta k}
             \big((1+k)\|g_k\|_\infty+\|g_k'\|_\infty\big)
\]
and zero mean. This is the first-order norm of Section~\ref{nl:sec}
on this symmetry class up to equivalent weights.

\paragraph{Analyticity with the period constraint.}
The map in \eqref{ss:F} is real analytic near $(\kappa_0,0)$,
with a common neighborhood and bounds for all large $n$.
For clarity, the period and the frequency vary together here. Set
$u=\lambda r_{\rm hor}$ in the horizontal integration defining the
potential, so its limits are $-\pi n,\pi n$ and the phases are
$e^{-iku}$. Including the Jacobian, the kernel for the Taylor forms
is
\[
 \mathcal K_\lambda(u,v)=
 \lambda^{\alpha-1} n^{-\alpha}
              G_{\mathbb T^2}(u/n,\lambda v/n).
\]
For complex $\lambda$ in a sufficiently small disc about $\kappa_0$,
real $|v|\le3$ and $|u|\le\pi n$, this kernel obeys
\begin{equation}\label{ss:analytic}
 \frac{|\partial_v^{a-1}\mathcal K_\lambda(u,v)|}{a!}
       \le C_0^a |(u,v)|^{-\alpha-a+1}\qquad(a\ge1,\ (u,v)\ne0).
\end{equation}
Indeed on $|w-v|\le c_0|(u,v)|$ the singular term is a multiple
of $\lambda^{\alpha-1}(u^2+\lambda^2 w^2)^{-\alpha/2}$.
Its denominator before taking the power has real part at least
$c|(u,v)|^2$. The regular term is $O(n^{-\alpha})$ on the same
disc, using the analytic remainder at unit scale in the proof of
\eqref{nl:E}, with $c_0$ small and $n$ large. Apply Cauchy's estimate.
The horizontal mean of the potential at $g=0$ drops out of $F$.
For all positive orders, \eqref{ss:analytic} and the proof of
\eqref{nl:free}--\eqref{nl:total} give norm-convergent multilinear
series in $\mathcal X$ and the same bounds for small complex
changes of $\lambda$. This proves the claimed analytic dependence
by uniform convergence, with all powers of the parameter estimated
on a smaller disc.

\paragraph{The simple crossing.}
Write $F(\lambda,g)=-\mathcal B_\lambda g+\mathcal N_\lambda(g)$
where $\mathcal N$ starts at order two. On the $k$-th cosine
coefficient,
\[
 \mathcal B_{\lambda,k}=
 U^{\mathsf L}-T^{+,\mathsf L}_{k\lambda}
      =D_{k\lambda,0}^{\mathsf L}\qquad(k\ge1).
\]
Indeed $p(jg)=\rho g$ on $E$, so the linearized potential uses the
even kernel. Put $\lambda_*=\lambda_n(0)$ equal to the zero of the
periodic crossing constructed in the proof of Theorem~\ref{fs:torus}
at $\mu=0$, and $\mathsf L_*=2\pi n/\lambda_*$. Let $v_*$ be the
positive unit null function of $\mathcal B_{\lambda_*,1}$ on
$\mathcal H=L^2(I,\nu)$. The periodic perturbation estimates
\eqref{fs:Uerror} and \eqref{fs:period-Gerror} hold also in one
$\lambda$ derivative. Thus the simple eigenvalue and its derivative
converge to those in Theorem~\ref{fs:band} near $\kappa_0$.
In particular
\begin{equation}\label{ss:slope}
 \langle v_*,(\partial_\lambda\mathcal B_{\lambda,1})_{\lambda_*}
          v_*\rangle\ge c>0 .
\end{equation}
The same regularity and convergence argument as in the proof of
\eqref{fs:period-graph} gives $v_*\ge c$ and
$\|v_*\|_{C^m}\le C_m$ for each $m$. The restriction to $v_*^\perp$
is uniformly positive in forms, and so are all the blocks $k\ge2$.

Let $V(x,y)=v_*(y)\cos x$, $\ell(g)=\langle v_*,g_1\rangle$ and
$\mathcal P g=V\ell(g)$. Define
$\mathcal R=(\mathcal B_{\lambda_*}|_{\ker\ell})^{-1}(1-\mathcal P)$
coefficient by coefficient. This map is uniformly bounded on
$\mathcal X$. In fact the $L^2(\nu)$ bound on each block lifts to
a $C^m(I)$ bound with constant $C_m$ independent of $k,n$, by
writing $\mathcal B_{\lambda_*,k}g_k=h_k$ as
$g_k=(U^{\mathsf L_*})^{-1}(T^{+,\mathsf L_*}_{k\lambda_*}g_k+h_k)$
and iterating as in Proposition~\ref{fs:res}. Here $h_k$ already
incorporates the complementary projection. Apply the $C^0$ bound
to the term with weight $1+k$ and the $C^1$ bound to the derivative.

\paragraph{Solving the complementary and scalar equations.}
Write $g=-r V+w$ with $\ell(w)=0$. The complementary equation is
\begin{equation}\label{ss:iteration}
 w=\mathcal R\big((\mathcal B_{\lambda_*}-\mathcal B_\lambda)
                    (-rV+w)+\mathcal N_\lambda(-rV+w)\big).
\end{equation}
For $|\lambda-\lambda_*|,|r|$ sufficiently small this is a contraction
on a fixed small ball about zero in $\ker\ell$, by the uniform
bounds just proved and $\mathcal N_\lambda'(0)=0$. Iteration from
zero gives a real analytic $w(\lambda,r)$ with
$\|w\|_{\mathcal X}\le C|r|(|\lambda-\lambda_*|+|r|)$.
The remaining equation is
\[
 \mathcal H_*(\lambda,r)=
 r^{-1}\ell\big(F(\lambda,-rV+w(\lambda,r))\big)=0.
\]
The quotient is analytic across $r=0$ since $w(\lambda,0)=0$.
At $(\lambda_*,0)$ it vanishes and its $\lambda$ derivative equals
the left side of \eqref{ss:slope}, because
$\partial_r w(\lambda_*,0)=0$ and $\ell\mathcal B_{\lambda_*}=0$.
The scalar implicit function theorem gives $\lambda=\lambda_n(r)$.
The existence interval and bounds for the first two derivatives
are uniform in $n$ by \eqref{ss:slope} and the uniform analytic
bounds, which also follow for $w$ by the same complex contraction.
Translation $x\mapsto x+\pi$ preserves the symmetry space, commutes
with the equations and changes the sign of the first coefficient.
Uniqueness gives $\lambda_n(-r)=\lambda_n(r)$, proving
\eqref{ss:parameters} and $\|w\|_{\mathcal X}\le Cr^2$.

\paragraph{All vertical derivatives at one amplitude.}
We verify that this branch is smooth without decreasing $r_*$
at each order. For a series $f$ write
\[
 [f]_{m,\gamma}=\sum_{k\ge1}e^{\gamma k}
                         \|\partial_y^m f_k\|_{C^0(I)}.
\]
For every $m\ge1$, $\gamma>0$,
\begin{equation}\label{ss:top-inverse}
 [\mathcal R f]_{m,\gamma}
     \le C[f]_{m,\gamma}+C_m\sum_{i<m}[f]_{i,\gamma},
\end{equation}
with the first constant independent of $m$. To see this,
differentiate the equation for $g_k$ above, moving all convolution
derivatives onto the even extension of $\rho g_k$. The new leading
term is the convolution of $\rho g_k^{(m)}$ on $I$ and its
reflected copy with sign $(-1)^m$. For $|y-z|<\varepsilon_1$
the integral of the absolute kernel against the bounded density is
at most $C\varepsilon_1^{2-\alpha}$. Choose $\varepsilon_1$ so that
this part is absorbed by the lower bound on $U^{\mathsf L_*}$.
On the remaining region integrate by parts once, including the
boundary contributions at distance $\varepsilon_1$. This costs only
$C_m\|g_k\|_{C^{m-1}}$ by the differentiated kernel bounds away
from zero. The derivatives of the rank-one subtracted term at $k=1$
are bounded by $C_m\|f_1\|_{C^0}$. The lower-order inverse estimates
prove \eqref{ss:top-inverse}.

Let $w^{(a)}$ be the iterates of \eqref{ss:iteration} from zero at
$\lambda_n(r)$, and set $g^{(a)}=-rV+w^{(a)}$.
They satisfy $\|g^{(a)}\|_{\mathcal X}\le C|r|$ and
$\|w^{(a)}\|_{\mathcal X}\le Cr^2$ uniformly.
For $m\ge1$ put $\gamma_m=\beta(1+1/m)$. We claim
\begin{equation}\label{ss:wj}
 [w^{(a)}]_{m,\gamma_m}\le C_m r^2\qquad(a\ge0).
\end{equation}
The case $m=1$ is proved. Suppose it holds through $m-1$.
In $\partial_y^m\mathcal N_\lambda(g^{(a)})$, move derivatives to
$p$ and to the inputs by common vertical translation as in
Lemma~\ref{nl:one}. In each term of degree $j\ge2$ with all $m$
derivatives on one input, that input is the free factor of
\eqref{nl:free}. The total bound at radius $\gamma_m$ for these
terms is
\[
 \sum_{j\ge2} j C_0^j(C|r|)^{j-1}[g^{(a)}]_{m,\gamma_m}
 \le C'|r|[g^{(a)}]_{m,\gamma_m},
\]
where $C'$ is independent of $m$. In the remaining terms take an
input with the largest number of derivatives as the free factor.
If $m\ge3$, every other differentiated input has at most $m-2$
vertical derivatives. Its extra first-order norm is covered by
the induction hypothesis, using $\gamma_{m-1}-\gamma_m>0$ for
a horizontal derivative. Undifferentiated inputs keep the uniform
first-order bound. For $m=2$ the only exceptional split is $(1,1)$.
With the first differentiated input free, one needs a second
vertical derivative of the other input or a horizontal derivative
of its first derivative. The former gives an extra
$C|r|[g^{(a)}]_{2,\gamma_2}$, with the sum over input choices
bounded by the corresponding series with $2j^2$ in place of $j$.
The latter uses the radius gap. All lower-order terms together cost
$C_m r^2$, since at most $m$ factors use order-dependent constants
and sums of polynomials in $j$ against $(C_0 C|r|)^j$ converge.
The linear difference in \eqref{ss:iteration} has leading bound
$C|\lambda-\lambda_*|[g^{(a)}]_{m,\gamma_m}$ by the Cauchy estimate
in $\lambda$ for \eqref{ss:analytic}, and lower-order cost $C_m r^2$.
The same estimates through order $m-1$ bound the lower terms in
\eqref{ss:top-inverse}. Hence
\[
 [w^{(a+1)}]_{m,\gamma_m}\le C_m r^2+
                C'' |r| [w^{(a)}]_{m,\gamma_m}
\]
with $C''$ independent of $m$. These estimates applied successively
also justify differentiability of the iterates, by convergence of
the differentiated multilinear sums. Taking $C'' r_*\le1/2$
proves \eqref{ss:wj}. Compactness on $I$ for each coefficient using
one additional derivative, and the positive horizontal radius,
pass the bounds to the limit. In particular, on the two bands,
\begin{equation}\label{ss:profile}
 Z_r(x,y)=-r j(y)v_*(|y|)\cos x+O_{C^m}(r^2)
                  \quad\text{for every }m .
\end{equation}

\subsection{Velocity of the steady solutions}

Let $W_r$ be the scaled profile reconstructed from $Z_r$.
By \eqref{ss:F} and the graph identity \eqref{nl:graph}, $W_r$
is steady for the periodic velocity with no exterior field.
It is smooth by \eqref{ss:profile} and flatness of the density at
the endpoints. Its average equals that of $b^{\mathsf L}$, since
the horizontal mean of the displacement of each label is zero.
Thus $\theta_r(z)=\delta^\alpha(W_r(z/\delta)-\bar b)$, with
$\bar b$ as in \eqref{fs:period-scalar}, solves the original
equation. Inversion of the graphs gives
$\|W_r-b^{\mathsf L}\|_{C^m}\le C_m r$ and the claimed estimates
for the physical scalar.

Write $\psi_r=\Lambda^{-s}W_r$ in the scaled coordinates, with
zero constant mode, $s=2-\alpha$, and let $\psi_b$ be the potential
of the flat strip at the same period. Uniformly in the large
period, for $|Y|\le\mathsf L/2$ and $l\ge0$,
\begin{equation}\label{ss:potential}
 |\nabla^l\psi_b(Y)|+
 r^{-1}|\nabla^l(\psi_r-\psi_b)(X,Y)|
       \le C_l (1+|Y|)^{-q-l}.
\end{equation}
For $|Y|\le3$ transfer the derivatives to the sources, which are
supported on $|Y|\le5/4$ in the central cell. The kernel in that
range is bounded in absolute value by
$C|(X,Y)|^{-\alpha}+C\mathsf L^{-\alpha}$ in the central cell,
with bounded integral over each strip of fixed height since
$1<\alpha<2$. For $|Y|>3$ differentiate the kernel instead.
Its $l$-th derivatives are bounded by
$C_l\,\operatorname{dist}((X,Y),\mathsf L\mathbb Z^2)^{-\alpha-l}$
by scaling and smoothness off the pole. The vertical distance to
the support modulo $\mathsf L$ is comparable to $|Y|$, giving
\eqref{ss:potential} by horizontal integration.

In the inner plateau $|Y|\le1/2$ expand the potential more precisely:
\begin{equation}\label{ss:core}
 \psi_r(X,Y)=\psi_b(Y)-r A(Y)\cos(\lambda X)+r^2 E_r(\lambda X,Y),
 \qquad
 A(Y)=\int_E G_{\lambda_*}^{\mathsf L_*}(Y-y)
                      \rho(y)v_*(|y|)\,dy .
\end{equation}
Here $E_r$ is even in each variable with all its derivatives bounded
uniformly. Indeed the change in scalar to first order is
$-r\rho(Y)v_*(|Y|)\cos(\lambda X)$ by \eqref{ss:profile}.
The remainder is $O_{C^l}(r^2)$ by smooth graph inversion, or one
can integrate the potential directly between the displaced and flat
interfaces. Replacing the kernel in the leading coefficient by its
value at $\lambda_*$ uses \eqref{ss:parameters} and
\eqref{fs:period-Gerror} away from the origin. The angular argument
$\lambda X$ stays unchanged. The coefficient $A$ is even and
$A(0)\asymp1$ by positivity of $v_*$ and \eqref{fs:kernels}.

The physical velocity is $\delta J\nabla\psi_r(z/\delta)$.
Evenness gives stagnation at the origin and zero diagonal entries
of its derivative there. The remaining entries in \eqref{ss:matrix}
are
\[
 a_r=-\partial_Y^2\psi_r(0,0)=(U^{\mathsf L})'(0)+O(r),\qquad
 b_r=r^{-1}\partial_X^2\psi_r(0,0)=\lambda_*^2 A(0)+O(r).
\]
This proves \eqref{ss:matrix} by \eqref{fs:shear} and \eqref{fs:Uerror}.

\subsection{A global flow estimate at the central exponent}

Use variables $(X,Z)=(z_1/\delta,z_2/(\delta\sqrt r))$ and time
$\tau=\sqrt r\,t$ in this subsection. Here $Z$ denotes a scaled
vertical coordinate, distinct from the graph $Z_r$. The flow in
these variables has vector field
\[
 \mathfrak v(X,Z)=
 \left(-r^{-1/2}\partial_Y\psi_r(X,Y),
            r^{-1}\partial_X\psi_r(X,Y)\right),\qquad Y=\sqrt r\,Z .
\]
From \eqref{ss:potential} its derivatives of positive order are
uniformly bounded. For the first component of the flat part, at
least one vertical derivative must be taken to obtain a nonzero
term, and this supplies $\sqrt r$. Write
$\gamma_r=\sigma_r/\sqrt r=\sqrt{a_r b_r}\asymp1$ and
$\mathfrak d(X)=1-\cos(\lambda X)$.

\paragraph{Trajectories near the central line.}
For $|Y|\le\eta$ with $\eta>0$ fixed sufficiently small,
\eqref{ss:core} gives
\begin{equation}\label{ss:jac}
 D\mathfrak v=
 \begin{pmatrix}0&a_r\\ b_r\cos(\lambda X)&0\end{pmatrix}
                 +O\big(Y^2+r\mathfrak d(X)\big).
\end{equation}
For the upper-right entry use evenness in $Y$ and subtract the
value at the origin. The $X$ dependence of this entry is $O(r)$
in $C^2$ and even. For the lower-left entry the leading cosine is
exact at $Y=0$ up to an $O(r)$ correction. After subtracting the
actual value at zero times the cosine, that correction vanishes
to second order at each $\lambda X\in 2\pi\mathbb Z$. The diagonal
entries are bounded by $C\sqrt r |Y||\sin(\lambda X)|$ by the two
reflections. These facts imply \eqref{ss:jac}.

Conjugate the variational equation by
$\operatorname{diag}(1,\sqrt{a_r/b_r})$. The symmetric part of
the leading matrix has norm
$\gamma_r(1+\cos(\lambda X))/2$. The conjugating matrices and
their inverses are bounded. For either time direction the upper
bound for the logarithmic derivative of the conjugated length,
per unit elapsed scaled time, is therefore
\begin{equation}\label{ss:log}
      \gamma_r-c_1\mathfrak d(X)+C r Z^2
\end{equation}
with $c_1>0$ uniform if $r_*$ is small.

The last term can be absorbed after integration. Indeed
$\mathfrak v_2\sin(\lambda X)\ge0$ by \eqref{ss:core}, since
$A(Y)\ge c$ there and the derivative of the even periodic
remainder vanishes at $\lambda X\in\pi\mathbb Z$.
Also $cZ^2\le Z\mathfrak v_1\le C Z^2$ by \eqref{fs:shear},
\eqref{fs:Uerror}, \eqref{ss:core} and evenness in $Y$. Along a
trajectory in the region, in forward time,
\[
 \frac{d}{d\tau}(Z\sin(\lambda X))
   =\mathfrak v_2\sin(\lambda X)+
                      \lambda Z\mathfrak v_1\cos(\lambda X)
   \ge c Z^2-C Z^2\mathfrak d(X).
\]
On any time interval $J$ spent entirely in this region it follows that
\[
 r\int_J Z^2\,d\tau
 \le C\eta\sqrt r+C\eta^2\int_J\mathfrak d(X)\,d\tau .
\]
This inequality is independent of which endpoint of $J$ is the
initial time. Fix $\eta$ small enough to absorb the last term
in the integral of \eqref{ss:log}. Thus the derivative in the
scaled coordinates satisfies
\begin{equation}\label{ss:first}
 \|D\widetilde\Phi_J\|\le C
     \exp\left(\gamma_r|J|-c\int_J\mathfrak d(X)\,d\tau\right)
\end{equation}
for the flow map between the endpoints in either order.

\paragraph{Other trajectories.}
Use $|Y|$ for the distance to zero on the vertical circle.
Take a fixed large $R>3$ with $3R<\mathsf L/2$ by choosing the
minimum $n$ large. On $|Y|\ge R$, \eqref{ss:potential} gives
$\|D\mathfrak v\|\le C R^{-q-2}\le\gamma_r/2$
for $R$ large, since the flat potential depends only on $Y$.
This implies \eqref{ss:first}, after reducing $c$ so that
$2c\le\gamma_r/2$.

Consider next $\eta/8\le|Y|\le3R$. Here
$|\partial_Y\psi_r|\ge c_{\eta,R}>0$. Indeed $U(Y)>0$ for
$Y>0$ by the strict decrease of $G_0$ in distance, and its
periodization converges locally to $U$ by the argument of
\eqref{fs:Uerror}. Use the coordinates
$(X,H)$ with $H=\psi_r(X,Y)/\sqrt r$. The derivative of this
coordinate change from $(X,Z)$ and its inverse are bounded by
\eqref{ss:potential}. In these coordinates $H$ is constant and
$X'=\mathfrak v_1(X,Z(X,H))=:V(X,H)$ has absolute value
comparable to $1/\sqrt r$. Also
$|\partial_H V|=|\partial_Y^2\psi_r/\partial_Y\psi_r|\le C_{\eta,R}$.
For variations at fixed $H$, the scalar variational multiplier between
two times is the ratio of the final and initial values of $V$,
as is seen by differentiating $V$ along the trajectory.
Variation of constants now bounds the full derivative by
$C_{\eta,R}(1+|J|)$. Thus \eqref{ss:first} holds also on such
intervals, since its exponent is at least $\gamma_r|J|/2$.

There is no loss from repeated transitions between regions. Each
trajectory stays in one of the three overlapping regions for all
time. To prove this, note that the flat potential is strictly
decreasing for $0<Y<\mathsf L/2$. For $0<Y\le2$ this follows
from $U(Y)>0$, $U'(0)>0$ and convergence in $C^1$ with the odd
symmetry. For $2\le Y<\mathsf L/2$ use the pairing
\[
 U^{\mathsf L}(Y)=\sum_{j\ge0}
 \left(U(j\mathsf L+Y)-U((j+1)\mathsf L-Y)\right)>0.
\]
Here $U$ is strictly decreasing on $[2,\infty)$ by
\eqref{fs:kernels} and the odd density. Differences of flat
potential values between any two distinct fixed nonnegative
heights up to $3R$ have a positive lower bound for large $n$.
Since $\|\psi_r-\psi_b\|_\infty\le Cr$ and $\psi_r$ is conserved,
trajectories with initial $|Y|\le\eta/4$ stay in $|Y|\le\eta$,
those with initial $|Y|\ge2R$ stay in $|Y|\ge R$, and the
remaining trajectories stay in $\eta/8\le|Y|\le3R$.
Thus \eqref{ss:first} holds on the whole torus.

\paragraph{Higher derivatives.}
For a trajectory let $W(J)$ denote the exponent in
\eqref{ss:first}. It is additive on adjacent time intervals and
$W(J)\ge c_2|J|$ with $c_2>0$. By induction the order $m$
derivative of the scaled flow is bounded by $C_m e^{mW(J)}$.
Indeed the inhomogeneous terms in the order $m\ge2$ variational
equation are products of lower derivatives of total order $m$
with bounded derivatives of $\mathfrak v$. Parameterize the path
by elapsed scaled time $u$ and split $J$ into the elapsed and
remaining intervals $J_u,J^u$. Variation of constants bounds the
order $m$ derivative by
\[
 C_m\int_0^{|J|} e^{W(J^u)+m W(J_u)}\,du
 \le C_m e^{mW(J)}\int_0^{|J|}
                 e^{-(m-1)c_2(|J|-u)}\,du .
\]
This proves the induction for either time direction. Returning
to physical coordinates costs one factor $\delta$ on the output
and at most $(\delta\sqrt r)^{-1}$ for each input, which proves
\eqref{ss:flow}. At zero the derivative is the exponential of the
constant matrix in \eqref{ss:matrix}. Its first diagonal entry is
$\cosh(\sigma_r t)$, proving the last assertions of
Theorem~\ref{ss:steady}.\hfill$\square$

\subsection{Sharpness at each order}

\begin{corollary}\label{ss:lower}
For every integer $m\ge1$ there are constants $T_m,c_m>0$
independent of $n,r$ such that
\[
 \sup_z\|D^m\Phi_t(z)\|\ge c_m\delta^{1-m}r^{-m/2}
                            \exp(m\sigma_r|t|)
                  \qquad(\sqrt r\,|t|\ge T_m).
\]
\end{corollary}
\begin{proof}
Work on the lift in the scaled variables $(X,Z)$ and put
$T=\sqrt r\,|t|$, $\gamma=\gamma_r$, $P=2\pi/\lambda$.
Fix $B>0$. For $T$ sufficiently large in terms of $B$, a trajectory
from $(0,Z_0)$, $0\le Z_0\le B e^{-\gamma T}$, cannot reach either
line $X=\pm P$ by elapsed scaled time $T$ in either direction.
Indeed it stays in the inner region. There the stream function at
$X=0$ decreases strictly with $|Y|$, as
$Z\mathfrak v_1\ge cZ^2$. Thus at a crossing at elapsed time
$u\le T$ one has $|Z(u)|=Z_0$ by conservation and periodicity.
The endpoints are within $Z_0$ of the distinct equilibria
$(0,0)$ and $(\pm P,0)$, respectively. Flowing from each endpoint
to the midpoint of the time interval and using the global bound
\eqref{ss:first}, that midpoint is within
$C e^{\gamma u/2} Z_0\le CB e^{-\gamma T/2}$ of each equilibrium.
This contradicts their uniform separation.

For a fixed time direction let $F(w)$ denote the lifted first
coordinate at elapsed time $T$ from $(0,e^{-\gamma T}w)$.
On $[0,B]$ one has $|F|\le P$, whereas by \eqref{ss:matrix}
\[
 |F'(0)|=e^{-\gamma T}\sqrt{a_r/b_r}\sinh(\gamma T)\ge c .
\]
For $m\ge2$ the Taylor polynomial of degree $m-1$ at zero,
rescaled to $[0,1]$, has derivative at zero bounded by a constant
times its supremum norm by finite-dimensional norm equivalence.
The Taylor remainder therefore gives
\[
 |F'(0)|\le C_m\left(P/B+B^{m-1}\|F^{(m)}\|_\infty\right).
\]
Take $B=B_m$ large enough, then $T\ge T_m$, to get
$\|F^{(m)}\|_\infty\ge c_m$. For $m=1$ this already holds.
Undoing the scaling gives exactly the claimed factor
$\delta(\delta\sqrt r)^{-m} e^{m\gamma T}$ from the $m$-th
vertical derivative of the first output.
\end{proof}

\section{Kinetic energy and the scalar invariants}\label{ki:sec}

Write $s=2-\alpha$, $q=\alpha-1=1-s$ and assume $0<s<1$.
We use normalized spatial means $\langle\cdot\rangle$ and the
corresponding $L^2$ norm. For a smooth real mean-zero scalar $f$ put
\begin{equation}\label{ki:energies}
 \mathcal H(f)=\tfrac12\langle f\Lambda^{-s}f\rangle
             =\tfrac12\|\Lambda^{-s/2}f\|_2^2,\qquad
 \mathcal K(f)=\langle|J\nabla\Lambda^{-s}f|^2\rangle
             =\|\Lambda^q f\|_2^2 .
\end{equation}
Thus $\mathcal K$ is twice the kinetic energy per unit area.
The identities follow by Parseval, with the multiplier set to zero at
frequency zero. Along a smooth solution the flow preserves area, hence
the entire value distribution of the scalar. With $\psi=\Lambda^{-s}\theta$,
self-adjointness and integration by parts give
\[
 \frac{d}{dt}\mathcal H(\theta)
 =-\langle \psi\,u\cdot\nabla\theta\rangle
 =\langle\theta\,u\cdot\nabla\psi\rangle=0,\qquad u=J\nabla\psi .
\]
We first compute a strict kinetic gain along a single solution. We then
ask whether the conserved quantities give any finite upper bound for
$\mathcal K$ across a class of solutions.

\subsection{A quadratic gain from the first two Fourier shells}

Set $d=s/2$ and introduce the constants and function
\begin{equation}\label{ki:gap}
 c=\frac{2^{1-d}-1}{2^d-1},\qquad
 G(x)=x^q-c-(1-c)x^{-d}\quad(x>0),\qquad
 D=\frac{1-2^{-d}}4 .
\end{equation}
\begin{proposition}\label{ki:gain}
For the initial scalar $f(x,y)=\cos x+\cos(x+y)$, the unique maximal
smooth solution satisfies $\mathcal K(\theta(t))\ge\mathcal K(f)$
throughout its lifespan. Moreover,
\begin{equation}\label{ki:asymptotic}
 \lim_{t\downarrow0}
 \frac{\mathcal K(\theta(t))-\mathcal K(f)}{t^2}
      =2G(5)D^2>0 .
\end{equation}
In particular, on some nonempty interval $0<t<\varepsilon$ strictly
inside the lifespan, the gain is greater than $G(5)(D/2)^2t^2$.
\end{proposition}

\begin{proof}
Theorem~\ref{lt:local} gives the solution on a positive time interval.
For $z=x^d$ the relation $q=1-2d$ yields
\[
 x^dG(x)=z^{(1-d)/d}-1-c(z-1).
\]
The last two terms subtract the secant line of the power function
through $z=1$ and $z=2^d$. The exponent exceeds one. Thus $G(1)=G(2)=0$
and $G(x)>0$ for $x>2$. Every nonzero lattice frequency has squared
length either $1$, $2$ or greater than $2$. By Parseval and the
conservation of $\|\theta\|_2^2$ and $\mathcal H(\theta)$,
\begin{align}
 \mathcal K(\theta(t))-\mathcal K(f)
 &=\mathcal K(\theta(t))-c\|\theta(t)\|_2^2
                      -2(1-c)\mathcal H(\theta(t))\nonumber\\
 &=\sum_{k\ne0}G(|k|^2)|\widehat\theta(t,k)|^2\ge0 .
 \label{ki:gainseries}
\end{align}
The first equality uses the Fourier support of $f$.

Write $p=(1,0)$, $v=(1,1)$ and $r=p+v$. The nonzero coefficients of
$f$ are $1/2$ at $\pm p,\pm v$. With
$a\wedge b=a_1b_2-a_2b_1$, the equation at time zero gives
\[
 \partial_t\widehat\theta(0,k)=
 \sum_{\substack{a+b=k\\a\ne0}}
       (a\wedge b)|a|^{-s}\widehat f(a)\widehat f(b).
\]
The two ordered pairs producing $r$ contribute $1/4$ and $-2^{-d}/4$,
giving $D$. The same holds at $-r$. Collinear pairs have zero wedge
and the remaining outputs $\pm(p-v)$ have squared length one.

In \eqref{ki:gainseries} every nonzero weight multiplies a mode with
zero initial coefficient. After division by $t^2$ we may thus use the
squared modulus of the difference quotient at every mode. On a closed
smooth interval $[0,S]$ the quotient is bounded by
$\sup_{0\le u\le S}|\partial_t\widehat\theta(u,k)|$, which decays faster
than every power of $|k|$ by spatial integration by parts. The weights
grow at most quadratically. Dominated convergence now gives
\eqref{ki:asymptotic}, including the factor two from the conjugate pair.
\end{proof}

\subsection{Steady shears with two prescribed invariants}

Every smooth periodic mean-zero scalar depending only on $x$ gives a
global steady solution. Its potential also depends only on $x$, so
its velocity is vertical.
\begin{proposition}\label{ki:two}
For each $1<\alpha<2$ there is a sequence of smooth mean-zero steady
solutions with $\|f\|_2^2=1$, $\mathcal H(f)=1/4$ and
$\mathcal K(f)\to\infty$.
\end{proposition}
\begin{proof}
For positive integers $n$ so large that $\sigma=n^{-s}<1/2$ put
\[
 f=A\cos x+B\cos(nx),\qquad
 A=\sqrt{\frac{1-2\sigma}{1-\sigma}},\qquad
 B=\sqrt{\frac1{1-\sigma}} .
\]
Orthogonality gives
\[
 \|f\|_2^2=\frac{A^2+B^2}2=1,\qquad
 \mathcal H(f)=\frac{A^2+\sigma B^2}4=\frac14 ,
\]
and
\[
 \mathcal K(f)=\frac{A^2+n^{2q}B^2}2\ge\tfrac12 n^{2q}.
\]
\end{proof}

\subsection{Fixing the full value distribution}

One can keep all scalar Casimirs fixed by varying the lengths of
intervals that carry compressed copies of the same function. The length
of a single long interval will set the Hamiltonian.

\begin{theorem}\label{ki:law}
For each $0<\rho<1$ there exist a compactly supported nonatomic
probability measure $\mu_\rho$ on $\mathbb R$ and constants
$c_\rho,C_\rho>0$ with the following property. For every $1<\alpha<2$
and every integer $n\ge \exp(C_\rho/(2-\alpha))$ there is a smooth
real mean-zero steady shear $f=f_{\alpha,n}$ on the torus satisfying
\begin{equation}\label{ki:all}
 \langle F(f)\rangle=\int_{\mathbb R}F\,d\mu_\rho
       \quad\text{for every bounded Borel function }F
\end{equation}
and
\begin{equation}\label{ki:kinetic}
 \|f\|_2^2=1,\qquad \mathcal H(f)=\rho/2,\qquad
 c_\rho n^{2q}\le\mathcal K(f)\le C_\rho n^{2q} .
\end{equation}
The same distribution works for all the exponents in this range.
\end{theorem}

\begin{proof}
We work on the $x$ circle with normalized measure $dx/(2\pi)$, which
gives the same norms as on the torus for these shears. Let $\Pi_1$
project onto the modes $\pm1$. Choose a smooth real function $h$ on
$[0,2\pi]$ with all jets zero at both endpoints and
\begin{equation}\label{ki:pulse}
 \langle h\rangle=0,\qquad \|h\|_2=1,\qquad \|\Pi_1 h\|_2^2>\rho .
\end{equation}
For instance, normalize the function
$\sin x\,\exp(-\delta/(1-\cos x))$ on the open interval and extend it
by zero at the endpoints. Reflection gives zero mean. This function tends to
$\sqrt2\sin x$ in $L^2$ as $\delta\downarrow0$, so a sufficiently small
$\delta$ works. Its value distribution $\mu_\rho$ is compactly supported
and has no atoms, since the function is real analytic and nonconstant
on the open interval.

For $0<\lambda<1$, place one copy $g_\lambda(x)=h(x/\lambda)$ on
$[0,2\pi\lambda]$, extended by zero. Set $\tau=(1-\lambda)/n$.
On each of the $n$ consecutive intervals
$[a_j,a_j+2\pi\tau]$, $a_j=2\pi(\lambda+j\tau)$, $0\le j<n$,
set $w(x)=h((x-a_j)/\tau)$. Extend $w=w_{\lambda,n}$ by zero on
the first interval $[0,2\pi\lambda]$. Flatness makes both pieces
smooth on the circle. Put $f=g_\lambda+w$. Each copy has integral
zero. A change of variables on each interval gives
\[
 \langle F(f)\rangle=(\lambda+n\tau)\langle F(h)\rangle
                     =\int_{\mathbb R}F\,d\mu_\rho .
\]
This proves \eqref{ki:all} and $\|f\|_2^2=1$ for every choice of
$\lambda$. For fixed $n$ the map $\lambda\mapsto f$ is continuous
in $L^2$ by bounded convergence.

Choose $0<a<\rho$ and then $a<b<1$ so close to one that
$\|\Pi_1 g_b\|_2^2>\rho$. This is possible by \eqref{ki:pulse} and
$g_b\to h$ in $L^2$. We restrict $\lambda$ to $[a,b]$.
Let $P(x)=\int_0^x h(y)\,dy$ and form a periodic primitive $W$ of $w$
using $\tau P((x-a_j)/\tau)$ on each small interval and zero elsewhere.
The mean-zero condition on $h$ gives $P(2\pi)=0$. Thus
\[
 \|w\|_2^2=1-\lambda,\qquad
 \|\Lambda^{-1}w\|_2^2
 =\|W-\langle W\rangle\|_2^2
 \le n\tau^3\|P\|_2^2\le n^{-2}\|P\|_2^2 .
\]
By H\"older's inequality on the Fourier coefficients, for
$0\le\gamma\le1$,
\begin{equation}\label{ki:primitive}
 \|\Lambda^{-\gamma}w\|_2
 \le \|\Lambda^{-1}w\|_2^\gamma\|w\|_2^{1-\gamma}
 \le M n^{-\gamma},\qquad M=\max(1,\|P\|_2).
\end{equation}

At $\lambda=a$ the norm $\|\Lambda^{-s/2}g_a\|_2$ is at most
$\sqrt a$, since the multiplier is bounded by one. At $\lambda=b$
it is at least $\|\Pi_1 g_b\|_2$, since the multiplier equals one on
the first shell. Increase $C_\rho$ so that
\[
 M\exp(-C_\rho/2)
 <\min\{\sqrt\rho-\sqrt a,\ \|\Pi_1 g_b\|_2-\sqrt\rho\}.
\]
For the stated $n$, \eqref{ki:primitive} with $\gamma=s/2$ shows that
$\|\Lambda^{-s/2}f\|_2$ is strictly below $\sqrt\rho$ at $a$ and
strictly above it at $b$. This norm is continuous in $\lambda$.
An intermediate value therefore gives $\mathcal H(f)=\rho/2$ exactly.

The kinetic bounds are uniform on the whole interval $[a,b]$.
Disjoint interiors of the supports and Fourier duality give
\[
 1-b\le 1-\lambda=\langle f w\rangle
 =\langle\Lambda^q f\,\Lambda^{-q}w\rangle
 \le \mathcal K(f)^{1/2} M n^{-q}
\]
by \eqref{ki:primitive}. In the other direction,
\[
 \|\partial_x f\|_2^2=
 \left(\lambda^{-1}+\frac{n^2}{1-\lambda}\right)\|h'\|_2^2 .
\]
The interpolation bound
$\|\Lambda^q f\|_2\le\|f\|_2^{1-q}\|\partial_x f\|_2^q$
gives the required upper bound after enlarging $C_\rho$.
\end{proof}

The restriction $0<\rho<1$ is sharp at unit scalar square mean.
Positivity excludes $\rho=0$, and equality at $\rho=1$ forces
Fourier support on the first shell, hence $\mathcal K=1$.
For any fixed $0<\rho<1$, interpolation between orders $-s/2$ and
$q$ also gives $\mathcal K\ge\rho^{-2q/s}$. In particular a family
with that energy ratio must pay an increasing kinetic cost as
$\alpha\uparrow2$.

Theorem~\ref{ki:law} rules out a finite upper bound depending only
on the value distribution and Hamiltonian, even at a single fixed
exponent. The shears are distinct steady solutions. Equality of the
value distributions does not assert that a smooth area-preserving flow
connects them. These examples leave open a uniform-in-time kinetic
bound along an individual solution up to a finite maximal smooth time.

\clearpage
\phantomsection

\end{document}